\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Theorem (1+1.664) on the Goldbach Conjecture in Logarithmic Intervals}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Theorem (1+1.664) on the Goldbach Conjecture in Logarithmic Intervals\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}

\title{Theorem $(1+1.664)$ on the Goldbach Conjecture\\in Logarithmic Intervals}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\maketitle
\begin{abstract}
In the terminology of Li and Liu, we prove Proposition $(1+1.664)$
on the Goldbach conjecture. Namely, for every fixed $A>0$, every
sufficiently large even integer $N$ and every interval $I\subset[0,1]$
of length at least $(\log N)^{-A}$, there are $\gg_A |I|N/(\log N)^2$
primes $p$ with $p/N\in I$ and $N=p+rq$, where $q>N^{.055}$ is prime
and either $r=1$ or $r$ is a prime with $N^{.055}<r\le q^{.664}$.

We combine five signed weights before estimating their positive part.
Higher spectral moments give the distribution estimates with shift $N$.
Refining the integrals associated with the seven largest prime factors
of the auxiliary sieve modulus reduces the upper sieve coefficient
and improves the intermediate exponent $1.664333$ to $1.664$.
\end{abstract}
\tableofcontents

\section{Introduction}\label{intro}

\sectionopening{In this section, we state our result on $1+1.664$
and give quantitative bounds at intermediate stages of the proof.
Section~\ref{proofoutlines} explains the common argument.}

Put $L=\log N$, and take $N$ even.
We use the normalization
\[
 C_N=\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
           \prod_{\substack{\ell\mid N\\ \ell>2}}
                    \frac{\ell-1}{\ell-2},\qquad
 \mathfrak S(N)=2C_N,\qquad H_N=C_NN/L^2 ,
\]
where the products run over primes. Let $D_{b,\alpha}(N,I)$
count the primes $p$ with $p/N\in I$ for which $N-p$ is either
a prime greater than $N^\alpha$ or the product of two primes
$N^\alpha<r<q$ with $r\le q^b$.

\begin{theorem}\label{thm:main}
For every fixed $A>0$, for all sufficiently large even $N$
and every interval $I\subset[0,1]$ with $\delta=|I|\ge L^{-A}$,
\begin{equation}\label{eq:main-bound}
 \boxed{D_{.664,.055}(N,I)>.00020207\,\delta H_N.}
\end{equation}
For the same range $D_{2/3,.055}(N,I)>.02230637\,\delta H_N$.
\end{theorem}

Thus in the terminology of Li and Liu~\cite{LL} we obtain
$1+1.664$. Taking $I=[0,1]$ gives
\[
 N=p+rq,\qquad p,q\ \text{prime},\quad q>N^{.055},\qquad
 r\in\{1\}\cup\{\ell\ \text{prime}:N^{.055}<\ell\le q^{.664}\}.
\]
For prime $r$ the upper bound is equivalent to
\[
 r\le q^{.664}
 \quad\Longleftrightarrow\quad r^{208}\le (N-p)^{83}
 \quad\Longleftrightarrow\quad r\le (N-p)^{83/208}.
\]
We first obtain the bounds at $b=2/3$ and $b=.6644$ using a common
upper sieve. Successive subdivisions give $b=.664333$ and finally
$b=.664$ in Corollaries~\ref{cor:delayonly} and~\ref{cor:refined}.

\subsection{How the exponent 0.664 is obtained}

\sectionopening{In this subsection, we explain the dependence on $b$ in
\eqref{eq:sieve-comparison} and the effect of the last change of level in
Section~\ref{sec:capdirect}.}

In units of $|I|H_N$ its main term is
\[
 S-K\bigl(U+\log(1/b)\bigr).
\]
Here $S$ is the lower bound for a signed sum over $p$.
The upper sieve with coefficient $K$ removes two contributions.
The first comes from remainders with at least three prime
factors and has angular integral at most $U$. The second
comes from the pairs $r<q$ with $r>q^b$. Its integral is
$\log(1/b)$, which increases as $b$ decreases.

\begin{lemma}[Rational bounds for the logarithm]\label{lem:log}
For $0<b\le1$, put $z=(1-b)/(1+b)$ and
$P_m(z)=2\sum_{i=0}^{m-1}z^{2i+1}/(2i+1)$. Then for $m\ge1$,
\[
 0\le\log(1/b)-P_m(z)
 \le\frac{2z^{2m+1}}{(2m+1)(1-z^2)}.
\]
\end{lemma}
\begin{proof}
Since $(1+z)/(1-z)=1/b$,
\[
 \log(1/b)-P_m(z)
 =2\int_0^z\frac{t^{2m}}{1-t^2}\,dt
 \le\frac{2}{1-z^2}\int_0^z t^{2m}\,dt .
\]
The integrand is nonnegative. 

\end{proof}

\proofstep{Combining the five weights}
A given remainder $m=N-p$ can occur at several roughness
cutoffs. Write $W_i(m)$ for its contribution at the $i$th
cutoff, including the coefficients of the marked divisors
in Section~\ref{sec:weight}. We use
\[
 \left[\sum_{i=1}^5 W_i(m)\right]_+
 \le \sum_{i=1}^5 [W_i(m)]_+,\qquad [v]_+=\max(v,0).
\]
For example, when an additional cutoff contributes a
negative weight to a positive sum, it reduces the amount
that the upper sieve must remove. We retain this reduction
when integrating over the prime factors of $m$. Among the
$454358$ cells counted in Section~\ref{sec:conclusion},
$22612$ give negative increments.
On the lower side we can still estimate the marked terms
separately. In particular, the order-nine comparison of
Section~\ref{sec:smooth} allows us to recover part of the
contribution of the four-prime terms for singletons and pairs.

\proofstep{The choice of the spectral moment}
The distribution estimate with shift $N$ limits the
levels at which the two sieves can be applied. We select
a squarefree product among the factors of the modulus.
The length of this product determines which moment of
a Hecke polynomial we use. In Section~\ref{sec:PowerArgument}
we obtain two inequalities \eqref{eq:PowerCriterion} for the
same moment parameter. Increasing the parameter improves
one inequality and worsens the other in the range
\eqref{eq:moment-range}. For example, at the upper endpoints
$.236$ and $.61795$ of the two ranges, the fourteenth
moment gives exponents $-.000750$ and less than $-.00090357$.
Both are negative, so the estimate saves a power there.

The signed Hecke estimate in Part~\ref{part:spectral}
also permits the selected product to contain several
primes. In applying it we allow the two copies of this
product in the dispersion sum to have a common divisor.

\proofstep{The change of level at rank seven}
The last saving in the upper sieve illustrates the size
of the improvement needed. Keep the values of $S$ and $U$
from \eqref{eq:signed-angular-contributions} fixed. Before subtracting the
seventh saving in \eqref{eq:seventh-correction}, the coefficient
is $K_6=6.537370714106636916$. At $b=.6644$ we have
\[
 S-K_6\bigl(U+\log(1/b)\bigr)<-.000309.
\]
For the last inequality use the lower estimate of
Lemma~\ref{lem:log} with $m=5$.

At the seventh step we increase the level on a further
set of ordered prime factors, retaining the
conditions at the third and fifth steps. This saves at
least $.000475599184362996$ in the coefficient.
After the contraction and rounding in \eqref{eq:seventh-correction}
we may take $K=6.536896$. We then obtain
\[
 S-K\bigl(U+\log(1/b)\bigr)>.000043056
 \qquad (b=.6644).
\]
Thus the seventh saving changes the sign of this particular
comparison. The remaining margin absorbs the uniform
$o(1)$ in \eqref{eq:sieve-comparison} for sufficiently large $N$. Corollary~\ref{cor:refine} gives the slightly smaller exponent $.6643957$.

\proofstep{From $.6644$ to $.664$}
Lemma~\ref{lem:changeK} quantifies the decrease in $K$ needed to
reduce $b$. For fixed $S,U$ the comparison is positive precisely when
$K<S/(U+\log(1/b))$. At $b=83/125$,
Lemma~\ref{lem:log} with $m=25$ gives
\[
 6.53165<\frac{S}{U+\log(125/83)}<6.53167.
\]
We refine the integration in Section~\ref{sub:refined}, keeping
the signed weights, sieve levels and spectral moments fixed.
The following lower bounds are in units of $\delta H_N$.
\[
 \begin{array}{l|c|c|c}
 \text{Refined integrals}&K&b&\text{lower bound}\\ \hline
 \text{None}&6.536896&.6644&.00004305\\
 \text{Seventh delay only}&6.536878065&.6643943&.0000003011\\
 \text{Also ranks three and four}&6.536065800&.664333&.0000007687\\
 \text{All five ranks}&6.531388256&.664&.00020207
 \end{array}
\]
Corollary~\ref{cor:delayonly} gives the two intermediate bounds.
The last subdivision replaces each former integral estimate on
its own region. In particular, we use just one estimate for
the seventh correction. Proposition~\ref{prop:fine} gives the final
coefficient and Corollary~\ref{cor:refined} gives the corresponding count.

\subsection{Comparison with earlier results}

\sectionopening{In this subsection, we compare our bounds with the two
results of Li and Liu. We also indicate how earlier sieve estimates
enter the argument of Part~\ref{part:spectral}.}

\proofstep{Unequal prime factors}
Li and Liu~\cite[Theorem~1.1 and (1.6)]{LL} prove Proposition
$(1+1.9)$ unconditionally. In our normalization their bound is
\[
 D_{1,1.9}(N)>.0004\,H_N ,
\]
where $D_{1,1.9}$ denotes their count of representations
$N=p+rq$ with $p,q$ prime and $r=1$ or a prime satisfying
$r\le q^{.9}$. For a prime $r$, their restriction amounts to
$r\le(N-p)^{9/19}$. Corollary~\ref{cor:refined} replaces $9/19$
by $83/208$, requires $r>N^{.055}$ when $r$ is prime and counts distinct
$p$ in each interval $p/N\in I$ of length at least $(\log N)^{-A}$.

\proofstep{Two primes}
In a separate preprint, Li and Liu~\cite[Theorem~1.1, pp.~3--5]{LLcond}
assume $\mathrm{GRH}(N)$ for all sufficiently large even $N$ and
their Hypothesis~S. The first assumption concerns the primitive
Dirichlet $L$-functions of conductor dividing $N$. The second
requires a zero-free region for their spectral function, with
a prescribed $h(N)\to\infty$. For a fixed nonzero symmetric
weight $0\le\phi\le1$ in $C_c^\infty(\mathbb R)$ supported on
$[1/3,2/3]$, with $\phi(u)=\phi(1-u)$, they obtain
\[
 \frac1N\sum_{\substack{n+m=N\\(nm,N)=1}}
 \Lambda(n)\Lambda(m)\phi(n/N)\phi(m/N)
 =\mathfrak S(N)\left(\int_0^1\phi(u)^2\,du+
             O_\phi\bigl(h(N)^{-1}\bigr)\right).
\]
In particular they obtain $\gg_\phi H_N$ ordered prime pairs
with both primes in $[N/3,2N/3]$. This is the case $r=1$.
Our unconditional lower bound includes the terms with $r$ prime
and does not give a lower bound for the contribution of $r=1$ alone.

\proofstep{Sieve estimates}
Write $a=1+b$, so that $r\le q^b$. To compare the estimates for
$a$, let $D_b(N)$ count the primes $p$ in the Li--Liu problem
without the lower cutoff on $r$. Then
\[
 D_b(N)=D_1(N)-\#\{p<N:N-p=rq,\ p,r,q\ \text{prime},\ q^b<r\le q\}.
\]
One can increase the lower bound for $D_1$, decrease the upper
bound for the subtracted term, or do both.

We record the exponents reported in the literature, grouped by method.
Li and Liu~\cite[p.~2, remark following Theorem~1.1]{LL}
indicate the refinement $a=1.894$.
The calculation based on Wu's method in~\cite{WuProject} gives
$a=1.8938$. Using Bombieri--Vinogradov, keqing (\texttt{muxkin})~\cite{Keq} reports
$a=1.88$. Zhang~\cite[Theorem~1]{Zhang8} gives $1.8$ and
subsequently $1.75$ in~\cite[Theorem~1]{Zhang75}.
Arzeno~\cite{Arz} reports $1.790$ and $1.788$.

Chan~\cite{ChanOct} obtains $a=1.74816964$. In the subsequent
paper~\cite[Theorems~1.1 and~1.2, Corollary~1.4]{Chan}, the theorem is stated for
$a=1.75$ and the numerical calculation gives $1.74816865$.
For $1/2<b<1$ the comparison takes the form
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_b(N)}{H_N}
 \ge 1.96176252-6.7617368\log(1/b).
\]
Wang, Zhu and Song~\cite{WZS} add $\binom{v_2}{2}$ to Chen's
weight. Here $v_2$ counts the prime factors of $N-p$ lying in
$[N^{31/200},N^{25/128})$. They obtain
$D_{.745928}(N)\ge H_N/400000$ for sufficiently large even $N$.

Using the sieve estimates specified in their notes, Su and
ChatGPT~\cite{Su} report successively
\[
 \begin{gathered}
 1.74695,\quad 1.74495,\quad 1.74184,\quad 1.7395,\\
 1.738173,\quad 1.73808,\quad 1.738,\quad 1.73789.
 \end{gathered}
\]
Zhu~\cite{Zhu1} gives $a=1.73307428661835795213$ and
then $a=1.70845$ in~\cite[Theorem~1.3]{Zhu}.

Guo, Li, Luo, Shen and Yan~\cite[Theorems~3.12 and~4.1]{Guo}
give explicit ranges. With $E_1(t)=10^t$ and $E_{j+1}(t)=10^{E_j(t)}$,
their bounds for even $N$ are
\[
 D_{.699998}(N)>\frac{3439258}{10^{12}}H_N\quad(N\ge E_7(14000)),
 \qquad D_{.9996}(N)>0\quad(N\ge4).
\]
Our threshold is ineffective. We use the division into bands and
the marked factors of~\cite[Section~2.4]{Guo}. For the distribution
estimates we build on Chan~\cite[Appendix~A]{Chan} and
Zhu~\cite[Appendix~B]{Zhu}. We change the signed coefficients,
carry the Buchstab decomposition further and evaluate the integrals
with the interval length retained in both bounds.

Shi~\cite[Proposition~1.1 and Section~5]{Shi} gives a conditional
comparison at $b=.69979759$ with varying cutoffs. Li and Liu~\cite[Theorem~1.3]{LL}
obtain $a=1.4$ under their conjecture $\mathrm{WEH}(.999)$.
Vahedi~\cite{Vah} reports $1.2676$ under Elliott--Halberstam
and $1.2271$ with an additional switching assumption.
Under unweighted Elliott--Halberstam, keqing~\cite{Keq}
reports $a=1+\epsilon$ for every fixed $\epsilon>0$.
None of these conditional bounds enters our proof.

In an announcement dated 18 December 2026, Zhu~\cite[Theorems~1.1 and~1.2]{Zhu2}
states $1+1.69977$ and, using the additional terms of
Guo et al.~\cite{Guo}, $1+1.69428$ for sufficiently large even integers.
The short Hecke moment and the signed Hecke product described in
\cite[Sections~1 and~2]{Zhu2} are closely related to the arguments
of Sections~\ref{sec:PowerArgument} and~\ref{sec:signedhecke}.
The announcement defers the analytic proofs and numerical
calculations. We prove the estimates used here, keeping the
dependence on $|I|$ in both sieves.

\subsection{Structure of the paper}

\sectionopening{In this subsection, we describe the organization of the proof.
Sections~\ref{notationprelim} and~\ref{proofoutlines} give the notation and
the two reductions used below.}

Part~\ref{part:distribution} defines the signed weight and
specifies the factorizations of the moduli needed for its
use and for the upper sieve. Part~\ref{part:spectral} proves
the dispersion estimates for these factorizations. The
higher moments enter in Section~\ref{sec:PowerArgument}.

Part~\ref{part:lower} estimates the signed sum over primes.
Part~\ref{part:upper} bounds the contribution from the
excluded remainders and completes the proof in
Section~\ref{sec:conclusion}.
The link between the two bounds is Proposition~\ref{prop:reduction}.

Appendix~\ref{app:amplitudes} gives the $1990$ integer numerators
used to compute both columns of the table in
\eqref{eq:signed-angular-contributions} of Section~\ref{sec:conclusion}.
For the signed column we multiply each numerator by the
corresponding signed lower bound from Part~\ref{part:lower}.
For the angular column we use the same numerators to form
the cumulative weights of Section~\ref{sec:angular} before
taking positive parts. Summing the columns with their
respective scale factors gives $S$ and $U$. The upper sieve
of Section~\ref{sec:capdirect} supplies $K$ separately.

\medskip
\noindent\textbf{Acknowledgments.} OpenAI Codex and Anthropic Claude
assisted with drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}\label{notationprelim}

\sectionopening{In this section, we distinguish the two sums associated with
$N=p+m$ and fix the normalization of the integrals in
Section~\ref{sec:weight}.}

\proofstep{The interval and the remainder}
We keep $A>0$ fixed and write $L=\mathcal L=\log N$.
We use $\log_N u=(\log u)/L$. With $I$ and $\delta$ as in
Theorem~\ref{thm:main}, we measure the sums in units of
$\delta H_N$. The two arguments of the interval weight
satisfy $p/N=1-m/N$. Thus the same function $w$ restricts
the prime in the lower bound and the product in the upper bound.
On the support chosen in Section~\ref{sec:weight} we have
\[
  1-\frac{(A+6)\log L}{L}\le \log_N m\le 1 .
\]
This estimate is uniform even when $I$ meets an endpoint
of $[0,1]$.

\Needspace{10\baselineskip}
\proofstep{Prime factors and logarithmic coordinates}
Write $P^-(m)$ for the least prime factor of $m>1$.
\begin{lemma}[Multiplicity of a marked divisor]\label{lem:marks}
Let $m$ be squarefree and $(\mathcal P_i)_i$ a partition of its
prime factors. Put $h_i=|\mathcal P_i|$. For $0\le j_i\le h_i$,
\[
 \#\{d\mid m:\#\{p\in\mathcal P_i:p\mid d\}=j_i\ \text{for all }i\}
 =\prod_i\binom{h_i}{j_i}.
\]
The number of orderings within the bands is $\prod_i h_i!$.

\end{lemma}
\begin{proof}
Unique factorization identifies $d$ with the family of subsets
$\{p\in\mathcal P_i:p\mid d\}$. Each $\mathcal P_i$ admits $h_i!$ orderings.

\end{proof}

Put $u_i=\log_N\ell_i$ and $t_i=\log\ell_i/\log m$.
Then $u_i=t_i\log_N m$ and $\sum_i t_i=1$.
On this simplex we eliminate $t_k$ and use the measure
\[
  \frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}.
\]
Section~\ref{sec:weight} justifies passage to this measure
with the factor coming from the length of $I$ retained.

\proofstep{Sums in arithmetic progressions}
The form of distribution needed for either
construction is
\begin{equation}
 \sum_d\rho(d)\left(\sum_{n\equiv N\bmod d}W(n)
       -\frac1{\varphi(d)}\sum_{(n,d)=1}W(n)\right)
       = O_E(NL^{-E})                                         \label{eq:progression-mean}
\end{equation}
for each fixed $E>0$. In this display $W(n)$ denotes the
data on a prime or product of indexed primes, including the
smooth interval cutoff. It is distinct from the signed
weight on remainders used below. All coefficients $\rho$
are supported on moduli coprime to $N$. We give the
support and factorization arguments for these specific
coefficients. Throughout, Greek letters used as exponents
of auxiliary variables have local meaning.

\section{Outlines of the proofs}\label{proofoutlines}

\sectionopening{In this section, we reduce the two assertions of
Theorem~\ref{thm:main} to the three estimates of Section~\ref{sec:weight}.
Only the integral for a pair of primes depends on $b$.}

\proofstep{The three estimates}
For the first comparison we use the constants
\[
 S=4.857136664434971197324594,\quad
 U=.33415661644592343629,\quad K=6.536896.
\]
The lower sieve gives $S$ in units of $\delta H_N$. Its weight
can be positive on products with three or more prime factors.
The integral of this positive part is at most $U$. For the
upper sieve we fix the factors of $m$ and sieve $N-m$ for
primality. The resulting coefficient $K$ multiplies both
$U$ and the measure $\log(1/b)$ of the excluded pairs.
For $b=2/3$ the displayed value of $K$ suffices. For $b=.664$
we keep $S,U$ fixed and replace $K$ by $K'=6.531388256$,
as in Proposition~\ref{prop:fine} and Corollary~\ref{cor:refined}.

Three estimates suffice. Section~\ref{sec:weight} reduces
the theorem to a signed lower bound, an angular integral and
an upper sieve on complete products. We establish the common
distribution estimates first. The signed lower bound then
uses the ordinary sieve of Section~\ref{sec:ordinary-sieve}
and the four-prime correction in Section~\ref{sec:smooth}.
The upper bound is proved in Section~\ref{sec:capdirect}.
Only after combining the signed weights do we integrate the
positive part in Section~\ref{sec:angular}.

\proofstep{The shift in the distribution estimate}
In the sum over $p$ the condition $d\mid N-p$ places $p$
in the class $N\bmod d$. In the sum over products the
condition $d\mid N-m$ places $m$ in the same class.
The shift therefore has size $N$ in both applications of
\eqref{eq:progression-mean}. In Part~\ref{part:distribution} we group
the factors of $d$ according to the lengths of the variables
being summed. The choice of the squarefree group retained
in the dispersion estimate determines the range of levels
available to the sieve.

\proofstep{The spectral estimate}
After Cauchy's inequality and Poisson summation the
off-diagonal terms give Kloosterman sums. In
Part~\ref{part:spectral} we apply the trace formula and
estimate the resulting sums of Fourier coefficients.
For the higher moments we expand a power of a Hecke
polynomial before applying a large sieve inequality.
Here one must keep the normalization at the level of
the trace formula even for a form of smaller conductor.
In the signed Hecke estimate we keep track of the common
divisor of the two copies of the selected squarefree group.

\proofstep{The two sieve bounds}
On the lower side each choice of marks gives a signed
term. We use the ordinary sieve for the terms of
Section~\ref{sec:ordinary-sieve} and the order-nine
comparison of Section~\ref{sec:smooth} for the remaining
singletons and pairs. On the upper side successive changes
of level in the Buchstab identity give the coefficient $K$.
For a product of at least three primes the amount to be
removed is bounded using $[W(m)]_+=\max(W(m),0)$.

The cancellations between the five supports occur before
this positive part is formed.

\proofstep{The two choices of $b$}
\begin{lemma}[Measure of the excluded pairs]\label{lem:pairs}
Let $0<b\le1$, $m=rq$ with primes $r<q$, and $t=\log r/\log m$.
Then $r>q^b$ if and only if $b/(1+b)<t<1/2$. Moreover,
\[
 \int_{b/(1+b)}^{1/2}\frac{dt}{t(1-t)}=\log(1/b).
\]
\end{lemma}
\begin{proof}
We have $t<1/2$ and
\[
 r>q^b\iff t>b(1-t)\iff t>\frac b{1+b}.
\]
The integral equals $[\log(t/(1-t))]_{b/(1+b)}^{1/2}=-\log b$.

\end{proof}
Consequently \eqref{eq:sieve-comparison} gives the lower coefficient
$S-K(U+\log(1/b))$ up to an error tending to zero.
Section~\ref{sec:conclusion} evaluates this expression
at $b=.6644$ and $b=2/3$ with $K$, and at $b=.664$ with $K'$.

\begin{lemma}[Effect of changing the upper sieve coefficient]\label{lem:changeK}
Suppose that \eqref{eq:lowergoal} and \eqref{eq:anggoal} hold with
$S,U$ fixed and that \eqref{eq:uppergoal} holds with $K_1<K_0$.
For $1/2\le b_1\le b_0\le1$ put $F(b,K)=S-K(U+\log(1/b))$. Then
\[
 F(b_1,K_1)-F(b_0,K_0)
 =(K_0-K_1)(U+\log(1/b_0))-K_1\log(b_0/b_1).
\]
If the right side exceeds $-F(b_0,K_0)$, then
$D_{b_1,.055}(N,I)\gg\delta H_N$ for fixed parameters.
\end{lemma}
\begin{proof}
Substitute $\log(1/b_1)=\log(1/b_0)+\log(b_0/b_1)$ and subtract.
The strict inequality gives $F(b_1,K_1)>0$, so \eqref{eq:sieve-comparison}
gives the result once the error is smaller than $F(b_1,K_1)/2$.
\end{proof}

\proofstep{Where the estimates are proved}
Table~\ref{tab:proofs} lists the estimates used before their proofs.
In particular, Sections~\ref{sec:products} and~\ref{sec:prime}
specify the coefficients for the dispersion argument. The spectral
estimates take the size and factorization conditions on these
coefficients as hypotheses. They do not assume either distribution
conclusion.

\begin{table}[htbp]
\centering
\caption{Estimates used in the proof of Theorem~\ref{thm:main}}
\label{tab:proofs}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.43\linewidth}p{.52\linewidth}@{}}
\hline
Estimate required & Proof or evaluation \\
\hline
Three-variable estimate in Section~\ref{sec:prime}
 & Lemma~\ref{lem:three} \\
Diagonal and zero frequency in \eqref{eq:dispersion-square}
 & Lemma~\ref{lem:diagonal} \\
Spectral norms and oldforms in Section~\ref{sec:dispersion}
 & Propositions~\ref{prop:norms} and~\ref{prop:old}, Corollary~\ref{cor:continuous} and Lemma~\ref{lem:bessel} \\
Basic range \eqref{eq:prime-placement} & Lemma~\ref{lem:difference} and the estimate \eqref{eq:complementary-dyads} \\
Higher moments for \eqref{eq:moment-range}
 & Propositions~\ref{prop:moment}, \ref{prop:twist} and~\ref{prop:aggregate} \\
Selected products in the signed sieve
 & Propositions~\ref{prop:signed} and~\ref{prop:signedplacement}, Lemma~\ref{lem:momentchoice} \\
Ordinary terms in \eqref{eq:lowergoal}
 & Proposition~\ref{prop:prime}, Lemmas~\ref{lem:changes}--\ref{lem:delaygrid} and Proposition~\ref{prop:ordinarysplit} \\
Order-nine terms in \eqref{eq:lowergoal}
 & Lemmas~\ref{lem:cancel}--\ref{lem:strip} and Proposition~\ref{prop:late} \\
Upper coefficient in \eqref{eq:uppergoal}
 & Propositions~\ref{prop:finite}, \ref{prop:seventh} and~\ref{prop:realize} \\
Passage to prime products in \eqref{eq:uppergoal}
 & Propositions~\ref{prop:products}, \ref{prop:transfer} and~\ref{prop:upper} \\
Positive part in \eqref{eq:anggoal}
 & Lemmas~\ref{lem:fourier} and~\ref{lem:tails}, Proposition~\ref{prop:rounding} \\
Evaluation of $S$ and $U$ in \eqref{eq:sieve-comparison}
 & Proposition~\ref{prop:linear}, Lemma~\ref{lem:appendix} and Proposition~\ref{prop:numerical} \\
Conclusion of Theorem~\ref{thm:main}
 & Proposition~\ref{prop:reduction} and Lemma~\ref{lem:log}, applied in Section~\ref{sec:conclusion} \\
Refinement in Corollary~\ref{cor:delayonly}
 & Proposition~\ref{prop:delayonly} and Lemma~\ref{lem:early}, with the same $S,U$ \\
First bound in Theorem~\ref{thm:main}
 & Lemma~\ref{lem:fullsum} and Proposition~\ref{prop:fine}, with the same $S,U$ \\
\hline
\end{tabular}
\end{table}

\paperpart{The signed weight and the distribution estimates}\label{part:distribution}

\section{The weight and the reduction}\label{sec:weight}

\sectionopening{In this section, we define the signed weight using the
coefficients of Appendix~\ref{app:amplitudes}. We then reduce
Theorem~\ref{thm:main} to estimates for the signed sum, the upper sieve and
the integral in Section~\ref{sec:angular}.}

Set $\mathcal L=L$, $\beta=100/1149$ and
$(\alpha_1,\ldots,\alpha_5)=(.055,.060,.064,.07,\beta)$.
The first eighteen bands carry ordinary marks and three
further bands carry marks for the order-nine construction.
The common endpoints are
\[
\begin{gathered}
.055,.07,\beta,.105,.1195,.1345,.14275,.15175,.16675,.18375,25/128,\\
.19825,.2015,.21975,.22975,.24125,.25575,.26275,.2945,\\
.31,.32,.333,.36,.375,.39,.4,.43,.891 .
\end{gathered}
\]
Use left-closed right-open bands numbered from zero. On support
$i$ clip each endpoint from below at $\alpha_i$ without
renumbering. Extend the final band through $1$ for one or two
factors. For $k\ge3$ no exponent can exceed $.89$.
Let $n_{i,\ell}(m)$ count prime factors with $\log_N$ in band
$\ell$ and let $\nu_\ell(t)$ be the multiplicity of $\ell$ in
a nondecreasing list $t$. Choosing subsets of distinct factors
gives the binomial multiplicity below. Let $P^-$ denote the
least prime factor, and set $h=5$ in the next formula.
Give support $i$ a constant coefficient $c_i\ge0$
and nonnegative coefficients $x_{i,t}$. Require
$\sum_i c_i=1$. Use only terms for which a signed lower bound
has been proved on the given support. For
squarefree remainders $m>1$ define
\[
 W(m)=\sum_{i=1}^h {\bf1}_{P^-(m)>N^{\alpha_i}}
       \left\{ c_i+
       \sum_{t\ne\emptyset}(-1)^{|t|}x_{i,t}
          \prod_{\ell=0}^{20}
             \binom{n_{i,\ell}(m)}{\nu_\ell(t)}
       \right\}
\]
and set $W=0$ elsewhere. Appendix~\ref{app:amplitudes}
specifies the $x_{i,t}$, including $x_{i,\emptyset}=c_i$.
A vanishing constant on a support does not force its other
coefficients to vanish.
More precisely, if $C_{i,t}$
is the integer lower bound for the corresponding signed term in
units of $10^{-15}$ and $x_{i,\emptyset}=c_i$, the
total signed lower coefficient is
\[
 S=10^{-15}\sum_{i=1}^h\sum_t C_{i,t} x_{i,t}.
\]

Take $B=A+6$ and a smooth
function $0\le w\le1$ supported inside
$I\cap[2\mathcal L^{-B},1-2\mathcal L^{-B}]$.
Choose it equal to one there except within distance
$\mathcal L^{-B}$ of the endpoints, with derivatives
$O_j(\mathcal L^{Bj})$. Its integral is
$\delta+O(\mathcal L^{-B})$. Use $w(p/N)$ in every
signed term and $w(1-m/N)$ on each product $m$ after
switching. Their mixed Euler derivatives satisfy the
required polylogarithmic bounds uniformly in $I$.
For any fixed finite approximation, the total error from
\eqref{eq:progression-mean}, divided by $\delta H_N$, is
$\ll L^{A+2-E}=o(1)$ for $E>A+2$.

On this support $m=N-p$ has $\log_N m=1+O_B(\log L/L)$.
A prime remainder has weight one. On a pair $r<q$ the larger
prime has exponent above $.333$, so only negative singleton
corrections are possible and the weight is at most one.
If $r>q^b$, $1/2\le b\le1$, then
\[
 \log_N r>\frac b{1+b}\log_N m>.333
\]
uniformly for large $N$. Both factors are unmarked and $W=1$.
Use the same formula on lists of real shares, with the
indicators read on the smallest coordinate. Define
\[
 \mathcal U=\sum_{k=3}^{18}
 \int_{\substack{.055<t_1<\cdots<t_k\\\sum t_j=1}}
 [W(\mathbf t)]_+\frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}.
\]
Here $[v]_+=\max(v,0)$ and $t_k=1-\sum_{i<k}t_i$.
For the remainder of the proof we require the following three estimates.
\begin{align}
 \sum_{p\ {\rm prime}}w(p/N)W(N-p)&\ge (S-o(1))\delta H_N,
 \label{eq:lowergoal}\\
 \mathcal U&\le U,\label{eq:anggoal}\\
 \sum_{\ell_1,\ldots,\ell_k} w(1-m/N)V\mathbf1_{N-m\ {\rm prime}}
 &\le (K\mathcal I(V)+o(1))\delta H_N.\label{eq:uppergoal}
\end{align}
In the last sum the $\ell_j$ are individually indexed primes, $m=\prod\ell_j$,
$2\le k\le18$ and $\mathcal I(V)$ is the integral in
Lemma~\ref{lem:angular} for any of the fixed nonnegative cells used here,
supported on exponents at least $.055$. The same symmetry divisor
may be applied to both sides.

\begin{proposition}[Reduction to three estimates]\label{prop:reduction}
Let $1/2\le b\le1$. Under \eqref{eq:lowergoal}--\eqref{eq:uppergoal},
uniformly for the intervals in Theorem~\ref{thm:main},
\begin{equation}\label{eq:sieve-comparison}
 \frac{D_{b,.055}(N,I)}{\delta H_N}\ge
 S-K\big(U+\log(1/b)\big)-o(1).
\end{equation}
\end{proposition}
\begin{proof}
Let $\mathcal B_b$ consist of the products $rq$ with primes
$r<q$ and $r>q^b$. Write $\Omega(m)$ for the number of prime
factors counted with multiplicity. The preceding bounds give
\[
 \begin{aligned}
 D_{b,.055}(N,I)\ge{}&
 \sum_p w(p/N) W(N-p)\\
 &-\sum_{p} w(p/N)\Bigl({\bf1}_{N-p\in\mathcal B_b}
 +{\bf1}_{\Omega(N-p)\ge3}[W(N-p)]_+\Bigr),
 \end{aligned}
\]
where both sums are restricted to $p/N$ in the support of $w$.
Indeed $W$ vanishes on nonsquarefree remainders and is at most
one on every admissible remainder. By \eqref{eq:uppergoal} and
Lemma~\ref{lem:pairs}, the second sum is at most
\[
 \begin{aligned}
 &\delta H_N\left\{K\left(\int_{b/(1+b)}^{1/2}\frac{dt}{t(1-t)}
             +\mathcal U\right)+o(1)\right\}\\
 &\qquad\le\delta H_N\bigl\{K\bigl(\log(1/b)+U\bigr)+o(1)\bigr\}.
 \end{aligned}
\]
Now apply \eqref{eq:lowergoal}. All errors are uniform in $I$ for fixed $A$.

\end{proof}

\subsection*{Passage from primes to angular integrals}

\sectionopening{In this subsection, we compute the limiting measure in
\eqref{eq:uppergoal}. We retain the factor $|I|$ throughout, as required in
Section~\ref{sec:capdirect}.}

In the rest of this section put $\alpha=.055$.
In both applications we may remove coprimality in
the mean after summing the modulus coefficient.
Indeed, for a product $m$ of at most eighteen prime
variables each at least $N^{\alpha/2}$, the absolute
density error for any such bounded coefficient
$\lambda'_d$ is
\[
 \sum_{\substack{\ell\mid m\\\ell\ {\rm prime}}}
   \sum_{\substack{d\le N\\\ell\mid d}}
        \frac{|\lambda'_d|}{\varphi(d)}
   \ll\sum_{\substack{\ell\mid m\\\ell\ {\rm prime}}}
       \frac{\mathcal L}{\ell-1}
   \ll\mathcal L N^{-\alpha/2}.
\]
Here $\varphi(\ell d')\ge(\ell-1)\varphi(d')$
and $\sum_{d'\le N}1/\varphi(d')\ll\mathcal L$.
The same estimate covers the original singleton.
There are $O(N)$ such ordered tuples by unique
factorization and bounded rank. This argument applies
even to signed coefficients.

\emph{The signed lower bound.}
The prime number theorem~\cite[Theorem~10.11 with modulus one]{Ked} and partial summation give
\[
        \sum_{p\ {\rm prime}} w(p/N)
           =(\delta+o(\delta))N/\mathcal L
\]
uniformly on the trimmed support. Thus the singleton
distribution and densities of \eqref{eq:prime-level}--\eqref{eq:marked-density}, with
\eqref{eq:moment-range} where used, give every directed signed term its
original normalized value in units of $\delta H_N$.
In the lower estimate the prime divisors of $N$ contribute $N^{o(1)}$,
and remainders with a repeated prime factor above the
cutoff contribute $O(N^{1-\alpha+o(1)})$ by summing multiples
of their squares. Each cutoff is rational with reduced
numerator exceeding one, so $N^{\alpha_i}$ cannot itself be prime.
\begin{lemma}[Prime products on a logarithmic interval]\label{lem:angular}
Let $m=\prod_{i=1}^k\ell_i$ run over products
of individually indexed primes. For a fixed polyhedral cell of bounded nonnegative
step weight $V$, supported on exponents bounded away
from zero, write $V_-$ for its limiting value on
$\sum_i t_i=1$ approached from products below $N$.
In our applications the cells are specified by bands
in $\log_N\ell_i$, order conditions, and, for pairs,
a bound on the ratio of logarithms. Then
\begin{equation}
 \sum_{\ell_1,\ldots,\ell_k}w(1-m/N)V
  =\frac{\delta N}{\mathcal L}
   \left(\int_{\sum t_i=1} V_-(\mathbf t)
          \frac{dt_1\cdots dt_{k-1}}{\prod_i t_i}
       +o(1)\right).                                       \label{eq:product-density}
\end{equation}
Here the sum is over primes and the integral eliminates
$t_k$. Any fixed symmetry divisor applies to both sides.
\end{lemma}

\begin{proof}
To prove the formula, replace prime counting successively
by $dx_i/\log x_i$. For the remaining product $r$ fixed,
each coordinate section has bounded total variation.
The affine substitution into the interval cutoff preserves
variation, since its derivative is $O(L^B)$ on two strips
of length $O(L^{-B})$ and vanishes elsewhere. Band and ratio
tests add boundedly many jumps. For later cutoffs of variation
$O(L^{O(1)})$ increase the prime number theorem saving accordingly.
The error from that variable is
$O_D((N/r)\mathcal L^{-D})$ for every fixed $D$ by
the prime number theorem and partial summation, since
its lower endpoint exceeds a fixed power of $N$.

For fixed $0<c<1$, Mertens' theorem~\cite{Mertens} gives
\[
 \sum_{\substack{N^c\le\ell\le N\\ \ell\ {\rm prime}}}\frac1\ell
 =\log(1/c)+o(1),\qquad
 \int_{N^c}^N\frac{du}{u\log u}=\log(1/c).
\]
Thus the total error is $O_D(N\mathcal L^{-D})$, with $D>A+2$.
Put $y=\prod_i x_i$ and $t_i=\log x_i/\log y$.
The Jacobian of $(\log y,t_1,\ldots,t_{k-1})\mapsto(\log x_i)_i$
has absolute value $(\log y)^{k-1}$, whence
\[
    \prod_i\frac{dx_i}{\log x_i}
      =\frac{dy}{\log y}\frac{dt_1\cdots dt_{k-1}}{\prod_i t_i}.
\]
Uniformly here $\log y/\mathcal L=1+O_B(\log\mathcal L/\mathcal L)$,
so the integral of $w(1-y/N)\,dy/\log y$ is
$(\delta+o(\delta))N/\mathcal L$. Each proper affine
wall moves by $O_B(\log\mathcal L/\mathcal L)$ on
the simplex, with a constant depending on the cell.
Its strip has measure $o(1)$ by integrating in a
coordinate of nonzero slope, since the density is
bounded there. A wall constant on the whole simplex
is decided by the interior radial trace. This proves
\eqref{eq:product-density}, including the case of a box whose upper
endpoints sum to one and which meets the simplex
only at a vertex.
\end{proof}

\begin{lemma}[Smooth majorants on the simplex]\label{lem:majorant}
Let $V$ be a nonnegative cell weight as in Lemma~\ref{lem:angular},
supported on $\log_N\ell_i\ge\alpha=.055$. For every $\varepsilon>0$
there is a smooth nonnegative function $V^+$ of the shares
$t_i=\log\ell_i/\log m$, supported on $t_i>3\alpha/4$, such that
for all sufficiently large $N$ on the trimmed support,
\[
 V\le V^+(\mathbf t),\qquad
 \mathcal I(V^+)\le\mathcal I(V)+\varepsilon .
\]
\end{lemma}
\begin{proof}
It suffices to consider one indicator, since there are finitely
many cells. On the simplex, discard any constant inequalities
decided by the trace from $m<N$, retaining the empty set if
one fails. Let $C$ be the closed region cut out by the remaining
weak inequalities. Its boundary lies in finitely many proper
affine hyperplanes. Thus $C$ has the same integral as the trace,
including when $C$ has smaller dimension.

Since $\log_N m=1+o(1)$ uniformly, every limit of admissible
share vectors belongs to $C$. If $C=\varnothing$, compactness
gives $V^+=0$ for large $N$. Otherwise let $C_r$ be the
$r$-neighborhood in the affine span of the simplex. Choose $r>0$
so small that
\[
 C_{2r}\subset\{\min_i t_i>3\alpha/4\},\qquad
 \mathcal I({\bf1}_{C_{2r}\setminus C})<\varepsilon .
\]
This follows by continuity from above. For a smooth probability
density $\phi$ supported in the ball of radius $r/2$ about zero
in the translation space, put
\[
 V^+={\bf1}_{C_{3r/2}}*\phi,\qquad
 {\bf1}_{C_r}\le V^+\le {\bf1}_{C_{2r}}.
\]
Compactness puts every admissible vector in $C_r$ for large $N$.

\end{proof}

The proof of \eqref{eq:product-density} applies to these smooth weights.
Since $3\alpha/4=.04125$ and $\log_N m=1+o(1)$, each prime
exceeds $N^{.035}$, as required in Section~\ref{sub:transfer}.

\begin{lemma}[Uniformity in the exponent]\label{lem:moving}
Suppose \eqref{eq:sieve-comparison} holds for every fixed $b\in[1/2,1]$,
uniformly in $I$, with the same $S,U,K$. Then
\[
 \sup_{\substack{1/2\le b\le1\\ |I|\ge L^{-A},\ I\subset[0,1]}}
 \left[S-K\bigl(U+\log(1/b)\bigr)
             -\frac{D_{b,.055}(N,I)}{|I|H_N}\right]_+=o_A(1).
\]
\end{lemma}
\begin{proof}
Fix $m\ge1$ and put $b_i=2^{-1+i/m}$ for $0\le i\le m$.
Let $E_m(N)$ be the displayed supremum restricted to these points.
For $b_i\le b\le b_{i+1}$,
\[
 D_{b,.055}(N,I)\ge D_{b_i,.055}(N,I),\qquad
 K\log(b/b_i)\le K(\log2)/m .
\]
The supremum is at most $E_m(N)+K(\log2)/m$.
First let $N\to\infty$ with $m$ fixed, then let $m\to\infty$.
\end{proof}

\section{Distribution of products of primes in arithmetic progressions}\label{sec:products}

\sectionopening{In this section, we prove \eqref{eq:product-distribution} for products of
primes using Lemma~\ref{lem:diagonal}, \eqref{eq:complementary-dyads} and
Proposition~\ref{prop:moment}. We specify how the prime
factors of the modulus are divided among the three groups.}

Write $\mathcal L=\log N$ and put $\alpha=.055$ in this product estimate.
Consider $2\le k\le 18$ individually indexed primes $\mathbf p=(p_i)$
with each $p_i\ge N^{\alpha/2}$ and
$N/\mathcal L^B\le m=\prod_i p_i\le N$, for fixed $B>0$.
Use smooth weights $\Psi(\mathbf p)$ supported there with
each fixed mixed Euler derivative, including the weight itself,
bounded by a fixed power of $\mathcal L$. Fixed multiplicative
changes in the support bounds are harmless, enlarging the fixed multiplier in the roughness cutoff if necessary. Put
\[
 E_d(\Psi)=\sum_{\mathbf p}\Psi(\mathbf p)
 \left({\bf1}_{m\equiv N\bmod d}
       -\frac{{\bf1}_{(m,d)=1}}{\varphi(d)}\right).
\]
For a single prime we use the same notation. Section~\ref{sec:prime}
treats the additional ranges of lengths in this case.
\begin{proposition}[Distribution of complete products]\label{prop:products}

Consider the finite sieve below. Each modulus is a product of
a small-prime divisor and a bounded number of rough primes.
For a fixed choice of the middle group of exponent $s$ throughout
the medium range, impose
\begin{equation}
       T\le T_{\max}<2/3,\qquad T-s>1/3                 \label{eq:product-level}
\end{equation}
with fixed margin. This second restriction applies to the
placement for \eqref{eq:moment-range}. For the basic tests \eqref{eq:prime-placement} the
placement may change with the medium length. The conclusion
also applies on a range with the variable moment in
\eqref{eq:PowerCriterion} provided \eqref{eq:dispersion-lengths} holds
and $v=T-s-n-r\ge-\eta$. There the second Poisson zero
exponent is at most $4T+s-3+4\eta$ before support errors.
For the product argument assume $T_{\max}<.64$ with fixed
margin, as in Section~\ref{sec:capdirect} where $T_{\max}=.61795$.

Choose $0<\epsilon_0<.0006$ sufficiently small and take
\[
 T'=.64,\qquad 0<6\kappa<.0275,\qquad 108\kappa+3T'/2<1.
\]
For each term require either $d<N^{.41}$ or the placements
specified below. The first two rough ranks satisfy the first
condition since their rough mass is at most $2\cdot .19998$.

Write $\rho(d)$ for the resulting signed coefficient, bounded
by a fixed constant, with $(d,N)=1$ on its support. Then
for every fixed $E>0$,
\begin{equation}
             \sum_d \rho(d) E_d(\Psi)
                 \ll_{E,\Psi} N\mathcal L^{-E}.           \label{eq:product-distribution}
\end{equation}
The dependence on $\Psi$ is through the fixed support and
derivative bounds, uniformly in the intercepts of the
interval cutoffs. The same coefficient occurs in both terms.
\end{proposition}

\emph{The required placements.}
Write
\[
 x=UV=N^{1+o(1)},\qquad (U,V)=(x^n,x^{1-n}),\qquad
 (Q,S,R)=(x^q,x^s,x^r).
\]
Fix a sufficiently small $\kappa>0$. For each
$n\in[\kappa,1/3+\epsilon_0]$ we need a factorization of the
modulus into three groups of lengths $Q,S,R$. In \eqref{eq:prime-placement},
$b$ is the exponent of the second group. For the fourteenth moment
in \eqref{eq:moment-range}, before perturbing the support, we require
\begin{equation}
          q\le n-\eta,\qquad r\le T-s-n+\eta              \label{eq:factor-placement}
\end{equation}
for sufficiently small fixed $\eta>0$. The strict analytic
inequalities must have fixed margin. In the basic case this
is required after any common contraction of the auxiliary
sieve exponents. The way to obtain margin at the width
equality is given at \eqref{eq:admissible-levels}.

For a descending list of exponents $t_i$ put
$S_i=\sum_{j\le i}t_j$, with $S_0=0$, and let $J$ be the
selected subset, $s=\sum_{i\in J}t_i$. The full and
complement square tests, respectively, are
\begin{equation}
 S_{i-1}+2t_i\le T,\qquad
 s+\sum_{\substack{j<i\\j\notin J}}t_j+2t_i\le T
                     \quad(i\notin J\text{ in the second test}).
                                                               \label{eq:square-conditions}
\end{equation}
For a strict comparison use $<$ in \eqref{eq:square-conditions}.
For the partition into groups it suffices to use $\le$.

\begin{lemma}[Partition of the complementary factors]\label{lem:partition}
Assume the second inequality of \eqref{eq:square-conditions} for every
$i\notin J$. Given $A_1,A_3\ge0$ with $A_1+A_3=T-s$, there is
a partition $J^c=J_1\sqcup J_3$ such that
$\sum_{i\in J_k}t_i\le A_k$ for $k=1,3$.
\end{lemma}
\begin{proof}
Process $i\notin J$ in order. If $B_k=\sum_{j<i,\ j\in J_k}t_j$, then
\[
 (A_1-B_1)+(A_3-B_3)
 = T-s-\sum_{\substack{j<i\\j\notin J}}t_j\ge 2t_i.
\]
Hence $B_k+t_i\le A_k$ for some $k\in\{1,3\}$.
Assign $i$ to that group and continue by induction.
\end{proof}
Take $0\le n-\eta\le T-s$ and apply Lemma~\ref{lem:partition} with
\[
 (A_1,A_3)=(n-\eta,T-s-n+\eta).
\]
This proves \eqref{eq:factor-placement}. In particular it applies throughout
\eqref{eq:moment-range} by \eqref{eq:product-level} for small enough $\epsilon_0$.
When using a full-square placement instead, the same
argument on the whole list applies to any two nonnegative
upper bounds with sum $T$. In either placement, after the
exposed list the complement squares coincide with the
full squares. A retained cube implies the square at that
position and at the next one by ordering. At the start
of a lower continuation the residual level is at least
twice the cutoff, which supplies the first square there.
A later change of level must independently justify the
placement of the full retained term at its new level.

\emph{The estimate on a medium convolution.}
For the moment take separate one-bounded coefficients on
the three groups, supported on integers prime to $N$.
The second and third groups have only prime factors
$>x^{1/(\log\log x)^3}$, and the second group is squarefree.
Assume the $U$ coefficient satisfies the roughness and
auxiliary character estimate \eqref{eq:primitive-character-mean}, and the $V$ coefficient
has a fixed divisor bound, allowing fixed logarithmic
losses on both. Put $W=RS$. Choose $T_{\max}<T'<2/3$
and take $\epsilon_0<(2/3-T')/2$. With the support errors
small enough that $QW\le x^{T'}$, one has for some
fixed $\delta>0$
\begin{equation}
 Q\le Ux^{-\delta},\qquad QW\le Vx^{-\delta},
 \qquad \min(U,V)\ge x^\delta .                           \label{eq:product-lengths}
\end{equation}
For the larger intermediate ranges for a singleton the same
statement follows from the strict tests $q<n$, $n+T<1$
of \eqref{eq:prime-placement}, choosing support errors within those gaps.
The mixed count and mean term in the outer square has
nonzero frequency length
\begin{equation}
 H_1=\frac{QW(\log x)^5}{V}
       \le x^{-\delta+o(1)}<1.                            \label{eq:first-frequency}
\end{equation}
Indeed the progression there has a single $w$ factor
after the extra coprimality restriction is dropped
in the argument at \eqref{eq:dispersion-coprimality}. Rapid decay gives
\[
    \sum_{h'\ne0}
       |\widehat\psi(h'V/(jw))|\ll_i (QW/V)^i
                       \qquad(i>1,\ j\asymp Q,\ w\asymp W).
\]
The product of two $w$
factors in the count-count term requires a different
estimate.

In the basic case apply \eqref{eq:dispersion-lengths}--\eqref{eq:spectral-norms} with the two
final tests of \eqref{eq:prime-placement}, by \eqref{eq:complementary-dyads}. In the seventh-moment
case the diagonal inequality follows from
$2n+2r+s\le 2T-s+2\eta<1$ by the margin of \eqref{eq:moment-range}.
The second Poisson zero exponent is bounded by
$4T+s-3+3\eta<0$, and \eqref{eq:exceptional-moment}--\eqref{eq:seventh-moment-test} give the
required nonzero estimate. Here the ranges on $s,T$
are nominal. At their endpoints the proof still applies
to sufficiently small perturbations. The strict diagonal
test, the gap $.000305$ in the seventh-power length
test and the gap $.00075$ in \eqref{eq:seventh-moment-test} may all be
reduced slightly. The short estimate with exponent below
$-10^{-5}$ and the complementary case are split using
the actual exponents. Thus no assumption that a contracted
endpoint still lies in the same closed interval is needed.

For clarity, the analytic implications used here are
the bounds on the expanded square, independent of
any distribution conclusion for sieve trees.
The diagonal saves by $HF_*/S\ll x^{-\delta'}$ for
some $\delta'>0$, and the estimates on the remaining
terms of \eqref{eq:dispersion-square} give $Q|E_{\rm nz}|/U^2\ll x^{-\delta''}$
for some $\delta''>0$, where $E_{\rm nz}$ is the
nonzero CRT term with its Poisson factor $V$ removed.
Together with \eqref{eq:first-frequency} and the principal variance bound,
the outer variance is $O_D((VU^2/Q)(\log x)^{-D})$
for every fixed $D$. Multiplication by the outer Cauchy
factor $QV(\log x)^{O(1)}$ and extraction of square roots give
arbitrary fixed logarithmic savings on $UV$.

\emph{From exponents to sieve coefficients.}
The partition depends only on the exponents already specified.
We replace each auxiliary exponent $t$ by $ct$, where
\[
 c=1\quad\text{in the signed lower sieve},\qquad
 0<1-c\ll1\quad\text{in the upper sieve}.
\]
Choose the moment first and then the parameter in the partition
within the strict inequalities for that moment.
Choose $1-c$ small enough for these placements and the final
density bound. For width placements take a separate $\eta$
much smaller than both $1-c$ and $\kappa$. Take the support
margin $\omega$ much smaller than either placement parameter,
then $h>0$ sufficiently small in terms of $\omega$. Finally
choose the mesh and then $N$. Attach the small-prime polynomial
\eqref{eq:product-minorant} below $N^{ch}$ to group one in its entirety.
Its coefficients have absolute value at most one and
support at most $N^\omega$ by taking
$m_0=\lfloor\omega/(8ch)\rfloor$. All other primes are
at least $N^{ch}$, hence satisfy the roughness requirement
for large $N$. Divide the remaining range into intervals $J$
of length at most $\Delta$. As in \eqref{eq:marked-density}, choose the
auxiliary exponents independently with probability measure
\[
 d\mu_J(t)=\frac{{\bf1}_J(t)\,dt}{t\int_J du/u}.
\]
The pointwise sieve inequality and the density calculation
use only inclusion-exclusion and the one-prime measures.
They do not use \eqref{eq:product-distribution}.

For fixed $h$ the number of prime factors is bounded.
For each multiset of intervals and each convolution length,
split the expectation according to the sign, the rule for
choosing the level and the partition into groups. There
are only finitely many choices. Within each class the
primes in a given interval are exchangeable.
Choose one exponent vector in the class. If $s_j$ is the
sum in group $j$ and $d_j$ the corresponding divisor, then
\[
 \log_N d_j=cs_j+O_h(\Delta)+o(1)+O(\omega){\bf1}_{j=1}.
\]
This accounts for dyadic subdivision and
$\log N/\log x=1+o(1)$. Choose $\Delta$ last.
One can split the expectation separately for each
convolution length since this is an identity for the
same fixed coefficient.

In an interval with multiplicities $m_1,m_2,m_3$ use
unordered squarefree products separately in the groups,
multiplying the external scalar by
$\prod_i m_i!/(m_1+m_2+m_3)!$ to cancel the number of
allocations of distinct primes. Different intervals are
disjoint, as are the rough and small primes. This gives
one-bounded group coefficients with no separate cutoff
on the product of groups. In the discrepancy only, remove
the distinctness restrictions between groups with an error of
\[
 N^{o(1)}
 \sum_{\substack{d\le D_*\\p^2\mid d\text{ for some prime }p\ge N^{ch}}}
       (N/d+1+N/\varphi(d))
       \ll (N+D_*)N^{-ch+o(1)}
\]
by summing multiples of $p^2$. Here $D_*<N^{T'}$ with
margin by the choice of supports. The product multiplicity
of the data is bounded by a fixed divisor power.
Squarefreeness inside the second group is preserved.
The original coefficient is bounded by a fixed constant
since the number of rough positions and the number of
their allocations are bounded. This proves the needed
coefficient assertions without an estimate for primes in
any prescribed residue class.

\emph{Complete products.}
For the terms with a medium placement, split into smooth
dyadic ranges and use the order-three identity in the
proof of \eqref{eq:roughness-projector} on each original prime variable.
Inserting $\Lambda/\log$ and the roughness projector
contributes $O(N^{1-\alpha/4+o(1)})$ away from equality
$m=N$. Indeed the reciprocal mass of proper prime
powers above $N^{\alpha/2}$ is $O(N^{-\alpha/4+o(1)})$
by dyadic summation, and the number of modulus divisors
of the nonzero shift is $N^{o(1)}$. At equality the
contribution is $D_*N^{o(1)}$. Take
\[
 z=(2^{6k+2}N)^{1/(\log\log(2^{6k+2}N))^3}
\]
for the common roughness cutoff. Each retained range
has at most $6k$ variables and product of dyadic lengths
$x$ within fixed factors of the complete product, so
$N=x^{1+o(1)}$ and $x^{1/(\log\log x)^3}\le z
\le x^{2/(\log\log x)^3}$ eventually. Roughness factors
exactly over the variables. Separate the smooth data on
scaled logarithmic coordinates as in \eqref{eq:roughness-projector}.
For the dyadic partitions take envelopes supported on
$[P/2,2P]$. Three integrations by parts per coordinate
bound the Fourier coefficients by a fixed logarithmic power
times $\prod_i(1+|\xi_i|)^{-3}$. Choose the logarithmic
truncation exponent after this derivative loss and the
requested precision. This gives arbitrary logarithmic
accuracy, by the absolute shifted divisor moments there.

If a variable has exponent in $[\kappa,1/3+\epsilon_0]$,
use its rough sequence for $U$. The elementary
Siegel--Walfisz calculation following \eqref{eq:roughness-projector} applies
also with the retained smooth twist and sharp individual
M\"obius endpoint. The remaining product has fixed
divisor multiplicity, up to logarithms. Apply the medium
estimate just proved. Otherwise each original prime
must have a variable above $1/3+\epsilon_0$, since
$6\kappa<\alpha/2$ for small enough $\kappa$. Thus
there are exactly two long variables and both are unrestricted
integer variables, because each truncated M\"obius factor
has exponent at most $1/3+o(1)$. Choose $\kappa$
so small that $6k\kappa+3T'/2<1$. Use \eqref{eq:roughness-projector} to
remove roughness on these two variables, keeping the small
divisors fixed. A multiplier sharing a prime with the
modulus kills both terms. Otherwise the two-variable
Poisson calculation following \eqref{eq:singleton-length} gives
$x^{o(1)}\sqrt d$ per modulus $d$, since both axes
cancel against the exact coprime mean. Summing over
the small variables and moduli contributes at most
$x^{6k\kappa+3T'/2+o(1)}$.

\begin{lemma}[Large conductors below level $.41$]\label{lem:conductors}
In the separated product sum let $V_1$ be the length of one
prime variable and $V_2$ that of the remaining product. Suppose
\[
 V_1V_2\ll N,\qquad \min(V_1,V_2)\gg N^{\alpha/2}.
\]
For fixed $j$, the contribution in absolute value of characters
of modulus $jt<N^{.41}$ induced by primitive characters of
conductor $t\asymp M$, $t>1$, is
\[
 \begin{aligned}
 &\ll\frac{\mathcal L^{O(1)}}{M\varphi(j)}
        \sqrt{V_1V_2(V_1+M^2)(V_2+M^2)}\\
 &\ll\frac{\mathcal L^{O(1)}}{\varphi(j)}
       \left(\frac{N}{M}+N^{1-\alpha/4}+\sqrt N M\right).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Write
\[
 A_i(\chi)=\sum_{\substack{n\asymp V_i\\(n,j)=1}}a_i(n)\chi(n).
\]
Bounded rank and unique factorization give
$\sum_n|a_i(n)|^2\ll V_i\mathcal L^{O(1)}$. By the primitive
large sieve~\cite[Theorem~16.2]{Ked},
\[
 \sum_{t\asymp M}\frac{t}{\varphi(t)}
 \sideset{}{^*}\sum_{\chi\bmod t}|A_i(\chi)|^2
 \ll (V_i+M^2)V_i\mathcal L^{O(1)}.
\]
Cauchy's inequality for $A_1A_2$ gives the first bound.
For the second use
$\sqrt{V_i+M^2}\le\sqrt{V_i}+M$ and
$\max(V_1,V_2)\ll N^{1-\alpha/2}$.
Here $\varphi(jt)\ge\varphi(j)\varphi(t)$, and the
conductor phase and bounded modulus coefficient contribute $O(1)$.
\end{proof}

For $d<N^{.41}$ separate the original prime variables and expand
in characters. The principal character cancels with the coprime
mean. For $\mathcal L^B\le M\ll N^{.41}$, Lemma~\ref{lem:conductors}
and $\sum_{j\le N}1/\varphi(j)\ll\mathcal L$ give a total
\[
 \ll\mathcal L^{O(1)}
 (N\mathcal L^{-B}+N^{1-\alpha/4}+N^{.91})
 \ll_E N\mathcal L^{-E}
\]
if $B$ is sufficiently large in terms of $E$.

For the smaller conductors use Siegel--Walfisz~\cite[Theorem~10.11]{Ked} and
partial summation on the prime variable, deleting at most
the number of distinct prime factors of $j$. Count
the remaining product trivially. The sum over
$t$ and its characters introduces a fixed logarithmic power,
which the arbitrary Siegel--Walfisz accuracy absorbs.

This proves \eqref{eq:product-distribution} for the complete products.

\begin{lemma}[A single prime below level one half]\label{lem:weightedBV}
Fix $B,C>0$ and $0<\epsilon<1/2$. Put $Q=N^{1/2-\epsilon}$.
Let $\Psi$ be supported on $[N/\mathcal L^B,N]$ with supremum
and total variation at most $\mathcal L^C$. Then for every $E>0$,
\[
 \sum_{d\le Q}\max_{(a,d)=1}\left|
 \sum_{p\equiv a\bmod d}\Psi(p)
 -\frac1{\varphi(d)}\sum_{(p,d)=1}\Psi(p)\right|
 \ll_{B,C,E,\epsilon}N\mathcal L^{-E},
\]
where both inner sums run over primes.
\end{lemma}
\begin{proof}
For $N/\mathcal L^B\le x\le N$ and each fixed $J>0$,
Bombieri--Vinogradov~\cite[Theorem~17.1]{Ked} gives
\[
 \sum_{d\le Q}\max_{(a,d)=1}
 \left|\psi(x;d,a)-\frac{x}{\varphi(d)}\right|
 \ll_{B,J,\epsilon}N\mathcal L^{-J},
\]
since $Q\le x^{1/2}(\log x)^{-D}$ for every fixed $D$ and
sufficiently large $N$. Averaging over reduced classes and
subtracting gives the same estimate with the coprime mean.
Removing the higher prime powers contributes
$\ll Q\sqrt N\,\mathcal L^2$ in total. In partial summation
against $\Psi(t)/\log t$, sum absolute values over $d$ inside
the integral and use the displayed bound at each $t$.
The supremum and total variation of the weight are
$O(\mathcal L^C)$. Take $J>E+C+1$ and use
$Q\sqrt N=N^{1-\epsilon}$.
\end{proof}

The longer singleton cases use the separate
length analysis following \eqref{eq:singleton-length}.

\section{Distribution of primes with prescribed factors of the remainder}\label{sec:prime}

\sectionopening{In this section, we establish the analogue of \eqref{eq:product-distribution}
for a prime with prescribed divisors of its complement. This gives the
distribution estimate used in Section~\ref{sec:ordinary-sieve}.}

Let $p$ be prime. Each marked prime divides $N-p$.
For the corresponding progression and density estimates with explicit
thresholds see Guo et al.~\cite[Lemmas~3.4 and~3.5]{Guo}.
We give independent proofs in the ranges used here.

Put $L=\log N$. Write $\mathcal C\in\{+,-\}$ for an upper
or lower sieve of the residual quotient associated with a fixed
family of distinct marked primes, possibly empty.
Initial marks have exponents $\log_N p_i$ bounded below by a
fixed positive constant. Their intervals and the initial
roughness cutoff $w>0$ are fixed, and $w$ does not exceed any
initial mark exponent. A lower estimate on a positive term
uses $\mathcal C=-$, and on a negative term uses
$\mathcal C=+$. We allow a fixed finite number of Buchstab
steps changing the level on specified regions of exposed
primes of exponents bounded away from zero. These primes have
the same status as the initial marks for choosing the new
level. The regions have piecewise affine boundaries and
choices at each step use only the primes already exposed.

For repeated band indices include the corresponding permutation factors.

We use the upper and lower Rosser sieves. For the underlying
Buchstab identity and its iteration see Ford~\cite[Chapter~VII, pp.~7--8, (7.6)--(7.7)]{Ford}.
At each choice, let $M$ be the mass of all exposed marks,
$T$ the total level, and $R=T-M$ the residual level, with
$R$ bounded below by a fixed positive constant on active
regions. Use a lower continuation only when $R>2w$, using
zero otherwise. After exposing a further prime the new
cutoff is its exponent. At a possible rejection the
level may be increased before deciding whether to retain
the initial segment. Such updates preserve the pointwise inequality
since the first rejected rank still has its required parity.

\emph{Admissible choices.}
The option $T<1/2$ requires no factorization. Otherwise
choose a nonempty subset of the exposed marks of mass $s$.
For each unselected mark of size $t_i$, with earlier
unselected mass $U_{i-1}$, require
\[
             s+U_{i-1}+2t_i\le T .
\]
One can use descending order for the unselected marks.
In addition to \eqref{eq:moment-range}, where its stated tests apply, the
following range suffices:
\begin{equation}
 \frac12<T<
 \min\left\{
    \frac{1+s}{2},\ \frac{105}{128}-s,\
    \frac{121}{128}-\frac32s,\ \frac{105}{64}-4s
 \right\}.                                                   \label{eq:prime-level}
\end{equation}
All strict margins are fixed before passing to actual
coefficients. In \eqref{eq:moment-range} we need only the complement squares,
since only the partition into the two unselected groups is
used in \eqref{eq:factor-placement}. There is no separate full-square test on
the exposed marks here. All subsequent residual variables
satisfy their complement squares by the cube tests, as
explained below. The lower sieve without initial marks, with $T=.57$
and $w\le.105$ is also admissible.

\begin{proposition}[Distribution for a prime]\label{prop:prime}
Under the preceding restrictions, fix the accuracy of the
ordinary density. There are finitely supported signed coefficients
$\rho$ with $\|\rho\|_\infty\ll1$ and $\rho(d)=0$ for $(d,N)>1$
such that, for each fixed $E>0$,
\[
 \sum_d\rho(d)\left(\sum_{p\equiv N\bmod d}W(p)
 -\frac{1}{\varphi(d)}\sum_{(p,d)=1}W(p)\right)\ll_E NL^{-E}.
\]
Here $p$ runs over primes. The estimate is uniform in the
positions of the cutoffs for smooth $W$ satisfying
\[
 \operatorname{supp}W\subset [N/L^B,N],\qquad
 \|(x\partial_x)^j W\|_\infty\ll_j L^{C_j}
\]
with fixed $B,C_j$. The one-sided density is given to the
prescribed accuracy by the linear sieve and the changes of
level below.

\end{proposition}

\emph{Two preliminary reductions.}
We detail the passage from the prime to the convolution
ranges to specify the auxiliary uniformity and the long-variable
ranges. Split into smooth dyadic pieces and replace the prime
indicator by $\Lambda/\log$ with a projector excluding prime
divisors $\le z$, where
$z=(128N)^{1/(\log\log(128N))^3}$. Each original prime
in the retained range exceeds $z$ eventually. The proper
prime powers contribute $N^{1/2+o(1)}$ away from equality with $N$,
by summing divisors of the shifted integer and using
the bound
\[
 \sum_{m\le N}\frac1{\varphi(m)}
 =\sum_{d\le N}\frac{\mu^2(d)}{d\varphi(d)}
   \sum_{j\le N/d}\frac1j
 \le (1+\log N)\prod_p\left(1+\frac1{p(p-1)}\right)\ll L.
\]
The equality itself contributes
$N^{T'+o(1)}$ at any actual support cap $N^{T'}$ used
below, with $T'<2/3$.

For an original dyad $[P,2P]$ use the order-three
Heath--Brown identity~\cite{HBidentity} in the form of Chan~\cite[(118)]{Chan}, with $Z=(2P)^{1/3}$,
$\mu_Z=\mu\mathbf1_{[1,Z]}$. Indeed
$\Lambda*(\delta_1-1*\mu_Z)^{*3}$ vanishes up to $2P$,
as each factor in parentheses is supported above $Z$.
Thus the terms are
$\mu_Z^{*j}*1^{*(j-1)}*\log$ with coefficients
$(-1)^{j-1}\binom3j$ for $1\le j\le3$.
The roughness projector factors across all variables.
Use a smooth dyadic partition in each variable, keeping the
sharp individual endpoints on $\mu_Z$ only. On each
intersecting box the product of variable lengths $x$ satisfies
$N/L^B\ll x\ll N$ and $x\le128N$, so that $N=x^{1+o(1)}$
and $z$ is between $x^{1/(\log\log x)^3}$ and
$x^{2/(\log\log x)^3}$ for large $N$.
Fourier expansion on fixed scaled logarithmic coordinates,
with two integrations by parts per variable, introduces a fixed
logarithmic power in total coefficient norm. One may retain
smooth individual envelopes on all variables. The frequency
range can be restricted to fixed logarithmic powers at any
desired logarithmic precision by taking sufficiently many
derivatives. Indeed the absolute values before cancellation
contribute only $N L^C$ by the divisor moments below. Individual
twists so retained have polylogarithmic derivative bounds.

Here is a shortcut for removing roughness from unrestricted
integer variables. Put $y=x^{1/\log\log x}$. For each such
variable $v$ we may use
\begin{equation}
 {\bf1}_{P^-(v)>z}
  \ \longmapsto\
      \sum_{\substack{d\mid v,\ d\le y\\P^+(d)\le z}}\mu(d)
                                                              \label{eq:roughness-projector}
\end{equation}
with error $O_E(NL^{-E})$ in the full discrepancy, for every
fixed $E$. Set $P^+(1)=1$ and $P^-(1)=\infty$. Indeed
with $\sigma=1/\log z$,
\[
 \sum_{\substack{d>y\\ P^+(d)\le z}}\frac1d
 \le y^{-\sigma}\prod_{\ell\le z,\ \ell\ \mathrm{prime}}
                          (1-\ell^{-1+\sigma})^{-1}
 \ll \exp\bigl(-c(\log\log x)^2\bigr),
\]
by the prime harmonic bound. Thus complete products $b\ll N$
where the substitution can change a summand lie in a set of
size $\ll N\exp(-c(\log\log x)^2)$. Away from $b=N$
their total absolute weights, after summing over moduli,
are bounded pointwise by
$L^C\tau(b)^C(1+\tau(|N-b|)^C)$ for a fixed $C$.
Here the shifted factor counts divisors in the progression
term and the exact mean introduces only logarithmic powers.
All fixed moments of these bounds sum to at most
$N$ times a logarithmic power, by Cauchy--Schwarz and
$\tau(j)^k\le d_{2^k}(j)$ for integer $k\ge1$.

The latter inequality follows on prime powers by recording,
at each unit of the exponent, the subset of the $k$ divisors
using that unit, then taking the histogram of those subsets.
Summing the ordered divisor function introduces a logarithmic
power by the harmonic series. Cauchy--Schwarz now proves
\eqref{eq:roughness-projector}, handling $b=N$ separately as before.
The inserted divisors have subpower size. In estimates
with a fixed power saving one may sum their errors directly.

In the later logarithmic estimate for three smooth factors
we instead sum with reciprocal divisor weights.

On a candidate medium variable of length $U=x^n$ with $n$
bounded below we instead \emph{retain} roughness. Its
auxiliary progression estimate for logarithmically bounded
moduli (the part of Chan~\cite[(120)]{Chan} needed here) follows directly
from the classical Siegel--Walfisz estimate for the M\"obius
function and elementary progression summation for $1$.
Indeed the two exact identities for the rough sequences are
\[
 {\bf1}_{P^->z}=1*(\mu{\bf1}_{P^+\le z}),\qquad
 \mu{\bf1}_{P^->z}=\mu*{\bf1}_{P^+\le z}.
\]
The same smooth-divisor tail as in \eqref{eq:roughness-projector} contributes
$O_E(UL^{-E})$ on this variable, since a multiple of $d$
up to $2U$ has at most $2U/d$ choices. On divisors
$d\le y$ coprime to the tested small modulus the progression
scale is $U/d\ge U^{1-o(1)}$. Other divisors
contribute to neither the reduced class nor its coprime mean.
The reciprocal sum on $d$ is $O(L)$, and partial summation
handles all twists. Inserting $(v,k)=1$ loses at most
$O(\tau(k)(U/z+1))$ in either sum by removing multiples of
primes dividing $k$ above $z$. Thus the estimate has
arbitrary logarithmic precision with the required uniform
factor $\tau(k)$. It applies to sharp subintervals as well.

For the M\"obius assertion one can use
Davenport's bound~\cite{Dav} in the form of Green and Tao~\cite[(1.1)]{GT}.
Expand a reduced class in additive characters. Their coefficients
have absolute sum one. The coprime average obeys the same
bound by averaging over reduced classes. Subtract two partial
sums and use partial summation for smooth factors.

\emph{A medium test including variables above one third.}
For clarity let $q,b,r$ be the exponents of the three
modulus groups in the order of \eqref{eq:factor-placement}, with $b$ now
the exponent of the second group, which need not always
equal the selected mass $s$. These letters denote lengths
on the logarithmic scale. In \eqref{eq:prime-level} we use only the
following sufficient tests:
\begin{equation}
\begin{aligned}
 q&<n,\qquad n+T<1,\qquad q+b+r\le T,\qquad 2n+2r+b<1,\\
 n+q+2r+5b&<121/64,\qquad
 n+q+2r+4b<105/64 . 
\end{aligned}                                                 \label{eq:prime-placement}
\end{equation}
We allow sufficiently small positive errors in the weak
support inequality when there is fixed margin in the others.

The medium estimate follows from \eqref{eq:dispersion-lengths}--\eqref{eq:spectral-norms}
and \eqref{eq:complementary-dyads} below with the auxiliary estimate following
\eqref{eq:roughness-projector}. Indeed the second Poisson zero exponent is
\[
 3n+q+4r+5b-3=(n+q+2r+5b-2)+(2n+2r-1)<0
\]
by \eqref{eq:prime-placement}. Adding $7/64$ or $23/64-b$ to the first
parenthesis gives the two strictly negative nonzero exponents.
The treatment of the alternative range \eqref{eq:moment-range} will use
\eqref{eq:seventh-moment-test}.

\emph{The placements.}
Put $D=T-s$ and choose $A_1,A_2\ge0$ with $A_1+A_2=D$.
For a remaining factor of exponent $t_i$, write $B_1,B_2$
for the sums already assigned. The second inequality in
\eqref{eq:square-conditions} gives
\[
 \max(A_1-B_1,A_2-B_2)\ge\tfrac12(D-B_1-B_2)\ge t_i.
\]
This argument also applies to the residual sieve factors.
Choose $\eta>0$ sufficiently small in terms of the strict
inequalities for the level and the lower bound on $n$.

When $D\ge s$ we can take any medium variable up to
$n=1/3+\epsilon_0$ for sufficiently small $\epsilon_0$.
If $n-\eta\le D$, use $b=s$ and upper bounds
$n-\eta,D-n+\eta$ for groups one and three. The diagonal
is bounded by $2T-s+2\eta$, and the last two left sides in
\eqref{eq:prime-placement} by $2T+3s+\eta$ and $2T+2s+\eta$.
They pass by \eqref{eq:prime-level}. If $n-\eta>D$, put the selected
group into group one first, and use upper bounds
$n-\eta-s,T-n+\eta$ for the remaining parts of groups
one and two, with $r=0$. These are nonnegative.

The diagonal is now at most $n+T+\eta$. The last two
left sides in \eqref{eq:prime-placement} are at most
\[
 5T-3n+4\eta\le2T+3s+4\eta,\qquad
 4T-2n+3\eta\le2T+2s+3\eta .
\]
This proves the assertion in this case. In the separate
range \eqref{eq:moment-range} use \eqref{eq:factor-placement} directly for these medium variables.

Suppose next $D<s$ in \eqref{eq:prime-level}. Then $.25<s<.28515625$
and $T<.541$, and we have
\begin{equation}
 w_*=\min(s,121/64-4s-T,105/64-3s-T)>.25 .                   \label{eq:singleton-length}
\end{equation}
Indeed $T<2s$ and $T<121/128-3s/2$ imply the stated
upper bound for $T$. For $w_*$ use $s>.25$ and
$T<105/64-4s$. The strict gaps needed below are fixed,
since $T$ has fixed margin over one half and below its caps.
Choose a small fixed $\epsilon>0$ after those gaps and set
\[
             w_0=w_*-\epsilon,\qquad
             v_0=s+\epsilon,\qquad e_0=1-T-\epsilon .
\]
In particular $w_0>1/4$, $v_0<.29$, $e_0>.45$.
Use medium variables up through $w_0$ and also on $[v_0,e_0]$.
In the first range, when $n-\eta\le D$ the placement with
$b=s$ above works. Otherwise put all unselected variables in
group one with $q\le D$, $b=s$, $r=0$. Now the diagonal
is at most $3s<1$ and the last two tests of \eqref{eq:prime-placement} follow
from $n+T+4s<121/64$ and $n+T+3s<105/64$
by the definition of $w_0$. In the second range
$n-\eta>s>D$ and $n+T\le1-\epsilon$.
Use the placement with $r=0$ and the selected group
in group one, as above, taking $\eta\ll\epsilon$.

This explains exactly which medium variables above $1/3$
are used. The argument is independent of Zhu~\cite[Lemma~8.6]{Zhu}.

\emph{The remaining long cases.}
Call a variable short if its exponent is below a sufficiently
small fixed positive threshold. Its choice makes the sum
of the at most six short exponents as small as desired.
In the first placement regime, including \eqref{eq:moment-range},
absence of a medium variable implies that one or two
variables exceed $1/3+\epsilon_0$ and all others are short.
The long variables have smooth weights, since the truncated
M\"obius variables have exponent at most $1/3+o(1)$.

Suppose that \eqref{eq:singleton-length} holds and no intermediate
convolution is available. Let $h$ and $k$ count the exponents
in $(w_0,v_0)$ and above $e_0$, respectively. The bounds for
$w_0,v_0,e_0$ and the total exponent $1+o(1)$ give
\[
 (h,k)\in\{(0,1),(1,1),(2,1),(0,2)\}.
\]
Indeed, if $k=0$, four such exponents have sum greater
than one, whereas three have sum too small. Two exponents
above $e_0$ exclude any exponent in $(w_0,v_0)$. The
variables of exponent above $e_0$ have smooth coefficients.

If $k=1$ and $h\le1$, the long variable has exponent at least
$1-v_0$ up to the contribution of the short factors, hence
greater than $T$. For $(h,k)=(2,1)$, apply
Lemma~\ref{lem:three} after \eqref{eq:roughness-projector} to the long variable.
For the other two variables the normalized coefficients have
modulus at most one and the exponents satisfy $a+b\le T+O(\epsilon)$
by the lower bound $e_0$ for the third exponent. The strict
inequality in the exponent obtained from \eqref{eq:fourth-moment-bound}
absorbs the short factors and the perturbation.

For completeness, in the single upper variable cases just
sum the smooth function in a reduced progression and in
the exact coprime mean. Each discrepancy is $O(x^{o(1)})$
by partial summation and inclusion-exclusion. On applying
\eqref{eq:roughness-projector} the variable length is divided by a subpower factor.
A noncoprime multiplier kills both terms. If the upper
variable has exponent $c>T$ the total contribution is
$x^{1-c+T+o(1)}$ before arbitrarily small support errors.

For two upper variables use Chan's calculation~\cite[(124)--(125)]{Chan}.
Remove roughness by \eqref{eq:roughness-projector}, fix the other variables
and denote the two remaining lengths by $U_1,U_2$. Write
$a'$ for the resulting reduced residue modulo the actual
modulus $m$. Poisson summation~\cite[(1.8.14)]{DLMF} in both variables expresses
the discrepancy, for weights $f_1,f_2$ in scaled variables,
as
\[
 \frac{U_1U_2}{m^2}
 \sum_{j,k\in\mathbb Z}
 \widehat f_1(jU_1/m)\widehat f_2(kU_2/m)
 \left(S(a'j,k;m)-\frac{c_m(j)c_m(k)}{\varphi(m)}\right),
\]
where $S$ and $c_m$ are the classical Kloosterman and
Ramanujan sums. Both axes vanish. Use the Weil bound~\cite[Corollary~11.12]{IK}
$\tau(m)\sqrt{m(j,k,m)}$ and $|c_m(j)|\le(j,m)$.
For $J>0$ the sum of $(1+|j|/J)^{-2}$ on nonzero
multiples of $d$ is $O(J/d)$. Thus the common divisor
contribution in the Weil term is bounded by
$\sum_{d\mid m}d^{-3/2}$ and each Ramanujan factor
introduces at most $\tau(m)$, after the two frequency lengths
cancel the prefactor. This proves the individual bound
$x^{o(1)}\sqrt m$. Summation gives
$x^{\mu+3T/2+o(1)}$ if all short factors together have
exponent at most $\mu$. This saves a power for sufficiently
small $\mu$. As above these strict tests tolerate small
support errors. The classical bound $T<1/2$ uses
Lemma~\ref{lem:weightedBV} before the convolution identity.

\emph{A direct one-sided density argument.}
We do not need convergence of an infinite series of
Rosser exits or equality between the literal sieve
density and its classical limiting value. Use the standard
dimension-one functions~\cite[Chapter~VII, (7.3)]{Ford} defined by
\[
 \begin{aligned}
 uF(u)&=2e^\gamma &&(0<u\le3),&
 (uF(u))'&=f(u-1)&&(u>3),\\
 uf(u)&=0 &&(0<u\le2),&
 (uf(u))'&=F(u-1)&&(u>2).
 \end{aligned}
\]
Extend $f$ by zero at nonpositive arguments. We recall why
$F\ge1\ge f$. For $u\ge1$ the function
$u(F-f)/(2e^\gamma)$ equals $\rho_0(u-1)$, where
$\rho_0(v)=1$ on $[0,1]$ and
$v\rho_0'(v)=-\rho_0(v-1)$ for $v>1$.
Since $v\rho_0(v)=\int_{v-1}^v\rho_0(t)\,dt$ for $v\ge1$,
this function stays positive and at most one.
Thus $F>f$, and $F$ decreases while $f$ is nondecreasing.
Indeed at a first failure after the initial intervals
one would still have $F(u-1)\ge F(u)>f(u)$ and
$f(u-1)\le f(u)<F(u)$, so the derivative signs persist.

The limits therefore coincide. Extend
$\Omega=(F+f)/(2e^\gamma)$ by zero below one and put
$J(t)=\int_1^\infty e^{-tu}\Omega(u)\,du$. The jump of
$u\Omega(u)$ at one and the delay equations give
\[
 -tJ'(t)=e^{-t}(1+J(t)),\qquad
 \log(1+J(t))=\int_t^\infty e^{-v}\frac{dv}{v}.
\]
Integration by parts yields
\[
 \lim_{t\downarrow0}\log\big(t(1+J(t))\big)=\Gamma'(1)=-\gamma,
 \qquad \lim_{u\to\infty}\Omega(u)
 =\lim_{t\downarrow0}tJ(t)=e^{-\gamma}.
\]

\begin{lemma}[One-sided sieve estimates]\label{lem:oneside}
Fix $0<h<w$ and write $S_i=t_1+\cdots+t_i$, $S_0=0$.
For $w>t_1>\cdots>t_j\ge h$ impose $S_{i-1}+3t_i<R$
at odd $i$ for $\mathcal D_j^+$ and even $i$ for $\mathcal D_j^-$.
Put
\[
 P_h^\pm(R,w)=1+\sum_{j\ge1}(-1)^j
 \int_{\mathcal D_j^\pm}\prod_{i=1}^j\frac{dt_i}{t_i}.
\]
For $R>0$ in the upper estimate and $R\ge2w$ in the lower estimate,
\begin{equation}
  \frac{P_h^+(R,w)}h\le\frac{F(R/w)}w,\qquad
  \frac{P_h^-(R,w)}h\ge\frac{f(R/w)}w .                       \label{eq:linear-sieve-comparison}
\end{equation}
\end{lemma}
\begin{proof}
Separate $t_1=v$, interpreting empty integrals as zero. Then
\[
 \begin{aligned}
 P_h^+(R,w)&=1-\int_h^{\min(w,R/3)}
                         P_h^-(R-v,v)\,\frac{dv}{v},\\
 P_h^-(R,w)&=1-\int_h^w P_h^+(R-v,v)\,\frac{dv}{v}.
 \end{aligned}
\]
The equations for $F(R/w)/w$ and $f(R/w)/w$ are the same
with $1$ replaced by $F(R/h)/h$ and $f(R/h)/h$,
respectively, as differentiation in $w$ shows.
Since $F(R/h)\ge1\ge f(R/h)$, division by $h$ and
induction on $\lfloor R/h\rfloor$ prove \eqref{eq:linear-sieve-comparison}.
For $R<2w$ in a lower comparison take zero and do not
descend further. Thus the upper equation can be integrated
to $w$ if rejected lower bounds are assigned zero.
The extension of $F$ below one here is valid directly,
even when only a very small residual level is available.
\end{proof}

More generally an exposed first prime of exponent $v$
may be given a higher total level before choosing its
continuation. In the upper bound use the improved
lower bound, still with zero on every actual rejection.
In the lower bound use the improved upper bound for the next sum.
This only changes the integrand on the update region.
For a second update do the same substitution inside the
first integral. With either sign, at depth $j$ add to the
classical estimate at the preceding step the integral of
\begin{equation}
 (-1)^j
 \left(\frac{G((R'-\sum_{i=1}^j t_i)/t_j)}{t_j}
       -\frac{G((R''-\sum_{i=1}^j t_i)/t_j)}{t_j}\right)
                   \prod_{i=1}^j\frac{dt_i}{t_i},              \label{eq:iterated-density}
\end{equation}
where $R',R''$ are the new and inherited total levels
less the \emph{initial} mark mass. Use $G=F$ at
an upper bound and $G=f$ at a lower bound.
Indeed an upper estimate subtracts a lower bound and a
lower estimate subtracts an upper bound. Replacing each
term by its directed comparison in the first prime
recursion and integrating the unchanged classical terms
by the delay equations gives \eqref{eq:iterated-density}.
This telescoping at the level of comparisons avoids
subtracting two inequalities of the same direction.

It applies to updates away from $h$ and to a later
update even if the first level is left unchanged.

\emph{Coefficients of the finite sieve.}
Here are details ensuring both signs of the preceding
comparison are valid with the required modulus support.
Fix all strict gaps, the threshold for short variables, and then $\eta$
in the placements. An inequality with nonuniform strict
gaps may first be restricted to fixed inner subregions.
For example in the signed terms below, neighborhoods of
the initial band boundaries may use the classical level
$.499999$ throughout. All retained ordinary initial lists have upper
endpoint sum below $.499879$. The order-nine terms use their own
classical bound with at most two marks of total mass below $.428$.

The residual level is bounded below on the omitted strips since
\[
 .499999-.499879=.000120,\qquad .499999-.428>.000120 .
\]
The same argument applies at $T=1/2$. Near a boundary where
the level changes, retain the preceding level. The integrands
are bounded, so the resulting errors tend to zero with the
widths of the strips. In
particular the updated upper bound on a positive pair
has residual level at least its cutoff at every
active first step, since the pair required $R>2w$.

The exponents at the next step in these applications
bounded away from zero. No estimate on the number of
primes in individual marked progressions along a wall
is required.

Take a small support margin $\omega>0$ well inside those
margins. Choose $h$ much smaller than $\omega$ and below
all initial marks, initial cutoffs and update auxiliary exponents.
The following elementary construction treats the primes
less than $N^h$ and coprime to $N$.
Write $g_N(p)=1/(p-1)$ for eligible primes and zero
otherwise, and $V_N(y)=\prod_{p<y}(1-g_N(p))$.
Split the exponent interval $(0,h)$ into
$[h2^{-j-1},h2^{-j})$ for $j\ge0$.
Each block has $\sum_p g_N(p)\le C$ with an absolute
constant by Mertens' formula~\cite{Mertens}, also for bounded endpoints.

The product of $1-g_N(p)$ on each block is bounded below
since $N$ is even and $g_N(p)\le1/2$.

For an integer $m_0$ choose the even truncation
$r_j=2(m_0+j)$ of inclusion-exclusion on block $j$.
Write $U_j$ for the upper polynomial and $G_j$ for the
elementary symmetric term at rank $r_j+1$ in the prime
divisibility indicators. By the binomial identity, the
exact sifted indicator there lies between $U_j-G_j$
and $U_j$, with $U_j,G_j\ge0$. Hence upper and lower
polynomials on all the small primes are
\begin{equation}
  U=\prod_j U_j,\qquad
  U-\sum_j G_j\prod_{i\ne j} U_i ,                           \label{eq:product-minorant}
\end{equation}
by telescoping the product of the exact indicators.
These polynomials have coefficients of absolute value
at most one as each correction exceeds just one block
limit. Their support exponents are at most
$\sum_{j\ge0}(r_j+1)h2^{-j}=(4m_0+6)h$.
Choose $m_0=\lfloor\omega/(8h)\rfloor$, so this is at most
$\omega$ for small $h$.

Evaluate a polynomial on squarefree products
multiplicatively at $g_N$. This is expectation under
independent prime events of probabilities $g_N(p)$.
The relative gap of the two bounds in a block, compared
with its exact product, is at most
$C_1 C^{r_j+1}/(r_j+1)!$. Multiplying the upper ratios
and summing the corrections in \eqref{eq:product-minorant} therefore gives
for each polynomial
\[
         V_N(N^h)\left(1+O(e^{-c m_0\log m_0})\right)
\]
with absolute constants for sufficiently large $m_0$.
This avoids a uniformity assumption on the set of
primes dividing the varying target.

On the remaining exponent range, including all marks,
use half-open intervals of maximum width $\Delta$ with
the original band and cutoff boundaries among the endpoints.
For each prime choose an auxiliary exponent independently
in its interval with probability proportional to $dt/t$,
and use the same auxiliary exponents throughout the iteration. Take the
expectation of the signed polynomial in these choices.
This is a deterministic coefficient construction. Initial
marked sets carry their exact band restrictions and are
ordered by auxiliary exponent within each band. On repeated bands it is
the set of distinct positions that is counted, so no
multiplicity is lost. The remaining quotient is sieved
over the entire prescribed set of primes below the
initial cutoff, using the order supplied by the auxiliary exponents.

At each retained residual initial product take sign $(-1)^j$.
For any order, the missing inclusion-exclusion terms split
by their first unretained initial product. Each such sum is the
sign of that initial product times its divisibility indicator times
the sifted indicator on all later positions. Thus odd
first rejections give an upper bound and even first
rejections a lower bound. This is valid before averaging.
Multiply the resulting inequality by the exact small-prime
sifted indicator. In each signed term replace the latter
by the appropriate polynomial in \eqref{eq:product-minorant}, reversing
the choice on negative coefficients. This preserves the
desired direction without requiring the lower polynomial
to be nonnegative.

Only primes coprime to $N$ enter these polynomials.
For $p$ a prime not dividing $N$, every prime factor
of $N-p$ is already eligible. The exceptions $p\mid N$
contribute at most $N^{o(1)}$ in the original sums or the expanded
polynomials by the divisor bound. We may omit repeated
prime factors in the rough remainder when computing the
original signed terms. Indeed the number of nonzero
remainders up to $N$ divisible by the square of a prime
$\ge N^\alpha$ is $O(N^{1-\alpha})$, and fixed signed
multiplicities are at most $N^{o(1)}$.

For fixed $h$ all retained rough ranks are bounded.
In the model where the auxiliary exponents themselves are integrated
against $dt/t$, the sum of absolute rough weights is
$O(1/h)$ by the exponential series, including a fixed
factor for the initial marks. This remains true in the
limit of the actual density since on each fixed interval
$[a,b)$ with $a\ge h$ one has
\[
 \sum_{N^a\le p<N^b}g_N(p)=\log(b/a)+o(1).
\]
Here deleting divisors of $N$ introduces an error of $O_h(N^{-h})$.
Repeated actual primes have negligible mass for fixed
$h$. The conditional auxiliary exponent measures reconstruct exactly
the product of $dt_i/t_i$ on each interval multiset in
the limit, including the factorials from ordering.

By Mertens' formula~\cite{Mertens}
\[
 V_N(N^h)\sim\frac{2e^{-\gamma} C_N}{h L}.
\]
Indeed for $p>2$ the ratio of $1-g_N(p)$ to $1-1/p$
is $1-1/(p-1)^2$ when $p\nmid N$, and the modification
for $p\mid N$ contributes $(p-1)/(p-2)$ relative to that
factor. The omitted tails in this ratio tend uniformly
to one. The errors from \eqref{eq:product-minorant} therefore have size
$O(h^{-2}e^{-c m_0\log m_0})+o(1)$ in units $C_N/L$,
arbitrarily small with $h$ and then large $N$.
Consequently in those units the directed density
$\sum_m\rho(m)/\varphi(m)$ for the original continuation
is bounded in the indicated direction by the integral
over the initial mark list of
\begin{equation}
 \frac{2e^{-\gamma}}{w}G(R/w)\prod_i\frac{dt_i}{t_i},
 \qquad G=F\text{ or } f,                                   \label{eq:marked-density}
\end{equation}
up to the prescribed accuracy, by \eqref{eq:linear-sieve-comparison}.
Add the changes \eqref{eq:iterated-density} with the same initial mark
measure and factor $2e^{-\gamma}$. Thus the direct
unmarked formula is exactly the comparison
$4B_\pm(R/w)/w$ in the normalized notation
$B_\pm=(F,f)/(2e^\gamma)$ used for the signed terms.

\emph{Checking the coefficient in the discrepancy.}
Assign each term to its most recent choice
of level. From that choice on, the cube tests on alternating
variables give the complement squares for the tested variable and
the next variable because the next auxiliary exponent is no larger.
For a lower continuation the first variable requires $2w\le R$,
which we have imposed. At a newly chosen level the tests on
the unselected exposed marks are required directly.
No later change is used to justify an earlier term.
Without initial marks, take the shortest product of consecutive residual primes, starting with the largest, with
mass at least $.1401$ whenever one exists. Its mass
$s\le .1401+.105=.2451$ satisfies \eqref{eq:prime-level} for $T=.57$,
since even at the smallest mass $(1+s)/2\ge.57005$.

The complement consists only of later variables. Terms without
such an initial product lie strictly below half level including the
small-prime polynomial and can use Bombieri--Vinogradov~\cite[Theorem~17.1]{Ked}.

To obtain the separate modulus coefficients fix the
original convolution range first. Split each interval
multiset by the sign, active level option and grouping
of its positions in the placements. Only finitely many
pieces occur for fixed $h,\Delta$. A nonempty piece can
use a representative auxiliary exponent vector for the grouping.
The actual exponents differ from the representative by
$O_h(\Delta)+o(1)$ in every group, since
$\log_x N=1+o(1)$. Attach the small-prime divisor to
group one. Its contribution is at most
$\omega+o(1)$. Dyadic splitting has further $o(1)$ error
in exponents. Thus the strict inequalities survive by
choosing $\omega$ much smaller than the placement margins
and then $\Delta$ sufficiently small after $h$.

For each interval whose multiplicities in the three groups
are $j_1,j_2,j_3$, use a squarefree unordered product in
each group. Multiply the external scalar by
$\prod_i j_i!/(j_1+j_2+j_3)!$. This divides out precisely
the number of allocations of distinct actual primes,
since each marked subset is counted once before allocation.
This convention matters when comparing with ordered marks
in Chan~\cite[(111)]{Chan}. The remaining scalar is the signed
expectation of the piece, independent of the actual
primes within their intervals. This follows by exchangeability
of the auxiliary exponent draws. The group coefficients so obtained
are individually one-bounded before external constants.
Different rough and small prime supports are disjoint.
\begin{lemma}[Primes common to two groups]\label{lem:common}
Let $h>0$ be fixed and $d\le D_*\le N^{T'}$. Assume that
each $d$ has at most $N^{o(1)}$ representations, each with
coefficient $O(N^{o(1)})$, and that $W$ in \eqref{eq:progression-mean}
is supported on $[1,N]$ with $\|W\|_\infty\le N^{o(1)}$.
Allowing a prime $p\ge N^h$ to occur in distinct groups changes
the discrepancy by $O((N+D_*)N^{-h+o(1)})$.

\end{lemma}
\begin{proof}
Any extra modulus is divisible by $p^2$. Its progression
contains at most $N/d+1$ integers and the absolute contribution
of the mean is $\ll N^{1+o(1)}/\varphi(d)$. Since
$d/\varphi(d)\le\tau(d)$, the total is
\[
 \ll N^{o(1)}\sum_{p\ge N^h}\sum_{k\le D_*/p^2}
 \left(\frac{N}{kp^2}+1\right)
 \ll (N+D_*)N^{o(1)}\sum_{n\ge N^h}n^{-2}.
\]
The final sum is $O(N^{-h})$.
\end{proof}
Apply Lemma~\ref{lem:common} to the three groups, keeping
squarefreeness within each group. In particular the second
group has exactly the support required in the dispersion argument.

The whole actual modulus coefficient is bounded by a
constant depending on the fixed ranks and outer coefficients,
since an individual modulus has only boundedly many factors
of size at least $N^h$. The two terms of \eqref{eq:progression-mean} keep
that same coefficient.

This completes the realization and the distribution
proof. Choose any prescribed accuracy first, then the
fixed margins and the finite approximations, and finally
let $N$ tend to infinity. A lower bound with an $o(1)$
error on the resulting normalized count follows by letting
the prescribed accuracy decrease after that limit. The
argument does not require a mesh varying with $N$, or
a uniform theorem on progressions to one prescribed
product of marked primes.

\section{A fourth moment estimate for a product of three variables}\label{sec:three}

\sectionopening{In this section, we prove the fourth moment estimate
\eqref{eq:fourth-moment-bound} for the remaining case of Section~\ref{sec:prime}. Only the
longest variable needs a smooth coefficient.}

We adapt Heath-Brown's argument~\cite[Lemma~8, pp.~48--49]{HB}
to allow arbitrary bounded coefficients on the two shorter variables.

\begin{lemma}[Three variables]\label{lem:three}
Let $u\asymp U$, $v\asymp V$, $w\asymp W$ with
$\max(U,V)\le x^{o(1)}W$. Give $uvw$ the weight
$\alpha_u\beta_v\Psi(w/W)$, where $|\alpha_u|,|\beta_v|\le1$
are independent of the modulus and $\|\Psi^{(j)}\|_\infty\ll_j
(\log x)^{C_j}$ for fixed $j$. For $(a_q,q)=1$ sum the absolute
discrepancies of $uvw\equiv a_q\bmod q$ from the exact coprime
mean over $q\asymp Q$. The nonzero frequencies contribute at most
$x^{o(1)}$ times
\begin{equation}
   Q^{3/4} U^{3/4}V^{1/2}W^{1/4}(V^2+Q)^{1/4}.            \label{eq:fourth-moment-bound}
\end{equation}
All lengths are polynomially bounded and $x^{o(1)}$ allows
arbitrarily small fixed losses.
\end{lemma}
\begin{proof}
For $(uv,q)=1$, Poisson summation in $w$ gives
\[
 \sum_{w\equiv a_q\overline{uv}\bmod q}\Psi(w/W)
 =\frac Wq\sum_{h\in\mathbb Z}
 \widehat\Psi(hW/q)e(ha_q\overline{uv}/q).
\]
By inclusion--exclusion,
\[
 \frac{1}{\varphi(q)}\sum_{(w,q)=1}\Psi(w/W)
 =\frac{1}{\varphi(q)}
   \sum_{d\mid q}\mu(d)\left(\frac Wd\widehat\Psi(0)+O(x^{o(1)})\right)
 =\frac Wq\widehat\Psi(0)
  +O\left(\frac{\tau(q)x^{o(1)}}{\varphi(q)}\right).
\]
Summing the error over $u,v$ and $q\asymp Q$ gives
$O(UVx^{o(1)})$. Write $H=x^\varepsilon Q/W$. Frequencies
$|h|>H$ are negligible by smoothness. If $H<1$ the remaining
nonzero sum is empty. Otherwise group $u,h$ by
$r=h\overline u\bmod q$, $0<|h|\le H$, $(u,q)=1$.

If $A_q(r)$ denotes the multiplicity, then
\[
 \sum_r A_q(r)\ll UH,\qquad
 \sum_r A_q(r)^2\ll UH x^{O(\varepsilon)+o(1)} .
\]
Indeed $hu'=h'u+jq$ with
$|j|\ll 1+UH/Q\ll x^{\varepsilon+o(1)}$.
There are $O(UH)$ choices of $h',u$, after which the
remaining nonzero integer has only $x^{o(1)}$ factorizations.

For the second variable put
$B_q(r)=\sum_{(v,q)=1}\beta_v e(a_q r\overline v/q)$.
Orthogonality gives
\[
 \sum_{q\asymp Q}\sum_{r\bmod q}|B_q(r)|^4
 \ll x^{o(1)} Q(V^4+QV^2).
\]
Indeed the congruence after expansion is $q\mid D$, where
\[
 D=(v_1+v_2)v_3v_4-(v_3+v_4)v_1v_2.
\]
For $D\ne0$ there are at most $\tau(|D|)=x^{o(1)}$ moduli.
For $D=0$ write $1/v_1+1/v_2=c/d$ in lowest terms. Then
\[
 (cv_3-d)(cv_4-d)=d^2,
\]
so each pair $(v_1,v_2)$ gives $O(\tau(d^2))$ further pairs.

H\"older with exponents $4/3$ and $4$, applied after
taking absolute values of the first-variable and transform
coefficients, now is bounded by
\[
 x^{O(\varepsilon)+o(1)}(W/Q)(UHQ)^{3/4}
             [Q(V^4+QV^2)]^{1/4}.
\]
This proves \eqref{eq:fourth-moment-bound}.
\end{proof}

\begin{corollary}[Three-variable exponent]\label{cor:three}
Let $U=x^a$, $V=x^b$, $W=x^c$, $Q\le x^T$, and suppose
\[
 a\le b\le s,\quad a+b+c=1,\quad c\ge1-T,\quad
 T\le\min(2s,121/128-3s/2).
\]
Then \eqref{eq:fourth-moment-bound} is $\ll x^{1/4+(11/4)(121/448)}$.
\end{corollary}
\begin{proof}
Substitute $c=1-a-b$. The exponent is at most
\[
 \tfrac14+T+\tfrac12a+\tfrac14 b+
             \tfrac14(2b-T)_+ .
\]
Since $a\le b$ and $a+b\le T$,
\[
 \tfrac12a+\tfrac14b+\tfrac14(2b-T)_+
 \le\begin{cases}
 3T/8,&b\le T/2,\\
 (T+s)/4,&b>T/2 .
 \end{cases}
\]
Both are at most $(T+s)/4$ by $T\le2s$. Thus the exponent is at most
\[
       \tfrac14+\tfrac54 T+\tfrac14s .
\]
For $s\ge121/448$ this is at most
$1/4+(11/4)(121/448)<.993$, by $T\le121/128-3s/2$.
For $s\le121/448$ use $T\le2s$ for the same bound.
\end{proof}

In the application interchange the two shorter variables to
ensure $a\le b$. Let $\mu$ be the sum of the short exponents.
After expanding \eqref{eq:roughness-projector} on the long variable,
each additional divisor has size $x^{o(1)}$. A noninvertible
multiplier kills both terms. Otherwise multiply the residue by
its inverse. For the case $(h,k)=(2,1)$ of Section~\ref{sec:prime},
\[
 b\le s+\epsilon,\qquad c\ge1-T-\epsilon-o(1),\qquad
 a+b+c=1-\mu+o(1).
\]
In particular $a+b\le T+\epsilon+o(1)$. For a modulus of
exponent at most $T+\delta$, $\delta\ge0$, summing also over
the short variables gives the exponent in \eqref{eq:fourth-moment-bound}
at most
\[
 \tfrac14+T+\tfrac12a+\tfrac14 b+\tfrac14(2b-T)_+
      +\tfrac34\mu+\delta+o(1).
\]
For $2b>T$ the three terms involving $a,b$ sum to
$(a+b)/2+b/4-T/4\le(T+s+3\epsilon)/4+o(1)$.
For $2b\le T$ the bound $3T/8$ still applies. Thus the proof of
Corollary~\ref{cor:three} gives an upper bound
\[
 \tfrac14+\tfrac{11}4\cdot\tfrac{121}{448}
       +\tfrac34(\epsilon+\mu)+\delta+o(1).
\]
The error in the coprime mean is $x^{a+b+\mu+o(1)}$ in total.
Both exponents are strictly below one for sufficiently small
$\epsilon,\mu,\delta$, since $T<.541$ in this case.

\paperpart{Dispersion and spectral moments}\label{part:spectral}

\section{From the dispersion sum to Fourier coefficients at two cusps}\label{sec:dispersion}

\sectionopening{In this section, we reduce the discrepancy of
Section~\ref{sec:products} to sums of Fourier coefficients at two cusps.
Sections~\ref{sec:norms}--\ref{sec:transforms} give the spectral estimates
used in this reduction.}

Our reduction follows Chan~\cite[Appendix~A]{Chan} and
Zhu~\cite[Appendix~B]{Zhu}. We give the argument for the
factorizations in \eqref{eq:prime-placement} and \eqref{eq:moment-range}.

Put the entire small-prime polynomial in the first modulus
group. This is possible in the constructions of \eqref{eq:product-distribution} and
\eqref{eq:product-minorant}. In the notation below the small primes go
into $Q$, both $R$ and $S$ remain rough and $S$ is squarefree.
The support margin $\omega$ is fixed
well inside all the strict gaps, including $q<n$. For the
width construction choose the contraction before making this
last margin. Thus the other two modulus groups are rough,
with primes $>z_0=x^{1/(\log\log x)^3}$, as is the first
integer variable in the convolution. No smooth part of either
rough modulus group needs to be extracted.

More precisely write $a=N$, $x=UV$,
$U=x^n$, $Q=x^q$, $R=x^r$, $S=x^s$, $W=RS$,
$L=\log x$. In \eqref{eq:prime-placement} here $s$ denotes the actual second
group exponent $b$, after placement. Suppose
\begin{equation}
 U,V\ge x^\delta,\qquad Q\le U x^{-\delta},\qquad
 QW\le V x^{-\delta},\qquad 2n+2r+s<1                 \label{eq:dispersion-lengths}
\end{equation}
for some fixed $\delta>0$ and with a fixed gap in the last
test. We have $a=x^{1+o(1)}$, and all implicit powers of
$L$ are fixed. Let $j\asymp Q$, $r_i\asymp R$, $s_i\asymp S$,
with individual bounded coefficients supported on integers
coprime to $a$, and with $r_i,s_i$ rough and $s_i$ squarefree.
Let $\Lambda_w$ be the convolution of the last two group
coefficients, so that $|\Lambda_w|\le\tau(w)$.
The first group coefficient may be arbitrary on the indicated
support, bounded in absolute value by one. Let $u\asymp U$ carry a one-bounded
rough sequence $\alpha_u$ satisfying for every $A,B>0$
\begin{equation}
 \left|\sum_{(u,k)=1}\alpha_u\chi(u)\right|
       \ll_{A,B} UL^{-A}\tau(k)^C
     \quad (\chi\text{ primitive nonprincipal of conductor }
          \le L^B).                                        \label{eq:primitive-character-mean}
\end{equation}
This follows from the auxiliary calculation after \eqref{eq:roughness-projector}.
The complementary variable $v\asymp V$ may have coefficients
bounded by a fixed divisor power. We estimate the sum with
the indicated coefficients of
\[
  {\bf1}_{uv\equiv a\bmod jw}
     -\frac{{\bf1}_{(uv,jw)=1}}{\varphi(jw)}.
\]
All coefficient and length bounds may be multiplied by
fixed constants. Splitting off fixed logarithmic factors is
harmless since arbitrary logarithmic savings are sought.

\emph{Outer square and its principal term.}
Delete $uv=a$ in the first indicator only, with error
$QW x^{o(1)}$. Cauchy in $j,v$ introduces a factor $QV L^{O(1)}$
in the square by the divisor moment bound after \eqref{eq:roughness-projector},
so clipping of the complementary coefficient is unnecessary.
Retain $(j,a)=1$ and majorize the two intervals on $j,v$ by
$\psi(j/Q)\psi(v/V)$, with a nonnegative smooth function
on a compact subinterval of $(0,\infty)$. Choose it so
$|\widehat\psi(t)|\ll\exp(-c\sqrt{|t|})$.
One may use a suitable constant times a product of
translated, reflected copies of $e^{-1/t}{\bf1}_{t>0}$.
Cauchy's formula on circles of radius $t/2$ gives derivative
bounds $C^{k+1}(k!)^2$ on compact intervals by maximizing
$t^{-k}\exp(-c/t)$. Integration by parts with
$k\asymp c'\sqrt{|t|}$ proves the stated decay.

For each $j,v$ use the entire rectangle of the two rough
modulus variables with their separate coefficients. The
difference inside the square is
\[
 \sum_w\Lambda_w\left(
  \sum_{uv\equiv a\bmod jw,\, uv\ne a}\alpha_u
  -\frac{{\bf1}_{(v,jw)=1}B_w}{\varphi(jw)}
 \right),\qquad B_w=\sum_{(u,jw)=1}\alpha_u .
\]
The reference size is $\mathcal R=VU^2/Q$. In what follows
a negligible error is $O_A(\mathcal R L^{-A})$ for every
fixed $A$. In the count-count term restrict to
\begin{equation}
  (w_2,jw_1)=1,\qquad (u_1,u_2)=1.                         \label{eq:dispersion-coprimality}
\end{equation}
This restriction does not impose $(j,w_1)=1$. Each $u_i$ is coprime to $jw_i$ and
$u_1\equiv u_2\pmod j$. Before restoring
equalities, fix $j,v,u_1$ with $j\mid vu_1-a$.
A prime $p$ responsible for the first failure divides
$j(vu_1-a)$ and exceeds $z_0$. Then $pj\mid vu_2-a$,
even when $p\mid j$. A prime responsible for the other
failure divides $u_1$, is coprime to $j$, and forces
$p\mid u_2$. These give $O(L(U/(Qz_0)+1))$ choices in
total. Thus on ignoring divisor weights the contribution is
$O(\mathcal R L(z_0^{-1}+Q/U))$. Summing $w_i$ introduces
only powers of $\tau(|vu_i-a|)$. Every fixed joint
moment of these powers on the nonzero progression pairs
is $O(\mathcal R L^C)$. By Cauchy it suffices to keep
one of them, then count the other $u_i$ in $O(U/Q)$
ways, absorb the choices of $j$ by one more divisor
power, and use the shifted moments after \eqref{eq:roughness-projector}.

For the more general scale $a=x^{1+o(1)}$ the same
moment estimate holds on the shifted interval of length
$O(x)$. Indeed bound a fixed divisor power by an ordered
divisor function $d_J$ as in \eqref{eq:roughness-projector}. Omit one largest
factor in each ordered factorization. The product $d$
of the rest is at most $x^{(1-1/J)(1+o(1))}<x$.
The omitted factor then has $O(x/d)$ choices. Summing
the other $J-1$ factors by the harmonic series gives
$O_J(x(\log x)^{J-1})$, splitting at the zero of the
shift and omitting it. A further Cauchy proves
negligibility. This also deletes
$u_1=u_2$, since $u_1>1$.

In the count-mean term drop $(v,w_2)=1$ with negligible error.
Each $p\mid v$, $p>z_0$, gives
$\sum_{w_2\asymp W,\,p\mid w_2}\tau(w_2)\ll (W/p)L$,
and $|B_{w_2}|/\varphi(jw_2)\ll UL/(QW)$.
The remaining single count contributes $O(UV L^C)$ by the
same shifted moment. Now restore $vu_i=a$ before Poisson.
In the count-count case both equalities cannot occur.
One equality leaves $O(U/Q)$ choices for the other $u_i$,
one free modulus variable and the divisors of a nonzero difference.
The error is $WU x^{o(1)}$, negligible by \eqref{eq:dispersion-lengths}.

The count-mean case has the same bound from $B_{w_2}$.

For the mean-mean term the smooth sum over $v$ gives
$V\widehat\psi(0)$ times
\[
 c_j(w_1,w_2)=
 \frac{\varphi(jw_1w_2)}
 {jw_1w_2\varphi(jw_1)\varphi(jw_2)}
\]
multiplying $B_{w_1}\overline{B_{w_2}}$, by inclusion-exclusion.
The error summed over $j,w_1,w_2$ is $O(U^2 L^C/Q)$.
In the mixed term the zero-frequency ratio is
\[
 \frac{1/(jw_1\varphi(jw_2))}{c_j}
 =\frac{\varphi(jw_1)/(jw_1)}{\varphi(jw_1w_2)/(jw_1w_2)}
 =1+O(L/z_0),
\]
since only new prime divisors of $w_2$ contribute and each
exceeds $z_0$. The nonzero frequencies are negligible by
$QW/V\ll x^{-\delta}$. On \eqref{eq:dispersion-coprimality} the count-count zero
density is $1/(jw_1w_2)=\varphi(j)c_j$ for
$u_1\equiv u_2\pmod j$. Extend the expression
$\varphi(j)c_j$ to the discarded tuples, keeping individual
coprimalities and that congruence. Indeed
$\varphi(j)c_j\ll L^2/(QW^2)$, and for fixed $j$ at most
$O(W^2 L/z_0)$ pairs of $w_i$ violate the first condition
of \eqref{eq:dispersion-coprimality} by summing over common primes. The second
condition is controlled by the earlier progression bound on $u_i$.
Divisor powers are absorbed by Cauchy. This step extends
a main term, without applying CRT outside its range.

Write $d_w(b)$ for the discrepancy of
$\alpha_u{\bf1}_{(u,w)=1}$ on a unit class $b\bmod j$,
subtracting $B_w/\varphi(j)$. The combined principal terms
are therefore
\[
 V\widehat\psi(0)\sum_{(j,a)=1}\psi(j/Q)
 \sum_{w_1,w_2}\Lambda_{w_1}\overline{\Lambda_{w_2}}\,
 \varphi(j)c_j\sum_b^*d_{w_1}(b)\overline{d_{w_2}(b)} .
\]
For each $w$ and each fixed $B$ the sum over $j\asymp Q$
of $\tau(j)^B\sum_b^*|d_w(b)|^2$ is
$\ll_A \tau(w)^{2C}U^2L^{-A}$. To see this first omit
the divisor weight. Write $j=ht$ where $t>1$ is the
primitive conductor. Orthogonality and the multiplicative
large sieve for primitive characters~\cite[Theorem~16.2]{Ked} give, for fixed $h$
and $t\asymp M$, a bound
$\ll U(U/M+M)/\varphi(h)$ with $(u,hw)=1$ in the sequence.
Indeed $\varphi(ht)\ge\varphi(h)\varphi(t)$ without any
coprimality restriction. At fixed $h,w$ the induced sequence is
independent of $t$, and $1/\varphi(t)\ll(t/\varphi(t))/M$.

For $M>L^b$ the sum is $\ll U^2L^{2-b}+UQL^2$.
For smaller $M$ remove $(u,hw)=1$ in each character sum.
By roughness and $|\alpha_u|\le1$ this contributes
$\ll\sum_{p\mid hw,\,p>z_0} U/p\ll UL/z_0$ since
$hw\le x^{O(1)}$. Thus \eqref{eq:primitive-character-mean} with coprimality parameter
one gives any prescribed logarithmic saving uniformly in $w$,
by choosing $b$ first and then the error exponent. Indeed
there are $O(L^b)$ possible small conductors and the sum
of $1/\varphi(h)$ introduces only a logarithmic power.
Reinsert $\tau(j)^B$ by Cauchy and
$\sum_b^*|d_w(b)|^2\ll U^2/j$. The displayed principal
terms are now negligible by the bound on $\varphi(j)c_j$,
Cauchy in $w_1,w_2$ and the ordinary divisor moments.

\emph{The nonzero CRT frequency.}
Write $E$ for this part after removing the Poisson factor
$V$. Its phase at frequency $h\ne0$, with bars denoting
inverses at the displayed denominators, is
\[
 e\left(\frac{ah\overline{u_1w_2}}{jw_1}
       +\frac{ah\overline{u_2jw_1}}{w_2}\right)
 =
 e\left(\frac{ah f\overline{u_2w_1}}{u_1w_2}\right)
 e\left(\frac{ah}{ju_1w_1w_2}\right),\qquad
 f=\frac{u_1-u_2}{j}\ne0 .
\]
The first expression is CRT on $jw_1,w_2$. Reciprocity
on its first term followed by combining fractions gives
the second. In fact modulo $d=u_1w_2$ the combined numerator
is $-\overline{jw_1}+u_1\overline{u_2jw_1}
\equiv f\overline{u_2w_1}$. Here $(j,d)=(u_2w_1,d)=1$
by \eqref{eq:dispersion-coprimality} together with $(u_i,jw_i)=1$.
This calculation allows $(u_1,w_2)>1$.
Set $H=QW^2 L^5/V$ and truncate smoothly to $|h|\le2H$
without changing $|h|\le H$. The tail is negligible
even after the polynomially many tuples by the decay
chosen for $\widehat\psi$. If $2H<1$ there is nothing
to prove.

Before separating variables the remaining factors include
\[
 \frac{\psi(j/Q)}{jw_1w_2}
  \widehat\psi\left(\frac{hV}{jw_1w_2}\right)
       e\left(\frac{ah}{ju_1 w_1w_2}\right).
\]
On the scaled dyads take out $1/(QW^2)$. The result with
the smooth $h$ cutoff has every fixed derivative
$x^{o(1)}$ in $j/Q,w_i/W,u_1/U,h/H$, since
$a/x=x^{o(1)}$. On slightly enlarged compact boxes expand
in a Fourier series in the first four variables, retaining
the smoothness in $h/H$. The sums of all needed fixed
derivative seminorms of the coefficient functions are
$x^{o(1)}$ by integration by parts. We may therefore work
with one term at a time, with a fixed smooth $\omega(h/H)$
across zero but omitting $h=0$.

For each prescribed finite list of derivative orders and decay
powers below, first choose $k$ sufficiently large for the whole list.
Factor out the corresponding $C^k$ norm of each nonzero weight
before applying the uniform estimates and sum these norms at the end.

In this separation take the two $w_i$ coordinates to be
$\log(w_i/W)$, so that each Fourier phase factors between
$r_i$ and $s_i$. Use the full product rectangles throughout,
without putting an independent cutoff on $w_i$.
The same smoothness bounds hold in these coordinates.
The individual bounds on the three groups are sufficient,
and no polarization or cross-coprimality partition is needed.

Now use $f$ in place of $j$, determining $j$ uniquely.
With $u_1,u_2,r_1,r_2,s_2,f$ fixed, the entire dependence on
$s_1$ outside the phase is its own coefficient $\lambda_{s_1}$
and the condition $(s_1,au_1r_2s_2)=1$. In particular
$(u_2r_1,u_1r_2s_2)=1$ already follows before Cauchy.
There are $O(U^2R^2S L)$ choices of outer variables.
For each $0<|f|\ll U/Q$ count the $u_i$ in
$O(U^2/|f|+U)$ ways by $u_1\equiv u_2\bmod f$.
After Cauchy one may remove the congruence and every other
outer restriction except this coprimality, by positivity.
Collect $b=u_2r_1$, $c=u_1r_2s_2$ with multiplicity
at most $\tau(b)\tau_3(c)$. Put $D=UR$, $C=URS$,
$F_*=U/Q$. Splitting $f$ into dyads with $F\ll F_*$
and absorbing its sign gives
\[
 \left|\frac{QE}{U^2}\right|^2
 \ll \frac{x^{o(1)}}{U^2R^2S^3}\sup_F {\cal W}_F ,
\]
\begin{equation}
 {\cal W}_F=\sum_{(b,c)=1}\psi_1(b/D)\psi_2(c/C)
 \sum_{f>0}\psi_3(f/F)
 \left|\sum_{(s,ac)=1}\lambda_s\!
         \sum_{h\ne0}\omega(h/H)
       e\left(\frac{ah f\overline{bs}}{c}\right)\right|^2 .
                                                              \label{eq:dispersion-square}
\end{equation}
The supremum also permits the separated coefficients and
either sign of $a$. The $\psi_i$ are fixed nonnegative smooth
majorants supported on compact subintervals of $(0,\infty)$.
Thus the smoothing in $f$ used in \eqref{eq:fourteenth-moment}--\eqref{eq:conductor-sum}
is inserted before expanding the square.

\begin{lemma}[Diagonal and zero frequency]\label{lem:diagonal}
Assume \eqref{eq:dispersion-lengths} and the coefficient hypotheses of this section.
Normalize \eqref{eq:dispersion-square} by $U^2R^2S^3$. Let $D_{\rm diag}$
be the normalized diagonal and $Z_0$ the contribution of the
second Poisson zero frequency to the square of the normalized sum.
Then
\[
 D_{\rm diag}\ll x^{2n+2r+s-1+o(1)},\qquad
 Z_0\ll x^{3n+q+4r+5s-3+o(1)}.
\]

\end{lemma}
\begin{proof}
Expand \eqref{eq:dispersion-square}, exchanging the names of the two $s$ indices
so the numerator difference is $h_1s_1-h_2s_2$.
Its diagonal is $O(x^{o(1)}H S F D C)$ by the divisor
bound on a nonzero product. This contributes
$O(x^{o(1)}HF_*/S)$ after normalization, saving a power
by \eqref{eq:dispersion-lengths}. The rest is exactly
\[
 \sum_{z,y\ne0}\beta(y,z)\!\!
 \sum_{(c,bz)=1}\!\psi_1(b/D)\psi_2(c/C)
                         e(ay\overline{bz}/c),
\]
where $z=s_1s_2$, $y=f(h_1s_1-h_2s_2)$, and $\beta$ sums
$\lambda_{s_2}\overline{\lambda_{s_1}}\,
\omega(h_1/H)\overline{\omega(h_2/H)}\psi_3(f/F)$
over these factorizations with $h_1h_2\ne0$, $(z,a)=1$.
In particular no $b,c$ dependence enters $\beta$.
Writing $F_*=U/Q$, we have
$HF_*/S=x^{2n+2r+s-1+o(1)}$ up to the arbitrarily small
truncation allowance. Thus $H\ll S$ by \eqref{eq:dispersion-lengths}.
Lemma~\ref{lem:difference} applies with these weights. Its proof
also applies if the $s_i$ are not squarefree, since it
requires only $(s_1s_2,a)=1$ and $H\ll S$.

Poisson summation in $b$ on reduced classes gives the kernel
\[
 \sum_{(c,z)=1}\psi_2(c/C)\frac Dc
 \sum_{m\in\mathbb Z}\widehat\psi_1(mD/c)S(m\bar z,ay;c).
\]
Here $S(m,ay\bar z;c)=S(m\bar z,ay;c)$ by substitution.
We partition nonzero $|y|$ and later nonzero $|m|$
by smooth dyadic partitions of unity of bounded overlap
with bounded derivatives in the scaled variables. This keeps
the product cutoff smooth in the separation below.
On $|y|\asymp Y$, with $Z=S^2$, the zero frequency is
$\ll x^{o(1)} D\sqrt{YZ}\,\|\beta\|_2$ by
$\sum_{c\asymp C}(ay,c)\ll C\tau(|ay|)$.
Since $Y\ll FHS$ and $\|\beta\|_2^2\ll x^{o(1)}(HS)^2F$
by Lemma~\ref{lem:difference}, its squared contribution after division by
$(U^2R^2S^3)^2$ is
\[
 \ll x^{o(1)}\frac{H^3F^2}{U^2 R^2 S}
 \le x^{3n+q+4r+5s-3+o(1)} .
\]
Here the initial placement inequalities \eqref{eq:dispersion-lengths}
must be supplemented by the branch conditions. The saving follows
from \eqref{eq:prime-placement}, or from \eqref{eq:factor-placement} and
$4T+s<3$ on the new branches. In the first case the exponent is
\[
 (2n+2r+s-1)+(n+q+2r+4s-105/64)-23/64 .
\]
In the second case it is at most $4T+s-3+3\eta$ before
support errors, with $\eta$ chosen inside the strict gap.
\end{proof}

\emph{The two signs and the cusp at zero.}
Keep dyads $|m|\asymp P\ll S x^\epsilon$ with arbitrary small
$\epsilon>0$, the tail saving any required power by smoothness.
Take $m>0$ by replacing $ay$ with its negative if necessary.
Write
\[
 Y_0=\frac{4\pi\sqrt{|a|PY}}{C\sqrt Z},\qquad
 t=\frac{4\pi\sqrt{|a|m|y|}}{c\sqrt z\,Y_0}.
\]
Thus $c/C=\sqrt{(m/P)(|y|/Y)/(z/Z)}/t$ and $t$ lies on
fixed compact positive support. Extract $D/C$ from $D/c$
and insert the trace formula measure $1/(c\sqrt z)$,
with the additional factor $C\sqrt Z$. Expand the remaining smooth
factor in $m/P,|y|/Y,z/Z$, keeping $t$ as parameter.
All fixed $t$ derivatives have summable Fourier coefficients since
the factors $(PD/C)^k$ are absorbed by Schwartz decay.
The $m$ polynomial thus has bounded coefficients and
length $P$, independent of the form. The $y,z$ phases are
smooth weights on their dyads, with summable derivative
bounds, precisely as required when separating $f$ from the
difference polynomial. Now $Y\ll F_*HS\ll Z$ and
$Y_0^2\ll(|a|/x)(P/S)L^5$ by substitution, so
$Y_0\ll x^{\epsilon/2+o(1)}$ for the stated truncation.

For level $z$ take the scalings $1$ and
$W_z=\left(\begin{smallmatrix}0&-1/\sqrt z\\
 \sqrt z&0\end{smallmatrix}\right)$ at infinity and zero.
If $\gamma=\left(\begin{smallmatrix}h&d\\ zk&c\end{smallmatrix}\right)
\in\Gamma_0(z)$, the lower left entry of $\gamma W_z$ is
$c\sqrt z$, and its diagonal ratios are $d/c,-k/c$.
The determinant condition forces $(c,z)=1$ and
$-k\equiv\overline{zd}\pmod c$. Conversely each unit
$d\bmod c$ gives such a matrix by solving this congruence
and setting $h=(1+zdk)/c$. Translation on either side
removes exactly the choices of lifts. Thus the cusp sum is
$S(m,ay\bar z;c)$ for either sign. There is no translation
phase at this choice of cusp.
Use the signed Kuznetsov formula for trivial character,
Drappeau~\cite[Lemma~4.5]{Dr},
with the conjugated second Fourier coefficient at index
$\operatorname{sgn}(ay)|ay|$. For the opposite sign use the
$K$-Bessel transform, for equal signs the $J$-transform
and the holomorphic sum. To place the bar on the second
coefficient apply the cited lemma to the conjugate test and
conjugate the identity. The Kloosterman sum on the geometric
side is real by negating the unit variable. The transformed
test is the conjugate of the transform of the conjugate test,
which preserves the estimates used below.

The Fourier coefficient at zero is the one at infinity of
the Fricke transform. Reflection is unitary on weight zero
and interchanges positive and negative indices.

Use the coefficient $R_u(n)$ of
$\sqrt v K_{it_u}(2\pi |n|v)e(nu')$ at $u'+iv$.
The Maa\ss{} norm has weight $1/\cosh(\pi t_u)$.
For the holomorphic part remove $n^{(k-1)/2}$ and include
$\sqrt{(k-1)!/(4\pi)^{k-1}}$ in the normalized coefficient.
By Drappeau's (4.7), (4.9) and (4.15) this gives
$B_f(n)=\sqrt{4\pi\Gamma(k)n}\,\rho_f(n)$.
The holomorphic product in (4.15) is thus the corresponding
product of normalized coefficients divided by $4\pi$,
independently of $k$.
For Eisenstein series use $|n|^{it}\varphi(n,1/2+it)$
in the normalization of
Pascadi~\cite[(3.14)--(3.16) and Lemma~3.9]{Pas}. We keep Drappeau's transforms
in the signed identity. Absolute constants in
these three positive norms are immaterial. Indeed in
Drappeau's Whittaker normalization
$W_{0,it}(4\pi |n|v)=2\sqrt{|n|v}K_{it}(2\pi |n|v)$,
so $\sqrt{|n|}$ in the trace formula is absorbed by this
change of coefficient. In particular no index factor
remains to be bounded.

For the Eisenstein series with incoming coefficient one,
Fourier transformation of $v^s/(u'^2+v^2)^s$, $s=1/2+it$,
multiplies the normalized vector by $2\pi^s/\Gamma(s)$.
Its squared modulus is $4\cosh(\pi t)$. In Drappeau
(4.16) and (4.18) the product of Whittaker coefficients
times $\sqrt{mn}$ contributes the corresponding product of
$K$-Bessel coefficients divided by four. The literal trace
measure on the normalized vector products is therefore $dt/(4\pi)$.
Suppressing the same factor $1/4$ as in the Maa\ss{} norm
gives $dt/\pi$ in the positive norm used here.

On exceptional parameters $t_u=i\beta$ put
$\tau_u=2|\beta|\le7/32$. Either transform is
$\ll x^{o(1)}(1+Y_0^{-\tau_u})$ uniformly down to
$\beta=0$. For an argument $v\le1$ in the kernel
$K_{2\beta}(v)$ split the integral at $\log(2/v)$
in the representation
\[
 K_{2\beta}(v)=\int_0^\infty e^{-v\cosh t}\cosh(2\beta t)dt.
\]
This gives
$O((1+|\log v|)v^{-2|\beta|})$. For
$(J_{2\beta}(v)-J_{-2\beta}(v))/\sin(\pi\beta)$
differentiate the series in the order in $[-7/32,7/32]$,
giving the same bound. For $v\ge1$ the former kernel
decays and the latter is bounded by a fixed power of $v$
using the Poisson integral for $J$ and its order derivative.
All scales are polynomial. To interpret $Y_0\ll x^{o(1)}$,
first choose a retained height $x^{\epsilon'}$ with its fixed
power losses inside the final gaps. Then impose $Y_0\ll x^\delta$
with $0<\delta<\epsilon'$ by taking the auxiliary powers small
enough. The regular real bounds and high-parameter
truncation follow from Pascadi~\cite[Lemma~3.4, (3.20)--(3.21)]{Pas},
and integration by parts with the Bessel differential
equation as in Lemma~\ref{lem:decay}.

\emph{Spectral estimates and the Hecke relation at unramified primes.}
At infinity the cusp parameter of Pascadi~\cite[Lemmas~3.8 and~3.9]{Pas} is $1/z$.
These lemmas give, respectively, for
$(A,z)=1$ and a coefficient vector $v$ on $m\asymp M$,
\begin{equation}
\begin{aligned}
 \sum_{|t_u|\le K}\frac{|R_u(A)|^2}{\cosh(\pi t_u)}
    &\ll x^{o(1)}(K^2+\sqrt A/z),\\
 \sum_{|t_u|\le K}\frac{|\sum_m v_m R_u(m)|^2}{\cosh(\pi t_u)}
    &\ll x^{o(1)}(K^2+M/z)\|v\|_2^2.
\end{aligned}                                               \label{eq:spectral-norms}
\end{equation}
Here $K\ge1$ lies in a polynomial range. Both include
exceptional parameters. For an unbounded height tail
one can retain $(zAK)^\epsilon$ in the first estimate
and $(zMK)^\epsilon$ in the second, by the same lemmas.
These polynomial factors are absorbed by taking sufficiently
many integrations by parts in Lemma~\ref{lem:decay}. The second inequality holds also
for the continuous and holomorphic norms. Pascadi~\cite[Theorem~1.2, (1.4)--(1.5)]{Pas}
bounds the exceptional part of
the second sum with additional factor $X^{\tau_u}$ by
$x^{o(1)}(1+M/z)\|v\|_2^2$ for $1\le X\ll\max(1,z/M)$.

This uses only the classical range of Deshouillers and Iwaniec~\cite{DI}.
No averaging over the levels or restriction to a common
frequency is required here. The alternative \eqref{eq:primitive-coefficients}
also suffices with its polynomial height allowance.

Fix $l\mid z$ and normalize the primitive forms of conductor
$l$ to have norm one at level $z$. They are an orthonormal
subset, and $R_u(m)=R_u(1)\lambda_u(m)$ there for all
positive $m$, including at ramified primes. Thus \eqref{eq:spectral-norms}
applies with primitive weights $|R_u(1)|^2/\cosh(\pi t_u)$.
By Kim--Sarnak~\cite[Appendix~2, Proposition~2]{KS}
at good primes and the ramified estimate in the proof of
Proposition~\ref{prop:old} one has
$|\lambda_u(A)|\le\tau(A)A^{7/64}$. Multiplying the
first inequality by the square of this pointwise bound
gives the fixed-index fourth moment. For a polynomial
$F_u=\sum_{M<m\le2M}v_m\lambda_u(m)$ with $|v_m|\le1$,
the coefficients in $F_u^2$ are
\[
 b_k=\sum_{ij=k}\sum_{(d,l)=1} v_{di}v_{dj},\qquad
 |b_k|\le2M\tau(k)/\sqrt{k},\quad k\le4M^2 .
\]
The second inequality on dyadic pieces gives
$\sum_u w_u|F_u|^4\ll x^{o(1)}M^2(K^2+M^2/z)$.
These are the estimates in Zhu~\cite[(B.5)--(B.6)]{Zhu}.
\begin{lemma}[Products of Hecke polynomials]\label{lem:productnorm}
Fix the primitive conductor $l$. Let $v,w$ be supported on
positive indices up to $J,K$, respectively, where $JK$ is
polynomially bounded in $x$. For
$V_u(v)=\sum_m v_m\lambda_u(m)$ we have
\[
 V_u(v)V_u(w)=V_u(b),\qquad
 b_k=\sum_{ij=k}\sum_{(d,l)=1}v_{di}w_{dj},\qquad
 \|b\|_2\ll x^{o(1)}\|v\|_2\|w\|_2 .
\]
Here $b_k=0$ for $k>JK$, and $b$ is independent of $u$ at fixed $l$.
\end{lemma}
\begin{proof}
Write $m=di$, $n=dj$ in
\[
 \lambda_u(m)\lambda_u(n)
 =\sum_{\substack{d\mid(m,n)\\(d,l)=1}}\lambda_u(mn/d^2).
\]
At primes dividing $l$ the local coefficients are completely multiplicative.

For $A_i=\sum_d |v_{di}|^2$ and $B_j=\sum_d |w_{dj}|^2$,
two applications of Cauchy's inequality give
\[
 |b_k|^2\le\tau(k)\sum_{ij=k} A_iB_j,\qquad
 \sum_k |b_k|^2\le\max_{k\le JK}\tau(k)
 \left(\sum_m\tau(m)|v_m|^2\right)
 \left(\sum_n\tau(n)|w_n|^2\right).
\]
The divisor bound proves the assertion. After any fixed number
of products the support is still polynomially bounded, so the
same argument applies at every multiplication.
\end{proof}

An orthonormal basis of the oldspace consists of linear
combinations of $u(d\,\cdot)$ for $d\mid z/l$ with
coefficients $\ll z^{o(1)}$, by
Assing, Blomer and Li~\cite[(3.3)]{ABL}, or Proposition~\ref{prop:old}.
At index $m$ the raw dilate has coefficient
$\sqrt d\,R_u(m/d){\bf1}_{d\mid m}$. By Lemma~\ref{lem:fricke}, Fricke at level $z$
takes that dilate to the one with index $z/(ld)$ up to
the primitive Fricke eigenvalue. Thus $d$ divides the
argument of each nonempty sum, and in the short polynomial
the factor $\sqrt d$ is compensated by its shortened
length $P/d$. The numbers of conductor, basis and dilate
choices per primitive form are subpowers.

For an integer $A$ coprime to $z$ the normalized Hecke
operator satisfies
\[
 R_{T_Au}(m)=\sum_{d\mid(A,m)}R_u(Am/d^2).
\]
Indeed in $A^{-1/2}\sum_{hk=A}\sum_{b\bmod k}
u((h\,\cdot+b)/k)$ the $b$ sum imposes divisibility by
$k$ and the scalar is $k\sqrt{h/k}/\sqrt A=1$.
The normalized holomorphic coefficients obey the same
rule. Since $T_A$ commutes with Fricke, and is self-adjoint
for trivial character, on writing $|y|=\nu t$ with
$\nu\mid |a|^\infty$, $(t,a)=1$ we may put
$T_{|a|\nu}$ on the polynomial in $m$ instead of on the
polynomial in $t$. In fact $(t,|a|\nu)=1$ and
$(|a|\nu,z)=1$. On holomorphic forms its operator norm
is at most $\tau(|a|\nu)$ by
Deligne~\cite[Theorem~8.2]{Del}.
Indeed the normalized good-prime roots of the primitive form
have modulus one, giving a bound $j+1$ at $p^j$ by the Hecke
recurrence. Good operators act with the same eigenvalues on
all its dilates at this level. On almost every
continuous fibre the same bound follows from the unitary
character-pair decomposition of
Young~\cite[(4.2), (4.13), (8.3) and Proposition~8.2]{Young}.
Each good-index eigenvalue is a divisor convolution of
unit-modulus character powers. Reflection, Fricke and
basis changes preserve the positive norms. These two
parts therefore introduce no further power in either sign.
See also Corollary~\ref{cor:continuous} for a direct argument.

Restoring $(D/C)C\sqrt Z$ and the factor in \eqref{eq:dispersion-square}
gives exactly the square of the prefactor in the insertion
at \eqref{eq:comparison-scale},
\[
                  \frac{D^2Z}{U^4R^4S^6}.
\]
The remaining estimates are \eqref{eq:complementary-dyads} and \eqref{eq:seventh-moment-test}.

\section{Derivation of the fixed-level spectral norms}\label{sec:norms}

\sectionopening{In this section, we prove the three inequalities in
\eqref{eq:primitive-coefficients} at the level of the trace formula.
Section~\ref{sec:PowerArgument} applies them to Hecke polynomials of varying
length.}

\begin{proposition}[Spectral estimates at fixed level]\label{prop:norms}
On $\Gamma_0(z)\backslash\mathbb H$ use trivial character
and $d\mu=dx\,dy/y^2$. For an orthonormal cuspidal basis of
weight zero write
\[
 u_j(x+iy)=\sqrt y\sum_{n\ne0}R_j(n)K_{it_j}(2\pi|n|y)e(nx).
\]
For $M\ge1/2$ and $\operatorname{supp}v\subset[M,2M]$, put
\[
 {\cal Q}(K;v)=
 \sum_{|t_j|\le K}\frac{1}{\cosh(\pi t_j)}
        \left|\sum_n v_n R_j(n)\right|^2 ,
\]
including exceptional parameters. For $K\ge1$ we have,
with an absolute $C$,
\begin{equation}
\begin{aligned}
 {\cal Q}(K;v)&\ll K^C\log(2+M)(1+M/z)\|v\|_2^2,\\
 \sum_{j\ {\rm exc}}\frac{X^{2|\Im t_j|}}{\cosh(\pi t_j)}
  \left|\sum_n v_n R_j(n)\right|^2
   &\ll \|v\|_2^2\qquad(1\le X\le z/M),\\
 {\cal Q}(K;{\bf1}_{n=A})&\ll_\epsilon
 K^C A^\epsilon(1+\sqrt A/z)\qquad ((A,z)=1).
\end{aligned}                                                 \label{eq:primitive-coefficients}
\end{equation}
\end{proposition}
More generally let $X\ge1$ and $XM\le C_0z$ with $C_0\ge1$.
In the proof below with $K=1$ the moduli $c=zj\le M$
contribute $O(\sum_{1\le j\le C_0}(1+C_0/j))$ in units of
$\|v\|_2^2$. The remaining moduli contribute
$O(C_0^{3/2}\sum_{j\ge1}j^{-3/2})$ in the same units.
Hence the second estimate holds with a constant depending
only on $C_0$, or a subpower loss when $C_0=x^{o(1)}$.
The first line of \eqref{eq:primitive-coefficients} holds also
for the continuous and holomorphic parts in the normalization
of Chan~\cite[(104)]{Chan}, with the same allowance on the height power.

We need no holomorphic analogue of the sharper third line.

For the same-sign Kuznetsov formula at infinity we use
Iwaniec~\cite[Theorem~9.3]{Iw}. For the Bessel transforms see
Humphries and Khan~\cite[Appendix~A, Theorem~A.10]{HK}.
In Kuznetsov take
\[
 h(t)=(1/4+t^2)e^{-t^2/K^2}\{1+\cos(2t\log X)\}.
\]
Use $X=1$ in the first and third estimates, $K=1$ in
the second. This even test is admissible, nonnegative
on the real and exceptional spectra, and vanishes at
$t=\pm i/2$. At $X=1$ it majorizes an absolute constant
on $|t|\le K$ and on the exceptional range. For $K=1$
it majorizes a fixed positive multiple of $X^{2|\Im t|}$
on exceptional parameters, using $|\Im t|\le7/64$.
The diagonal is $O(K^4)\|v\|_2^2$. Up to absolute factors
the geometric term is
\[
 \sum_{c\equiv0\bmod z}\frac1c
 \sum_{m,n}v_m\overline{v_n}\,S(m,n;c)
       {\cal K}(4\pi\sqrt{mn}/c),\qquad
 {\cal K}(y)=\int_{\mathbb R}J_{2it}(y)
                    \frac{t h(t)}{\cosh(\pi t)}\,dt .
\]
Only positive $c$ occur. The continuous term is positive
in the resulting quadratic form and may be kept when
$X=1$.

For $j=0,1$ we have
\begin{equation}
 |(y\partial_y)^j{\cal K}(y)|\ll K^C
 \begin{cases}
 (Xy)^{3/2},&0<y\le1,\\
 y^{j-1/2},&y\ge1 .
 \end{cases}                                                \label{eq:kernel-derivatives}
\end{equation}
Indeed the Poisson integral~\cite[(10.9.4)]{DLMF}
\[
 J_\nu(y)=\frac{(y/2)^\nu}{\sqrt\pi\Gamma(\nu+1/2)}
              \int_{-1}^1 e^{iyu}(1-u^2)^{\nu-1/2}\,du
 \qquad(\Re\nu>-1/2)
\]
follows by the power series and beta integral.
For $y\le1$ move the line of integration in $t$ to $\Im t=-3/4$.
The possible pole at $-i/2$ cancels. The integrand has
Gaussian decay up to polynomial factors by the Poisson
integral and Stirling's formula~\cite[(5.11.9)]{DLMF}. The cosine contributes
at most $X^{3/2}$, and $\Re(2it)=3/2$. For $y\ge1$
on the real axis the integral in $u$, also with an
additional factor $u$, is
$O((1+|t|)y^{-1/2})$. To see this, integrate absolutely
within distance $1/y$ of the endpoints, and integrate
by parts once in between. The reciprocal gamma growth
$O(e^{\pi|t|})$ cancels against the hyperbolic denominator.
Differentiation may introduce one further factor $y+|t|$,
proving \eqref{eq:kernel-derivatives}.

For the fixed index use the Weil bound~\cite[Corollary~11.12]{IK}
$|S(A,A;c)|\le\tau(c)\sqrt{c(A,c)}$. On each dyad
$c\asymp B$,
\[
 \sum_{\substack{c\asymp B\\z\mid c}}\sqrt{(A,c)}
 \ll(B/z)\tau(A)
\]
by writing $c=zv$ and counting multiples of divisors of $A$.
Thus the dyad contributes at most
\[
 \ll_\epsilon K^C B^\epsilon\tau(A)\frac{\sqrt B}{z}
                 \min((B/A)^{1/2},(A/B)^{3/2}).
\]
Summing and shrinking $\epsilon$ proves the last line of
\eqref{eq:primitive-coefficients}.

For a general sequence fix $c$ and separate the variables
by Mellin inversion on a smooth dyad $y\asymp Y=M/c$,
including the fixed numerical constants from $4\pi$.
Specifically use the Fourier transform in $v=\log(y/Y)$
of $\phi(v)=\chi(v){\cal K}(Y e^v)$ for a fixed smooth
cutoff $\chi$ equal to one on the needed interval.
By \eqref{eq:kernel-derivatives} its Fourier $L^1$ norm is
\[
 \ll K^C
 \begin{cases}
 (XY)^{3/2}, &Y\le1,\\
 1,&Y>1 .
 \end{cases}
\]
For the second line use Cauchy--Schwarz and Plancherel
below and above frequency $Y$, giving
$O(\sqrt Y\|\phi\|_2+Y^{-1/2}\|\phi'\|_2)$.
For the first use the same split at one. Constants absorb
dyads meeting $y=1$.

At each Mellin frequency open $S(m,n;c)$ and apply
Cauchy--Schwarz on the reduced residues. Each squared
factor is at most $(c+2M)\|v\|_2^2$ by ordinary additive
orthogonality on all residues, since the additional Mellin
powers have modulus one and inversion permutes the units.
After the factor $1/c$ the bound is $O(1+M/c)$ times
the stated Fourier norm and $\|v\|_2^2$.
For $X=1$ the moduli $c\le M$ therefore contribute at most
$O(K^C\log(2+M)M/z)$ in these units. For $c>M$ sum
$(XM/c)^{3/2}$ on multiples of $z$, giving $O(1+M/z)$
when $X=1$, and $O(1)$ when $XM\le z$.

For $c=M$ one has $4\pi\sqrt{mn}/c\ge4\pi$ on this
dyad. Use a cutoff supported above one and the large-argument
estimate, giving a uniform bound at $K=1$ independently of $X$.
This proves the first two lines of \eqref{eq:primitive-coefficients}.

\emph{A direct strip estimate.}
We give an independent proof of the exceptional estimate and
derive the holomorphic bound including weight two.
\begin{lemma}[Multiplicity of the strip]\label{lem:stripnorm}
Let $Y>0$ and $0\le F\in L^1(\Gamma_0(z)\backslash\mathbb H,d\mu)$.
Then
\[
 \int_Y^\infty\int_0^1 F(x+iy)\frac{dx\,dy}{y^2}
 \ll\left(1+\frac1{zY}\right)
 \int_{\Gamma_0(z)\backslash\mathbb H}F\,d\mu .
\]

\end{lemma}
\begin{proof}
Indeed the lifts of $x+iy$ into
the strip correspond almost everywhere to primitive bottom
pairs $(c,d)$ modulo sign with $z\mid c$ and
\[
 \left\|(c\sqrt y,(cx+d)/\sqrt y)\right\|\le Y^{-1/2}.
\]
For distinct pairs modulo sign let $v,v'$ be the displayed
vectors and $\theta$ their angle. Then
\[
 z\le |cd'-c'd|=|\det(v,v')|\le Y^{-1}|\sin\theta|.
\]
Thus the directions modulo $\pi$ are separated by at least $zY$.
The multiplicity is $\le1+\pi/(zY)$. Integrate over the quotient.

\end{proof}

\begin{proposition}[Exceptional spectrum on a strip]\label{prop:stripbound}
For $X\ge1$, with the notation of Proposition~\ref{prop:norms},
\[
 \sum_{j\ {\rm exc}}\frac{X^{2|\beta_j|}}{\cos(\pi\beta_j)}
 \left|\sum_n v_n R_j(n)\right|^2
 \ll (1+MX/z)\|v\|_2^2,\qquad t_j=i\beta_j .
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:stripnorm} to $|\sum b_j u_j|^2$ for an orthonormal exceptional
family with $t_j=i\beta_j$. Take $Y=1/(200MX)$, $X\ge1$.
Parseval in $x$, retaining for each $n$ the interval
$1\le r=100Xny\le2$, gives
\[
 \sum_{M\le n\le2M}\int_1^2
 \left|\sum_j b_jR_j(n)K_{|\beta_j|}(2\pi r/(100X))\right|^2
 \frac{dr}{r}\ll (1+MX/z)\sum_j|b_j|^2 .
\]
By Cauchy's inequality we may replace each Bessel factor by
its integral $I_j$ against $dr/r$ on $[1,2]$, at a loss $\log2$.
For $1\le r\le2$ and $\nu=|\beta_j|$,
\[
 K_\nu(2\pi r/(100X))
 \ge\int_{\log X}^{\log X+1}e^{-(2\pi r/(100X))\cosh t}
                 \cosh(\nu t)\,dt\gg X^\nu .
\]
Thus $I_j\gg X^{|\beta_j|}$. Duality and $\cos(\pi\beta_j)\gg1$
give the assertion.
\end{proof}
Taking $X\le z/M$ in Proposition~\ref{prop:stripbound} gives
the second bound of \eqref{eq:primitive-coefficients}. The single-index bound
uses the preceding trace argument.

For a holomorphic combination $F=\sum b_j f_j$ in an
orthonormal basis of fixed even weight $k\ge2$, take
$Y=1/(100M)$ and apply Lemma~\ref{lem:stripnorm} to $y^k|F|^2$.
Writing $F(w)=\sum a_F(n)e(nw)$ gives by Parseval
\[
 \sum_{M\le n\le2M}|a_F(n)|^2(4\pi n)^{1-k}
 \Gamma(k-1,4\pi nY)\ll (1+M/z)\sum_j|b_j|^2 .
\]
Since $4\pi nY<1$, the incomplete gamma factor is at least
$e^{-1}\Gamma(k-1)$ by the integer recurrence.
Multiply by $k-1$ and dualize for the stated normalization.
Summing through $K+1$ introduces only a polynomial in $K$.

Finally a Fricke change of basis gives the same norms
at cusp zero, and translation to cusp one merely puts
a phase in the coefficients. Reflection deals with
the negative indices in the weight-zero spectrum.
By positivity one may keep any orthonormal primitive
subcollection in the ambient norm. For such a form
$R_j(A)=R_j(1)\lambda_j(A)$ when normalized at infinity.
Thus \eqref{eq:primitive-coefficients} supplies exactly the second moment on the
primitive subcollection used above. The height dependence
is sufficient because $K=x^{o(1)}$ on the retained part,
and polynomial growth is absorbed by the arbitrarily
rapid decay on the remaining smooth dyads.

\section{Elementary bounds for the oldspace coefficients}\label{sec:oldforms}

\sectionopening{In this section, we prove \eqref{eq:oldform-basis} for the oldspace
generated by a primitive form. The normalization at the ambient level is the
one used in Section~\ref{sec:norms}.}

We use the orthogonal decomposition into the spaces generated by
primitive forms of trivial character and their dilates,
as in Assing, Blomer and Li~\cite[p.~8, (3.3) and the following display]{ABL}.

\begin{proposition}[An orthonormal basis of oldforms]\label{prop:old}
Let $u$ be a primitive weight-zero form of conductor $l$,
with $l\mid z$, normalized to have norm one at the
ambient level $z$. Put $u_d(w)=u(dw)$ for $d\mid z/l$.
There is an orthonormal basis of its oldspace
\begin{equation}
             v_g=\sum_{d\mid g}\xi_g(d)u_d,\qquad
             g\mid z/l,\qquad
             |\xi_g(d)|\ll_\epsilon z^\epsilon .              \label{eq:oldform-basis}
\end{equation}
Here $\|u_d\|_{L^2(\Gamma_0(z)\backslash\mathbb H)}=1$.
For $d\mid n$ one has $R_{u_d}(n)=\sqrt d\,R_u(n/d)$,
and otherwise $R_{u_d}(n)=0$.

\end{proposition}

\begin{proof}
We recall first the ramified Hecke bound.
Write $l=pm$ for a prime $p\mid l$. The trace of $u$
to $\Gamma_0(m)$ vanishes by orthogonality to that
lower level. Representatives for
$\Gamma_0(l)\backslash\Gamma_0(m)$ are
\[
 \gamma_j=\begin{pmatrix}1&0\\-mj&1\end{pmatrix}
       \quad (0\le j<p)
\]
and, when $p\nmid m$, also
$\gamma_\infty=\left(\begin{smallmatrix}a&b\\m&p\end{smallmatrix}\right)$
with $ap-bm=1$. They are distinct by the lower-left
entry test and have the required cardinality by the
index formula. Compose the trace on the right by
the Fricke matrix $W_m$, represented projectively by
$\left(\begin{smallmatrix}0&-1\\m&0\end{smallmatrix}\right)$.
Then
\[
 \gamma_j W_m\sim W_l
       \begin{pmatrix}1&j\\0&p\end{pmatrix}.
\]
Thus the sum of the finite terms is
$\sqrt p\,\epsilon_l U_pu$, with $U_p$ the normalized
bad-prime Hecke operator and
$u|W_l=\epsilon_l u$. For $p\nmid m$ the remaining
matrix $\gamma_\infty W_m$ is an Atkin--Lehner
operator of exact divisor $m$, with eigenvalue
$\pm1$ on $u$. Indeed, for trivial central character the twist in
Saha~\cite[Lemma~3.4 and Remark~3.5]{Saha} is trivial, so the Atkin--Lehner
operator preserves the newvector line. Its square acts as the identity. This proves
$\lambda_u(p)=0$ if $p^2\mid l$ and
$\lambda_u(p)=\pm p^{-1/2}$ otherwise.
Together with the unramified Hecke bound this gives
the real coefficients and pointwise estimates used
in \eqref{eq:hecke-factor-norm}, also on powers of bad primes.

\emph{Trace calculation.}
Write $\Gamma=\Gamma_0(l)$. For a rational matrix $A$
of positive determinant let $C(A)$ denote the averaging
operator over the left cosets in $\Gamma A\Gamma$,
applying $f\mapsto f|B$ with $f|B(w)=f(Bw)$ for each
representative $B$. Set $C_n=C(\operatorname{diag}(1,n))$,
and
\[
 h_l(n)=n\prod_{\substack{p\mid n\\ p\nmid l}}(1+p^{-1}).
\]
The number of left cosets for $C_n$ is $h_l(n)$. Indeed
the stabilizer inside $\Gamma$ imposes the condition
$n\mid b$ on the upper right entry $b$, by conjugation.
Modulo a prime power $p^a\Vert n$ the corresponding
orbit of the line generated by $(0,1)^t$ has size
$p^a+p^{a-1}$ if $p\nmid l$, and $p^a$ otherwise.
In the latter case the lower coordinate is always a unit
and translations give every such line. These counts
multiply by Chinese remaindering and surjectivity of
reduction for $\mathrm{SL}_2(\mathbb Z)$, used modulo
a common multiple of $l,n$.

Left representatives are the matrices
\[
 \begin{pmatrix}a&b\\0&d\end{pmatrix},
 \qquad ad=n,\quad a,d>0,\quad (a,l)=1,\quad
 0\le b<d,\quad (a,b,d)=1 .
\]
To see this, reduce the first column of
$\operatorname{diag}(1,n)\gamma$, $\gamma\in\Gamma$,
using an integral determinant-one matrix. Its required
lower left entry is a multiple of $l$ because the gcd of
the column is prime to $l$. Reduce the second entry by
translations. The gcd of all entries is one, and the
displayed representatives are distinct modulo left
multiplication. The count of the displayed list is
multiplicative, and equals $p^a+p^{a-1}$ or $p^a$
at $p^a$ according as $p\nmid l$ or $p\mid l$.

This proves completeness.

Removing the last gcd condition gives the operator
$\sqrt n\,T_n$ in the usual unitary Hecke normalization
(including the $U_p$ operator at $p\mid l$), as a sum
rather than an average. Sorting by the common gcd of all
entries and applying M\"obius inversion therefore gives
\begin{equation}
 C_n u=\rho_l(n)u,\qquad
 \rho_l(n)=\frac{\sqrt n}{h_l(n)}
  \sum_{\substack{d^2\mid n\\(d,l)=1}}
          \frac{\mu(d)}{d}\lambda_u(n/d^2).
                                                               \label{eq:primitive-divisor-sum}
\end{equation}

If $(s,r)=1$, the stabilizer for
$A=\operatorname{diag}(s,r)$ imposes $r\mid b$ and
$ls\mid c$ on the off-diagonal entries $b,c$.
The degree is $h_l(s)h_l(r)$, since the second condition
alone gives index $[\Gamma_0(l):\Gamma_0(ls)]=h_l(s)$
and the two added local conditions are independent.
Thus
\[
           C(A)=C_s^* C_r .
\]
Indeed the adjoint corresponds to the inverse matrix by
changing variables in the invariant integral over the
common subgroup. The degrees for the inverse and the
original are equal. The product of the two averages has
$h_l(s)h_l(r)$ terms. Its multiset of left cosets is
right $\Gamma$-invariant and contains $\Gamma A$,
since the two diagonal representatives multiply to $A$
up to scalar. The orbit of that coset exhausts all terms.

For $d,e\mid z/l$ write $e/d=s/r$ in lowest terms.
Changing variable $w\mapsto dw$ in the inner product
and using invariant averages gives
\begin{equation}
 \langle u_d,u_e\rangle_z
   =\frac{\langle u,C(A)u\rangle_l}{\|u\|_l^2}
   =\rho_l(s)\rho_l(r).                                      \label{eq:dilate-inner-product}
\end{equation}
For the first equality the conjugate of $\Gamma_0(z)$
by $\operatorname{diag}(d,1)$ is a finite-index subgroup
of $\Gamma\cap A^{-1}\Gamma A$, because both $d,e$
divide $z/l$. Thus the normalized integral can be taken
over that intersection and unfolded to the average over
$\Gamma A\Gamma$. The volume ratio is determined by
the case of the identity since $\|u\|_z=1$.
For the second equality use \eqref{eq:primitive-divisor-sum} on both sides of
the inner product. This step only uses that $C_n u$
is a scalar multiple of $u$, and does not require the
same assertion for the adjoint at bad primes.

\emph{Orthogonalization.}
By multiplicativity of \eqref{eq:primitive-divisor-sum} the Gram matrix in
\eqref{eq:dilate-inner-product} is the tensor product of local Gram matrices.
At $p^a\Vert z/l$ write
\[
 A_p=\lambda_u(p)/\sqrt p,\qquad
 B_p={\bf1}_{p\nmid l}/p,\qquad
 \rho_j=\rho_l(p^j).
\]
Then
\[
 \rho_0=1,\qquad \rho_1=A_p/(1+B_p),\qquad
 \rho_j=A_p\rho_{j-1}-B_p\rho_{j-2}\quad(j\ge2),
\]
by the Hecke recurrence in \eqref{eq:primitive-divisor-sum}.
In particular for $p\mid l$ the local series has degree
at most one in the denominator, so $\lambda_u(p^j)=\lambda_u(p)^j$
and $\rho_j=A_p^j$ for $j\ge1$, including $\lambda_u(p)=0$.
Let $e_0,\ldots,e_a$ be the local vectors with inner
products $\rho_{|i-j|}$. The successive orthogonal vectors
are
\[
 e_0,\qquad e_1-\rho_1 e_0,\qquad
 e_j-A_p e_{j-1}+B_p e_{j-2}\quad(2\le j\le a).
\]
Write $w_j$ for these vectors. For $j\ge2$ and $i<j$,
\[
 \langle w_j,e_i\rangle=
 \begin{cases}
 \rho_{j-i}-A_p\rho_{j-i-1}+B_p\rho_{j-i-2},&i\le j-2,\\
 (1+B_p)\rho_1-A_p,&i=j-1
 \end{cases}
 =0.
\]
Since $\langle w_1,e_0\rangle=0$, we obtain
\[
 \|w_j\|^2=\langle w_j,e_j\rangle=
 \begin{cases}1,&j=0,\\1-\rho_1^2,&j=1,\\
 1-A_p\rho_1+B_p\rho_2=(1-B_p^2)(1-\rho_1^2),&j\ge2.
 \end{cases}
\]

At an unramified prime
\[
 |\rho_1|\le
 \frac{p^{7/64}+p^{-7/64}}{\sqrt p+1/\sqrt p}<1,
\]
by Kim--Sarnak~\cite{KS} and the product-one Satake parameters.
The upper bound is uniform since the ratio
\[
 \frac{\cosh((7/64)\log p)}{\cosh((1/2)\log p)}
\]
is decreasing for $p\ge2$ by logarithmic differentiation.
At a ramified prime $|\rho_1|\le1/p$.
After normalization each local coefficient is bounded by an
absolute constant $C$. Tensoring over the primes gives
$|\xi_g(d)|\le C^{\omega(z)}\ll_\epsilon z^\epsilon$,
where $\omega(z)$ counts distinct prime divisors. The Fourier
formula follows by substituting $dw$ in the expansion of $u$.

\end{proof}

\begin{lemma}[Fricke action on the dilates]\label{lem:fricke}
If $u|W_l=\epsilon_l u$ and $d\mid z/l$, then
$u_d|W_z=\epsilon_l u_{z/(ld)}$. In particular
\[
 v_g|W_z=\epsilon_l\sum_{d\mid g}\xi_g(d)u_{z/(ld)},
 \qquad |\xi_g(d)|\ll_\epsilon z^\epsilon.
\]
\end{lemma}
\begin{proof}
Put $d'=z/(ld)$. Then
\[
 (u_d|W_z)(w)=u(-d/(zw))=u(-1/(ld'w))=\epsilon_l u_{d'}(w).
\]
The map $d\mapsto d'$ is an involution on the divisors of $z/l$.
\end{proof}

\section{Hecke operators on Eisenstein series and estimates for Bessel transforms}\label{sec:transforms}

\sectionopening{In this section, we compute the action of Hecke operators on
the continuous spectrum and estimate the Bessel transforms in
Section~\ref{sec:dispersion}.}

Use the Kuznetsov formula of Drappeau~\cite[Lemma~4.5]{Dr}
with Eisenstein series indexed
by the cusps and normalized to have incoming coefficient one
at the specified cusp, zero at the others. All characters
of the modular groups here are trivial.

\emph{Good primes on the continuous spectrum.}
At level $z$ take cusp representatives $(k,h)$ with $k\mid z$,
$h\in(\mathbb Z/m\mathbb Z)^\times$, $m=(k,z/k)$, using a
single representative if $m=1$. The cusp is represented by $h/k$
with the numerator lifted coprime to $k$. Its width is
$w=z/(k^2,z)$ by conjugating a translation. To check the
representatives, take any primitive column $(A,C)^{\rm t}$ with
$(C,z)=k$ and write $C=kv$. Its numerator representative is
$Av\bmod m$. In fact complete the column to a unimodular
matrix with lower right entry $D$, and complete
$(h,k)^{\rm t}$ similarly with lower right entry $d$.
Their quotient taking the first column to the second
belongs to $\Gamma_0(z)$ precisely when $D-dv\equiv0\bmod z/k$.

This is soluble with $hd\equiv1\bmod k$ precisely when
$h\equiv Av\bmod m$, since $(v,z/k)=1$ and $AD\equiv1\bmod k$.
Different values of $k$ give different classes since
$(C,z)$ is invariant. This also handles the cusp at infinity.

For $p\nmid z$ put $(P_p b)_{k,h}=b_{k,ph}$ on vectors indexed by
the cusps. At spectral parameter $s$ with $s>1$ real consider
a linear combination of the Eisenstein series with incoming
vector $b$, so the leading term at $(k,h)$ is $b_{k,h}y^s$
in the coordinate scaled to width one. Under normalized
$T_p$ the new incoming vector is
\begin{equation}
       \big(p^{1/2-s}P_p+p^{s-1/2}P_p^{-1}\big)b .            \label{eq:eisenstein-hecke-action}
\end{equation}
Indeed the matrices of determinant $p$ in $T_p$ send
$(h,k)^{\rm t}$ to $(ph,k)^{\rm t}$ or to
$(h+jk,pk)^{\rm t}$ for $j\bmod p$. Exactly one column
has content $p$, giving cusp representative $(k,p^{-1}h)$.
The other $p$ columns have content one and give representative
$(k,ph)$. All target widths equal $w$. If the content is
$r$, conjugating with the initial and final scaling
matrices therefore gives an upper triangular matrix with
diagonal $r,p/r$ up to an overall sign. The change of
height is $r^2/p$. Multiplying by $p^{-1/2}$ proves
\eqref{eq:eisenstein-hecke-action}. This computes the full action, since subtracting
the combination with this incoming vector leaves a square
integrable eigenfunction of eigenvalue $s(1-s)<0$ for the
nonnegative Laplacian, which vanishes. Continue the identity
meromorphically.

\begin{corollary}[Good Hecke operators]\label{cor:continuous}
For $(A,z)=1$ the normalized operator $T_A$ on the continuous
spectrum of $\Gamma_0(z)$ with trivial character satisfies
$\|T_A\|\le\tau(A)$ on almost every fibre.
\end{corollary}
\begin{proof}
For $s=1/2+it$ and $p\nmid z$ put $U_p=p^{1/2-s}P_p$.
The cusp permutation is unitary, so the Hecke recurrence gives
\[
 T_{p^j}=\sum_{r=0}^j U_p^{j-2r},\qquad
 \|T_A\|\le\prod_{p^j\parallel A}(j+1)=\tau(A).
\]
Transposition and adjunction preserve the norm. The density
of the continuous trace is common to all cusps, and the
Fricke involution and reflection merely permute these
incoming vectors because their scalings preserve width one.
No character-pair decomposition is needed.
\end{proof}

\begin{lemma}[Bessel kernels for real spectral parameters]\label{lem:bessel}
At real $t$ and $v>0$, one has
\begin{equation}
 \frac{|J_{2it}(v)-J_{-2it}(v)|}{|\sinh(\pi t)|}
   +\cosh(\pi t)|K_{2it}(v)|
 \ll 1+|\log v|+\log(2+|t|),                               \label{eq:bessel-transforms}
\end{equation}
with the limit at zero understood.
\end{lemma}
\begin{proof}
For the $J$ terms use the Poisson integral~\cite[(10.9.4)]{DLMF}
\[
 J_\nu(v)=\frac{(v/2)^\nu}{\sqrt\pi\,\Gamma(\nu+1/2)}
     \int_{-1}^1 e^{ivu}(1-u^2)^{\nu-1/2}\,du.
\]
For $|t|\ge1$ use
$|\Gamma(1/2+2it)|^2=\pi/\cosh(2\pi t)$ by~\cite[(5.4.4)]{DLMF}, and for
$|t|\le1$ differentiate in $\nu$ on the imaginary segment.
For $K$ shift the line of integration in the representation~\cite[(10.32.9)]{DLMF}
$\tfrac12\int_{\mathbb R}e^{-v\cosh r+2itr}\,dr$
by $i\operatorname{sgn}(t)(\pi/2-1/(1+|t|))$.
The ends decay for each fixed $t$. After the factor
$\cosh(\pi t)$ the result is bounded by a constant times
$K_0(v\sin(1/(1+|t|)))$ for $t\ne0$, giving \eqref{eq:bessel-transforms}
by the integral at order zero. The holomorphic kernel
satisfies $|J_{k-1}(v)|\le1$ by its Fourier integral~\cite[(10.9.2)]{DLMF}.
\end{proof}

\begin{lemma}[Decay in the spectral parameter]\label{lem:decay}
Let $D=v\partial_v$, $W\in C_c^\infty([Y_0,2Y_0])$,
and let $B$ be one of
\[
 \frac{J_{2it}-J_{-2it}}{\sinh(\pi t)},\qquad
 \cosh(\pi t)K_{2it},\qquad J_{k-1},
\]
with $|t|\asymp K$ or $k-1\asymp K$, $K\ge2$.
For $j\ge0$,
\[
 \left|\int_0^\infty W(v)B(v)\frac{dv}v\right|
 \ll_j\left(\frac{1+Y_0}{K}\right)^{2j}
 \max_{r\le2j}\|D^r W\|_\infty\sup_{v\asymp Y_0}|B(v)|.
\]
\end{lemma}
\begin{proof}

For $L=D^2+v^2$ in the $J$ case and $L=D^2-v^2$ in the $K$ case,
$LB=\lambda B$ with $\lambda=-4t^2$ or $(k-1)^2$.
Since $D^*=-D$ for $dv/v$,
\[
 \int WB\,\frac{dv}v=\lambda^{-j}\int(L^j W)B\,\frac{dv}v.
\]
Use $D(v^2W)=v^2(D+2)W$ and $|\lambda|\asymp K^2$.
\end{proof}
Lemma~\ref{lem:decay} absorbs the polynomial dependence on $K$
in \eqref{eq:primitive-coefficients} at the height truncation preceding \eqref{eq:comparison-scale}.
Imaginary $t$ is treated separately in \eqref{eq:spectral-norms}.

\section{Spectral moments and completion of the difference sum}
\label{sec:PowerArgument}

\sectionopening{In this section, we establish the criterion
\eqref{eq:PowerCriterion}. We apply the estimates of Sections~\ref{sec:norms}
and~\ref{sec:oldforms} before summing over the two copies of the selected
divisor.}

Use the notation of \eqref{eq:dispersion-lengths}--\eqref{eq:spectral-norms}, in particular
$x=UV$, $U=x^n$, $Q=x^q$, $R=x^r$, $S=x^s$, $|a|=x^{1+o(1)}$.

The short estimate below suffices for \eqref{eq:prime-placement} with
$b=s$. The first range in which we use a higher moment is
\begin{equation}
 .212\le s\le .236,\qquad .606\le T\le .61795,\qquad
                         2T<1+s .                            \label{eq:moment-range}
\end{equation}
In this range let $n$ lie between a fixed positive
constant and $1/3+\epsilon_0$, with $\epsilon_0>0$
sufficiently small. Require the placement \eqref{eq:factor-placement} with
$\eta>0$ small compared with the strict margins.
All strict inequalities have fixed margin. Perturbations
of exponents much smaller than these margins and $\eta$
are allowed. In \eqref{eq:moment-range} the group of mass $s$ may consist of
any selected squarefree factors with the prescribed size and
coefficient conditions. Only the placement of the remaining
factors into two groups subject to \eqref{eq:factor-placement} matters.

We give a common argument for all required powers.
\begin{proposition}[Choice of the moment]\label{prop:moment}
Throughout this section $s$ denotes the actual exponent of
the middle group, and $\sigma_0$ an upper bound for it before
the small realization errors. Assume the hypotheses and
strict gaps of \eqref{eq:dispersion-lengths}. Suppose
\[
 0\le s\le\sigma_0\le .247330,\qquad
 T\le .61795,\qquad v=T-s-n-r\ge-\eta.
\]
For an integer $7\le p\le40$ put
\[
 B_p(w)=2w-\tfrac12+\frac{2(w-9/64)}{p},\qquad
 G_p(w,T)=2T+4w-\frac{137}{64}-\frac{9}{32p}.
\]
A sufficient condition for the medium estimate is
\begin{equation}
 B_p(\sigma_0)<0,\qquad G_p(\sigma_0,T)<0
 \quad\text{for some such }p.
 \label{eq:PowerCriterion}
\end{equation}
For each medium range fix $p$ before perturbation and take
$\eta$ sufficiently small compared with
$\min\{-B_p(\sigma_0),-G_p(\sigma_0,T)\}$.
The conclusion persists under perturbations sufficiently small
relative to all the strict margins.

\end{proposition}

For \eqref{eq:moment-range} one can take $p=7$ and
$\sigma_0=.236$, since
\[
 B_7(.236)=-.000750,\qquad
 G_7(.236,.61795)<-.00090357.
\]
Indeed \eqref{eq:factor-placement} gives $v\ge-\eta$ and the hypotheses
of \eqref{eq:dispersion-lengths} follow from $n+T<1$, $q+r+s\le T$
and $2n+2r+s\le 2T-s+2\eta<1$.

The diagonal in Lemma~\ref{lem:diagonal} saves a power by
\eqref{eq:dispersion-lengths}. The zero frequency in the second Poisson
sum was estimated there in the basic range. Under the
additional hypotheses of \eqref{eq:PowerCriterion} its exponent is
\[
 3n+q+4r+5s-3\le 4T+s-3+4\eta<0 .
\]
Here $q<n$ and $n+r\le T-s+\eta$. It remains to save a
power on the signed Kuznetsov sums.

\emph{Normalization.}
Write
\[
 \begin{gathered}
 f_0=n-q,\qquad d_*=1-2n-2r-s,\qquad F_*=U/Q,\\
 H=QR^2S^2(\log x)^5/V=x^{s-d_*-f_0+o(1)},\qquad
 Y_*=F_*HS,\qquad Z=S^2 .
 \end{gathered}
\]
Here $d_*,f_0>0$, so $F_*H\ll S$ and $Y_*\ll Z$.
Assume $H\ge1/2$, since otherwise the sum is empty.
Let $f\asymp F\ll F_*$ be positive after absorbing its sign,
$|y|\asymp Y\ll FHS$, $z=s_1s_2\asymp Z$,
and let $P\ll Sx^{o(1)}$ denote the second Poisson
frequency length. As usual $x^{o(1)}$ allows an arbitrarily
small fixed power with its own constants. This also covers
the truncations at such powers by smoothness.

At real parameters use $\xi=0$. At exceptional parameters
$t_u=i\beta_u$ put
\[
 \tau_u=2|\beta_u|\le\vartheta=7/32,\qquad
 \xi=\max(0,\log_x(Y_*/Y)).
\]
The contribution of the exceptional transform, before squaring,
is at most
\[
 x^{o(1)}(S/P)^{\vartheta/2}x^{\xi\tau_u/2},
\]
since $Y_0^{-2}\asymp C^2Z/(|a|PY)
=x^{o(1)}(S/P)(Y_*/Y)$ for $C=URS$.
Use Lemma~\ref{lem:bessel} for real parameters and the exceptional
calculation before \eqref{eq:spectral-norms} for the others. Only heights
up to arbitrarily small powers of $x$ need be retained.
More precisely, take the height cutoff $x^{\epsilon'}$
with $\epsilon'$ sufficiently small for the final savings,
then choose the exponent $\epsilon$ in $P\ll S x^\epsilon$
sufficiently small compared with $\epsilon'$. The estimate
$Y_0\ll x^{\epsilon/2+o(1)}$ then leaves a fixed power gap
for the integrations by parts, taking the other support
allowances small enough.

Indeed the two norm estimates of \eqref{eq:primitive-coefficients} introduce a fixed
power of height. Even before exploiting Hecke relations
all lengths, indices and coefficients in the original
trace sum are polynomially bounded. Applying the ordinary
norm estimate on each side, we obtain on a height interval
$K\le |t|<2K$ or $K\le k-1<2K$ a bound of the form
\[
 x^B K^B\left(\frac{1+Y_0}{K}\right)^{2j}
\]
by Lemmas~\ref{lem:bessel} and~\ref{lem:decay}, with $B$ independent
of $j$ and an implied constant depending on $j$. Here the scaled
derivatives of each fixed order contribute only subpowers.
For $K\ge x^{\epsilon'}$ and $1+Y_0\le x^{\epsilon'/2}$,
the sum over dyadic $K$ is $O_j(x^{B+\epsilon'(B-j)})$ for
$2j>B$. Taking $j$ sufficiently large gives any fixed power saving.

Let $\mathcal S$ be the spectral sum over these levels
and forms on a fixed choice of the dyads, before the
common geometric prefactor, including its transforms.
With $D=UR$, we need a power saving on
\[
 \mathcal E=\frac{D^2 Z}{U^4 R^4 S^6}|\mathcal S|^2 .
\]
Indeed the trace step contributes $(D/C)C\sqrt Z$
inside the normalized bound at \eqref{eq:dispersion-square}. Our comparison
scale for $|\mathcal S|^2$ is $PZ(HS)^2F$. We use
\begin{equation}
 \frac{D^2 Z}{U^4R^4 S^6}
 \left(\frac SP\right)^\vartheta PZ(HS)^2F
 \ll x^{n+q+2r+5s-2+o(1)}
     =x^{4s-1-d_*-f_0+o(1)}.                                \label{eq:comparison-scale}
\end{equation}
The left side only increases on raising $F$ to its upper
end and $P$ to $Sx^{o(1)}$.

\emph{The unshifted coefficient.}
\begin{lemma}[Second moment of the difference coefficients]\label{lem:difference}
Write $\beta(y,z)$ for the coefficient after \eqref{eq:dispersion-square},
thus $y=f(h_1s_1-h_2s_2)\ne0$ with $h_1h_2\ne0$.
The weights may include any of the separated smooth
factors there, of size $x^{o(1)}$ in total. For
$\nu\mid |a|^\infty$ one has
\begin{equation}
       \sum_z\sum_{\substack{|y|\asymp Y\\ \nu\mid y}}
          |\beta(y,z)|^2\ll x^{o(1)}HSY/\nu .                \label{eq:coefficient-square-sum}
\end{equation}
\end{lemma}
\begin{proof}
For fixed $y,z$, the choices $s_1s_2=z$ and $f\mid y$ have
multiplicity $x^{o(1)}$. By Cauchy's inequality it suffices
to count pairs of solutions with the same nonzero
$k_0=h_1s_1-h_2s_2$. Put $c_0=(f,\nu)$. Then
\[
 0<|k_0|\ll Y/F,\qquad \nu/c_0\mid k_0 .
\]
For equal solutions choose $s_1,h_1,f,k_0$ in that order.
The nonzero product $h_2s_2=h_1s_1-k_0$ has divisor multiplicity,
so the contribution is
\[
 \ll x^{o(1)}\sum_{c_0\mid\nu}
 SH\frac{F}{c_0}\frac{Yc_0}{F\nu}
 \ll x^{o(1)}HSY/\nu .
\]
For unequal solutions write $s_i=gu_i$, $(u_1,u_2)=1$. Then
\[
 (h'_1-h_1,h'_2-h_2)=j(u_2,u_1),\qquad 0<|j|\ll Hg/S.
\]
Since $(z,a)=1$ and $\nu\mid |a|^\infty$, we have $(g,\nu)=1$.
Hence $\nu/c_0\mid k_0/g$. Choosing $u_1,h_1,f,k_0/g,j$
and factoring $h_2u_2$ gives
\[
 \ll x^{o(1)}\sum_{g\le2S}\sum_{c_0\mid\nu}
 \frac Sg H\frac F{c_0}\frac{Yc_0}{Fg\nu}\frac{Hg}S
 \ll x^{o(1)}H^2Y/\nu .
\]
Since $H\ll S$, this proves \eqref{eq:coefficient-square-sum}.
If $h_i=0$ and $h_j\ne0$, where $\{i,j\}=\{1,2\}$, then
$f|h_j|s_j=|y|$. For each of the $O(Y/\nu)$ possible $y$,
there are $x^{o(1)}$ choices of $(f,h_j,s_j)$ and $O(S)$ choices
of $s_i$. Once $z$ is fixed, $s_i=z/s_j$ is determined.
Thus even after squaring the multiplicity the contribution is
$\ll x^{o(1)}SY/\nu$.

\end{proof}

\emph{Primitive moments.}
\begin{lemma}[Fourth moment of a Hecke polynomial]\label{lem:hecke}
Fix $l\mid z$. For primitive forms $u$ of conductor $l$ and
trivial character, normalized at level $z$, put
\[
 w_u=\frac{|R_u(1)|^2}{\cosh(\pi t_u)},\qquad
 \|V\|_p^p=\sum_{|t_u|\le x^{\epsilon'}}w_u|V_u|^p,\qquad
 V_u=\sum_{j\le J}v_j\lambda_u(j).
\]
One may restrict to either real or exceptional parameters.
As above, the subpower allowance includes a fixed power of the
height bound, with $\epsilon'$ sufficiently small relative to
the strict gaps. Then
\begin{equation}
 \|V_u\|_4\ll x^{o(1)}
       \|v\|_{\ell^2}(1+J^2/z)^{1/4},                      \label{eq:fourth-spectral-moment}
\end{equation}
in particular
\begin{equation}
 \|V_u\|_4\ll x^{o(1)}
       \sqrt J(1+J^2/z)^{1/4}\qquad(|v_j|\le1).            \label{eq:bounded-fourth-moment}
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:productnorm} with $w=v$. The result has
length at most $J^2$ and coefficient norm $\ll x^{o(1)}\|v\|_2^2$.
As $|V_u^2|^2=|V_u|^4$, summing \eqref{eq:primitive-coefficients} over the dyads
of this product gives
\[
 \|V_u\|_4^4\ll x^{o(1)}(1+J^2/z)\|v\|_2^4.
\]
Here Cauchy's inequality over the dyads introduces at most
$O(\log(2J))$. Taking fourth roots proves \eqref{eq:fourth-spectral-moment},
and $\|v\|_2\le\sqrt J$ gives \eqref{eq:bounded-fourth-moment}.
\end{proof}

Iterating to the seventh power and applying \eqref{eq:primitive-coefficients}
on dyads gives
\begin{equation}
 \|V_u\|_{14}\ll x^{o(1)}
      \|v\|_{\ell^2}(1+J^7/z)^{1/14},                     \label{eq:fourteenth-moment}
\end{equation}
and furthermore
\begin{equation}
 \sum_{u\ {\rm exc}} w_u X^{\tau_u}|V_u|^{14}
 \ll x^{o(1)}\|v\|_{\ell^2}^{14},
 \qquad X\ge1,\quad XJ^7\le z x^{o(1)}.                    \label{eq:exceptional-moment}
\end{equation}
All the product coefficients at a fixed conductor are
independent of $u$. The normalized primitive forms are
an orthonormal subset at the ambient level as required
in these applications.

For any $(A,z)=1$ and positive integer $B$, we have
\begin{equation}
 \|\lambda_u(AB)\|_2\ll x^{o(1)}
       B^{7/64}(1+\sqrt A/z)^{1/2}.                         \label{eq:hecke-factor-norm}
\end{equation}
Apply
\[
 \lambda_u(ij)=\sum_{\substack{e\mid(i,j)\\(e,l)=1}}
        \mu(e)\lambda_u(i/e)\lambda_u(j/e)
\]
by inversion of the Hecke product. Use \eqref{eq:primitive-coefficients} for
the good index $A/e$ and the bound
$|\lambda_u(B/e)|\le\tau(B)B^{7/64}$ by Kim--Sarnak~\cite{KS}
and the ramified calculation of \eqref{eq:oldform-basis}.
All these estimates are for polynomially bounded lengths
and indices. On dyads extending to infinity one may use
an additional factor of that dyadic length to an
arbitrarily small positive power.

\emph{The short moment estimate.}
Split $|y|=\nu t$ where $\nu\mid |a|^\infty$ and
$(t,a)=1$. At each fixed level $z$ use the Hecke
operator of index $|a|\nu$ as after \eqref{eq:spectral-norms}.
The primitive multiplier has
\[
 \|\lambda_u(|a|\nu)\|_4^2
 \ll x^{o(1)}(|a|\nu)^{7/64}
        \big(1+(|a|\nu)^{1/4}/S\big)
\]
by interpolation of \eqref{eq:hecke-factor-norm} with the pointwise bound.
The Poisson polynomial of length $P$ on the other
side has fourth norm $\ll x^{o(1)}\sqrt P$ by Lemma~\ref{lem:hecke}.
For each raw dilate of index $d\mid z/l$ this uses length
$O(P/d)$ and the coefficient factor $\sqrt d$.
The oldform expansion \eqref{eq:oldform-basis} introduces only subpowers,
including after Fricke.

Use H\"older with exponents $4,4,2$ for these two
factors and the remaining unshifted sum at indices $t$.
To see the normalization, for each primitive representation
and each of its orthonormal oldvectors write the short
coefficient as $R_u(1)$ times the dilate sum of \eqref{eq:oldform-basis}.
Give each of the two fourth-norm factors the multiplier
$|R_u(1)|^{1/2}$, retaining measure $1/\cosh(\pi t_u)$
in all three norms. The multiplicities of divisors and
oldvectors in the first two factors introduce subpowers.

The third factor consists of the raw Fricke coefficients
of the oldvector. Fricke acts unitarily, so no primitive
weight has to be introduced in this last factor.
For the last norm we can use the full orthonormal basis,
placing $X^{\tau_u}$ with $X=x^\xi$ in its squared
exceptional norm. In fact $XY/\nu\ll Z$ up to subpowers.
Thus \eqref{eq:primitive-coefficients} bounds that norm by the Euclidean norm
of the coefficients up to subpowers. Cauchy on levels
is $O(\sqrt Z)$, and Lemma~\ref{lem:difference} bounds the sum of
their coefficient squares by $x^{o(1)}HSY/\nu$.
There are a subpower number of admissible $\nu$ up to
any fixed power of $x$, since
$\prod_{p\mid a}(1-p^{-\epsilon})^{-1}\ll_\epsilon
|a|^\epsilon$ for every fixed $\epsilon>0$.
Indeed every sufficiently large prime factor contributes
at most $p^\epsilon$. Their remaining powers are
$\ll \nu^{-1+23/64}$ in the squared bound.

Taking $F_*$ instead of $F$ on the left of \eqref{eq:comparison-scale}
gives $HSY\ll(HS)^2 F_*x^{-\xi}$, also when $\xi=0$.
Consequently
\begin{equation}
 \mathcal E\ll x^{n+q+2r+5s-2-\xi+o(1)}
                    \big(x^{7/64}+x^{23/64-s}\big).
                                                               \label{eq:complementary-dyads}
\end{equation}
For holomorphic and continuous spectra the parenthesis
may be omitted by the good-index divisor bounds after
\eqref{eq:spectral-norms} and the two ordinary norm estimates, so these
parts save a power in both ranges. Indeed
$n+q+2r+5s-2=4s-1-d_*-f_0$ is strictly negative either
by the basic test or by $s\le .247330$. This proves the
remaining estimates for \eqref{eq:prime-placement}. From now on use
the hypotheses of \eqref{eq:PowerCriterion}. Since $s<1/4$,
the larger exponent in \eqref{eq:complementary-dyads} is
\[
 A_0-\xi,\qquad
 A_0=3s-.640625-d_*-f_0 .
\]
Choose $0<\rho\le10^{-5}$ small enough for the strict
margins of \eqref{eq:PowerCriterion}. In \eqref{eq:moment-range} take
$\rho=10^{-5}$. Use \eqref{eq:complementary-dyads} if $A_0-\xi<-\rho$.
On the remaining dyads,
\[
 d_*+f_0+\xi\le3s-.640625+\rho.
\]
In particular $2(d_*+f_0)<s$ with fixed margin since
$5s\le1.23665<1.28125-2\rho$. Thus $H^2>S$ and $F\ll H$.
In the special case $s\le .236$ we also have
\begin{equation}
 7(f_0+\xi)-2s\le19(.236)-7(.640615)=-.000305,
 \label{eq:seventh-power-margin}
\end{equation}
so $x^{7\xi}F^7\ll z$. For larger $s$ we account explicitly
for any excess in the corresponding length condition.

\emph{Completion in the first Poisson variable.}
Add the cases of exactly one vanishing $h_i$, using the
same smooth weights through zero as in \eqref{eq:dispersion-square}.
These corrections will be subtracted separately.
Using the stronger single-zero bound following \eqref{eq:coefficient-square-sum}
and the pointwise bound on the good-index multiplier
instead of its fourth norm gives the exponent
\[
  n+q+2r+5s-2+\vartheta-\log_x H-\xi
       \le 3s-1+\vartheta+o(1)<0.
\]
Here the factor $\nu^\vartheta$ is harmless by the
same summation as before. The actual difference is
still nonzero. We can now apply Poisson summation
in a full integer variable.

Return to the spectral coefficient at $|a y|$ without
splitting off $\nu$. Fix the ordered pair $s_i=gu_i$
as in \eqref{eq:coefficient-square-sum}, and write
$k=h_1u_1-h_2u_2$, $|y|=fg|k|$.
Fix the sign of $k$ and a smooth dyad $|y|\asymp Y$.
On this side, after Fricke and \eqref{eq:oldform-basis}, fix a raw
dilate $d_0\mid z/l$. Its Fourier coefficient, apart from
$R_u(1)$ and unit factors, is taken as zero when
$d_0\nmid fgk$ and otherwise equals
\[
 \sqrt{d_0}\,\lambda_u(|a|fg|k|/d_0).
\]
The sign of the spectral index is handled by reflection
parity. For a fixed $k$ the congruence for $h_2$ modulo
$u_1$ is $h_2\equiv-k\overline{u_2}$. Thus the weighted
multiplicity at $k$ equals
\[
 \frac1\sigma\sum_{j'\in\mathbb Z}
    e(-k j'\overline{u_2}/u_1)G_{j'}(k/(Hu_1)),
 \qquad \sigma=u_1/H,
\]
where $e(v)=\exp(2\pi i v)$ and
\[
 G_{j'}(v)=\int_{\mathbb R}
   W_1(v+t u_2/u_1)W_2(t)e(-j't/\sigma)\,dt .
\]
Here $W_i$ are the smooth weights on $h_i/H$,
with any conjugation included. Integration by parts
gives every fixed derivative of $G_{j'}$ the bound
$O_D(x^{o(1)}(1+|j'|/\sigma)^{-D})$ for all fixed $D$.
Other smooth factors in $|y|/Y$ are kept outside this
Poisson sum.

\emph{Separating the Hecke factors.}
Put
\[
 b_1=(d_0,g),\quad b_2=(d_0/b_1,f),\quad
 g_0=g/b_1,\quad d=d_0/(b_1b_2).
\]
Then $d_0\mid fgk$ means $d\mid k$. Apply the inverse
Hecke relation first to $|a|g_0 f/b_2$ and $|k|/d$,
with divisor $e_0$ squarefree and coprime to $l$.
Put $e_1=(e_0,|a|g_0)$, $e_2=e_0/e_1$, so
$e_2\mid f/b_2$ and $A_1=|a|g_0/e_1$ is integral.
Apply the inverse relation again to $A_1$ and
$f/(b_2e_2)$ with divisor $r_0\mid A_1$ coprime to $l$.
The result is a sum with signs $\mu(e_0)\mu(r_0)$ of
\[
 \lambda_u(A_1/r_0)\lambda_u(m)\lambda_u(j_0),
 \qquad f=b_2 e_2 r_0 m,\qquad |k|=d e_1 e_2 j_0 .
\]
Fix $b_2,e_1,r_0$ and group $e_2\asymp E$ in a dyad.
Every fixed choice so far other than $s_1,s_2$
introduces at most subpowers by divisor bounds or dyadic
splitting. We must still sum over the integers $e_2$
in their interval. The other two lengths are
\[
      m\asymp L=\frac{F}{b_2 E r_0},\qquad
      j_0\asymp J=\frac{Y}{Fg d e_1 E}.
\]
In particular $J\ll HS/(g d E)$, $E\ll F$.

The condition defining $b_2$ is exactly
$(d,e_2 r_0 m)=1$. The conditions on $e_0$ require
$e_1e_2$ squarefree, $(e_1e_2,l)=1$ and
$(e_2,|a|g_0)=1$. None couples $m$ to $e_2$ or $j_0$.
The smooth weights on $f/F$ and $fg|k|/Y$ in
\eqref{eq:dispersion-square} and the trace step have bounded fixed scaled
derivatives up to subpowers. Expand them in the scaled
variable $m/L$ on a slightly larger fixed box, leaving
smooth dependence on $j_0/J$. The Fourier bounds are
summable with each needed scaled derivative by integration
by parts. The coefficient on $m$ is thus independent of
$e_2,j_0,j'$ and the $j_0$ weight is smooth on scale $J$.

It includes $G_{j'}$, whose derivative bounds survive
since $d e_1 E J\ll HS/g$. We henceforth absorb summable
bounds of these separations. Fix these modes and those
preceding the trace formula. The coefficient vector is
independent of the primitive form. Take the scalar transform
and fixed-dilate oldform bounds outside the sums. For fixed
parity and reduced denominator the Atkin--Lehner factor and
gamma ratio below are common to the numerator sum for each
form at fixed Mellin height, so they may be bounded after
that sum.

The fixed multiplier satisfies
\begin{equation}
 \|\lambda_u(A_1/r_0)\|_{2p/(p-1)}
 \ll x^{1/4-s+(s-9/64)/p+o(1)} g_0^{7/64}.
 \label{eq:fixed-multiplier}
\end{equation}
Indeed $A_1/r_0$ is a product of a divisor of $|a|$
and a divisor of $g_0$. By \eqref{eq:hecke-factor-norm} its second
norm is $\ll x^{1/4-s+o(1)}g_0^{7/64}$ since $s<1/4$.
Interpolate with the supremum
$x^{7/64+o(1)}g_0^{7/64}$, with respective interpolation
weights $1-1/p$ and $1/p$.

Write $V_u$ for the polynomial over $m\asymp L$.
Its coefficients have Euclidean norm $O(\sqrt L)$
after separating the summable Fourier bounds. Put
$c_p=2s/p$ and $\lambda_0=\min(\xi,(c_p-f_0)_+)$, where
$w_+=\max(w,0)$. Set $\tau_u=0$ on the real spectrum.
Then
\[
 \big\|x^{\lambda_0\tau_u/2}V_u\big\|_{2p}
 \ll x^{o(1)}\sqrt L\,x^{(f_0-c_p)_+/2}.
\]
To prove this, iterate the product argument of \eqref{eq:fourteenth-moment}
with $p$ factors. The resulting coefficient norm is at most
$x^{o(1)}L^{p/2}$ and the length is $O_p(L^p)\ll_p F^p$.
When $\lambda_0>0$ the spectrum is exceptional, and
$X=x^{p\lambda_0}$ satisfies
$XF^p\ll x^{p(\lambda_0+f_0)}\le x^{2s}\asymp z$.
The weighted estimate of \eqref{eq:primitive-coefficients} on each dyad
therefore gives the asserted bound, exactly as in
\eqref{eq:exceptional-moment}. For $\lambda_0=0$ use the ordinary bound,
which introduces the extra factor
$(1+F^p/z)^{1/(2p)}\ll x^{(f_0-c_p)_+/2}$.

In either case keep the actual length $L$ in $\sqrt L$.
The transform still introduces a factor $x^{\vartheta(\xi-\lambda_0)/2}$
besides $(S/P)^{\vartheta/2}$ and subpowers.

\emph{Additive duality for the compressed difference.}
We describe explicitly the transformation used to sum
the $j_0$ polynomial. For a reduced twist $a'/c$
with $(c,l/(c,l))=1$ put $l'=l/(c,l)$ and
$\mathcal C=c^2l'=c[c,l]$. Choose $b',d'$ satisfying
$a'd'l'-b'c=1$. The matrix
\[
        \begin{pmatrix}a'l'&b'\\cl'&d'l'\end{pmatrix}
\]
has determinant $l'$ and is an Atkin--Lehner matrix
for the exact divisor $l'$ of $l$. It sends
$-d'/c+i/(\mathcal C y')$ to $a'/c+iy'$.
By Saha~\cite[Lemma~3.4 and Remark~3.5]{Saha} its eigenvalue on a primitive form
of trivial character has modulus one and is independent of the numerator. Indeed
the quotient of two such matrices with the same $c$
belongs to $\Gamma_0(l)$. The dual numerators $-d'$
are permuted modulo $c$ as $a'$ runs over the units.
The horizontal derivative $y'\partial_x$ transforms
with an additional minus sign, since the complex derivative
at the indicated point is $-\mathcal C(y')^2$.

For reflection parity $\epsilon_u$ and $j=0,1$ define
\[
 \begin{aligned}
 L_j(v,a'/c)&=\sum_{m'\ge1}
   \frac{\lambda_u(m')}{(m')^v}
   \big(e(m'a'/c)+(-1)^j\epsilon_u e(-m'a'/c)\big),\\
 \gamma_j(v)&=\pi^{-v}
    \Gamma\left(\frac{v+j+it_u}2\right)
    \Gamma\left(\frac{v+j-it_u}2\right).
 \end{aligned}
\]
\Needspace{7\baselineskip}
\begin{proposition}[Functional equation of an additive twist]\label{prop:twist}
Let $u$ be as above, $(a',c)=1$, $l'=l/(c,l)$, $(c,l')=1$,
$\mathcal C=c^2l'$ and $a'd'l'\equiv1\pmod c$. For $j=0,1$,
$\gamma_j(v)L_j(v,a'/c)$ is entire and satisfies
\[
 \gamma_j(v)L_j(v,a'/c)
   =\omega_{u,j,c}\mathcal C^{1/2-v}
      \gamma_j(1-v)L_j(1-v,-d'/c)
\]
with $|\omega_{u,j,c}|=1$.
The scalar is independent of $a'$ for fixed $c$.
\end{proposition}
\begin{proof}
For $j=0,1$ apply the Mellin transform to $(y\partial_x)^j u$
at $x=a'/c$. With $n>0$ the integral for the positive frequency
is, by~\cite[(10.43.19)]{DLMF},
\[
 \int_0^\infty (2\pi i n y)^j K_{it_u}(2\pi n y)y^v\frac{dy}y
 =\frac{(2i)^j}{4}n^{-v}\gamma_j(v)
 \qquad(\Re v>|\Im t_u|).
\]
For $\Re v>1+7/64$ the Hecke bound gives absolute convergence
after integration, so we may sum the Fourier expansion termwise.
The negative frequency contributes the parity factor
$(-1)^j\epsilon_u$. The substitution $y\mapsto1/(\mathcal C y)$
in the completed integral gives $\mathcal C^{1/2-v}$.
More explicitly, set $F_j(y)=(y\partial_x)^j u(a'/c+iy)$
and let $F_j^\vee$ denote the same expression at $-d'/c$.
For a unit scalar $\epsilon$ independent of $a'$,
\[
 \begin{aligned}
 F_j(y)&=(-1)^j\epsilon\, F_j^\vee(1/(\mathcal C y)),\\
 \int_0^\infty F_j(y)y^{v-1/2}\frac{dy}y
 &=(-1)^j\epsilon\,\mathcal C^{1/2-v}
   \int_0^\infty F_j^\vee(y)y^{1/2-v}\frac{dy}y .
 \end{aligned}
\]
The common factor $R_u(1)(2i)^j/4$ cancels.
Exponential decay at both ends makes the integrals entire and
bounded on each closed vertical strip. To justify shifting the line of integration
below, fix the form and twist. On $\Re v=2$ absolute convergence
bounds $L_j$, and on $\Re v=-2$ the functional equation and
Stirling's formula give polynomial growth. Inside the strip the
reciprocal gamma factors give at most exponential growth.
Apply the maximum principle on expanding rectangles to
\[
 e^{\eta v^2}(3+v)^{-B}L_j(v,a'/c),\qquad 0<\eta\le1,
\]
with $B$ larger than the two boundary exponents. The horizontal
bounds tend to zero for fixed $\eta$, and the vertical bounds are
independent of $\eta$. Letting $\eta\downarrow0$ gives polynomial
growth throughout the strip. Linear combinations recover either
twist. These arguments include the exceptional parameters.
\end{proof}

For a smooth weight $W$ on scale $J$, Mellin invert
$\sum_{j_0}\lambda_u(j_0)e(a'j_0/c)W(j_0/J)$ and shift
to $\Re v=-2$. Apply Proposition~\ref{prop:twist} and split the dual
indices into dyads $m'\asymp M$. On shifting one dyad
to $\Re v=-D$, where $D$ now denotes the displacement of the line of integration,
the fourth norm for either dual sign
is at most
\begin{equation}
 x^{o(1)}
 \frac{\sqrt{\mathcal C}}{M}
 \left(\frac{\mathcal C}{JM}\right)^D
 (1+M^2/z)^{1/4}\sup_{t\in\mathbb R}\|b(t)\|_{\ell^2}.      \label{eq:dual-fourth-moment}
\end{equation}
Here $b_{m'}(t)$ denotes the coefficients at $v=-D+it$
after extracting the displayed size factors and an
integrable height majorant. For one twist they are
bounded by one, so the vector norm is $O(\sqrt M)$.
In detail the dual powers are $(m')^{v-1}$ and the test
contributes $J^v\widehat W(v)$ with $\widehat W$ the
Mellin transform. Take out the common gamma ratio and
unit scalars before \eqref{eq:fourth-spectral-moment}. For clarity, put
$r=\Re v$ and $t=\Im v$. On $-3\le r\le3/4$ every numerator
gamma argument in $\gamma_j(1-v)/\gamma_j(v)$ has real part
at least $(1/4-7/64)/2=9/128$. For real $t_u$ pair the factors
of equal absolute imaginary part. Stirling's formula~\cite[(5.11.9)]{DLMF} and
boundedness of reciprocal gamma on compact sets give
\[
 \left|\frac{\gamma_j(1-v)}{\gamma_j(v)}\right|
 \ll\prod_{\pm}(1+|t\pm t_u|)^{1/2-r}.
\]
For exceptional $t_u$ the product bound becomes
$O((1+|t|)^{1-2r})$ by adding the two real-part differences.
Both bounds are $O((1+|t|+|t_u|)^7)$, including the transition
regions. Mellin decay absorbs the $t$ dependence and retained
heights contribute a subpower.
For sums of weights and twists at the same $c$ and parity,
first add their coefficients at each fixed form and Mellin
height, then take the uniform bound for the common scalar.
The combined vector in \eqref{eq:dual-fourth-moment} is independent of the form.
Explicitly, fix conductor, parity, dilates, separation modes,
reduced denominator $c$, dual sign and Mellin height $t$.

After extracting the common scalar the dual vector has entries
\[
 b_w(t)=\chi_M(w)(w/M)^{-D-1+it}
 \sum_{j',e_2}v_{j',e_2}(t)e(\pm w a^*_{j',e_2}/c).
\]
Here $\chi_M$ denotes the dyadic cutoff and the sum includes only
twists reducing to $c$. The weights include the normalized Mellin
transforms of the separated weights and the M\"obius coefficients.
They are independent of both $w$ and the form. Take enough fixed
derivatives for an integrable majorant after multiplication by
the gamma ratio. Apply the triangle inequality in height and
the fourth moment at each height, bounding the common scalar
only after forming the numerator sum.

Take $D=3$ if $M>\mathcal C/J$, and $D=-3/4$
otherwise. No numerator pole is crossed, since
$1-7/64>3/4$. In the unbounded tail the additional
$M^\epsilon$ loss is absorbed by the decay.
For $M<S$ the dyads for a single twist sum to
$O(x^{o(1)}\sqrt J)$, by geometric summation about
$\mathcal C/J$. In fact after division by $\sqrt J$
the bounds up to subpowers below and above this transition
are respectively $(JM/\mathcal C)^{1/4}$ and
$(JM/\mathcal C)^{-7/2}$. For $M\ge S$ use
$(1+M^2/z)^{1/4}\ll\sqrt M/z^{1/4}$.

The corresponding sum is
$O(x^{o(1)}\sqrt{\mathcal C}/z^{1/4})$ for a single
twist, and allows the norm saving from any simultaneous
coefficient estimate on these longer dyads.

\begin{proposition}[Aggregation of the additive twists]\label{prop:aggregate}
Let $\mathcal D_E$ be the fourth norm of the $j_0$
polynomial summed over $e_2\asymp E$ and $j'$, including
the factor $1/\sigma$ but excluding the oldform factor
$\sqrt{d_0}$. Under the preceding hypotheses,
\begin{equation}
 \mathcal D_E\ll x^{o(1)}\frac{\sqrt E\,S}{\sqrt{gd}}
  \left(\sigma^{-1/2}
      +\sigma^{-1}\left(\sqrt{H/S}+\sqrt{Eg/S}\right)\right).
                                                               \label{eq:conductor-sum}
\end{equation}
\end{proposition}
\begin{proof}
For $j'=0$ the conductor is $l\le z/d$, giving
$O(x^{o(1)}(E/\sigma)(\sqrt J+\sqrt{S/d}))$ by
\eqref{eq:dual-fourth-moment}. This is covered by the last two terms of
\eqref{eq:conductor-sum} since $J\ll HS/(gdE)$.

For $j'\ne0$ restrict to $|j'|\le\sigma x^\epsilon$
for arbitrarily small fixed $\epsilon>0$. The omitted
tail saves any power by the derivative bounds on
$G_{j'}$ and the trivial polynomial bounds.
Put $c_*=u_1/(u_1,d e_1)$. The additive phases now have
fractions $a_*j'e_2/c_*$ with $a_*$ a fixed unit.
Every prime of $u_1$ occurs exactly once in $z$ since
both $s_i$ are squarefree. Thus each reduced denominator
$c\mid c_*$ satisfies $(c,l/(c,l))=1$ and $c\mid z/d$.
As $l\mid z/d$ too, we get
$\mathcal C=c[c,l]\le c_*z/d$.

Fix a reduced denominator $c\mid c_*$ and a numerator $a$.
Before duality the congruence
\[
 a_*j'e_2\equiv a(c_*/c)\pmod {c_*}
\]
fixes one residue class of $j'e_2$, since $a_*$ is a unit.
The product is nonzero and has absolute value
$\ll E\sigma x^\epsilon$. There are
$O(1+E\sigma x^\epsilon/c_*)$ possible products and each admits
$x^{o(1)}$ factorizations. Proposition~\ref{prop:twist} replaces
$a$ by $-\overline{al'}\bmod c$, where $l'=l/(c,l)$.
This permutation preserves the multiplicities, as does either
choice of sign. Thus the number $r_a$ of pairs giving any fixed
dual numerator satisfies
\[
 \max_a r_a\ll x^{\epsilon+o(1)}(1+E\sigma/c_*),\qquad
 \sum_a r_a\ll E\sigma x^\epsilon.
\]

On a long dual dyad $M\ge S$, any coefficients $v_{j',e_2}$
of modulus at most one, including normalized Mellin weights,
give
\[
 \sum_{m'\asymp M}
 \left|\sum_{j',e_2} v_{j',e_2}
       e(m'a^*_{j',e_2}/c)\right|^2
 \ll x^{2\epsilon+o(1)}M E\sigma(1+E\sigma/c_*),
\]
where the numerators are those of one fixed dual sign
and denominator. To see this, let $b_a$ be the sum of the
coefficients of pairs with dual numerator $a$. On a full period,
\[
 \sum_{m'\bmod c}\left|\sum_{a\bmod c} b_a e(m'a/c)\right|^2
 =c\sum_a |b_a|^2\le c(\max_a r_a)\sum_a r_a .
\]
Cover the dyad by $O(1+M/c)$ periods. Since $c\ll S\le M$,
their total length is $O(M)$, which gives the asserted estimate.

The remaining power of $m'/M$ is common and bounded.
Using \eqref{eq:dual-fourth-moment} for these dyads therefore gives at most
\[
 \frac{x^{\epsilon+o(1)}}{\sigma}
 \sqrt{E\sigma(1+E\sigma/c_*)}
       \frac{\sqrt{\mathcal C}}{z^{1/4}}
 \ll x^{\epsilon+o(1)}
       \frac{\sqrt E\,S}{\sqrt{gd\sigma}}.
\]
Indeed $z\asymp S^2$, $\mathcal C\le c_*z/d$ and
$c_*+E\sigma\ll u_1\ll S/g$ since $E\ll F\ll H$. Thus
\[
 (1+E\sigma/c_*)\mathcal C/\sqrt z
 \ll (c_*+E\sigma)S/d\ll S^2/(gd).
\]
For $M<S$ sum the single-twist estimate over the
$O(E\sigma x^\epsilon)$ pairs before dividing by $\sigma$.
Since $J\ll HS/(gdE)$, the resulting bound is
\[
 x^{\epsilon+o(1)}E\sqrt J
 \ll x^{\epsilon+o(1)}\frac{\sqrt E\,S}{\sqrt{gd\sigma}}
        \sqrt{\frac{H\sigma}{S}}.
\]
Here $H\sigma=u_1\ll S$. There are $x^{o(1)}$ divisors $c$ of
$c_*$, and $\epsilon>0$ is arbitrary. This proves \eqref{eq:conductor-sum}.
\end{proof}

\emph{Completion of the estimate.}
Apply H\"older with exponents $2p/(p-1),2p,4,4$ to
\eqref{eq:fixed-multiplier}, the weighted polynomial over $m$, the
Poisson polynomial of length $P$, and the sum in Proposition~\ref{prop:aggregate}
in the same primitive measure. Each oldvector contributes
a product of two raw dilate coefficients and hence the
factor $|R_u(1)|^2$ in this measure. The number of choices
of oldvectors, conductors and dilates at fixed $z$ per
primitive representation introduces subpowers. The dilate on
the Poisson side is absorbed as in \eqref{eq:complementary-dyads},
and on the difference side
\[
 \sqrt{d_0}\,g_0^{7/64}\frac{\sqrt{EL}}{\sqrt{gd}}
      =g_0^{7/64-1/2}\sqrt{F/r_0}\le\sqrt F .
\]
\begin{lemma}[Summation over the common divisor]\label{lem:gcdsum}
Assume $E\ll F$, $FH\ll S$, $H\ll S$ and
$\sigma\asymp S/(gH)$, with $g=(s_1,s_2)$ and $s_i\asymp S$.
Then
\[
 \sum_{s_1,s_2\asymp S}
 \left(\sigma^{-1/2}+\frac{\sqrt{H/S}+\sqrt{Eg/S}}{\sigma}\right)
 \ll x^{o(1)}S^2\sqrt{H/S}.
\]
\end{lemma}

\begin{proof}
At fixed $g$ there are $O((S/g)^2)$ pairs. After division
by $S^2$, the first sum is $\ll\sqrt{H/S}\sum_g g^{-3/2}$.
The other two contribute
\[
 \frac HS\sum_{g\le2S}\frac1g
     \left(\sqrt{H/S}+\sqrt{Fg/S}\right)
       \ll x^{o(1)}\sqrt{H/S}
\]
since $\sum_{g\le2S}g^{-1/2}\ll\sqrt S$ and
$(H/S)\sqrt F\ll\sqrt{H/S}$ by $FH\ll S$.
\end{proof}

Put
\[
 \Delta_p=(f_0-c_p)_++\vartheta(\xi-\lambda_0).
\]
By Lemma~\ref{lem:gcdsum}, with the single-zero corrections estimated
separately, the completed sum satisfies
\begin{equation}
 |\mathcal S_{\rm comp}|
 \ll x^{1/4-s+(s-9/64)/p+\Delta_p/2+o(1)}
   (S/P)^{\vartheta/2}\sqrt{PF}\,S^3\sqrt{H/S}.
 \label{eq:completed-sum}
\end{equation}
Dividing the square by the comparison scale gives
\[
 \frac{|\mathcal S_{\rm comp}|^2}{(S/P)^\vartheta PZ(HS)^2F}
 \ll x^{1/2-2s+2(s-9/64)/p+\Delta_p+o(1)}S/H .
\]
As $S/H=x^{d_*+f_0+o(1)}$, substitution into
\eqref{eq:comparison-scale} gives the exponent $B_p(s)+\Delta_p$.
For $p=7$ in \eqref{eq:moment-range}, \eqref{eq:seventh-power-margin} implies
$\Delta_7=0$, so
\begin{equation}
 B_7(s)=2s-\tfrac12+\tfrac{2}{7}(s-9/64)
                         \le -.00075 . \label{eq:seventh-moment-test}
\end{equation}
The stated numerical margins in \eqref{eq:seventh-power-margin} and
\eqref{eq:seventh-moment-test} use the nominal endpoint $.236$. Allowing
$s\le .236+10^{-6}$ gives upper bounds $-.00028$ and
$-.00074$ respectively, since the slopes are $19$ and $16/7$.
Shrink the other allowances inside the placement and diagonal
gaps separately.

In general the short and completed estimates supply,
on the dyads for which $A_0-\xi\ge-\rho$, the two exponents
\begin{equation}
 A_0-\xi,\qquad
 B_p(s)+(f_0-c_p)_++\vartheta(\xi-(c_p-f_0)_+)_+ .
 \label{eq:moment-exponents}
\end{equation}
The latter bounds the completed sum in the squared
normalization, with the single-zero corrections still
estimated separately. As $\vartheta\le1$ and $\xi\ge0$,
$\Delta_p\le(f_0+\xi-c_p)_+$. Furthermore
\[
 A_0=2T+2s-1.640625-2v-f_0,\qquad
 f_0+\xi\le 2T+2s-1.640625+2\eta+\rho .
\]
Thus
\[
 \begin{aligned}
 B_p(s)+\Delta_p
 &\le \max\{B_p(s),\,G_p(s,T)+2\eta+\rho\}\\
 &\le \max\{B_p(\sigma_0),\,G_p(\sigma_0,T)+2\eta+\rho\}<0 .
 \end{aligned}
\]
Here the last inequality uses the nominal exponents.

\Needspace{7\baselineskip}
\begin{lemma}[Stability of the moment estimate]\label{lem:momentstability}
Fix $7\le p\le40$ as in Proposition~\ref{prop:moment}. Put
\[
 M_p(h)=\max\{B_p(s),G_p(s,T)+2h+\rho\}.
\]
If each of $s,T,n,r$ changes by at most $\epsilon$, then
\[
 |\Delta M_p(\eta)|\le6\epsilon,\qquad
 |\Delta M_p(-v)|\le 8\epsilon+2|\Delta n|,
 \qquad v=T-s-n-r,
\]
where $\eta,\rho$ are fixed and $\Delta$ denotes the change in value.
\end{lemma}
\begin{proof}
Taking the maximum is $1$-Lipschitz for the supremum norm. We have
\[
 B_p'=2+2/p\le16/7,\qquad
 |\Delta G_p|\le4|\Delta s|+2|\Delta T|.
\]
For the second estimate use
\[
 G_p(s,T)-2v=6s+2n+2r-137/64-9/(32p).\qedhere
\]
\end{proof}

Apply Lemma~\ref{lem:momentstability} with $h=\eta$ if $v\ge-\eta$
on the actual support. Otherwise retain $h=-v$ in the first maximum
above and use $-v\le\eta$ at the nominal exponents only.
Choose $2\eta+\rho<-G_p(\sigma_0,T)$ and then $\epsilon$ so that
\[
 10\epsilon<\min\{-B_p(\sigma_0),-G_p(\sigma_0,T)-2\eta-\rho\}.
\]
Decrease $\epsilon$ further to preserve the placement and diagonal
inequalities. Since $p\in\{7,\ldots,40\}$, the number of iterations
and the powers of the height allowance are uniformly bounded.
The nominal choice of $p$ therefore suffices even across a boundary
between two moment ranges.

Combined with \eqref{eq:complementary-dyads} on the complementary dyads and
the separate single-zero estimate, this saves a power
in $\mathcal E$ in both signs and for the entire spectrum.
Taking the roots in \eqref{eq:dispersion-square} and the first Cauchy
inequality still leaves a power saving on this part.
Together with the arbitrary logarithmic savings on the
principal terms this proves the required medium estimate
in both ranges.

\section{A signed Hecke estimate for all selected squarefree products}\label{sec:signedhecke}

\sectionopening{In this section, we give a second estimate for the nonzero
frequencies in Section~\ref{sec:dispersion}. We retain the signs in the Hecke
product and allow the selected squarefree divisors to have a common factor.}

Zhu~\cite[Corollary~3.6, p.~7]{Zhu2} includes the term
\[
 B(t)=\min(3/4-3t/4,9/4-6t)
\]
in the announced maximum $\max\{9/17,E(t),B(t)\}$ for a prescribed prime
of exponent $1023/4000\le t<589/2000$,
citing a signed Hecke product at the exact level.
The proof is deferred there. We give an argument in the
present setting for a selected product of \emph{any}
number of distinct marked primes. In particular we treat
all proper primitive conductors, including the case where
the two copies of the selected group share prime factors.

\begin{proposition}[Signed Hecke estimate]\label{prop:signed}
In the notation of \eqref{eq:dispersion-lengths}--\eqref{eq:spectral-norms} put
\[
 \begin{aligned}
 E&=n+q+2r+5s-2,\qquad a_s=(1/2-2s)_+,\\
 h_*&=2n+2r+2s-1 .
 \end{aligned}
\]
In addition to the strict tests of \eqref{eq:dispersion-lengths}, suppose
\begin{equation}
                   E+a_s+\max(h_*,.020)<0 .\label{eq:signed-hecke-test}
\end{equation}
With fixed margins, these hypotheses suffice for the intermediate
convolution estimate without the last two inequalities of \eqref{eq:prime-placement}.

\end{proposition}

By Lemma~\ref{lem:diagonal} the two exponents are
\[
 2n+2r+s-1<0,\qquad E+2n+2r-1<E-s<0.
\]

We prove the estimate for the remaining frequencies in detail.

\emph{Collisions with a prescribed dilate.}
\begin{lemma}[A prescribed divisor of the difference]\label{lem:collision}
Keep $h_1h_2\ne0$ throughout and write
$g=(s_1,s_2)$, $s_i=gu_i$, $z=s_1s_2$ as for \eqref{eq:coefficient-square-sum}.
The three integers $g,u_1,u_2$ are pairwise coprime.
Let $\beta_{\bf s}(y)$ be the contribution of this ordered
pair to $\beta(y,z)$ on $|y|\asymp Y$.
For every $d\mid z$ we claim
\begin{equation}
 d\sum_{d\mid y}|\beta_{\bf s}(y)|^2
                  \ll x^{o(1)} g^2 H^2 F .\label{eq:overlapping-divisors}
\end{equation}
The weights need only the same absolute bounds as in \eqref{eq:coefficient-square-sum}.
\end{lemma}

\begin{proof}
For fixed $y$ there are $O(\tau(|y|))$ choices of $f$. For fixed
$f$ the solutions of $y=fg(h_1u_1-h_2u_2)$ are of the form
\[
 (h_1,h_2)=(h_1^*,h_2^*)+j(u_2,u_1),\qquad |j|\ll Hg/S.
\]
It remains to count triples $f,h_1,h_2$ with $d\mid y$,
allowing multiplicity $O(1+Hg/S)$.

Set $d'=d/(d,g)$ and $c=(d',f)$.
Then $d'/c=d_g d_1 d_2$, uniquely with
$d_g\mid g$, $d_i\mid u_i$, since $d\mid g^2u_1u_2$.
The requirements include
\[
  d_2\mid h_1,\qquad d_1\mid h_2,\qquad
  h_2u_2\equiv h_1u_1\pmod {d_g}.
\]
There are $O(H/d_2)$ choices of the nonzero $h_1$.
For $h_2$ the bound is
$O(H/(d_1d_g)+1)$ by coprimality.
In the nonempty case $d_1\ll\min(H,S/g)$.
At each $c\mid d'$ there are $O(F/c)$ choices of $f$.
Thus up to divisor powers the left side of \eqref{eq:overlapping-divisors}
is bounded by
\[
 (1+Hg/S)\,d\frac F c\frac H{d_2}
     \left(\frac H{d_1d_g}+1\right)
 \ll (1+Hg/S)g H^2 F\big(1+\min(g,S/H)\big)
 \ll g^2 H^2 F .
\]
The last inequality uses $H\ll S$. This proves \eqref{eq:overlapping-divisors}.
The simultaneous treatment of the congruence modulo
$d_g$ and the multiplicity $1+Hg/S$ allows the later
sum over $g$.
\end{proof}

\emph{Signed product on a primitive component.}
Fix a conductor $l\mid z$ and a raw dilate $d\mid z/l$
on the difference side after Fricke, using \eqref{eq:oldform-basis}.
Write $A=|a|$. Its positive index is $A|y|$, so
$d\mid y$ since $(A,z)=1$. The spectral coefficient
apart from $R_u(1)$ is
$\sqrt d\,\lambda_u(A|y|/d)$. Use the inverse relation
after \eqref{eq:hecke-factor-norm}, writing it as
\[
       \sqrt d\sum_{e\mid (A,|y|/d)}
                  \mu(e)\lambda_u(A/e)\lambda_u(|y|/(de)).
\]
All $e$ are coprime to $l$. Thus, apart from the subpower
oldvector coefficients, the difference side divided by
$R_u(1)$ is
\[
 \sqrt d\sum_{e\mid A}\mu(e)\lambda_u(A/e)
    \sum_{de\mid y}\beta_{\bf s}(y)\lambda_u(|y|/(de)).
\]
Here, as in \eqref{eq:spectral-norms}, the coefficients are fixed after
separation of smooth variables. Normalize the Poisson
side by the same factor and take the measure
$|R_u(1)|^2/\cosh(\pi t_u)$ for the primitive components
embedded at level $z$. First take the triangle inequality
over $e\mid A$. For each such $e$ apply H\"older
$2,4,4$ to the fixed multiplier, the Poisson polynomial,
and this unshifted sum. The first contributes
$x^{a_s/2+o(1)}$ by \eqref{eq:hecke-factor-norm} at indices $A/e,1$,
since $A/e\le x^{1+o(1)}$ and $z\asymp S^2$. The second contributes
$x^{o(1)}\sqrt P$ by \eqref{eq:bounded-fourth-moment}, including its own
oldform factor. The signs of the spectral indices are
absorbed by reflection as before.

For a fixed sign of $y$ the map $y\mapsto |y|/(de)$
is injective. Hence by Lemmas~\ref{lem:hecke} and~\ref{lem:collision} the fourth
norm on the difference side is
\[
 \begin{aligned}
 &\ll x^{o(1)}\sqrt d
    \left(1+\frac{Y^2}{d^2e^2 z}\right)^{1/4}
    \left(\sum_{de\mid y}|\beta_{\bf s}(y)|^2\right)^{1/2}\\
 &\ll x^{o(1)}g H\sqrt F\,(1+Y/S)^{1/2}.
 \end{aligned}
\]
There are at most $O((S/g)^2)$ ordered pairs at given
$g$. The common $g$ factor is summable at subpower loss
after division by $S^2$, and all conductor, basis and
dilate choices per pair contribute subpowers. This estimate
works for both real and exceptional parameters since
\eqref{eq:fourth-spectral-moment} includes the latter. The squared exceptional
transform contributes $x^{\vartheta\xi+o(1)}(S/P)^\vartheta$.
Summing the bounds over ordered pairs and applying
\eqref{eq:comparison-scale} therefore gives
\[
 \mathcal E\ll x^{E+a_s+(h_*-\xi)_+
                              +\vartheta\xi+o(1)} ,
\]
since $Y/S\ll F_*H x^{-\xi}=x^{h_*-\xi+o(1)}$
up to constants. Use $\xi=0$ for regular parameters.
The holomorphic and continuous terms save a power
by the divisor estimates as at \eqref{eq:complementary-dyads}.

The short estimate for these dyads uses the coefficient conditions and
\eqref{eq:dispersion-lengths} up through the display \eqref{eq:complementary-dyads}.
Since $\max(7/64,23/64-s)=7/64+a_s/2$, the exponent
in \eqref{eq:complementary-dyads} for exceptional dyads is at most
$E+a_s+7/64-a_s/2-\xi$. For $\xi\le h_*$ the new bound
contributes at most $E+a_s+h_*$ in the exponent. Otherwise
\[
 \min\{\vartheta\xi,7/64-a_s/2-\xi\}
 \le \frac7{39}(7/64-a_s/2)_+
 \le \frac{49}{2496}<.020 ,
\]
by intersecting the two affine functions on $\xi\ge0$
when the second intercept is nonnegative. Regular parameters
contribute at most $E+a_s+(h_*)_+$. Thus in \eqref{eq:signed-hecke-test} one
can even replace $.020$ by $\frac7{39}(7/64-a_s/2)_+$.
We retain the simpler sufficient condition in the placements.

\emph{Placement for the selected product.}
Proposition~\ref{prop:signed} permits the following further choice of the total
level of the signed terms, imposing the same complement
squares on unselected marks.
\begin{equation}
 \frac14<s<.291666,\qquad
 \frac12<T<\min\{(3-3s)/4,\ 9/4-6s\}.\label{eq:selected-product-range}
\end{equation}
Write $D=T-s$. As before use the exponent $b$ for
the actual second group, replacing $s$ by $b$ in
\eqref{eq:signed-hecke-test}. Its left side is increasing in all three
modulus exponents, even through $b=1/4$.
Every placement below has $q<n$, $n+T<1$ and
$2n+2r+b<1$ with fixed margin, and tolerates small
support errors. We compute the last test at nominal
upper bounds, suppressing arbitrarily small errors from
$\eta$ in those computations.

For $n-\eta\le D$ use the two groups in \eqref{eq:factor-placement}
and the selected mass in the middle. The last
diagonal expression is at most $2T-s+2\eta<1$.
At nominal upper bounds $q=n,b=s,r=D-n$ the two
expressions in \eqref{eq:signed-hecke-test} are bounded by
\[
       4T+3s-3,\qquad 2T+3s-1.980 .
\]
Both are strictly negative since $4T+3s<3$ and
$1.5s<.438$.

For $n-\eta\ge\max(s,D)$ and $n\le 1-T-\epsilon$
put the selected group into the first group, then distribute
the unselected factors between the groups subject to the remaining bounds
$n-\eta-s,T-n+\eta$ of groups one and two, with
$r=0$. The second group now contains only rough unselected
variables, internally squarefree as required for \eqref{eq:overlapping-divisors}.
The small-prime polynomial stays in the first group.
The diagonal is bounded by $n+T+\eta$.
At $q=n$, $b=T-n$, the two left sides in \eqref{eq:signed-hecke-test}
reduce to
\[
      7T-3n-3+a_b,\qquad 5T-3n-1.980+a_b.
\]
They decrease with $n$. When $b\ge1/4$ take
$n\ge D$ and use the two preceding bounds. When
$b\le1/4$ take $n\ge T-1/4$, obtaining
$4T-2.25<0$ and $2T-1.230<0$. This covers
the medium range through $1/3+\epsilon_0$ if $D\ge s$,
since $T<.5625$.

If $D<s$ use the two separated ranges through $w_0$
and from $v_0$ to $e_0$ of \eqref{eq:singleton-length}, now with
\[
 w_*=\min(s,1-T/3-2s)>1/4,\qquad
 w_0=w_*-\epsilon,\quad v_0=s+\epsilon,\quad
 e_0=1-T-\epsilon .
\]
Here $v_0<.292$ for sufficiently small $\epsilon$.
In the first range only $n-\eta>D$ remains.
Use $q\le D,b=s,r=0$. The diagonal is at most
$3s<1$. The two tests become
\[
 3n+T+6s-3<0,\qquad n+T+4s-1.980<0 .
\]
The first follows from $n\le w_0$ and the second
from $n\le1-T/3-2s$, $T<.5625$, $s<.292$.
In the second range the preceding first-group placement
applies.

When $D<s$ and no medium variable occurs, each remaining
variable has exponent in the excluded interval or above $e_0$. Four
intermediate variables exceed total exponent one and three or
fewer fall short. Since $T<\min(2s,(3-3s)/4)\le6/11$,
one has $e_0>.45$ for small enough $\epsilon$.
As in the proof after \eqref{eq:singleton-length}, the only extra case
is two intermediate variables and one long variable. The final
exponent of \eqref{eq:fourth-moment-bound} is now bounded by
\[
 \frac14+\frac54 T+\frac14s<1
\]
up to arbitrarily small errors. Indeed for $s\le3/11$
insert $T<2s$, and for $s\ge3/11$ insert
$T<(3-3s)/4$. The limiting values agree at $s=3/11$.
In fact if $T\le(3-3s)/4-\gamma$ throughout,
the maximum with $T\le2s$ occurs at $s=(3-4\gamma)/11$
and is $1-\gamma$. Thus the strict gap in \eqref{eq:selected-product-range}
makes the saving uniform even near this point. All other long cases and
finite coefficient arguments are unchanged. This
proves the additional option \eqref{eq:selected-product-range} for the integrated
marked terms, including all Buchstab terms.

\subsection{A uniform test below one quarter}
\label{sec:uniform-moment-choice}

\sectionopening{In this subsection, we choose the moment in
Section~\ref{sec:PowerArgument} uniformly for each of the intervals of
exponents needed in Section~\ref{sec:capdirect}.}

\begin{proposition}[Placement for the signed sieve]\label{prop:signedplacement}
Let $s$ be the sum of the exponents of the selected distinct rough primes
in a term of the signed sieve and assume all exposed
complement squares in \eqref{eq:square-conditions}. Take
\begin{equation}
 .236\le s<.247330,\qquad 2s<T\le.61795,\quad 2T<1+s .
 \label{eq:extended-moment-range}
\end{equation}
In addition, suppose some integer $7\le p\le40$ satisfies
\begin{equation}
 2(p+1)s< p/2+9/32,\qquad
 2T+4s<137/64+9/(32p).
 \label{eq:extended-moment-tests}
\end{equation}
With fixed margins in $2s<T$, $2T<1+s$ and
\eqref{eq:extended-moment-tests}, the signed estimates for \eqref{eq:moment-range}
extend to \eqref{eq:extended-moment-range}. The endpoint $.247330$
is a bound on the nominal mass. No uniform lower bound on
$.247330-s$ is required.

\end{proposition}

\begin{proof}
We verify this by the medium convolution proof. In
particular we do not assume that $T-s>1/3$.

Put $D=T-s$. For a medium variable $\kappa\le n\le1/3+\epsilon_0$
and $n-\eta\le D$, use \eqref{eq:factor-placement}, placing the selected
auxiliary exponents in group two. The unselected auxiliary exponents, including any
retained residual variables, fit groups with upper bounds
$n-\eta,D-n+\eta$ by the complement squares. If $D<n-\eta$,
put the entire selected group in group one. The remaining
auxiliary exponents fit groups with upper bounds $n-\eta-s,T-n+\eta$ for
groups one and two. Both upper bounds are nonnegative since
$D>s$ and $T>2s>1/3+\epsilon_0$. Group three is empty.

The second group still has the prescribed prime support
and squarefreeness. In both cases, at the nominal exponents,
writing $b$ for the actual second mass and $q,r$ for the
first and third masses, we have
\[
 b\le s,\qquad q\le n-\eta,\qquad v=T-b-n-r\ge-\eta .
\]
Indeed in the second case $b\le T-n+\eta<s$ and $r=0$.
Each remaining prime belongs to exactly one group, so the
same separate coefficient construction applies. The
small-prime polynomial remains in group one.

The tests in \eqref{eq:product-lengths}--\eqref{eq:first-frequency} hold as before,
since $n+T<1$ with fixed margin. In the first case the
diagonal inequality follows from $2T-s+2\eta<1$.
In the second case $2n+2r+b\le2/3+2\epsilon_0+.247330<1$.
The second Poisson zero bound follows from
$4T+b-3+4\eta<0$ in either case.
For the second placement with $b\le.24$ the short estimate
\eqref{eq:complementary-dyads} alone works, since its larger exponent is
at most $2n+4b-1.640625<-.013$ for small $\epsilon_0$.

Otherwise $.236\le b\le s$. Apply \eqref{eq:PowerCriterion}
with actual middle mass $b$. The numerical inequalities
\eqref{eq:extended-moment-tests} hold at $b$ by monotonicity, and
$v\ge-\eta$ above gives the required placement margin.
This verifies the nonzero estimate.
All remaining variables through $1/3+\epsilon_0$ are covered.
The absence of a medium variable therefore leads to exactly
the same one or two long smooth factors as for
\eqref{eq:moment-range}. The actual support margin and the
auxiliary exponent mesh can be chosen after these fixed margins
in the original order. In particular, at a new level
no full-square test on the exposed marks was needed.
\end{proof}

\begin{lemma}[An explicit choice of the moment]\label{lem:momentchoice}
For $p=7,\ldots,40$ define integers
\[
 \mathcal B_p=249998-\left\lceil\frac{109375}{p+1}\right\rceil,\qquad
 C_p=1070310+\left\lfloor\frac{140625}{p}\right\rfloor .
\]
Thus $\mathcal B_{40}=247330$. For $.236\le s<\mathcal B_{40}/10^6$ choose
the least such $p$ with $10^6 s<\mathcal B_p$ and set
\begin{equation}
            T=\min\{.61795,10^{-6}C_p-2s\}-10^{-6}.
 \label{eq:moment-level}
\end{equation}
Then \eqref{eq:extended-moment-range} holds, and the exponents of
Proposition~\ref{prop:moment} satisfy
\[
 B_p(s)<-4\cdot10^{-6},\qquad G_p(s,T)\le-7\cdot10^{-6}.
\]
\end{lemma}
\begin{proof}
The two integer roundings give
\[
 \begin{aligned}
 s&<10^{-6}\mathcal B_p
   \le \frac14-\frac{7}{64(p+1)}-2\cdot10^{-6},\\
 T+2s&\le10^{-6}(C_p-1)
   \le\frac{137}{128}+\frac9{64p}-3.5\cdot10^{-6}.
 \end{aligned}
\]
Subtract the two unperturbed endpoints and multiply by
$2+2/p$ and $2$, respectively. Also $C_p\ge C_{40}=1073825$,
so $T\ge.579164$, $T-2s>.084$ and $1+s-2T\ge.000102$.
These bounds are uniform in $s$.
\end{proof}
The choice in Lemma~\ref{lem:momentchoice}, justified by Proposition~\ref{prop:signedplacement}, is used in addition to \eqref{eq:ordinary-level}.
Below $.236$ keep the earlier option from $.212$ onward,
so apart from transition walls both can be evaluated by
including $(1+s)/2$ in the minimum of
\eqref{eq:moment-level}. The last two arguments of
the minimum are nonincreasing in $s$ because $p$ is
nondecreasing and $C_p$ nonincreasing.

The box lower estimate therefore uses the left endpoint
for $(1+s)/2$ and the right endpoint for both others,
inside the open interval. For the ceiling reverse the
endpoints, allowing intersections with the closed interval.
\begin{lemma}[Least admissible moment]\label{lem:leastp}
For an integer $q_0<\mathcal B_{40}$ the least $p\in[7,40]\cap\mathbb Z$
with $q_0<\mathcal B_p$ is
\[
 p=\max\left(7,\left\lfloor
                 \frac{109374}{249997-q_0}
                \right\rfloor\right).
\]
\end{lemma}
\begin{proof}
Put $D=249997-q_0>0$. Then
\[
 q_0<\mathcal B_p\iff
 \left\lceil\frac{109375}{p+1}\right\rceil\le D
 \iff (p+1)D\ge109375 .
\]
Thus $p\ge\lceil109375/D\rceil-1=\lfloor109374/D\rfloor$.
\end{proof}
In Lemma~\ref{lem:leastp} take $q_0=\lfloor10^6s_{\rm right}\rfloor$
for the lower estimate and $q_0=\lceil10^6s_{\rm left}\rceil-1$
for the upper estimate. In the latter case the least admissible
$p$ bounds all possible levels from above.

\paperpart{The signed lower bound}\label{part:lower}

\section{The ordinary terms in the signed lower bound}
\label{sec:ordinary-sieve}

\sectionopening{In this section, we determine the signed lower bounds for the
ordinary terms of Section~\ref{sec:weight}. We first vary the sieve level and
then bound each resulting integral by rational numbers.}

For each of
\[
 \alpha=.055,\ .060,\ .064,\ .070,\ \beta,\qquad \beta=100/1149,
\]
use a common smooth interior weight on $p/N$ of integral
$\delta+O(L^{-A-5})$. We normalize by $\delta H_N$.
Throughout this section a term of rank $j$ counts all sets
of $j$ distinct marked prime divisors of $N-p$ in its
specified bands, on the squarefree support
$P^-(N-p)>N^\alpha$. Its sign is $(-1)^j$.
Repeated rough factors affect $O(N^{1-\alpha})$ integers.
All multiplicities are bounded since there are at most
$18$ rough factors. Smoothing the ends of the interval changes
a bounded signed sum by $O(NL^{-A-5}+1)=o(\delta H_N)$.

Take all estimates for the same smooth weight.
\begin{proposition}[Linear combination of the signed bounds]\label{prop:linear}
Let $10^{-15}C_{\alpha,t}$ be the signed lower bound for term
$(\alpha,t)$, including $t=\varnothing$. For fixed
$x_{\alpha,t}\ge0$ let $W$ be the corresponding linear combination.
In Appendix~\ref{app:amplitudes} the amplitudes have denominator
$10^9$ and omitted amplitudes are zero. Then
\begin{equation}
 \frac{\sum_p W(N-p)w(p/N)}{\delta H_N}
 \ge S-o_A(1),\qquad
 S=10^{-15}\sum_{\alpha,t}x_{\alpha,t} C_{\alpha,t}.
 \label{eq:signed-lower-bound}
\end{equation}
\end{proposition}
\begin{proof}
For the trimmed weight of Section~\ref{sec:weight},
$\log p=L+O_A(\log L)$ on its support. By partial summation
and the prime number theorem~\cite[Theorem~10.11 with modulus one]{Ked},
\[
 M_w:=\sum_p w(p/N)
 =N\int\frac{w(t)}{\log(Nt)}\,dt+O_A(NL^{-A-3})
 =\frac{\delta N}{L}(1+o_A(1)).
\]
Fix $\epsilon>0$ and a signed term with lower coefficient
$c=10^{-15}C_{\alpha,t}$. Proposition~\ref{prop:prime},
\eqref{eq:marked-density} and the changes of level give
\[
 \frac L{C_N}\sum_m\frac{\rho(m)}{\varphi(m)}
 \ge c-\epsilon+o(1).
\]
Multiplying by $LM_w/(\delta N)=1+o_A(1)\ge0$ preserves the
inequality for either sign of $c$. The normalized discrepancy
is $O(L^{A+2-E})=o(1)$ for $E>A+3$. Sum with coefficients
$x_{\alpha,t}$ and let $N\to\infty$ before $\epsilon\downarrow0$.

\end{proof}

Here one may use the larger of two proved lower coefficients
on the same whole signed term. This allows the separate
order-nine calculation on certain singletons and pairs.
We will specify exactly how the ordinary coefficients are formed.

\emph{Choice of total level.}
The unmarked terms use total exponent $.570$. For all nonempty lists
use the classical level $.499999$. Alternatively select
any nonempty subset of the marks, of total exponent $s$.
Take
\begin{equation}
 T=-10^{-6}+
 \min\{(1+s)/2,\ 105/128-s,\ 121/128-3s/2,\ 105/64-4s\}.\label{eq:ordinary-level}
\end{equation}
For $.212<s<.236$ one may also take
$T=\min\{(1+s)/2,.61795\}-10^{-6}$.
Below $.606$ this extra level is already covered by
\eqref{eq:ordinary-level}. Discard levels below the classical bound.
For $.236\le s<.247330$ include \eqref{eq:moment-level}.
For $.25<s<.291666$ include the minimum in
\eqref{eq:selected-product-range} less $10^{-6}$.
The classical bound uses Bombieri--Vinogradov~\cite[Theorem~17.1]{Ked} independently of any selection.
The small transition where the proposed level lies
between $.499999$ and $1/2$ is covered by the classical
estimate by a limiting argument.

For unselected marks in decreasing order impose
\[
           s+\sum_{i<j,\ i\ {\rm unselected}}t_i+2t_j<T
                \qquad(j\ {\rm unselected}).
\]
Use the largest available level, denoted by $T({\bf t})$,
taking a fixed order on exact ties. The inequalities and
optimizations have finitely many piecewise linear boundaries.
One may first work away from their walls, approximating the
level from inside on a fixed sufficiently fine subdivision.
Losses tend to zero by refining the subdivision after the
asymptotic limit. On initial wall neighborhoods use the
level given by Bombieri--Vinogradov. At a later boundary between levels keep the previous
level, as in the realization of \eqref{eq:iterated-density}. These changes
affect the directed density by a quantity tending to zero
with the widths of the neighborhoods.

The level $1/2$ itself is interpreted from below.

\subsection{Changes of level in the Buchstab identity}\label{sub:buchstab}

\sectionopening{In this subsection, we use \eqref{eq:iterated-density} of
Section~\ref{sec:prime} to change the level after one, two or three further
prime factors have been specified.}

For the ordinary terms in use, the sum of the right endpoints
of the initial marks is below $.499879$.
Thus even at the classical bound the residual exponent exceeds
$.000120$. Every ordinary singleton has right endpoint
at most $.2945$, so its residual exceeds $2\alpha$.

The ordinary terms of ranks five and six need just the
initial estimates below. No rank-seven term has nonzero
amplitude in Appendix~\ref{app:amplitudes}.

Write $B_+=F/(2e^\gamma)$ and $B_-=f/(2e^\gamma)$, with
$B_+(s)=1/s$ for $0<s\le3$ and $B_-(s)=0$ for $s\le2$.
Following \eqref{eq:marked-density}, let
\[
 V_\pm(R,z)=\frac4z B_\pm(R/z).
\]
For the initial marks $\mathbf t=(t_1,\ldots,t_j)$ in
descending order, put $T_0=T(\mathbf t)$ and
$R_0=T_0-\sum_i t_i$. The signed baseline is $V_-(R_0,\alpha)$
on even ranks and $-V_+(R_0,\alpha)$ on odd ranks.
Integrate over the ordered bands with measure
$\prod_i dt_i/t_i$. On the empty list take $T_0=.57$.
This is the initial choice justified by the shortest initial segment of
mass at least $.1401$. If $R_0\le2\alpha$ on a positive term,
use zero and stop. On a negative term we may reduce the
cutoff to $z=\min(\alpha,R_0/2)$, enlarging the count.

The baseline stays unchanged by the initial formula for $B_+$.
This new cutoff exceeds $.000060$. In the actual construction
one can use a lower approximation constant on each fixed box
and refine the boxes in the limiting comparison. The densities
are bounded on this range and only walls of measure zero are
affected in the limit. The roughness restriction on the
original count is unchanged. For a negative term the reduced
cutoff applies throughout its Buchstab expansion. Include the
first correction only below that cutoff. We only use corrections with
every newly exposed share above $.011$, keeping inherited
choices elsewhere.

\begin{lemma}[Successive changes of level]\label{lem:changes}
For each list append smaller shares $v,u,x$ in that order as
needed, with $0<x<u<v<\alpha$. Put $y_1=v,y_2=u,y_3=x$ and
\[
 \begin{aligned}
 T_i&=\max\{T_{i-1},T(\mathbf t,y_1,\ldots,y_i)\},&
 d_i&=T_i-T_{i-1},\\
 R_i&=R_{i-1}+d_i-y_i,&
 G_\pm(R,d,y)&=\left|V_\pm(R+d-y,y)-V_\pm(R-y,y)\right|.
 \end{aligned}
\]
Relative to the initial mark measure, the correction at depth
$i$ is
\[
 \begin{cases}
 G_+(R_{i-1},d_i,y_i),&\text{upper estimate},\\
 G_-(R_{i-1},d_i,y_i),&\text{lower estimate}
 \end{cases}
 \quad\text{integrated against }\prod_{k=1}^i\frac{dy_k}{y_k}.
\]

\end{lemma}
\begin{proof}
For the lower estimate assume $R\ge2z$ and for the upper
estimate assume $R>z$. The delay equations give
\[
 V_\pm(R,z)=V_\pm(R,y)-\int_y^z V_\mp(R-t,t)\,\frac{dt}{t}
 \qquad (0<y\le z).
\]
By \eqref{eq:iterated-density}, changing the exponent at the next step only in
the subtraction yields the stated correction in the signed lower
coefficient. The upper bound decreases in the positive term,
and the lower bound increases in the negative term.
Repeating the argument at the new level gives nonnegative
corrections even if an earlier increment vanishes.
No subtraction of two one-sided estimates for the same term
is involved.
\end{proof}

\emph{The first two changes of level.}
We apply Lemma~\ref{lem:changes} with $i=1,2$.
On positive pairs use $G_+(R_0,d_1,v)$ and then
\begin{equation}
 G_-(R_1,d_2,u),\qquad 0<u<v<\alpha,\quad R_0>2\alpha .
 \label{eq:negative-correction}
\end{equation}
Indeed $2v<R_0$ and $R_1>v$. If the inherited lower term
is positive then $3u<R_1$, so its appended mark passes
the square test. If it vanishes there is no inherited
distribution requirement at that term. A positive
replacement at a higher level uses its own placement.

On negative singletons and triples use $G_-(R_0,d_1,v)$
with $2v<R_0$ as required by the shortened cutoff.
On a singleton take the second correction
\begin{equation}
 G_+(R_1,d_2,u),\qquad 0<u<v<\alpha,\quad R_0>3v .
 \label{eq:positive-correction}
\end{equation}
Now $R_1>2v$ and $2u<R_1$, verifying the inherited squares.

\emph{Fifth marked factors.}
On positive quadruples and negative triples respectively
the additional integrals are
\begin{equation}\label{eq:fifth-factor-integrals}
\begin{aligned}
 &\int_{\substack{.015<v<\alpha\\R_0>2\alpha}}
     G_+(R_0,d_1,v)\,\frac{dv}{v},\\
 &\iint_{\substack{.015<v<\alpha,\ .012<u<v\\2v<R_0,\ 2v<R_1}}
     G_+(R_1,d_2,u)\,\frac{du}{u}\frac{dv}{v}.
\end{aligned}
\end{equation}
In the first case $2v<R_0$. In the second case the
first subtraction already used the improved lower term.
The condition $R_1>2v$ permits its expansion even when
$R_0-v\le2v$, and $2u<R_1$ proves the new inherited square.
For a positive pair one may use the third correction
\begin{equation}
 \iiint_{\substack{.011<x<u<v<\alpha\\
           R_0>2\alpha,\ R_1>2u,\ R_2>2u}}
 G_+(R_2,d_3,x)\,\frac{dx}{x}\frac{du}{u}\frac{dv}{v}.
 \label{eq:third-pair-correction}
\end{equation}
The lower term at $T_2$ may be expanded because $R_2>2u$.
The new share satisfies $2x<R_2$. Again all improved
levels must pass their own square tests. The marked
positions in these arguments serve only to estimate the
original signed terms. They do not enter the angular weight.

The integrations may be restricted to any of the smaller
domains used below. At the level of the pointwise choices
the preceding corrections are always available, even on boxes
missed by an earlier quadrature. Independent lower sums can
therefore be added when they bound successive corrections at
these same levels. A short fixed lower exponent for the
actual sieve can be taken below every included new share.
The initial and additional marks are disjoint by size.
All levels at which contributions are used meet the
placement conditions of \eqref{eq:prime-level}, \eqref{eq:moment-range},
\eqref{eq:selected-product-range}, \eqref{eq:moment-level} or the classical bound.
Repeated factors and endpoint strips have the bounds established
in the actual construction.

\subsection{Directed quadrature for the ordinary terms}\label{sub:ordinaryquad}

\sectionopening{In this subsection, we give lower bounds for the integrals of
Section~\ref{sub:buchstab}. The signs determine which endpoints of each
interval enter the calculation.}

Write $D=9192000000$ for the common exponent denominator.
\begin{lemma}[Curvature of the sieve functions]\label{lem:curvature}
The function $B_+$ is convex on $(0,\infty)$ and $B_-$ is concave
on $[2,\infty)$. On the respective intervals both $D_+=-B_+'$
and $D_-=B_-'$ are nonnegative and nonincreasing, with one-sided
derivatives at endpoints.
\end{lemma}
\begin{proof}
By monotonicity $D_\pm\ge0$. Away from the break points,
\[
    (s^2D_+(s))'=-s D_-(s-1)\quad(s>3),\qquad
    (s^2D_-(s))'=-s D_+(s-1)\quad(s>2).
\]
For $0<s\le3$ we have $s^2D_+(s)=1$. The delay equations
give matching one-sided values of $D_+$ at $3$. Thus $s^2D_+$
and $s^2D_-$ are nonnegative and nonincreasing on their respective
intervals. Dividing by $s^2$ gives the assertion.

\end{proof}

Write each mark box as $[l_i,h_i]$. Bound its optimum
level below by using the lower selected mass for increasing
constraints and upper selected mass for decreasing ones,
testing all complement squares at the upper endpoints.
For the extra option require the entire selected interval
inside the interval. Reverse the endpoints and permit any
interval intersection for an upper bound. A floor to the
grid $1/D$ before subtracting $10^{-6}$ is safe in the
lower calculation. Omit that buffer in the upper calculation,
which accounts for rounding down. The classical bound requires no square
test. Applying these rules at each depth gives bounds
$T^-,T^+$ at the preceding step and correspondingly on each term.

For example the first correction uses
\[
 R_{\rm lo}=T^--\sum h_i,\quad R_{\rm hi}=T^+-\sum l_i,\quad
 d_{\rm lo}=\big(T({\bf t},v)^--T^+\big)_+ .
\]
For the second correction one may use the original lower
level for its initial residual and the maximum of the two
upper levels for $T_1$. This permits different meshes for
each integral because all of them enclose the same
pointwise choice.

For the baseline, replace the total exponent by $T^-$.
Over the uniform box the average of the affine residual
is the midpoint of its two extremes. Use the chord bound
at those extremes, omitting a positive term if the lower
residual is at most $2\alpha$. The harmonic factor
$\prod 1/t_i$ and the lower density are coordinatewise
decreasing, whereas the upper density is increasing.
Thus the product of the two separate averages is valid
in the desired direction, by the one-variable monotone
covariance inequality successively in every coordinate.
Integrate $1/t$ by its midpoint lower or trapezoid upper.

For each correction replace the increase by its lower bound.
Then $G_+$ decreases in $R$ and increases in $v$.
Indeed its integral in the level increment $x\in[0,d]$
has integrand
$4D_+((R+x-v)/v)/v^2$. This has the asserted monotonicity
by Lemma~\ref{lem:curvature} and its proof, using the monotonicity of $D_+$ and $s^2D_+$.
For $G_-$ the analogous statement holds on $R\ge3v$.
For $R\le3v$ the old term vanishes and the new one
$4B_-((R+d-v)/v)/v$ increases with $R$ and decreases with $v$.
Thus on a rectangle the minimum is attained among the
corners. One may omit the corner $(R_{\rm lo},v_{\rm lo})$
because it is bounded below by a neighboring corner,
moving either to the right in $R$ or upward in $v$.
Use the midpoint lower rule for the positive harmonic
integrals. All neglected correction boxes contribute nonnegatively.

At the fifth marked position in \eqref{eq:fifth-factor-integrals} and
\eqref{eq:third-pair-correction} it is enough to try subsets containing the
new mark. For each subset of the four older marks let $l,h$
be the endpoint sums on this subset. For the remaining
old marks in descending order put
\[
 g=\max\bigg(\{0\}\cup
 \Big\{\sum_{\substack{i<j\\i\ {\rm unselected}}}t_i^+
      +2t_j^+: j\ {\rm unselected}\Big\}\bigg).
\]
For the new share in $[x^-,x^+]$, test a lower level
at selected interval $[l+x^-,h+x^+]$, requiring it to
exceed $h+g+x^+$. This checks every complement square.
Further exclusions only reduce this last correction. The upper
bounds on all preceding levels use all subsets.
Use the upper residual endpoint and the lower share
endpoint for each of these $G_+$ terms.

\emph{Meshes and rounding.}
For all five supports set the scale $M=10^{15}$, delay
step $1/n$ with $n=512000$, and use the following
endpoints $J$ of the delay tables.
\begin{equation}
\begin{array}{c|rrrrr}
 \alpha & .055 & .060 & .064 & .070 & \beta\\\hline
 J &11&10&10&9&8
\end{array}
\label{eq:rank-cutoffs}
\end{equation}
For $\alpha=.055,.060,.064$ use $J=11$ whenever the initial
list contains band $0$ or $1$. In all other cases use the
indicated value of $J$. For $sB_+(s)$ and $sB_-(s)$ start at values one
and zero through three and two respectively. Advance their
bounds one mesh step by integrating
$(sB_\pm(s))'=B_\mp(s-1)$. Use the smaller and larger
endpoint bounds respectively by monotonicity, rounding
the increment outward at scale $M$. Divide by $s$ with
the same direction of rounding to recover $B_\pm(s)$.
For intermediate arguments use the appropriate endpoint
by monotonicity. Beyond the table the lower bound on
$B_-(J)$ and upper bound on $B_+(J)$ enclose both
functions. Below one evaluate $B_+$ by the reciprocal.

Each entry of the next table is in millionths. The first
number in each tuple is the common initial width. The
others give the successive widths for $v,u,x$.
\[
\begin{array}{c|rrrr}
 j &\text{baseline}&\text{first}&\text{second}&\text{third}\\\hline
 1&1&(6,45)&(75,180,190)&-\\
 2&12&(65,80)&(300,440,500)&(600,600,600,600)\\
 3&60&(360,300)&(600,600,600)&-\\
 4&300&(550,500)&-&-\\
 5&700&-&-&-\\
 6&1000&-&-&-
\end{array}
\]
Begin each initial coordinate at its lower band endpoint
and shorten the last cell. Descend in $v$ from $\alpha$,
in $u$ from the left endpoint of the $v$ cell, and in $x$
from the left endpoint of the $u$ cell. For a first update
stop at right endpoints at least $.016$. For second
updates on ranks one and two take minimum right endpoints
$.021,.013$ in $v,u$ respectively. For the second update
on triples take $.016,.013$. For the third update on pairs
take $.016,.014,.012$. Require the residual tests on the
whole box. Dropping any positive correction is permissible.

For example on the second pair update, if
$3u^++v^+\ge .61795-\sum_i t_i^+$ the computation can
simply omit this box.

At $\alpha=.070$ and $\beta$ the first updates on ranks
one and two stop with right endpoints at least $.018$.
At $.070$ on triples the ordinary computation also compares
the baseline plus first update with widths $120,(1100,800)$
and minimum right endpoint $.018$. Use the larger lower
bound for the whole term, then add the second update common
to the two choices. The third update at $.070$ is used only
on ordinary pairs with both final band indices below $16$.

At $\beta$ the only active ordinary terms are a pair and a
quadruple. Stop after the second update on the pair and
use only the baseline on the quadruple.

For a harmonic integration on an interval $[l,h]$ multiply
the nonnegative integer by $2(h-l)/(h+l)$ for a lower sum
or by $(h-l)(h+l)/(2lh)$ for an upper sum, rounding down
or up respectively. At each correction subtract an upper
endpoint value of the subtrahend from a lower one of the
minuend, taking the positive part. Round down after
multiplication by $4/y$ and after each application of the
harmonic rule. On a baseline use the two endpoint values
of $B_\pm$ as above, multiply their sum by $2/\alpha$
and round in the indicated direction. Retain the upper
magnitude on negative terms until after harmonic integration.

For repeated band indices sort the initial cells within each
band. Divide by $m!$ per group of $m$ identical cells
with outward rounding. Indeed the exact integrand extended
by sorting is symmetric in these coordinates. In the
chord calculation the enclosing affine residual is itself
symmetric on identical cells. For positive corrections a
constant lower bound on the ordered cell also works on
each permutation of that cell before integrating the
symmetric harmonic factor.

In the negative baseline calculation the magnitude of
the unintegrated density is at most $4/.000120<33334$.
The absolute value of the product before the first division
is bounded by
\[
 (33334\cdot10^{15}+1)(.0007)(.589)D^2 <1.17\cdot10^{36}.
\]
Here the negative ordinary ranks used are at most five.
After the first harmonic factor it is bounded by
$33334\cdot10^{15}(.0007)/.055+2<4.25\cdot10^{17}$.
For the last support the two ordinary terms are positive.
At rank six
the initial lower density is at most $4/.055$, and every
band used at this rank has trapezoid mass at most $3/11$.
The latter bound follows directly from the endpoints,
including $[.055,.07)$ and $[.07,\beta)$.

\emph{Reconstruction of the signed coefficients.}
For the four nonzero constants in Appendix~\ref{app:amplitudes} we use the
following lower bounds at scale $M$, obtained from
$4B_-(.57/\alpha)/\alpha$ by the delay recurrence.
\[
\begin{array}{c|r}
 \alpha& C_{\alpha,\emptyset}\\\hline
 .055&20416698754401018\\
 .060&18715307126705200\\
 .064&17545600256827187\\
 .070&16041689808444114
\end{array}
\]
For precision concerning indices, the ordinary bands in
the final numbering have successive endpoints
\[
\begin{gathered}
 .055,.070,\beta,.105,.1195,.1345,.14275,.15175,.16675,.18375,\\
 25/128,.19825,.2015,.21975,.22975,.24125,.25575,.26275,.2945 .
\end{gathered}
\]
Intersect each interval with $[\alpha,1]$, retaining the
numbering starting at zero and dropping empty intervals.
The three additional bands up to $.333$ are handled by
the order-nine calculation only.

Use the numbering of Appendix~\ref{app:amplitudes} for every support.
For $\alpha=.055,.060,.064$ evaluate the contributions from
$[\alpha,.070)$ and $[.070,\beta)$ separately. For $\alpha=.070$
only the second of these intervals occurs. At $\alpha=\beta$,
\eqref{eq:moment-level} and \eqref{eq:selected-product-range} give the two
ordinary coefficients
\[
 C_{5,(9,14)}=6143870672499,\qquad
 C_{5,(2,2,2,2)}=374391025610.
\]
The singleton $(17)$ uses the order-nine estimate.

For each list, first include all applicable ordinary corrections
in the signed lower bound, including the corrections for pairs,
triples and quadruples. When the order-nine bound also applies,
take the larger of the two signed lower bounds. No ordinary
correction enters the order-nine bound. Multiply the resulting
integer by the corresponding amplitude numerator before summing
in \eqref{eq:signed-lower-bound}.

\subsection{Checking the integer enclosures}

\sectionopening{In this subsection, we verify the rounding in
Section~\ref{sub:ordinaryquad} and sum the resulting bounds against the
coefficients in Appendix~\ref{app:amplitudes}.}

\begin{lemma}[Integer bounds for the delay equations]\label{lem:delaygrid}
Use $n=512000$, $M=10^{15}$ and the table endpoints in
\eqref{eq:rank-cutoffs}. Denote integer bounds on $M B_\pm(j/n)$ by
$l_\pm(j),u_\pm(j)$, and bounds on $M(j/n)B_\pm(j/n)$ by
$L_\pm(j),U_\pm(j)$. For $j\ge n$ start with
$L_+=U_+=M$ through $3n$ and $L_-=U_-=0$ through $2n$.
Thereafter the four increments at step $j$ are
\[
\begin{array}{c|cc}
 & L_\pm(j)-L_\pm(j-1)&U_\pm(j)-U_\pm(j-1)\\\hline
 +&\lfloor l_-(j-n-1)/n\rfloor&\lceil u_-(j-n)/n\rceil\\
 -&\lfloor l_+(j-n)/n\rfloor&\lceil u_+(j-n-1)/n\rceil .
\end{array}
\]
In both the initial and subsequent ranges take
$l_\pm(j)=\lfloor n L_\pm(j)/j\rfloor$ and
$u_\pm(j)=\lceil n U_\pm(j)/j\rceil$.
Then $l_\pm(j)\le M B_\pm(j/n)\le u_\pm(j)$ for all grid indices $j\ge n$.
\end{lemma}
\begin{proof}
Put $s_j=j/n$. Beyond the initial ranges,
\[
 s_j B_\pm(s_j)-s_{j-1} B_\pm(s_{j-1})
 =\int_{s_{j-n-1}}^{s_{j-n}} B_\mp(t)\,dt .
\]
By monotonicity the endpoint values bound the
integrand in the indicated order. Multiply by $M$, round
outwards and divide by $s_j>0$. Induction gives the bounds.

\end{proof}
For a lower value between consecutive mesh points in Lemma~\ref{lem:delaygrid},
take the right endpoint for $B_+$ and the left for $B_-$, reversing
these rules for an upper value. In particular the integer for the unmarked term is
\[
 \left\lfloor\frac4\alpha\,
     l_-\big(\lfloor .57n/\alpha\rfloor\big)\right\rfloor .
\]

The box calculation uses integer endpoints
at scale $D$, so the buffer in the level tests is exactly
$9192$ units. On a box with initial endpoints $l_i,h_i$
in unscaled shares, distinguish
\[
 L=T^--\sum_i h_i,\qquad H=T^--\sum_i l_i,\qquad
 R_{\rm hi}=H+T^+-T^- .
\]
Here $L,H$ denote local residuals. The chord for the baseline
uses $L,H$ with the \emph{same} level $T^-$. In contrast,
a first correction uses $[L,R_{\rm hi}]$. For instance, writing
$b_+(s)$ for an upper integer bound on $MB_+(s)$ and $b_-(s)$
for a lower integer bound on $MB_-(s)$, the unsigned baseline
integers prior to harmonic integration are
\[
 \left\lceil\frac{2}{\alpha}
    \{b_+(L/\alpha)+b_+(H/\alpha)\}\right\rceil,\qquad
 \left\lfloor\frac{2}{\alpha}
    \{b_-(L/\alpha)+b_-(H/\alpha)\}\right\rfloor
\]
on odd and even ranks respectively, using zero on even ranks
when $L\le2\alpha$. The factor two is the normalization
four times the one-half in the chord average.

For an update at depth $i$, an enclosure of $R_{i-1}$ is obtained
by taking successive maxima of the level bounds, then subtracting
the sum of the preceding share endpoints in the adverse direction.
A smaller lower level, for example $T^-$, can also be used.
A lower bound for $d_i$ is the positive part of the proposed
lower level minus the preceding upper level, with the difference
taken before the positive part. Evaluate each surviving corner
of the correction by taking a lower integer for the larger of the two
$B$ values and subtracting an upper integer for the smaller.

The increasing function has its larger value at the new level,
the decreasing function at the inherited level. Truncate below
at zero, multiply by $4/y_i$, round down and take the minimum.
Discarding the box when the new lower argument at a corner
is at most two is permitted for $G_-$. The sums over
new shares proceed from the innermost one outward. Apply the
harmonic rule to each term before summation,
then to the initial shares in descending order. Finally divide
by the product of the equal-cell factorials. These operations
preserve lower bounds on nonnegative corrections, and with upward
rounding preserve upper bounds on the odd baseline magnitude.

\begin{proposition}[Ordinary contributions to the signed sum]\label{prop:ordinarysplit}
Of the $1990$ nonzero amplitudes, $1910$ use the ordinary sieve
and $80$ use the estimates of Section~\ref{sec:smooth}.
The ordinary count includes the unmarked term when present.
The last column gives the signed ordinary contribution in
units of $10^{-24}$, as in \eqref{eq:signed-angular-contributions}.
\[
\begin{array}{c|r|r|r}
 \alpha&\text{ordinary}&\text{order nine}&\text{ordinary numerator}\\\hline
 .055 &852&28&-3445657734347473962496861\\
 .060 &600&24&-70182579274502766700327\\
 .064 &415&17&145004488477575966799906\\
 .070 &41&10&9338546559188065308699512\\
 \beta&2&1&374981708654902265742
\end{array}
\]
\end{proposition}
\begin{proof}
Among the printed lists, the order-nine terms are precisely
those with one or two indices and largest index at least $16$.
Counting these in Appendix~\ref{app:amplitudes} gives respectively
$(5,5,4,5,1)$ singletons and $(23,19,13,5,0)$ pairs.
Let $\mathcal O_i$ contain all other printed lists on support $i$. With $a_{i,t}=10^9x_{i,t}$ the three entries are
\[
 |\mathcal O_i|,\qquad
 |\{t:a_{i,t}>0\}|-|\mathcal O_i|,\qquad
 \sum_{t\in\mathcal O_i}a_{i,t}C_{i,t}.
\]
Here only nonzero amplitudes enter $\mathcal O_i$. The directed
sums above give the integers $C_{i,t}$. Multiplying before adding
introduces no further rounding. The first two columns sum to
$852+600+415+41+2=1910$ and $28+24+17+10+1=80$.
For example, the last ordinary numerator is
\[
 59594858\cdot6143870672499+23607960\cdot374391025610
 =374981708654902265742.
\]
\end{proof}

\begin{lemma}[Choice of a signed lower bound]\label{lem:selectsigned}
For a fixed support $i$ and list $t$, let $\mathcal C_{i,t}$ be
a nonempty finite set of integers, each giving a lower bound in
units of $10^{-15}$ for the same signed term in \eqref{eq:signed-lower-bound}.
Then one may take
\[
  C_{i,t}=\max\mathcal C_{i,t},\qquad
  S=10^{-24}\sum_{i,t}a_{i,t}\max\mathcal C_{i,t}.
\]
The maximum is taken after including the sign of the term.
\end{lemma}
\begin{proof}
For each list choose an estimate attaining the maximum. Its
error tends to zero uniformly in $I$ since there are only finitely
many estimates. Multiply by $10^{-9}a_{i,t}\ge0$ and sum using
Proposition~\ref{prop:linear}. In particular, if a term has
negative sign and two upper bounds $u,v$ before that sign is
inserted, its lower bound is $\max(-u,-v)=-\min(u,v)$.
\end{proof}

\section{Order-nine estimates for signed singletons and pairs}
\label{sec:smooth}

\sectionopening{In this section, we apply the Heath--Brown identity of order
nine to the terms with one large marked prime. For a single marked prime or a
pair we compare the result with the corresponding estimate of
Section~\ref{sec:ordinary-sieve}.}

We work with the five residual cutoffs
$\alpha=.055,.060,.064,.070,\beta$, where $\beta=100/1149$.
An exponent is always a logarithm to base $N$ unless indicated
otherwise. For each prime $p$ with the given nonnegative smooth
interior weight, mark a prime divisor of $N-p$ with exponent
$s\in[.25575,.333)$. In the pair case also mark a smaller prime
divisor of exponent $u\in[\alpha,.16675)$. Retain the marked
choice if the quotient after removing the marks has no prime
factor at most $N^\alpha$. All marked choices count, and the two
ranges are disjoint, so no symmetry divisor occurs.

\begin{lemma}[Exceptional marked products]\label{lem:endpoints}
In these marked sums, exact endpoints, repeated prime factors
above the cutoff and primes $p\mid N$ contribute $o(\delta H_N)$.
\end{lemma}
\begin{proof}
There are at most $1/\alpha$ prime factors above $N^\alpha$,
so each remainder is counted $O_\alpha(1)$ times. Each endpoint
fixes at most one prime. The total contribution is therefore
\[
 \ll_\alpha N^{1-\alpha}
 +N\sum_{n>N^\alpha}n^{-2}+\log N
 \ll_\alpha N^{1-\alpha}=o(\delta H_N).
\]

Finally $(N,N-p)=(N,p)$, so a prime dividing $N$ can be
omitted from the sieve except when $p\mid N$.

\end{proof}

After these omissions, justified by Lemma~\ref{lem:endpoints}, we give upper bounds for the singleton counts and lower bounds for
the pair counts, in units of $\delta H_N$. Integrate the stated
densities against $ds/s$ and $(ds/s)(du/u)$ respectively, with
arbitrarily small errors for sufficiently large $N$. We use
\[
 V_\pm(R,\alpha)=\frac{2e^{-\gamma}}{\alpha}(F,f)(R/\alpha)
\]
as in \eqref{eq:marked-density}. The estimates here and the ordinary
sieve estimate on a given term are alternatives. Choose the larger
lower bound for the whole signed term.

\subsection{Choice of parameters and the majorant}\label{sub:majorant}

\sectionopening{In this subsection, we construct a majorant for the prime
indicator and bound its excess on products of four primes.
Section~\ref{sub:recover} uses this bound at several levels.}

The symbol $m$ below denotes the integer in the prime
variable. Its sifted complement is $N-m$, and the four primes
in the excess factor $m$, independently of the marks in $N-m$.
The symbol $u$ is local to the majorant construction until the
pair comparison resumes.

Zhu~\cite[Lemma~4.3, Proposition~4.4 and Corollary~4.5]{Zhu2}
proposes cancelling the contribution
of four prime factors in the Heath--Brown identity of order eight~\cite{HBidentity}
against a nonnegative majorant for primes. We use the
identity of order nine, a smooth restriction on the six pair
sums and Maynard's estimate~\cite[Proposition~5.4]{May}.

Divide the range of $s$ into strips $[l,h)$ of width $.00005$,
inserting the two additional endpoints $.272671875$ and
$.280609375$. Each strip receives its own level $T$ and
four-prime majorant of limiting excess density $\kappa$.
Include every strip endpoint and each boundary of the
small-mark subdivision for pairs in the actual mesh.
On each such piece keep its majorant and level fixed
through all further refinements.
The first upper comparison at $s$ is
\begin{equation}
      (1+\kappa)V_+(T-s,\alpha). \label{eq:initial-majorant}
\end{equation}
We recover part of this excess by a lower sieve. In the pair
case we reverse both directions. Throughout this section the
chosen levels apply to full continuations without further
changes to their levels.

\emph{The two admissible ranges.}
Write $U_*=121/64$, $V_*=105/64$, $\epsilon_*=10^{-5}$.
Set
\[
 \begin{aligned}
 T&=\min\left\{.57125,\frac{2+l}{4}-3\epsilon_*,
                    \frac{2-h}{3}-20\epsilon_*,\right.\\
 &\hspace{4.3em}\left.\frac{6+5U_*+3V_*+15l}{43}-2\epsilon_*\right\},\\
 d&=\max(.1113,2T-1+24\epsilon_*),\\
 a_0&=10^{-6},\quad a_1=d+10\epsilon_*,\quad
 a_2=h+5\epsilon_*,\quad a_3=1-T-4\epsilon_*,\\
 m_*&=\max\{.002,(5T-U_*)/3-l,(4T-V_*)/2-l\}+\epsilon_*,\\
 n_*&=\max\{a_2,(5T-U_*)/3,(4T-V_*)/2\}+\epsilon_*,\\
 b_*&=2m_*+2T-1+\epsilon_*,\qquad
 r_*=1-2n_*-T+l-\epsilon_* .
 \end{aligned}
\]
For the following placement a rough medium factor of exponent $n$ obeying the
auxiliary estimate \eqref{eq:primitive-character-mean} may be used anywhere in
\begin{equation}
              [a_0,a_1]\ \cup\ [a_2,a_3].                  \label{eq:majorant-ranges}
\end{equation}
Use the following upper bounds for \eqref{eq:prime-placement}, before
the small-prime margin. Place the mark as indicated
and divide the residual factors in the two listed groups
by the complement squares.
\[
\begin{array}{c|ccc|cc}
 n&q&b&r&\text{mark}&\text{residual}\\ \hline
 {}[a_0,m_*]&0&b_*&T-b_*&3&2,3\\
 {}[m_*,a_1]&n-\eta&T-s-n+\eta&s&3&1,2\\
 {}[a_2,n_*]&s&T-s-r_*&r_*&1&2,3\\
 {}[n_*,a_3]&n-\eta&T-n+\eta&0&1&1,2
\end{array}
\]
The remaining upper bounds are nonnegative. In particular
$h<T-b_*$, $T-h>r_*$, $a_1<T-h$ and $n_*>h$.
Group one always carries the small-prime polynomial
and the others are rough. We have $q<n$ for all four
placements with $\eta$ small enough, and $n+T<1$.
Up to $O(\eta)$ the remaining three strict tests
of \eqref{eq:prime-placement} are bounded by the corresponding entries below.
\[
\begin{array}{ccc}
 2m_*+2T-b_*&m_*+2T+3b_*&m_*+2T+2b_*\\
 a_1+T+h&5T-3l-3m_*&4T-2l-2m_*\\
 2n_*+T-l+r_*&n_*+5T-4l-3r_*&n_*+4T-3l-2r_*\\
 a_3+T&5T-3n_*&4T-2n_*
\end{array}
\]
In the second and fourth cases the second-group load includes the
$\eta$ adjustment. For example in the second case the diagonal
is $n+T+s+\eta$ and the other two tests are
$5T-3s-3n+4\eta$ and $4T-2s-2n+3\eta$.
On every strip these columns are strictly below
$1,121/64,105/64$, respectively, by rational substitution.
Choose $\eta$ small relative to the fixed gaps and
$a_0$, then the support margin and the small-prime
cutoff as for \eqref{eq:product-minorant}. We tolerate sufficiently
small perturbations in the exponents throughout.

\emph{Construction and exact cancellation.}
Use the scale $N$ for all exponents and restrict the
integer $m$ representing the prime variable to
$N/(\log N)^B\le m\le N$ for fixed $B$. Thus
$\log_N m=1+o(1)$ uniformly. Write $z$ for the roughness
cutoff of \eqref{eq:roughness-projector}, increasing the fixed factor in
$128N$ if needed for the larger fixed number of variables.
On the present strip set
\[
 \begin{aligned}
 e&=1-T-.0001,& a&=h+.00015,\\
 u&=(3e-1)/2-.00002,& v&=1-3e/2+.00007 .
 \end{aligned}
\]
The following inequalities will be used.
\[
 \begin{aligned}
 &1/9<d<u,\qquad d+a_0<a_1,\qquad v<\min(a_3,3d),\\
 &2(u-18a_0)>a_2,\qquad
   2a_3+d>1+18a_0,\qquad 3a_2+18a_0<1 .
 \end{aligned}
\]
Let $\chi$ be a fixed smooth function with values in
$[0,1]$, zero up to $e$ and one from $e+.00003$ on.
Let $\chi_0$ be smooth with values in $[0,1]$, equal
to one up to $h+.00010$ and zero from $a$ on.
Let $\psi$ be smooth with values in $[0,1]$, equal to
one up to $.00004$ and zero from $.00005$ on.
For four exponents $t_i$ set
\[
                   C({\bf t})=\prod_{i<j}\chi(t_i+t_j)\prod_i\chi_0(t_i).
\]
On squarefree $m$ we use the weight
\begin{equation}
 M(m)={\bf1}_{P^-(m)>z}
 \left(\Lambda(m)+6\log m
      \sum_{\substack{m=p_1p_2p_3p_4\\p_1<p_2<p_3<p_4}}
       C(\log_N p_1,\ldots,\log_N p_4)\right),              \label{eq:fourth-prime-weight}
\end{equation}
with $p_i$ prime. Put $M(m)=0$ otherwise. Thus
$M(m)/\log m\ge{\bf1}_{m\ {\rm prime}}$
on the support for large $N$. Removing nonsquarefree
rough $m$ or restoring them in any bounded number of
convolutions with divisor-bounded coefficients introduces
arbitrary logarithmic savings. Indeed there are
$O(N/z)$ such integers, so use the shifted divisor
moments after \eqref{eq:roughness-projector}, treating $m=N$ separately.
This observation also permits removal of all cross-variable
coprimality conditions that only discard repeated
prime factors.

Expand the rough $\Lambda$ by the order-nine
identity, with $\mu_Z=\mu{\bf1}_{[1,Z]}$,
$Z=(2N)^{1/9}$. As above this follows from the vanishing
of $\Lambda*(\delta_1-1*\mu_Z)^{*9}$ on $m\le N$.
The term indexed by $j$ has $j$ M\"obius variables, $j$
other variables, a logarithm on the last of the latter, and
factor $(-1)^{j-1}\binom9j$. For
\[
 m=p_1p_2p_3p_4 w,\qquad
 p_1<\cdots<p_4,\quad p_i>N^{d},\quad
 w\le N^{.00005},
\]
remove from each term the fraction
$C({\bf t})\psi(\log_N w)$ with $t_i=\log_N p_i$
whenever the four specified primes occur in distinct
non-M\"obius variables. There is at most one such list of
primes for a given $m$. Each prime exceeds $Z$.

\begin{lemma}[Cancellation in the identity of order nine]\label{lem:cancel}
Let $m=p_1p_2p_3p_4w$ be squarefree as above and
$(j)_4=j(j-1)(j-2)(j-3)$. With the common roughness indicator and the factor
$C({\bf t})\psi(\log_N w)$ taken outside the sum, the contribution
from assignments to distinct ordinary variables is
\[
 \sum_{j=4}^9(-1)^{j-1}\binom9j(j)_4
   \left(\frac{\log(p_1p_2p_3p_4)}j{\bf1}_{w=1}
                           +\Lambda(w)\right)
 =-6\log m\,{\bf1}_{w=1}.
\]
\end{lemma}
\begin{proof}
Since $w<Z$, every distribution of its factors is allowed.
For $j\ge4$, Dirichlet convolution gives
\[
 \mu^{*j}*1^{*j}={\bf1}_{\{1\}},\qquad
 \mu^{*j}*1^{*(j-1)}*\log=\Lambda .
\]
There are $(j)_4$ injections into the ordinary variables,
of which $(j)_4/j$ send a given prime to the logarithmic variable.
This gives the left side. To evaluate the two sums apply
$\sum_{j=0}^9(-1)^j\binom9j P(j)=0$ first to $P(X)=(X)_4$
and then to $P(X)=(X-1)(X-2)(X-3)$. Both vanish at
$1,2,3$, whereas their values at zero are $0$ and $-6$.
Thus
\[
 \sum_{j=4}^9(-1)^{j-1}\binom9j(j)_4=0,\qquad
 \sum_{j=4}^9(-1)^{j-1}\binom9j\frac{(j)_4}{j}
 =(-1)(-2)(-3)=-6 .
\]
For $w=1$ and $C\ne0$, adding the three pair inequalities
containing $t_i$ gives $1+2t_i>3e$, hence
$t_i>(3e-1)/2>u>d$. Thus the removed contribution is
exactly the negative of the added term in \eqref{eq:fourth-prime-weight}.
\end{proof}
By Lemma~\ref{lem:cancel} the remaining identity represents $M$, up to the
negligible nonsquarefree terms.

\emph{Distribution of the remaining identity.}
Use the same smooth dyadic partitions and separation
as in \eqref{eq:roughness-projector}. Exponents of variables may be taken at the
dyadic lengths since the fixed number of errors is
$O(1/\log N)$. All decisions involving the usable
ranges allow perturbations much smaller than the strict
margins. For the initial four-variable classification call
a variable short below $.0001$. First set aside the boxes in which exactly
four variables are remaining, all four are ordinary and have
exponents between $u$ and $v$. Every term with a
nonzero removal factor lies in these boxes. In fact
the four corresponding exponents $t_i$ satisfy
\[
        (3e-1)/2<t_i<\min(a,1-3e/2)
\]
by the pair inequalities (also summing the three pairs excluding $i$)
and the upper cutoff. Each containing variable has
exponent at most $t_i+.00005$, and all other variables
are at most $N^{.00005}$. These margins keep the
classification valid throughout every overlapping dyad.

In the boxes not set aside we may directly take any
one variable, or a product of two or three variables, in \eqref{eq:majorant-ranges}.
For a product the sum of lengths on the logarithmic scale
is used. At least one constituent has exponent bounded
below by a fixed positive constant, and gives \eqref{eq:primitive-character-mean}
by the auxiliary calculation after \eqref{eq:roughness-projector}, with the
remaining variables fixed and summed by the harmonic bound. All twists here have frequencies
bounded by fixed logarithmic powers. The coefficient on
the product is bounded by a fixed divisor power. Truncate
it at $\log N$ after stripping any explicit logarithmic
factors, and divide by this cutoff. Indeed for fixed $J$
\[
 \sum_{\substack{u\asymp U\\P^-(u)>z}}\tau(u)^J
 \ll U\prod_{z<p\ll N}(1-1/p)^{-2^J}
 \ll_J U(\log N)^{o(1)}
\]
by $\tau(u)^J\le d_{2^J}(u)$ and Mertens' formula~\cite{Mertens}.
Thus the removed part is negligible to arbitrary
logarithmic precision in \eqref{eq:primitive-character-mean}, by choosing the
moment $J$ after specifying the precision. In the full
discrepancy the same follows by counting $O(N/u)$
multiples of each discarded factor $u$ and applying
the shifted divisor moments. This argument will also
apply to products formed after refining the boxes.

\begin{lemma}[A pair or triple in the medium range]\label{lem:grouping}
Let $m\ge5$ and $d\le t_i\le a_2$ for $1\le i\le m$. If
\[
 1-18a_0+o(1)\le\sum_{i=1}^m t_i\le1+o(1),
\]
then some two or three of the $t_i$ have sum in $[a_2,a_3]$.
\end{lemma}

\begin{proof}
Order the $t_i$ increasingly. For $m\ge7$,
\[
 a_2<3d\le t_1+t_2+t_3\le\frac3m\sum_i t_i\le3/7+o(1)<a_3.
\]

Suppose $m=5,6$ and no such pair exists.
The least two have sum at most $.4+o(1)$, hence
less than $a_2$. With $t$ the least, $t<a_2/2$.
Every other exponent is below $a_2-t$ or above $a_3-t$.
Call $t$ and those in the former class small.
Every two small ones sum to less than
$2(a_2-d)<a_3$, so their sum is below $a_2$.
Two nonsmall ones are impossible since
$2a_3+t\ge2a_3+d>1$. If all are small, or one is
nonsmall and four are small, pairing the small ones
gives total at most $3a_2<1$. With one nonsmall and
five small, the three smallest have sum at most
\[
             3(1-a_3+a_2/2)/5+o(1)<a_3
\]
and at least $3d>a_2$. In the preceding exclusions we used
$3a_2<1-18a_0$, so the argument holds over the full stated range.
\end{proof}
In each comparison with the two medium ranges, choose dyadic exponents as before, allowing
errors below the support margins.

\emph{Boxes outside the four put aside.}
Use a single variable, pair or triple as a medium whenever
possible. For a pair or triple, fix all but one variable
of positive exponent for \eqref{eq:primitive-character-mean}, summing
the harmonic bounds in the others. The same divisor
moment and truncation argument given above covers
any product of at most three factors. When this fails
to provide a medium, every remaining short exponent is
below $a_0$, since a variable in $[a_0,.0001)$ would already
be usable. Thus the short exponents sum to at most
$18a_0+o(1)$, and all remaining variables are ordinary since
$1/9<a_1$. They consist of variables with exponents in $(a_1,a_2)$
and long variables above $a_3$.

With no long variable, three or fewer intermediate variables fall short
since $3a_2+18a_0<1$. Five or more are covered by
Lemma~\ref{lem:grouping}. With four, a pair of sum below $a_2$ would give a total below
$3a_2+18a_0+o(1)<1$. Since no pair lies in $[a_2,a_3]$,
all six sums exceed $a_3$. Write $S$ for the sum of the four
exponents. The three pairs containing $t_i$ and the three
excluding it give, respectively,
\[
 S+2t_i>3a_3,\qquad 2(S-t_i)>3a_3 .
\]
As $S\le1+o(1)$ and $a_3=e+6\epsilon_*$, we obtain
$u<t_i<v$ for each $i$. These boxes were put aside.

With two long variables there is no intermediate variable since
$2a_3+d>1$. Fix the other variables, remove the roughness of the two long
ones by \eqref{eq:roughness-projector} and use the two-variable Poisson
bound $N^{o(1)}\sqrt{d'}$ per modulus $d'$. Its total
exponent is at most $3T/2+18a_0+o(1)<1$.

With a single long variable there can be at most three
intermediate variables. In fact, with at least four, any three have
sum between $3d$ and $1-a_3-d+o(1)$, strictly in
the second medium range. With at most one intermediate variable the
long exponent is at least $1-a_2-18a_0+o(1)>T$.

After \eqref{eq:roughness-projector}, elementary progression summation on
this variable with all other variables fixed contributes $N^{o(1)}$
per modulus, giving a power saving.

If there are three intermediate variables then every pair of intermediate variables has
sum below $a_2$, since the sum is at most
$1-a_3-d+o(1)<a_3$. Group two intermediate variables as one factor,
which introduces at most a divisor bound. Temporarily write $a\le b$
for the two resulting short exponents. We have
$b\le a_2$ and $a+b\le3a_2/2$. The estimate
of Lemma~\ref{lem:three}, including the short variables, has exponent at
most
\[
 \max\{1/4+T+9a_2/16,\ 1/4+3T/4+a_2\}
                +18a_0+o(1)<1.
\]
Here for $2b\le T$ use $a\le(a+b)/2$ and otherwise
use $a+b\le3a_2/2$, $b\le a_2$.

With two intermediate variables the three factors are smooth after
removing the roughness projectors. For moduli through
exponent $.501$ use \eqref{eq:fourth-moment-bound}. Since
$a+b\le1-a_3+o(1)$ and $b\le a_2$ for the shorter exponents $a\le b$, the two branches
contribute at most
\[
 \max\{.751+3(1-a_3)/8,\ 
         .62575+(1-a_3)/2+a_2/4\}
      +18a_0+o(1)<1.
\]
For larger moduli
we apply Maynard~\cite[Proposition~5.4]{May},
p.~10 of the
\href{https://ora.ox.ac.uk/objects/uuid:da3b7279-d413-4ab1-962e-afa5d67507c2}{accepted manuscript}.
In that result, applied to dyadic moduli $qr$ with
$q\asymp Q$, $r\asymp R$, write $QR=X^{1/2+\delta}$.
For three smooth lengths $N_1,N_2,N_3$ and a fourth
length $M_0$, with $N_1N_2N_3M_0\asymp X$, the conditions
on the latter are
\[
 M_0<(\log X)^{-C}\min(R X^{-4\delta},
                            Q^{1/2} X^{-2\delta}).
\]
For any desired large $A$ and $C=C(A)$ sufficiently
large, the summed absolute discrepancies, with a
supremum over reduced residues for each pair, are
$O_A(X(\log X)^{-A})$. The three weights are smooth
functions supported on $[1,2]$ with derivative bounds
$\ll((j+1)\log X)^{Aj}$ for every $j\ge0$, and the
fourth coefficient is bounded by $\tau(m)^A$.

Here use the marked prime as $q$ and the entire
residual modulus as $r$. Each mark and residual have
bounded coefficients on these terms, and the theorem
allows absolute values before their summation. Fix
the product $m_0$ of the short variables, keeping their individual values fixed.
Expand the three
roughness projectors by \eqref{eq:roughness-projector} and fix the inserted
divisors $d_1,d_2,d_3$. With $d_*=m_0d_1d_2d_3$
one may omit nonunit multipliers, as both terms vanish.
For unit multipliers use the residue $N\overline{d_*}$.

The three lengths after division by $d_i$ have product
$N/(d_*(\log N)^B)\ll X\ll N/d_*$, in particular
$X\ge N^{1-18a_0-o(1)}$. To put this three-variable
discrepancy literally in the stated form take $M_0=3/2$
and the fourth coefficient supported at $m=2$, of
value one. Replace the residue by $2N\overline{d_*}$,
which is a unit as all moduli are odd. The fourth coefficient
is independent of both modulus variables. Take absolute values
and the supremum over reduced residues separately for each
pair before discarding unit restrictions and bounded weights.

Writing $Q=N^{s+o(1)}$ on sufficiently fine mark
boxes and $R=N^\rho$, we have $s+\rho\le T$ up to
arbitrarily small support errors. The denotation $s$
here can always be the actual dyadic exponent, since
the gaps tolerate the arbitrarily small widths of
the mark boxes. Then, up to those errors and $o(1)$,
\[
 \begin{aligned}
 \log_N(RX^{-4\delta})&\ge 2-36a_0-3T-s>.00008,\\
 \log_N(QX^{-4\delta})&\ge 2-36a_0-4T+s>.00008 .
 \end{aligned}
\]
In fact, on the $1547$ strips the minima of
$2-36a_0-3T-h$ and $2-36a_0-4T+l$ are $141/250000$ and
$21/250000$ respectively by direct rational substitution.
Since $X^{4\delta}=(QR)^4/X^2$, the two quantities
in Maynard's minimum before the logarithmic factor are
\[
 \frac{X^2}{Q^4R^3},\qquad \frac{X}{Q^{3/2}R^2}.
\]
The second exponent is therefore at least $21/500000$
before support errors. Take those errors small enough that both
quantities exceed $N^{.00002}$. This absorbs $M_0=3/2$ and
every fixed power of $\log X$. The ordinary smooth
dyadic partitions may be chosen of Gevrey order two,
supported strictly inside $[1,2]$ by taking overlapping
scales of ratio $\sqrt2$. For instance normalize a
positive bump on an interior interval of ratio exceeding
$\sqrt2$ by the sum of all its scaled translates.

The bump $e^{-1/t}{\bf1}_{t>0}$ at both endpoints
has derivative bounds $C^{j+1}(j!)^2$ as in the
dispersion proof. Leibniz' rule and differentiation of
a reciprocal bounded away from zero preserve these
bounds with a different constant, by induction.
After the smooth separation used for \eqref{eq:roughness-projector}, each
weight retained is a fixed envelope on the scaled
dyad times a Fourier phase of logarithmically bounded
frequency, possibly in the logarithmic coordinate.

These satisfy the required derivative bounds for a
sufficiently large $A$, by Leibniz' rule and the explicit
derivatives of $v^{it}$ or $\exp(itv)$ on $[1,2]$.
In choosing the Fourier cutoff first fix the desired
error from discarding the tail. The total absolute
coefficient norm on the retained frequencies is at
most a fixed power of $\log N$ by separation, so
one can increase $A$ afterwards. The same estimates
apply after dividing each length by $d_i$ because the
weights in scaled coordinates are unchanged.

Finally the sums of $1/d_*$ with absolute weights
introduce only logarithmic powers by the harmonic sum on
each short variable and inserted divisor. This gives the
claimed arbitrary logarithmic saving for three variables.

\emph{Refinement of the four exceptional variables.}
Split each of the four ordinary variables in the
set-aside boxes by the number of its prime factors
above $N^d$. This number is at most two since $3d>v$.
Write each variable as their product times a rough factor
with all prime factors at most $N^d$. If two such
primes occur use both orders with coefficient $1/2$
on the squarefree support. As above, cross-prime
repetitions are negligible. If a variable has zero or
two large primes then the removal factor vanishes
since the four removed primes must be in distinct
variables and their residual product is at most
$N^{.00005}$. Otherwise each variable has exactly one,
and the remaining coefficient contains the smooth
factor $1-C({\bf t})\psi(\log_N w)$, where $w$ is
the product of the four residual factors and all
original short variables. The formula is valid also when
$w>N^{.00005}$. No ordering is imposed on the four
primes here since their variables distinguish them
and $C$ is symmetric. Use smooth dyadic partitions
in the new variables. All smooth weights, including
this factor and the original variable cutoffs, separate
with logarithmic losses by Fourier expansion. Sharp prime
thresholds stay within the respective coefficients.

If one of the original short variables has exponent at
least $a_0$, it provides a medium. Otherwise split
each residual factor by the exact threshold $N^{a_0}$.
Take the first one attaining it, if any.
Multiply its primes in decreasing order
until their product reaches $N^{a_0}$. Write this residual factor
as $m_1 p v_1$ where $p$ is the last prime just used and
$m_1$ is the preceding product. Thus
\[
 m_1<N^{a_0}\le m_1p,\qquad
 P^-(m_1)>p>P^+(v_1),\qquad z<p\le N^{d}.
\]
Here $P^+(1)=1$ and $P^-(1)=+\infty$. This description is unique on
squarefree products, and all primes of this
residual factor are required to be at most $N^{d}$.
The rough product $m_1p$ has exponent between $a_0$
and $d+a_0<a_1$ and will serve as the medium. The crossing enforces
the lower cutoff on this factor. The strict tests
also allow dyadic localization down to $a_0/3$.

We justify the separation across this cut. Subdivide
the $p$ range into geometric intervals of ratio
$1+(\log N)^{-J}$ and require $P^+(v_1)$ to be below
the left endpoint of the chosen interval. This
changes the sum only on multiples of pairs of primes
$p,p'$ above $z$ with
$p'\le p\le p'(1+(\log N)^{-J})$. Equal primes
are negligible by roughness. For distinct primes the
number of such multiples is
\[
 \ll N\sum_{z<p'\le N}\frac1{p'}
       \sum_{p'<p\le p'(1+(\log N)^{-J})}\frac1p
 \ll N(\log N)^{1-J}.
\]
Choose $J$ sufficiently large for the final precision
and use the shifted divisor moments. There are only
logarithmically many groups up to a fixed power.
Keep the other inequalities on $m_1,p$ within their
common coefficient, with $P^+(m_1)\le N^{d}$.
After the original smooth separation and additional
dyadic partitions the coefficient obeys \eqref{eq:primitive-character-mean}.
Indeed fix $m_1$ and sum on $p$ in a subinterval of
$p\asymp U/m_1$, where $U$ is the medium length and
$U/m_1\gg z$. Siegel--Walfisz~\cite[Theorem~10.11]{Ked} for primes, partial
summation for the twists and
$\log z\gg(\log N)^{1/2}$ give any fixed logarithmic
saving measured against $U/m_1$. Excluding primes
dividing the auxiliary integer introduces at most its
divisor count. The harmonic sum over $m_1$ and the
number of geometric intervals introduce fixed logarithmic
powers. The remaining coefficient only requires a
divisor bound. Thus \eqref{eq:majorant-ranges} handles this case.

It remains to suppose that each residual factor and
each original short variable lies below $N^{a_0+o(1)}$.
Their product is at most $N^{18a_0+o(1)}$, so $\psi=1$.
Every one of the four variables contains at least one
prime above $N^d$ since $u>d>a_0$.
All these prime exponents are at most $v+o(1)<a_3$,
so use any one in $[a_2,a_3]$ as a medium.
If there are five or more primes and no such
single prime, use Lemma~\ref{lem:grouping}.

With precisely four, each has exponent at least
$u-18a_0+o(1)$. Thus every pair exceeds $a_2$.
If none can be used as a medium, each pair sum
exceeds $a_3-o(1)>e+.00003$ and each exponent is
at most $a_2+o(1)<h+.00010$. Then $C=1$ throughout
the dyad. Its remaining coefficient vanishes.
For products of two or three primes, \eqref{eq:primitive-character-mean} follows
from the prime estimate with the remaining variables
fixed, using the same divisor truncation as above.

This proves the discrepancy estimate for $M$ with
arbitrary logarithmic precision.

\emph{Main term and the order of the sieve.}
Here $W(v)$ denotes a smooth nonnegative weight in the integer
variable on the trimmed support, with the same scaled derivative
bounds as the interval weight. We take $W(v)=w(v/N)$.
The common mass satisfies
\begin{equation}
 \sum_m W(m)\frac{M(m)}{\log m}
 = (1+\kappa+o(1))\int W(v)\frac{dv}{\log v}
                         +O_E(N(\log N)^{-E}) .           \label{eq:majorant-mean}
\end{equation}
To see this, the prime part is the prime number
theorem. Replace each of the four prime sums in the
added part by its logarithmic integral. On the support
all primes are above $N^{.14}$ and at most $N^{.334}$,
so the smooth restrictions and all derivatives in
scaled coordinates introduce fixed logarithmic powers.
The error has arbitrary logarithmic savings by the
prime number theorem on each dyad, with the remaining
variables summed by the harmonic bound, after allowing
permutations and removing prime repetitions at
negligible error. Write $v$ for the product, $u=\log_N v$,
and $t_i$ for the logarithms of the four primes to
base $N$. Relative to $dv/\log v$ the added integral
has density
\[
 \frac{u}{4}\int
     C({\bf t})\frac{dt_1dt_2dt_3}{t_1t_2t_3t_4},
 \qquad t_4=u-t_1-t_2-t_3,\quad t_i>0 ,
\]
since $6/4!=1/4$. Uniformly $u=1+o(1)$, so by
continuity on the support one may use $u=1$ with error
$o(1)$ in this density. Write $\kappa$ for its
value at $u=1$, proving \eqref{eq:majorant-mean}.

\emph{Rational upper bounds.}
For any restriction of this density to pair sums
above $E$, with $e\le E<1/2$, the three
coordinates $t_1+t_j$, $j=2,3,4$, lie in the cube
$[E,1-E]^3$ and have Jacobian of absolute value two.
All four $t_i$ are positive on the whole cube.
The concavity of $\log(t_1t_2t_3t_4)$ puts its minimum
at a vertex. Up to permutation the four coordinates
$t_i$ there are $v,(1-v)/3,(1-v)/3,(1-v)/3$ with
$v=(3E-1)/2$ or $v=1-3E/2$. Put $r=1-2E$,
\[
 p_0=256\min_v v((1-v)/3)^3,\qquad P=256t_1t_2t_3t_4 .
\]
Then $0<p_0\le P\le1$ and $1/P\le1+(1-P)/p_0$.
In coordinates $x_j=2(t_1+t_{j+1})-1$, $1\le j\le3$,
uniform on $[-r,r]^3$, we have
\[
 \begin{aligned}
 P&=(1+x_1+x_2+x_3)(1+x_1-x_2-x_3)\\
   &\quad\cdot(1-x_1+x_2-x_3)(1-x_1-x_2+x_3),\\
 \mathbb E P&=1-2r^2-r^4/15
 \end{aligned}
\]
by direct expansion. The contribution with only the
cube constraint is therefore at most
$32r^3(1+(2r^2+r^4/15)/p_0)$. Put
\[
 a'=\max(a,(1-E)/2),\qquad d=\max(0,3r-(4a'-1)).
\]
The four corners $t_i\ge a'$ each make $C$ zero and
are disjoint up to null sets by $t_i+t_j\le1-E$.
Each has volume $d^3/6$ in the $x_j$ coordinates,
since $4t_i-1$ is a signed sum and $0\le d\le2r$.
Since $1/P\ge1$, we can subtract at least
$32r^3\cdot4d^3/(6(2r)^3)$ for these corners.
Independently, retaining just $t_i\le a$, the deficits
$a-t_i$ form a simplex of volume $(4a-1)^3/6$ in the
first three coordinates, and the product $t_1t_2t_3t_4$
is at least $a^3(1-3a)$ by the vertex calculation.
A common rational upper bound is therefore
\[
 B(E,a)=\min\left\{
      32r^3\big(1+(2r^2+r^4/15)/p_0\big)-8d^3/3,\
      \frac{(4a-1)^3}{24a^3(1-3a)}
           \right\}.
\]

For each marked prime, the actual upper polynomial
of \eqref{eq:product-minorant} and its subsequent signed expansion together
majorize the exact sifted indicator pointwise, so the
complete upper polynomial is nonnegative. Replace the
prime indicator by $M(m)/\log m$ \emph{before}
expanding this polynomial. After expansion use the
preceding discrepancy, then remove $(m,d)=1$ in
the coprime mean for each modulus $d$. Indeed each
excluded prime divisor of $d$ must exceed $z$, introducing
$O((N/z+1)\tau(d))$ in the integer sum up to weight
bounds. Summing with $1/\varphi(d)$ introduces only fixed
logarithmic powers. Thus the entire signed density
multiplies the \emph{same} unconditioned mass. That
density is nonnegative since it is the expectation
of the upper polynomial under the local prime model.

We may now apply \eqref{eq:majorant-mean} to the common mass and
\eqref{eq:marked-density} to the signed density. This proves \eqref{eq:initial-majorant}.

\subsection{Recovering the excess}\label{sub:recover}

\sectionopening{In this subsection, we subtract a lower estimate for the
excess of the majorant of Section~\ref{sub:majorant}. We do this separately on
each interval of the exponent of the marked prime.}

On any one of the strips we can improve \eqref{eq:initial-majorant}.
Put $t\in[l,h)$ for the mark exponent and
$V=V_+(T-t,\alpha)$. For the prime-variable
weight in \eqref{eq:fourth-prime-weight}, write $M/\log m={\bf1}_{m\ {\rm prime}}+E_4$
on the trimmed support. Subtract a lower sieve
for $E_4$ from the upper sieve for $M/\log m$.
\begin{lemma}[Removing the four-prime contribution]\label{lem:excess}
For the exact sifted indicator $S$ of the marked quotient,
let $L\le S\le U$ pointwise. Then
\[
 {\bf1}_{m\ {\rm prime}}S\le (M/\log m)U-E_4L .
\]
\end{lemma}
\begin{proof}
Writing $P={\bf1}_{m\ {\rm prime}}$, we have $M/\log m=P+E_4$ and
\[
 (M/\log m)U-E_4L-PS=P(U-S)+E_4(U-L)\ge0.\qedhere
\]
\end{proof}
In Lemma~\ref{lem:excess} the lower bound may vary on the support of $E_4$.
On any subinterval with $D_i-t\le 2\alpha$ take the
zero lower polynomial on piece $i$ below. Else the residual
lower continuation has its first square from $D_i-t>2\alpha$
and the subsequent squares from the alternating cubes. Use
precisely the same eligible primes in both
polynomials, including when $m$ shares a factor with
$N$.

\emph{Choice of lower levels.}
For $1\le i\le J=\lfloor 1000(T-.5)\rfloor$ set
\[
 \lambda_i=.5-.001i,\qquad D_i=1-\lambda_i-.00002,
 \qquad D_0=.499999 .
\]
Let $\theta$ be a smooth nondecreasing function from
zero to one, zero on $(-\infty,0]$ and one on
$[.00001,\infty)$. Define
\[
 \rho_i({\bf t})=\prod_{l<m}\theta(t_l+t_m-\lambda_i)
         \quad(1\le i\le J),\qquad \rho_0=0,\quad\rho_{J+1}=1 .
\]
Here $\mathbf t$ denotes the four prime exponents on the
support of $C$ in \eqref{eq:fourth-prime-weight}, and the product ranges over
the six pairs. Split $E_4$ by the nonnegative functions
$\rho_{i+1}-\rho_i$ and use lower level $D_i$ on
piece $i$, $0\le i\le J$.

For $i\ge1$ some pair has exponent
$n\le\lambda_i+.00001$ on the piece.
As in \eqref{eq:majorant-mean}, first allow all orders of the four
primes with the factor $1/4!$, omitting coincidences
with negligible error. A smooth choice of such a pair follows by the ordered
telescoping of the two products defining the difference,
using all factors one at index $J+1$. On each summand
use the pair for which the individual difference occurs.
The exponents satisfy
\[
      e\le n\le\lambda_i+.00001,\qquad
              n+D_i\le .99999 .
\]
When $D_i-t>2\alpha$ assign the mark to the first group.
The remaining factors may be divided between the first
two groups with respective exponent bounds
\[
 n-\eta-t,\qquad D_i-n+\eta .
\]
The third group is empty. Both bounds are nonnegative,
and \eqref{eq:prime-placement} holds for sufficiently small $\eta$,
since the last three tests are at most
\[
 n+D_i,\quad 5D_i-3n,\quad 4D_i-2n
\]
up to $O(\eta)$. The pair satisfies \eqref{eq:primitive-character-mean} after
separation by Siegel--Walfisz~\cite[Theorem~10.11]{Ked} for one prime with
the other fixed, and has bounded multiplicity.
The previous finite realization applies with support
losses sufficiently small for these finitely many margins.
Indeed $e>.428$, $D_i<T\le.57125$, so that the
last two estimates are below $1.58$ and $1.44$,
respectively. On piece zero the argument for small moduli in the
proof of \eqref{eq:product-distribution} suffices. In that argument one may
replace the exponent $.41$ by any fixed exponent less
than $1/2$, since the term $\sqrt N M$ there still
saves a power and the treatment of the smaller
conductors is unchanged. The smooth angular factors
permit exactly the same separation. Cross-prime
repetitions remain negligible as in \eqref{eq:fourth-prime-weight}.

\emph{Angular comparison.}
Let $\kappa_i$ be the limiting density of
the excess with the additional factor $\rho_i$.
It is the integral after \eqref{eq:majorant-mean} with $C\rho_i$ in place
of $C$ at $u=1$. In particular $\kappa_{J+1}=\kappa$.
We have $\kappa_i\le U_i$ where
\[
 U_0=0,\qquad U_i=B(\lambda_i,a)\ (1\le i\le J),\qquad
                    U_{J+1}=B(e,a).
\]
Indeed $\rho_i$ vanishes unless every pair sum exceeds
$\lambda_i\ge e$, for $1\le i\le J$.
The same prime number theorem and exact mean argument
as in \eqref{eq:majorant-mean} applies separately to each piece.

Write $V_i=V_-(D_i-t,\alpha)$. Since
$0\le V_0\le\cdots\le V_J\le V$, the new upper
comparison at $t$ is at most
\begin{equation}
 \begin{aligned}
 &V+\kappa_{J+1}V-\sum_{i=0}^J(\kappa_{i+1}-\kappa_i)V_i\\
 &=V+\kappa_{J+1}(V-V_J)
          +\sum_{i=1}^J \kappa_i(V_i-V_{i-1})\\
 &\le (1+U_{J+1})V-\sum_{i=0}^J(U_{i+1}-U_i)V_i .
 \end{aligned}                                             \label{eq:singleton-upper-bound}
\end{equation}
Thus only upper bounds for angular integrals are needed.
We verify that $U_{i+1}-U_i\ge0$ for every $i$.
For fixed $a$ write $r=1-2E$. The two vertex products in the
definition of $p_0$ differ by $16r^3$, and
\[
 p_0=(1-3r)(1+r)^3,\qquad
 \frac{dp_0}{dr}=-12r(1+r)^2,\qquad
 d=\min\{2r,[3r+1-4a]_+\}.
\]
Here $0<r<1/3$. In particular $p_0>0$, and on every interval
of differentiability $0\le d'\le3$. Hence
\[
 \frac{d}{dr}\left(32r^3-\frac83d^3\right)
 =96r^2-8d^2d'\ge0 .
\]
This expression inside the derivative is continuous and vanishes
at $r=0$. The remaining term $32r^3(2r^2+r^4/15)/p_0$ is
nonnegative and increasing. Taking the minimum with the positive
constant $(4a-1)^3/(24a^3(1-3a))$ preserves nonnegativity
and monotonicity. Since $\lambda_1>\cdots>\lambda_J>e$,
\[
 0=U_0\le U_1\le\cdots\le U_{J+1}.
\]
The same inequalities hold after applying a common upward
rounding to the $U_i$.

\subsection{The pair comparison}
\label{sec:two-mark-comparison}

\sectionopening{In this subsection, we apply the decomposition of
Section~\ref{sub:recover} with a second, smaller marked prime. The sign now
requires a lower bound for the sifted sum.}

For the four cutoffs $\alpha\le .07$ put $t=s+u$. Use only rectangles on which
\[
     t<.428,\qquad s+2u<T,\qquad T-t>2\alpha .
\]
Use zero on other rectangles.
\begin{lemma}[Pointwise comparison for two marks]\label{lem:pairpoint}
For the quotient by both marks let $S$ be the exact sifted
indicator, $P={\bf1}_{m\ {\rm prime}}$ and
$E^{(i)}=E_4(\rho_{i+1}-\rho_i)$. If $L\le S\le U^{(i)}$
at levels $T$ and $D_i$, respectively, then
\[
 PS\ \ge\ (P+E_4)L-\sum_{i=0}^J E^{(i)}U^{(i)}.
\]
\end{lemma}
\begin{proof}
Since $E^{(i)}\ge0$ and $\sum_i E^{(i)}=E_4$, the difference is
\[
 P(S-L)+\sum_i E^{(i)}(U^{(i)}-L)\ge0.\qedhere
\]
\end{proof}
Use the same eligible primes throughout, also when $m$
shares a factor with $N$.

For $P+E_4$ put just the large mark in its prescribed group
in \eqref{eq:majorant-ranges}. The smaller mark comes first in the
complement, with square $s+2u<T$. The first residual square
follows from $T-t>2\alpha$ and the rest from the even cubes.
The discrepancy argument for the majorant is linear in the
modulus coefficients. In the three smooth factors case of
Maynard~\cite[Proposition~5.4]{May} take just the large mark as $q$.
The other mark stays in the complementary modulus $r$.
Its multiplicity is bounded since there are only boundedly
many prime factors of $r$ with exponent at least $\alpha$.
Cross-group repetitions contribute a negligible amount as in
\eqref{eq:marked-density}.

For $E^{(i)}$, $i\ge1$, keep the chosen pair in the
four-prime product of exponent $n\ge e\ge .42865$ with
$n+D_i\le .99999$. Both marks fit in group one since
$t<.428$. Divide the remaining factors into two groups with upper bounds
$n-\eta-t$ and $D_i-n+\eta$ by the upper cubes. Thus
the three final inequalities are as for \eqref{eq:singleton-upper-bound}.
The residual upper level exceeds $.499999-.428>\alpha$
for $\alpha\le .07$ on the pair terms used here. For $i=0$
use the small-modulus estimate for the four original
prime variables as above. The coprime means and angular densities
therefore factor in exactly the same manner.

Write $L_*=V_-(T-t,\alpha)$, $V_i=V_+(D_i-t,\alpha)$.
Then $V_0\ge\cdots\ge V_J\ge L_*$ by monotonicity and
$D_i<T$. Putting $H_i=U_i$ for the angular upper bounds
of \eqref{eq:singleton-upper-bound}, Lemma~\ref{lem:pairpoint} gives the lower density
\begin{equation}
\begin{aligned}
 &(1+\kappa_{J+1})L_*-\sum_{i=0}^J(\kappa_{i+1}-\kappa_i)V_i\\
 &=L_*-\kappa_{J+1}(V_J-L_*)-\sum_{i=1}^J\kappa_i(V_{i-1}-V_i)\\
 &\ge (1+H_{J+1})L_*-\sum_{i=0}^J(H_{i+1}-H_i)V_i .
\end{aligned}
\label{eq:pair-lower-bound}
\end{equation}
This remains valid upon increasing the $H_i$ with $H_0=0$.
For a nonnegative measure on any rectangle we may take
the positive part of a uniform lower estimate on that rectangle.

\subsection{Directed evaluation}
\label{sec:directed-order-nine}

\sectionopening{In this subsection, we enclose the integrals of
Sections~\ref{sub:recover} and~\ref{sec:two-mark-comparison} by rational sums.
Section~\ref{sec:conclusion} uses the resulting integer coefficients.}

For $\alpha=\beta$ put $t=s$. The only order-nine term needed is
the negative singleton with $.26275\le s<.2945$.
On each strip $0<T-h\le T-t\le T-l<4\alpha$.
With $u=((T-l)/\alpha-3)_+$ set
\[
 P(u)=1+\int_0^u
     \left(\sum_{j=1}^{13}\frac{(-1)^{j+1}y^j}{j}\right)
     \left(\sum_{m=0}^{12}\frac{(-1)^m y^m}{2^{m+1}}\right)dy .
\]
Here $u<.6$, so the alternating series bound the
two nonnegative factors $\log(1+y)$ and $1/(2+y)$
from above. The delay equations give
\[
 V=\frac4{T-t}\left(1+
   \int_0^{((T-t)/\alpha-3)_+}\frac{\log(1+y)}{2+y}\,dy\right)
 \le \frac{4P(u)}{T-t}.
\]
For the lower terms define
\[
 W_i=
 \begin{cases}
 0,&D_i-h\le2\alpha,\\
 \displaystyle\frac4{D_i-h}\log\left(\frac{D_i-h}\alpha-1\right),
      &D_i-h>2\alpha .
 \end{cases}
\]
Indeed $V_i\ge W_i$ since the lower function increases
and $D_i-l<4\alpha$.

\Needspace{9\baselineskip}
\begin{lemma}[The signed contribution of a singleton strip]\label{lem:strip}
For a unit negative term the contribution of this strip
is at least
\begin{equation}
 \begin{aligned}
 &-(1+U_{J+1})P(u)\,\frac4T\log\frac{h(T-l)}{l(T-h)}\\
 &\hspace{2em}+\sum_{i=0}^J(U_{i+1}-U_i)\frac{h-l}h\,W_i .
 \end{aligned}                                             \label{eq:strip-contribution}
\end{equation}
\end{lemma}
\begin{proof}
Integrate \eqref{eq:singleton-upper-bound} against $-dt/t$. For the negative term use
the upper bound for $V$ and
\[
 \int_l^h\frac{dt}{t(T-t)}
 =\frac1T\log\frac{h(T-l)}{l(T-h)}.
\]
For the positive terms use $V_i\ge W_i$, $U_{i+1}\ge U_i$ and
$\int_l^h dt/t\ge(h-l)/h$.
\end{proof}
In Lemma~\ref{lem:strip} use scale $10^{15}$. Round the first line down with
the odd series for $\log x$ in $z=(x-1)/(x+1)$, namely
$2\sum_{j=0}^{23}z^{2j+1}/(2j+1)$ plus
$2z^{49}/(49(1-z^2))$ for $x\ge1$. In the second line first round each
$(h-l)W_i/h$ down, using the first 12 terms of the
same logarithm series without a remainder. Multiply
by the exact nonnegative rational weights, add and
round down again.

Summing over the specified singleton gives the coefficient for unit amplitude
\begin{equation}
 -1619842399468353\cdot 10^{-15}.
 \label{eq:singleton-coefficient}
\end{equation}

For each of the other four cutoffs we give one rule covering
both signs. The large marks have successive endpoints
\[
 .25575,\ .26275,\ .2945,\ .31,\ .32,\ .333 .
\]
The small marks have successive endpoints
\[
 \alpha,\ .07,\ \beta,\ .105,\ .1195,\ .1345,\ .14275,\ .15175,\ .16675 ,
\]
omitting any empty band. For these cutoffs
$D_i-s\ge .499999-.333>2\alpha$, so every singleton
excess term admits the lower continuation.
Refine the smaller bands at multiples of $.00005$ and keep
the same $1547$ strips for the larger bands. Use
$Q_0=10^6$, $A_0=Q_0\alpha$ and fixed point scale $10^{15}$.
Round $T$ down and both upper endpoints of the marks up
to multiples of $1/Q_0$. Test the three strict pair
inequalities with these rounded values. In evaluating a
density use the rounded upper endpoint for each mark and the
rounded lower $T$. Since $D_i$ is on the same grid, this
rounds all residual arguments down, which increases $V_+$
and decreases $V_-$.

For $0<R\le .32$ and $w=R/\alpha\le64/11$ put
\[
 J_0(v)=\int_0^v\frac{\log(1+y)}{2+y}\,dy,\qquad
 J_j(v)=\int_0^v\frac{J_{j-1}(y)}{j+2+y}\,dy\quad(j=1,2)
\]
for $v\ge0$, and set $J_j(v)=0$ for $v<0$.
The delay equations give
\[
 \begin{aligned}
 V_+(R,\alpha)&=\frac4R\big(1+J_0(w-3)+J_2(w-5)\big),\\
 V_-(R,\alpha)&=\frac4R\big(\log(w-1)+J_1(w-4)\big)
                                      &&(w>2).
 \end{aligned}
\]
The lower density vanishes at $w\le2$. Indeed the
logarithm in the lower function produces $J_0$ in the
upper function upon integration from $w=3$. Each next
integration shifts the threshold by one and inserts the
next denominator $j+2+y$ after translation. No further
lower correction enters before $w=6$. Here the residual
never exceeds $.57125-.25575<.32$.

Use mesh $1/A_0$ on $[0,(320000-3A_0)/A_0]$. The index
of a term $J_j(w-3-j)$ is
$\max(0,Q_0R-(3+j)A_0)$. For the logarithms take
$z=(x-1)/(x+1)\in[0,21/32]$ and use the first $32$
terms of the odd series with upper remainder
$2z^{65}/(65(1-z^2))$. Round the initial power, successive
multiplications by the exact rational $z^2$, each term
and the remainder outwards. For each upper integral
increment take the numerator at the right endpoint and
denominator at the left, reversing these choices for a
lower increment. For $J_0$ only, use the right endpoint of
the entire integrand for the upper sum and the left endpoint for
the lower sum for the choices in this table.
\[
 \begin{array}{c|l}
 \alpha & \text{marks}\\ \hline
 .060,\ .064 & \text{singletons and pairs with smaller index at least }2\\
 .070 & \text{all singletons and pairs}
 \end{array}
\]
For $\alpha=.055$ and for the remaining pairs at $.060,.064$,
retain the separate bounds on numerator and denominator.
The endpoint rule is valid throughout
$0\le y\le7/3$ since
$\log(1+y)\le\log(10/3)<1.3\le(2+y)/(1+y)$,
so $\log(1+y)/(2+y)$ is increasing there.
Round increments and densities outwards.

\begin{proposition}[Directed bounds for the order-nine terms]\label{prop:late}
For $\alpha\in\{.055,.060,.064,.070\}$ let $A$ be a uniform
upper bound from \eqref{eq:singleton-upper-bound} on $[l,h)$ and $B$ a uniform
lower bound from \eqref{eq:pair-lower-bound} on $[l,h)\times[a,b)$.
Round the angular bounds $H_i$ upwards, preserving their order.
The respective signed contributions are bounded below by
\[
 -A\frac{h-l}{l},\qquad
 [B]_+\frac{h-l}{h}\frac{b-a}{b}.
\]
Use the original endpoints. Round the first harmonic mass up,
the two others down, and each signed contribution down to
units of $10^{-15}$ before summation. More precisely, put
$M=10^{15}$ and
\[
 m^+(l,h)=\left\lceil M(h-l)/l\right\rceil,\qquad
 m^-(l,h)=\left\lfloor M(h-l)/h\right\rfloor .
\]
After rounding the $H_i$ and the densities, form $A$ and $B$
by exact rational arithmetic. The integers to add are
\[
 -\lceil A m^+(l,h)\rceil,\qquad
 \left\lfloor [B]_+m^-(l,h)m^-(a,b)/M\right\rfloor .
\]
A pair rectangle failing any of the three strict tests contributes
zero to the lower bound.

\end{proposition}
\begin{proof}
For a singleton write the last expression of \eqref{eq:singleton-upper-bound}
as
\[
 V+U_{J+1}(V-V_J)+\sum_{i=1}^J U_i(V_i-V_{i-1}).
\]
The coefficients of the $U_i$ are nonnegative. For a pair the
corresponding coefficients of $H_i$ in \eqref{eq:pair-lower-bound} are
$L_*-V_J$ and $V_i-V_{i-1}$, all nonpositive. Thus rounding
the angular bounds upwards decreases the signed estimate in
both cases. On $[l,h]$ we have
\[
 (h-l)/h\le\int_l^h dt/t\le(h-l)/l .
\]
Use the upper mass for a nonpositive lower bound on a negative
singleton. For pairs the true count is nonnegative, so a negative
lower bound may first be replaced by zero. The product of the
two lower masses then suffices. Summing the downward rounded
contributions preserves the inequality.
\end{proof}

\begin{lemma}[Separation of the two smallest bands]\label{lem:pairbands}
Fix a large band of index $j\in\{16,\ldots,20\}$.
For $\alpha=.055,.060,.064$ let $L_0,L_1$ be the lower bounds
from Proposition~\ref{prop:late} for pairs with smaller exponent
in $[\alpha,.070)$ and $[.070,\beta)$, respectively.
For nonnegative amplitudes $x_0,x_1$ their joint contribution
is bounded below by $x_0L_0+x_1L_1$ in the same normalization.
For $\alpha=.070$ only the second term occurs.
\end{lemma}
\begin{proof}
Each marked pair with smaller exponent in $[\alpha,\beta)$
belongs to exactly one of the two half-open intervals.
The larger exponent is at least $.25575>\beta$, so interchanging
the two primes adds no further choice. Apply the lower bound on
each interval before multiplying by its amplitude. Exact endpoints
are negligible by Lemma~\ref{lem:endpoints}.
\end{proof}

\paperpart{The upper sieve and the finite comparison}\label{part:upper}

\section{Upper sieve on complete products}
\label{sec:capdirect}\label{sec:upper-product-sieve}

\sectionopening{In this section, we prove \eqref{eq:uppergoal} of
Section~\ref{sec:weight}. We increase the level of the upper sieve
successively and estimate the contribution of each change.}

\begin{proposition}[Upper sieve for products of primes]\label{prop:upper}
Put $\mathcal L=\log N$, $H_N=C_NN/\mathcal L^2$ and
$\delta=|I|\ge\mathcal L^{-A}$. Let $0\le w\le1$ be smooth with
\[
 \operatorname{supp}w\subset I\cap[\mathcal L^{-A-6},1-\mathcal L^{-A-6}],
 \quad \int w=\delta+o(\delta),\quad
 \|w^{(j)}\|_\infty\ll_j\mathcal L^{C_j}.
\]
The estimate is uniform in the position of $I$ for fixed derivative bounds.

Let $2\le j\le18$, $m=\prod_{i=1}^j\ell_i$ for individually indexed primes
$\ell_i$, and let $V$ be a fixed nonnegative bounded step function
of their exponents $\log_N\ell_i$ as in \eqref{eq:product-density}, supported
where each exponent is at least $.055$. Its limiting trace from
$m<N$ on the unit simplex is denoted by $V_-$. We prove
\begin{equation}
\begin{aligned}
 \frac1{\delta H_N}
 \sum_{\substack{\ell_1,\ldots,\ell_j\\N-m\ {\rm prime}}}
 w(1-m/N)V
 &\le K\int_{\sum t_i=1}V_-(\mathbf t)
           \frac{dt_1\cdots dt_{j-1}}{\prod_i t_i}+o(1),\\
 K&=6.536896.
\end{aligned}\label{eq:upper-sieve-products}
\end{equation}
All fixed symmetry divisors may be applied on both sides.
\end{proposition}
The auxiliary primes introduced below divide the sieve modulus.
The rank of an initial segment counts these primes, independently of $j$.

\subsection{Levels and placements}\label{sub:levels}

\sectionopening{In this subsection, we define the levels through the seventh
prime factor of the auxiliary modulus and verify the hypotheses of
Section~\ref{sec:products}.}

Write $t_1\ge t_2\ge\cdots$ for the descending
auxiliary exponents and $S_i=\sum_{\nu\le i}t_\nu$. We first specify the
levels in ideal variables. A common contraction of these
auxiliary exponents gives the strict inequalities on the actual support.

Put $\Theta=.61795$, $\rho=.19998$, $\sigma=.2468$ and
$e=1/480000$. Start with all descending prime variables of
exponent $<\rho$. At rank three, for $x\ge y\ge z$,
take the maximum of the following admissible levels.
A subset of the variables with mass $b$ gives the level
\[
 L(b)=\min\left(\Theta,\frac{1+b}2-e,
               \frac{121/64-3b}2-e,\frac{105/64-2b}2-e\right).
\]
For $b\le\sigma$ we may also take
\[
 L_+(b)=\min\left(\Theta,\frac{1+b}2-e,\frac{9.742-23b}{7}\right).
\]
 
At each rank $3\le j\le7$ we also allow the level
$W_j$ if all full squares of the initial segment hold at $W_j$.
At rank three test just the first two full squares.
The condition at the third prime implies the third square inequality.
Put
\begin{equation}
\begin{aligned}
 E_j&=\max\Big(\{2y\}\cup
    \Big\{\sum_{2\le l<i}t_l+2t_i:4\le i<j\Big\}\Big),\\
 W_j&=\min\left(\Theta,\frac{32.742-23t_j}{53},
                   .6234-\frac{t_j}2,1-E_j\right).
\end{aligned}\label{eq:admissible-levels}
\end{equation}

\emph{The subsets at each rank.}
For a nonempty $J\subseteq\{1,\ldots,j\}$ put
\[
 d(J)=\sum_{i\in J}2^{i-1},\qquad b(J)=\sum_{i\in J}t_i .
\]
We identify $J$ with $d(J)$ in the numerical calculations.
For each $J$ test $L(b(J))$ and, if $b(J)\le\sigma$, also
$L_+(b(J))$. Each inequality is tested at the level under
consideration.

At rank three put $(x,y,z)=(t_1,t_2,t_3)$. For
$d(J)\in\{1,3,5,6,7\}$ a proposed level $D$ must satisfy
\[
 \max(2x,x+2y)<D,\qquad
 \begin{cases}
 x+z+2y<D &\text{if }d(J)=5,\\
 y+z+2x<D &\text{if }d(J)=6.
 \end{cases}
\]
For $4\le j\le7$ use both inequalities in \eqref{eq:square-conditions}
on $t_1,\ldots,t_j$. Only the subsets containing $j$ are new.
Their indices are
\[
 \begin{array}{c|cccc}
 j&4&5&6&7\\ \hline
 d(J)&8,\ldots,15&16,\ldots,31&32,\ldots,63&64,\ldots,127 .
 \end{array}
\]
Let $\mathcal D_j$ consist of the admissible levels for the
indicated subsets at rank $j$, together with $W_j$ when its
own inequalities hold. Define
\[
 L_3=\max\mathcal D_3,\qquad
 L_j=\max\bigl(\{L_{j-1}\}\cup\mathcal D_j\bigr)
 \quad(4\le j\le7).
\]
We keep $L_7$ thereafter. At odd indices retain a term
precisely when $S_i+2t_i$ is below the current level.
At $i=1$ this follows from $3\rho<\Theta$. At $i=3,5,7$
the respective inequalities are
\[
 x+y+3z<L_3,\qquad S_5+2t_5<L_5,\qquad S_7+2t_7<L_7.
\]
Equality on the integration boundaries does not affect the integrals.

The choice $J=\{1\}$ always gives $(1+x)/2-e$, since
$3x<(1+x)/2-e$ follows from $5\rho<1-2e$
and the other three bounds in the minimum are larger.
Every level used from rank three onwards therefore
exceeds $1/2-e$. We write $w=t_4$ at rank four.

\emph{Support and distribution.}
We apply Proposition~\ref{prop:products} with
\eqref{eq:product-level}--\eqref{eq:first-frequency}, with the estimates \eqref{eq:dispersion-lengths}--\eqref{eq:spectral-norms}
and the two sufficient spectral tests \eqref{eq:prime-placement} and
\eqref{eq:moment-range}, together with the variable-power criterion
of Proposition~\ref{prop:moment}. Assume $\kappa\le n\le1/3+\epsilon_0$
as there. For a subset of mass $b$ at its original level $L=L(b)$,
the last square at a retained third variable follows
from its cube, including the complement square if
that variable is unselected. Any later variable after the
fixed subset obeys the full squares by the retained
odd cubes and descending order, until the next change
where the new tests apply. After the last selected
variable the complement and full squares coincide.

Put $A=n-\eta$ for $\eta>0$ sufficiently small.
If $A\le L-b$ the upper bounds for the three groups
in \eqref{eq:factor-placement} are $A,b,L-b-A$. Place the selected
factors in the second group. The complement square
guarantees that the unused total in the first and
third groups is at least twice the next size.
One of them therefore accommodates it. If $A>L-b$,
use $A,L-A,0$ and the full squares for all factors.
Write $q,s,r$ for the three upper bounds, with $s=b$
in the first placement and $s<b$ in the second.

Here $L>A$ since the candidate actually chosen
dominates the first-variable level.
In both placements $q+s+r=L$,
$q<n$ and $n+L<1$. In the first,
\[
 2n+2r+s=2L-b+2\eta\le1-2e+2\eta,
\]
and in the second this quantity is $n+L+\eta<1$.
The remaining left sides in \eqref{eq:prime-placement} are
\[
 \begin{aligned}
 n+q+2r+5s&=2L+3s+\eta\le121/64-2e+\eta,\\
 n+q+2r+4s&=2L+2s+\eta\le105/64-2e+\eta .
 \end{aligned}
\]
This also covers actual loads smaller than the
upper bounds by monotonicity. In particular one does
not require $L-b>1/3$ in the second placement.

For $b\le.2125$ the additional level $L=L_+(b)$
equals the original one, since $2L+3b\le1+4b-2e$
and $2L+2b\le1+3b-2e$.
For $.2125<b<.236$ use \eqref{eq:moment-range} with the actual
selected group and nominal exponent $T=L_+(b)$.
Indeed $.606<T\le.61795$, $T-b>.37$,
$2T\le 1+b-2e$. Insert the unselected factors by
the same complement squares in the two groups with upper bounds
$A=n-\eta$ and $T-b-A$. Both are positive throughout
the required range of $n$. The last square of a retained
third factor follows again from the cubic inequality.

For this test fix $\eta$ sufficiently small compared
with the strict margins. After contraction by a common
factor $\lambda<1$ sufficiently close to one, retain
the same $T$ as nominal upper bound. With
$s=\lambda b$ the loads then satisfy
\[
 q\le\lambda A,\qquad
 r\le\lambda(T-b-A)\le T-s-A,\qquad
 .212<s<.236,\qquad 2T<1+s .
\]
In particular take $(1-\lambda)b<e$. This gives
\eqref{eq:factor-placement} with the appropriate margin for the short
additional factors. The lower and upper distances
from the selected-mass endpoints are uniform for
fixed $\lambda$. Use a separate, smaller $\eta$
for the width argument below. The two choices are
compatible since they affect the placement proof
of a retained term independently of the rule for truncating the sieve.

\begin{lemma}[Uniform margins in the moment criterion]\label{lem:extended}
Suppose $.236\le s\le.2468$, $T-s\ge .334$ and $7T+23s\le9.742$.
Then there exists an integer $7\le p\le34$ such that
\[
 B_p(s)<-.000010,\qquad G_p(s,T)<-.000040.
\]
\end{lemma}
\begin{proof}
Put
\[
 p=1+\left\lfloor\frac{s-9/64}{1/4-s-.000005}\right\rfloor .
\]
The quotient increases with $s$, so its endpoint values give
$7\le p\le34$. Thus
\[
 B_p(s)<-.000010,\qquad
 \frac1p\ge\frac{1/4-s-.000005}{7/64}.
\]
For the second bound use $p$ at most one plus the
displayed quotient. Consequently
\[
\begin{aligned}
 G_p(s,T)
 &=2T+4s-2.140625-\frac{.28125}p\\
 &\le \frac{2\cdot9.742}{7}-2.140625
       -\frac{18}{7}(.25-.000005)<-.000040 .
\end{aligned}
\]
\end{proof}
In particular
\[
 T\le4.314/7<.616286,\qquad
 1+s-2T>.0034,\qquad 4T+s<2.713 .
\]
Assume the middle group consists of whole squarefree
rough factors, with a placement as in \eqref{eq:factor-placement}
on the medium range in question. All estimates are uniform
in the range. The placement, branch and moment may depend
on its length exponent $n$. The same reduction gives
\eqref{eq:product-distribution} by the variable power criterion
\eqref{eq:PowerCriterion} and Lemma~\ref{lem:extended}. Here $s$ is the nominal upper
bound $\sigma_0$ of that criterion. Before perturbation
the actual selected load is $s$, and $T-s-n-r\ge-\eta$.
Also $n+T<1$ and $2n+2r+s\le 2T-s+2\eta<1$ give
the required margins in \eqref{eq:dispersion-lengths}.

Both inequalities have fixed margin, so the small losses
from placement and support perturbations can be absorbed.
This conclusion also covers the regular spectrum
with $\xi=0$. The integer power is chosen at the ideal
exponents, so all analytic conditions have margin
independent of the location of a power transition.

The other medium estimates apply with the same fixed
margins from $n+T<1$ and $2T<1+s$. For the small-prime
margin and the mesh, keep the nominal values when
choosing $p$. Changes of exponents are harmless once
the errors are smaller than the uniform power saving. In the absence of
a medium variable the argument with one or two long smooth
factors is unchanged. For $s=b\in[.236,.2468]$ the level
$T=L_+(b)$ satisfies the hypotheses, since
$9.742-30s\ge2.338$. The complement squares give the
placement as before. In particular $T-s>1/3+\epsilon_0$
for sufficiently small $\epsilon_0$.

\emph{Widths.}
Suppose $T=W_j$ is the last chosen level on a retained
vector. Write $x=t_1$, $y=t_2$, $z=t_3$, $v=2T-1$.
If $v\le x$ take the first variable as middle group.
The outer groups $A,T-A-x$ accommodate all the other variables
by the full squares. Here $T-x\ge(1-x)/2-e>1/3+\epsilon_0$ because
the level chosen is at least the first subset level.
The regular tests hold since
$2T+3x\le1+4x$ and $2T+2x\le1+3x$, with $x\le\rho$.
For $2T-x\le1$ use the contraction described below
at a limiting equality. In the remaining case $v>x$ put $x$ in the
middle and insert variables $2$ through $j-1$ into the
outer groups with upper bounds $A,T-A-v$. The outer
upper bounds sum to $1-T\ge E_j$. Thus except possibly at
variable three, the unused sum is at least twice the size
of each proposed variable at that insertion, so one of the
two groups accommodates it. In particular, for the
third variable, $x+z\ge v$ implies $y+2z\le1-T$ by the
retained cube. In the other case,
$y+2z\le x+2z<3v/2\le .35385<1-T$.

Continue with all three groups until the first
failure, with upper bound $v$ in the middle.
On the first failure put the failing variable into
the middle, freeze the resulting load $s$, and
finish in the outer groups with upper bounds $A,T-A-s$.
Indeed, if the former outer loads are $q,r$ and the
failing size is $t$, then $q+t>A$ and $q+r+s+t\le T$
by its full square, since $s$ already includes the failing
variable. Thus $r<T-A-s$. Each subsequent variable
fits one of the two outer groups by the same full squares.

Since $t\le t_j$, one has
\[
 v<s\le v+t_j\le.2468,\qquad
 7T+23s\le 53T+23t_j-23\le9.742 .
\]
If no insertion fails, write $s\le v$ for the
\emph{actual} middle load instead. In the two cases
put $T_*=T$ and $T_*=T-v+s$, respectively. In both,
before contraction,
\[
 q\le A,\qquad r\le T_*-A-s,\qquad
 2T_*-s\le 1,\qquad T_*\le T .
\]
Indeed in the second case $2T_*-s=1-v+s\le1$.
For $s\le.2125$ apply \eqref{eq:prime-placement}. The last
two regular tests follow as for $L_+$ from $2T_*\le1+s$,
allowing the small error $\eta$ in the outer placements.
The diagonal after contraction is at most
$2n(1-\lambda)+\lambda(1+2\eta)<1$ for sufficiently
small $\eta$ relative to $1-\lambda$, using $A=n-\eta$.

For $.2125<s<.236$ apply \eqref{eq:moment-range} with the
contracted middle mass $\lambda s$ and the nominal level
\[
        T'=\max\{.606,\ A+\lambda(T_*-A)\}.
\]
This is at most $.61795$. The outer loads satisfy
$\lambda q\le\lambda A$ and $\lambda r\le T'-\lambda s-A$.
If $T'=.606$ we have $2T'-\lambda s<1$ with fixed
margin for $\lambda$ close to one. On the other branch
\[
 2T'-\lambda s
   =2(1-\lambda)A+\lambda(2T_*-s)
   \le 2(1-\lambda)A+\lambda<1
\]
uniformly for fixed $\lambda$. The mass again stays a
fixed distance inside $(.212,.236)$. For the subsequent
mesh one may even increase $T'$ by $.01(1-\lambda)$.
Indeed $A<.34$ and $T_*\le.61795$ leave more than
$.27(1-\lambda)$ below the ceiling. The diagonal gap
on the second branch is at least $.32(1-\lambda)$,
and on the first branch is bounded below by a fixed
positive constant for $\lambda$ sufficiently near one.

Finally $s\ge.236$ is possible only on a failure,
since $v\le.2359$. Apply the preceding variable power estimate at $T'=\max(T,s+.334)$.
This has $7T'+23s\le9.742$ by $30s+7\cdot.334\le9.742$
and retains the outer placement bounds. The fixed
analytic margin permits the same small contraction
as before. The placements may depend on $n$, while the
iteration uses only the original initial segment data. Fix the
contraction first, then $\eta$ and finally the
support errors and the small-prime margin.

In particular at rank seven $E_7$ includes
$t_2+t_3+t_4+t_5+2t_6$, covering the last preliminary
insertion. The first failure then has size at most $t_7$.

\subsection{Finite comparison and radial integrals}\label{sub:radial}

\sectionopening{In this subsection, we express the changes of level of
Section~\ref{sub:levels} as integrals. With the smallest prime exponent fixed,
the other exponents occur through their ratios to it.}

Fix $h>0$ sufficiently small. At the $j$th step write
\[
 \mathbf t=(t_1,\ldots,t_j),\qquad t_1\ge\cdots\ge t_j\ge h,
 \qquad R=T-\sum_{i=1}^j t_i,\qquad w=t_j.
\]
Initially $(R,w)=(\Theta,\rho)$. For odd $j$ choose the level
before testing $R>2w$. If $R\le2w$, omit $\mathbf t$ and all
its extensions. Retain every term of even index.
For $j=1,2$ use $3\rho<\Theta$. At subsequent even indices
the preceding cubic inequality and $t_j\le t_{j-1}$ give $R\ge w$.

We now give the finite analogue of Lemma~\ref{lem:oneside} and \eqref{eq:iterated-density}.
\begin{proposition}[Finite sieve comparison]\label{prop:finite}
Use $G_j=F$ at even depth and $G_j=f$ at odd depth.
Set the value of an omitted tuple equal to zero. For a retained tuple
$\mathbf t$ use the value
\begin{equation}
 B_h(\mathbf t)=\frac{G_j(R/h)}h-
               \int_h^w B_h(\mathbf t,v)\frac{dv}{v}.\label{eq:sieve-recurrence}
\end{equation}
Let $A_h$ be given by the same recursion, with $1/h$ in place of
$G_j(R/h)/h$. Then
\[
 (-1)^j\bigl(B_h(\mathbf t)-A_h(\mathbf t)\bigr)\ge0.
\]
For constant continuation at the current level,
$B_h(\mathbf t)=G_j(R/w)/w$ on retained tuples.
\end{proposition}

\begin{proof}
Since $S_j\ge jh$ and $T\le\Theta$, the recursion terminates.
The rough divisor polynomial integrated against the ordered
measures $dt_i/t_i$, with its initial sign removed and divided
by $h$, satisfies the recursion for $A_h$. At a retained tuple,
\[
 (-1)^j(B_h-A_h)(\mathbf t)
 =\frac{(-1)^j(G_j(R/h)-1)}h+
 \int_h^w(-1)^{j+1}(B_h-A_h)(\mathbf t,v)\frac{dv}v.
\]
The first term is nonnegative by $F\ge1\ge f$. The second
is nonnegative by backward induction, since both values vanish
on omitted tuples.

For constant continuation write $D(v)=G_j(R/v)/v$. On each
interval of differentiability the delay equations give
\[
 -D'(v)=\frac{G_{j+1}((R-v)/v)}{v^2}.
\]
Indeed if $j$ is even, $R/v\ge1$ and $(sF(s))'=f(s-1)$,
with $f=0$ for $s\le2$. If $j$ is odd, retention implies
$R/v>2$, so $(sf(s))'=F(s-1)$ applies. The first case
also covers an omitted odd extension since its value is zero.
Integrating on $[h,w]$ and using continuity at the break points,
\[
 \frac{G_j(R/w)}w=\frac{G_j(R/h)}h-
 \int_h^w\frac{G_{j+1}((R-v)/v)}v\frac{dv}v.
\]
The right side is \eqref{eq:sieve-recurrence} after substitution at
the next depth. Backward induction proves the formula.

\end{proof}

For two choices of level at rank $k$ followed by constant
continuation, write $\Delta B_h=B_h^{\rm new}-B_h^{\rm old}$.
Let $\mathcal D_k$ consist of the ordered tuples with
$h\le t_k\le\cdots\le t_1\le\rho$ retained through rank $k-1$.
At every earlier depth the first terms of \eqref{eq:sieve-recurrence}
cancel. Iterating the difference of the integrals therefore gives
\[
 \Delta B_h(\varnothing)=(-1)^k
 \int_{\mathcal D_k}\Delta B_h(\mathbf t)
                         \prod_{i=1}^k\frac{dt_i}{t_i}.
\]
In this formula use Proposition~\ref{prop:finite} separately
for the two continuations, assigning zero to an omitted tuple.
Thus the domain is common even if just one of the two levels
satisfies $R>2w$ at an odd rank.

Start at constant level $\Theta$ and make the five changes
in order of increasing rank, each initially followed by
a constant continuation. The third level only decreases,
so its contribution can be bounded by extending the nonnegative
integral below $h$. Every later change raises the level
weakly, and its saving may be restricted to any of the
included regions. These regions are present for all small
enough $h$. Indeed the angular and delay coordinates in
the included quadratures are bounded, and the radial
variable $Y$ is bounded above by the old threshold
there. The smallest auxiliary exponent is $1/Y$. The factor $2e^{-\gamma}$
converts $B_h(\varnothing)$ to the normalization of
\eqref{eq:marked-density} before contraction.

\emph{Radial formulas.}
Write $\bar F=F/(2e^\gamma)$, $\bar f=f/(2e^\gamma)$
with $\bar f=0$ below two. The ordinary upper bound with
first cutoff $\rho$ and total level $\Theta$ is
\[
 \frac4\rho\,\bar F(\Theta/\rho)
 =\frac4\Theta+
 \frac4\Theta\int_0^{\Theta/\rho-3}\!\frac{\log(1+t)}{2+t}\,dt
 \le \frac4\Theta+\frac{(\Theta/\rho-3)^2}{\Theta}.
\]
To see the changes, apply the fixed-cutoff recursion
\eqref{eq:sieve-recurrence}, first at the constant level $\Theta$ and
then after each successive update. A change at variable
$k$ enters with sign $(-1)^k$ against the ordered
measure $\prod_{i\le k}dt_i/t_i$. The residual value,
including its normalization, is $4/t_k$ times
$\bar f$ at odd variables and $\bar F$ at even variables,
evaluated at $(L-S_k)/t_k$. Zero below two includes
the rejection at the odd variable itself. Thus lowering
the third level contributes $I_3$ and the four subsequent
increases save $G_4,G_5,G_6,G_7$ respectively. At either
even variable the inherited residual argument exceeds
one by the preceding retained cube. For the third
integral we may extend the nonnegative integral down to
zero variable size. For each saving we need only bounded
angular and delay ranges, on which the old radial
threshold is bounded. Hence the smallest included
variable stays above the rough cutoff for every sufficiently
small fixed cutoff.

Use $(x,y,z)=(a,b,1)/Y$ at rank three and
$(x,y,z,w)=(a,b,c,1)/Y$ at rank four.
In general write $t_k=1/Y$ and $t_i=a_i/Y$ for $i<k$.
Then $|dt_k|/t_k^2=|dY|$ and at fixed $Y$ the other
factors are $dt_i/t_i=da_i/a_i$. The measure without
$4$ is therefore $dY$ times the logarithmic measures in
the other coordinates, ordered from largest to smallest
with least coordinate at least one. To express a level
threshold $W/Y$, let $B$ be the mass in these scaled
coordinates of the selected subset, and $M$ the maximum
of $W$ and all required square left sides in those
coordinates. The least $Y$ for which this candidate
is available at the threshold is
\[
 H_j(W)=\max\left(\frac M\Theta,\frac{2M-B}{1-2e},
       \frac{2M+3B}{121/64-2e},\frac{2M+2B}{105/64-2e}\right)
\]
for a nonzero subset $j$ at its original level.
Also include
\[
 H_{j,+}(W)=\max\left(\frac M\Theta,\frac{2M-B}{1-2e},
                      \frac B{\sigma},\frac{7M+23B}{9.742}\right).
\]
The mass restriction $B/Y\le\sigma$ gives exactly the third
plane, so this also handles the discontinuity of the
additional option. For the width choice at rank $j$
put $u_i=Yt_i$ and use
\[
 H^{\rm w}_j(W)=\max\left\{\frac M\Theta,
       \frac{53M+23u_j}{32.742},\frac{2M+u_j}{1.2468},
       M+YE_j\right\}.
\]
At rank three the square list is $2a,a+2b$, with the
indicated extra test for subsets $5,6$. At later ranks
use \eqref{eq:square-conditions} for each nonzero subset and only the
full squares for the width. At the newly integrated rank
$k\ge4$ only the last full square of a new candidate
is automatic by this argument. Indeed, the target
$\sum_{i\le k}u_i+t$ with $u_k=1$ and $t\ge1$ dominates
$\sum_{i\le k}u_i+u_k$. Keep the prescribed tests at earlier
sieve conditions $j<k$ and for inherited levels. Write $H^{(j)}$ for the
minimum over all new choices at rank $j$, including
the width. In particular at an earlier sieve condition all
options through that rank are taken into account.

Each choice before taking minima is a maximum of affine
functions.

Writing $[v]_+=\max(0,v)$ and using the derivative of
each linear-sieve function to compare levels gives
the following radial lengths. Indeed a level $L$ reaches
the argument $t$ of the residual function precisely when
$L\ge S_k+t t_k=W/Y$, with $W=1+t+\sum_{i<k}a_i$.
Integrate the nonnegative derivative or its negative
between the two residual arguments, then exchange the
$t$ and $Y$ integrals. In particular the integral at rank three is
\begin{equation}
 I_3=4\int_{a\ge b\ge1}\frac{da\,db}{ab}
   \int_2^\infty \bar f'(t)
     [ H^{(3)}(W)-\max(a/\rho,W/\Theta)]_+\,dt,\qquad
     W=a+b+1+t .\label{eq:third-radial-integral}
\end{equation}
Here the radial interval starts at the first-cutoff and
reference-level requirements and ends when a rank-three
candidate first reaches $W/Y$. Likewise put
$R=a+b+3c$, $W=a+b+c+1+t$, and
\[
 D_4=H^{(3)}(W)-\max(a/\rho,H^{(3)}(R),H^{(4)}(W)).
\]
The condition involving $R$ enforces the old third cube.
Restricting to $a\le A=10$ and $t\le5$ gives
\begin{equation}
 G_4\ge4\int_{A\ge a\ge b\ge c\ge1}
      \frac{da\,db\,dc}{abc}\int_1^5(-\bar F'(t))[D_4]_+\,dt.
\label{eq:fourth-radial-integral}
\end{equation}
This uses only a portion of a nonnegative saving.

Use coordinates $(a,b,c,d,1)/Y$ for the five prime
exponents, and write $R=a+b+3c$, $W=a+b+c+d+1+t$.
Define $H^{(3)},H^{(4)}$ as in \eqref{eq:third-radial-integral}--\eqref{eq:fourth-radial-integral},
with fourth coordinate $d$ in place of $1$.
For $H^{(5)}$ take the minimum of both thresholds
for each of the $16$ new subsets with fifth coordinate
$1$ and the new width threshold, giving $33$ choices. We require $Y>H^{(3)}(R)$. Under that
condition the fourth variable is reached automatically.
The new level rises through $W/Y$ when some new
choice reaches the threshold and every older candidate
fails to do so. As in \eqref{eq:fourth-radial-integral}, the saving satisfies
\begin{equation}
 \begin{split}
 G_5&\ge4\int_{8\ge a\ge b\ge c\ge d\ge1}
     \frac{da\,db\,dc\,dd}{abcd}\int_2^4\bar f'(t)[D_5]_+\,dt,\\
 D_5&=\min\{H^{(3)}(W),H^{(4)}(W)\}
       -\max\{a/\rho,H^{(3)}(R),H^{(5)}(W)\}.
 \end{split}\label{eq:fifth-radial-width}
\end{equation}

Use coordinates $(a,b,c,d,g,1)/Y$ at rank six and put
\[
 R_3=a+b+3c,\quad R_5=a+b+c+d+3g,\quad
 W=a+b+c+d+g+1+t.
\]
With the same subsets on the corresponding initial segments, let
$H_{\le5}=\min_{3\le j\le5}H^{(j)}$ and use $H^{(6)}$
for the minimum over $65$ choices, both thresholds
for each of the $32$ new subsets and the new width threshold.
Here and in \eqref{eq:fifth-radial-width} the new subsets use both square
lists in \eqref{eq:square-conditions}, and the new widths use
only the full squares. The conditions at ranks three and five are
\[
 Y>H^{(3)}(R_3),\qquad Y>H_{\le5}(R_5).
\]
The minimizing choices may differ since we retain the
maximum of the preceding levels. For a positive contribution
each preceding level must be less than $W/Y$. With
\[
 D_6=H_{\le5}(W)-
  \max\{a/\rho,H^{(3)}(R_3),H_{\le5}(R_5),H^{(6)}(W)\}
\]
this gives
\begin{equation}
 G_6\ge 4\!\!\int_{8\ge a\ge b\ge c\ge d\ge g\ge1}
 \frac{da\,db\,dc\,dd\,dg}{abcdg}
 \int_1^3 \frac{[D_6]_+}{t^2}\,dt .\label{eq:sixth-radial-integral}
\end{equation}
Indeed $-\bar F'(t)=1/t^2$ there. These three savings
are taken on the same successive policies.

For \eqref{eq:third-radial-integral} to contribute, the singleton level must
be below $W/Y$, giving
$Y<(2W-a)/(1-2e)$. Since $Y\ge a/\rho$ and $b\le a$,
we have $a<1+t$ and the radial length is at most
$2.01(1+t)$. Further, for $t\ge12$,
\[
 \bar f'(t)\le
 \frac{\bar F(t-1)-\bar f(t-1)}{t}
 =\frac{\rho_{\rm Dickman}(t-2)}{t(t-1)}
 \le\frac1{t(t-1)\lfloor t-2\rfloor!}.
\]
Indeed $D(u)=(u+1)(\bar F(u+1)-\bar f(u+1))$ equals
one on $[0,1]$ and satisfies $uD'(u)=-D(u-1)$ above
one. These conditions characterize $\rho_{\rm Dickman}$.
Integrating gives $u\rho_{\rm Dickman}(u)
=\int_{u-1}^u\rho_{\rm Dickman}(v)\,dv$ for $u\ge1$,
and iteration proves the factorial bound.
The ordered angular area in logarithmic coordinates
is at most $\log^2(1+t)/2\le t/2$. Since
$4.02(1+t)/(t-1)<5$ for $t\ge12$, the omitted part is
at most $5\sum_{j\ge10}1/j!\le 5(11/10)/10!<.0000016$.

\subsection{Directed quadrature at ranks three through six}\label{sub:directed-quadrature}

\sectionopening{In this subsection, we estimate the third integral from above
and the next three from below. The inequalities of Section~\ref{sub:radial}
determine the required directions of rounding.}

The lower bounds integrate only nonnegative savings.
Omitting a cell from a saving is always permissible.
The third-rank integral requires an upper bound over its full domain.

At a rank-three cell center pick any candidate for the
upper endpoint (the one minimizing it is used) and one
of the two lower-endpoint planes. Keeping these choices
fixed gives an upper bound by the positive part of a
convex function. At rank four fix a choice for each
of the two minima at the lower endpoint. For the upper
endpoint, for each of the eleven candidates choose one
affine plane from its maximum, including a fixed affine
choice inside $M$. Take the minimum of these eleven planes.

This gives a lower bound by a concave function $d$ before
taking positive parts. We may discard a rank-four
cell altogether. For retained cells, any choices work,
so no comparison of two nearly equal center values has to be certified.

\begin{lemma}[Interpolation on ordered cells]\label{lem:interpolate}
Let $a>0$, $h>0$ and
$\Delta_j=\{a\le u_j\le\cdots\le u_1\le a+h\}$.
Let $\mathcal V_j$ be its vertices and $d\nu=\prod_i du_i/u_i$.
For convex $f\ge0$ and concave $d$ on $\Delta_j$,
\[
 \begin{aligned}
 \int_{\Delta_j} f\,d\nu
 &\le\frac{h^j}{a^j(j+1)!}\sum_{v\in\mathcal V_j}f(v),\\
 \int_{\Delta_j}[d]_+\,d\nu
 &\ge\frac{h^j}{(a+h)^j(j+1)!}
 \left[\sum_{v\in\mathcal V_j} d(v)\right]_+ .
 \end{aligned}
\]

\end{lemma}
\begin{proof}
For the barycentric coordinates $\lambda_v$,
\[
 f(u)\le\sum_v\lambda_v(u)f(v),\qquad
 d(u)\ge\sum_v\lambda_v(u)d(v),\qquad
 \int_{\Delta_j}\lambda_v\,du=\frac{h^j}{(j+1)!}.
\]
Apply $(a+h)^{-j}\le d\nu/du\le a^{-j}$ to the nonnegative
integrands, then use $\int[d]_+\,du\ge[\int d\,du]_+$.

\end{proof}

Apply Lemma~\ref{lem:interpolate} to each group of coordinates
in the same grid interval. On a product of simplices interpolate
successively in the different groups. For the lower bound take
the positive part only after summing over all vertices.

For a single coordinate use the secant upper bound
for $1/u$, or the tangent lower bound at $m=a+h/2$.
The integrated vertex weights are respectively
\[
 \frac h6\left(\frac2a+\frac1{a+h},\frac1a+\frac2{a+h}\right),
 \qquad
 \frac h{2m}\left(1+\frac h{6m},1-\frac h{6m}\right).
\]
The lower densities are positive. For rank four first
decrease the density against $[D_4]_+$, then replace
$[D_4]_+$ by the signed interpolant of $d$. Take the
positive part of the integral on each cell, which is
valid even if some of its vertex terms are negative.

The delay grid has step $1/m_0$ with $m_0=262144$.
We enclose $s\bar F(s)$ and
$s\bar f(s)$ at the grid points using the equations
$(s\bar F)'=\bar f(s-1)$ above three and
$(s\bar f)'=\bar F(s-1)$ above two. The initial values
are 1 and 0. The first right side is increasing and the
second decreasing, so left and right rectangles enclose
the increments. Divide by $s$ to obtain the arrays.
The nonnegative derivatives $\bar f'$ and $-\bar F'$
are decreasing on their respective ranges, by the same
equations. Thus on each fine interval with endpoints
$l,r$ an upper weight for the former and a lower weight
for the latter are
\[
 \frac{\bar F_{\rm up}(l-1)-\bar f_{\rm lo}(l)}{l},
 \qquad
 \left[\frac{\bar F_{\rm lo}(r)-\bar f_{\rm up}(r-1)}r\right]_+.
\]
These are multiplied by the two interpolation weights
at the midpoint of the fine interval, exactly integrating
the linear functions against the piecewise constant
derivative bounds.

At rank three divide the delay range into the four intervals
$[2,4]$, $[4,6]$, $[6,8]$, $[8,12]$ with respective cell widths
$1/64,1/32,1/16,1/8$. Use uniform
angular grids starting at one with respective widths
$1/96,1/48,1/24,1/24$, keeping cells with lower $a$
endpoint below $1+\sup t$. At rank four use delay
width $1/16$ and the same increasing grid for each
angular coordinate with widths $1/48,2/48,4/48$
on the successive ranges bounded by $1,5/2,5,10$.

The three integer scales are
\[
 D=768,\quad H=10^{16},\quad Q=10^{10}.
\]
All outer cell endpoints and centers have denominator dividing $D$.
At the finer mesh point $i/m_0$ store directed enclosures of $\bar F$
and $\bar f$ in units $1/H$. Start the two pairs of running sums
at $m_0 H$ and zero respectively. At $i>2m_0$ add the lower
$\bar F$ entry at $i-m_0$ to the lower sum for $\bar f$, and
the upper entry at $i-m_0-1$ to its upper sum. At $i>3m_0$
use instead the earlier lower and later upper $\bar f$ entries
for the increment of $\bar F$. Divide each sum by $i$ and round
outwards to get the entries. This is precisely the rectangle
enclosure above. A circular array of length $m_0+2$ suffices.
Round the nonnegative upper weight for $\bar f'$ up and the
nonnegative lower weight for $-\bar F'$ down in units $1/H$.

For a coarse interval of $h$ fine cells, multiply these entries
at offsets $0\le j<h$ by $2h-2j-1$ and $2j+1$ for the left
and right weights. Sum and divide by $2hm_0$, retaining both
floors and ceilings. This integrates the linear interpolants
against the chosen piecewise constant density.

For an angular cell with integer endpoints $x,y$ in units $1/D$,
let $d=y-x$ and $s=x+y$. The two secant weights are
$d(s+y,s+x)/(6xy)$ and the tangent weights are
$d(3s+d,3s-d)/(3s^2)$. Use the same ordered simplex rule on
repeated cells. Enclose all these weights and their successive
products on the same scale $H$. For the affine functions the
ten multipliers, before multiplying by the indicated integer
linear forms divided by $D$, are
\[
 \begin{gathered}
 20000/12359,\quad 240000/239999,\quad 240000/453749,\quad
 240000/393749,\quad 500/16371,\\
 2500/3117,\quad 50000/9999,\quad 2500/617,\quad 500/4871,\quad 1.
 \end{gathered}
\]
Their arguments are $M,2M-B,2M+3B,2M+2B,53M+23u_j$,
$2M+u_j,a,B,7M+23B,M+YE_j$, respectively.
For the additional level replace $d(J)$ by $d(J)+16$,
keeping $J$ fixed. The values $0,32$ correspond to $W_j$ at ranks
three and four respectively.
The table gives the floors on scale $Q$. Adding one to a floor
bounds the corresponding plane from above.

For the sums below use the following choices at the center.
Compare the floored plane values and take the first in a tie.
At ranks three and four order the candidates at each minimum by
increasing integer index, including the width choices $0$ and $32$.
At rank three use the larger of $W/\Theta$ and $a/\rho$ at the
center, preferring $W/\Theta$ in a tie. At rank four omit the cell
if the upper radial endpoint does not exceed the lower one in this
comparison. For each of the eleven old candidates first maximize
$M$ in the order $W,2a,a+2b$, then the extra square if present.
Use the first maximizing plane in the order displayed for
$H_j,H_{j,+}$ or $H^{\rm w}_j$ in Section~\ref{sub:radial}.
At the vertices keep this plane fixed. For a minimum in the
lower radial endpoint retain the minimizing candidate but
recompute its full maximum at each vertex.

At rank three take
an upper difference, its positive part and an upper weight. At rank
four take a lower difference. Multiply a nonnegative lower difference
by a lower weight and a negative one by an upper weight. Use the
positive part only after adding the signed terms in each cell.
Multiply the angular weights in coordinate order, treating a group
of identical intervals as one factor, then multiply by the delay
weight. Round outwards after each multiplication. Include the factor
four and divide the total integer sum by $H$ just once, rounding
up at rank three and down at rank four to obtain the bounds at scale $Q$.

We give the bounds needed for Lemma~\ref{lem:precision}.
The delay sums are below $14m_0H$,
the fine interpolation sums below $4m_0^2H$, and a product of
two rounded weights is below $4H^2$ before division. To bound the
cell sums, every absolute difference is below $140Q$
in integer units. Indeed $M\le50$, $B\le30$ at the
third sieve condition in rank four, and elsewhere $M\le41$,
$B\le31$. The plane $B/\sigma$ is then below $127$,
the plane with denominator $9.742$ is below $107$,
and the new width planes are below $90$.

The table index for the multiplier $500/16371$ is
at most $(53\cdot50+23\cdot10)768=2211840<2250000$;
all the others are at most $1040\cdot768<800000$.
The total rounded product weight of the vertices in a cell
is below $2H$, by the interpolation formulas and outward rounding
at the stated scale. Even $10^8$ cells including the factor four
therefore give less than $2\cdot10^{37}$.

Here $\Theta/\rho-3=1801/19998$. The first correction is at most
\[
 \frac2\Theta\int_0^{1801/19998}
 (t-t^2/2+t^3/3)(1-t/2+t^2/4)\,dt < .0123802912,
\]
by the alternating upper bounds for $\log(1+t)$ and
$1/(1+t/2)$. Keeping $.0000016$ for the tail as before, the directed sum gives
\[
 \begin{array}{crr}
 &\text{cells}&\text{directed bound}\\\hline
 I_3\ (t\le12)&8863320&\le .1293413180\\
 G_4\ (1\le t\le5)&76681216&\ge .0352221540 .
 \end{array}
\]
Consequently
\begin{equation}
 K_4\le 4/\Theta+.0123802912+.1293413180-.0352221540
                        +.0000016<6.579517 .\label{eq:fourth-rank-coefficient}
\end{equation}

\emph{Directed sums at ranks five and six.}
In units $1/32$ the angular
grids run from $32$ to $256$ with breaks at $80,160$.
The successive steps are $1,2,4$ at rank five
and $2,4,8$ at rank six. Use delay step $2$ in these
units throughout. A cell may be omitted altogether since
the desired integrals have nonnegative densities.

In particular at rank six one may discard a cell with
$2\inf g\ge 1+\sup t$, since then $W\le R_5$.

Select one fixed choice for each minimum appearing
in the lower endpoint of the radial interval, keeping
its full convex maximum. For the upper endpoint, fix
one affine plane for each old choice, including both
the branch of the outer maximum and the choice within
$M$. There are $28$ old choices at rank five and $61$
at rank six. Here the additional option for $J$ is denoted by
$d(J)+128$. We use $0$ for $W_3$ and $256+j$ for $W_j$ at ranks
$j\ge4$. The minimum of these planes minus the
convex lower-endpoint bound is a concave minorant before
taking positive parts. The centers used to choose
the affine functions may be rounded down. The calculation at
vertices floors each upper-endpoint plane on scale
$10^6$ and adds one unit to the floored lower endpoint.

\emph{Choices at the center for ranks five through seven.}
Use these conventions also for the additional regions and the
finer grids in Section~\ref{sub:refined}. Round each midpoint down
in the integer units of its grid before forming $W,R_3,R_5$, as
applicable. Compare the planes after flooring at scale $10^6$,
taking the first in a tie. For $M$ start with the target, then
test the squares in increasing order of position, the full square
before the complement square at each position. For the outer
maximum use the displayed order in Section~\ref{sub:radial},
expanding $E_j$ in increasing order of position.

At the third sieve condition take the minimum in the order
\[
 1,3,5,6,7,0,129,131,133,134,135 .
\]
At the fifth sieve condition use successively
\[
 1,3,5,6,7,0,\quad 8,\ldots,31,\quad
 129,131,133,134,135,\quad136,\ldots,159,\quad260,261 .
\]
For the new candidates at rank $k$ take $d,d+128$ consecutively
for $d=2^{k-1},\ldots,2^k-1$, then $256+k$.
Omit a cell if the upper radial endpoint is at most the lower
one in the center comparison. At each vertex evaluate the
chosen affine planes for the upper endpoint and the full maxima
of the chosen candidates for the lower endpoint. No sign assertion on the whole
cell is needed, since its contribution to the saving is nonnegative.

For integer widths $\Delta_i$, upper endpoints $b_i$
and equal-interval group sizes $r_j$, the constant
angular density $\prod_i b_i^{-1}$ gives total mass
\[
 \frac{\prod_i\Delta_i}{\prod_i b_i\prod_j r_j!}.
\]
Under this density the interpolation functions at the
valid angular vertices all have the same integral.
A group of $r$ coordinates lying in the same grid
interval $[b-h,b]$ forms a simplex. Write $n$ for the number
of all angular coordinates, $n=4$ or $5$.
Pointwise on a product of such simplices we have
\[
  \frac{1}{\prod_i x_i}
  \ \ge\ \frac{1}{\prod_i b_i}
   \left(1+\sum_i\frac{b_i-x_i}{b_i}\right),
\]
since $1/(1-u)\ge1+u$ for $0\le u<1$. Make this substitution
on the nonnegative integrand before using the signed interpolant.
With respect to the resulting density, the angular vertex share
just computed is multiplied by
\begin{equation}
 1+\sum_{\text{groups}}\frac{h}{b}\,
         \frac{r(r+1)/2+\ell}{r+2},\label{eq:angular-multiplier}
\end{equation}
where $\ell$ entries of that group's chosen vertex are at the
lower endpoint. Indeed, writing $\lambda_j$ for a barycentric
coordinate, integration of monomials on the unit $r$-simplex
gives
$\int\lambda_j\lambda_k/\int\lambda_j=(1+\mathbf 1_{j=k})/(r+2)$.
The group sum $\sum_i(b-x_i)$ takes the successive values
$0,h,\ldots,rh$ at its vertices. Integrating this affine
function against $\lambda_j$ gives the stated formula,
and the groups have independent uniform measures.

Multiply each signed vertex contribution by the value in
\eqref{eq:angular-multiplier} at scale $10^6$, rounding down each group term
and, for negative contributions only, adding $n$ units
to the multiplier. Divide out this scale in the final
per-cell division.

At rank five subdivide every delay interval into fine
steps of size $1/Z$, $Z=1024$. At a right endpoint $X/Z$
use the constant lower bound on $\bar f'$ given by
\[
 \frac{(4Z-X)Z}{2X(X-Z)}
 +\frac{(X-2Z)^3 Z}{3X^3(X-Z)}.
\]
Indeed $\bar f'(u)=(u/(u-1)-\log(u-1))/u^2$ is decreasing
on $[2,4]$. Substituting $u=X/Z$ and using
$\log(u-1)\le 2v+2v^3/(3(1-v^2))$ for $v=(u-2)/u$
by the positive odd series gives this bound.
Round each summand down on scale $10^9$. Integrate
the two linear interpolation functions against this
constant weight by their fine-interval midpoint values.

At rank six use the following delay weights instead. On each delay interval
$[u,u+\Delta]$, replace $1/t^2$ by its tangent at
$m=u+\Delta/2$, which is positive since $\Delta<m$.
The integrals of the left and right linear basis functions
against this tangent are
\[
 \frac{\Delta}{2m^2}\left(1\pm\frac{\Delta}{3m}\right).
\]
For both ranks take floors of the integrated weights
at scale $10^9$ and add one unit for negative vertex
contributions. This gives a lower sum even on cells
with terms of both signs. Take the positive part only
after summing all signed vertex terms on the cell.
Round down per cell to units $10^{-18}$, including
the factor $4$ in the integrals.

At rank six a cell retained in the sum has
$\inf g<(1+\sup t)/2\le2$. Since $2$ is a grid
endpoint, $g\le2$ throughout the cell, giving $R_5\le38$.
At both ranks $M\le49$, $B\le41$, $u_i\le8$.
Thus $B/\sigma<167$, the other new mass plane is below
$133$, and width planes are below $90$. The new numerator
magnitudes are bounded by
$2500\cdot10^6\cdot32(53\cdot49+23\cdot8)$
and the previous ones by
$10^4\cdot10^6\cdot240000$ and the resulting thresholds by
$200\cdot10^6$. The new tangent weight calculation uses
an intermediate product below $2\cdot10^{14}$.

The factors of \eqref{eq:angular-multiplier} at the chosen scale, including any
rounding allowances, are below $2\cdot10^6$ since
$h/b\le1/9$ throughout either grid. The angular denominator
before applying the vertex count and scale is at most
$256^5\cdot120$. For the final operations the scaled numerator magnitude is
at most
\[
 64\cdot(201\cdot10^6)\cdot(10^9+1)\cdot(2\cdot10^6)
       \cdot4000\cdot16^5<2\cdot10^{35}.
\]
The denominator lies between $32^4\cdot10^6$ and
$256^5\cdot120\cdot32\cdot10^6$. There are fewer than
$10^9$ cells on either indicated mesh. In the two delay fractions
at rank five the sum before division has at most $64$ terms,
each with density at most one and linear weight numerator
at most $128$.

The directed lower sums are
\[
\begin{array}{r|rrr|r}
 k&\text{cells}&\text{retained}&\text{positive}&
       10^{18}\text{ times the saving}\\ \hline
 5&221226880&40651179&39640109&32751668126496017\\
 6&88758768&14579813&11010177&4280626493135856
\end{array}
\]
Consequently the upper coefficient before arbitrarily
small realization losses satisfies
\begin{equation}
\begin{aligned}
 K_6&<6.579517-.032751668126496017-.004280626493135856\\
    &=6.542484705380368127 .
\end{aligned}\label{eq:sixth-rank-coefficient}
\end{equation}

\emph{Two further delay intervals.}
Keep the entire policy and all choices fixed. We now take
additional savings from $4\le t\le6$ in \eqref{eq:fifth-radial-width} and
$3\le t\le5$ in \eqref{eq:sixth-radial-integral}. The radial intervals have
exactly the same endpoints as before, with these new delays.
At the sixth rank one uses the weight $-\bar F'(t)$ in place
of $1/t^2$. The measures of the boundary slices are zero.
Thus each supplementary integral is nonnegative and is
disjoint in the delay variable from the previous part at the
same rank. Later sieve conditions and the support proof do not change.

We give the new lower delay weights explicitly. Use $M_0=65536$
and $H_0=10^{12}$. At $i/M_0$ enclose the functions $\bar F$
and $\bar f$ by integer pairs $F_i,G_i$ and $f_i,g_i$,
respectively, at scale $H_0$. Start with zero entries for
$i<M_0$ and running sums $X_-=X_+=M_0H_0$, $Y_-=Y_+=0$.
For $M_0\le i\le6M_0$, set $j=i-M_0$. If $i>2M_0$ add
$F_j,G_{j-1}$ to $Y_-,Y_+$ respectively. If $i>3M_0$ add
$f_{j-1},g_j$ to $X_-,X_+$. Form the lower and upper entries
as the floor and ceiling of the respective running sums
divided by $i$. As in the third-rank quadrature these bound
the delay integrals by monotonicity of their integrands.

For $3M_0<i\le6M_0$ put
\[
 r_i=\left\lfloor\frac{M_0}i
 \begin{cases}
     (F_j-g_i)_+&\text{at rank five},\\
     (F_i-g_j)_+&\text{at rank six}
 \end{cases}\right\rfloor .
\]
Indeed $\bar f'(s)=(\bar F(s-1)-\bar f(s))/s$ and
$-\bar F'(s)=(\bar F(s)-\bar f(s-1))/s$ there.
Both derivatives so signed are nonnegative and nonincreasing,
by monotonicity of the functions in their numerators.
Consequently $r_i/H_0$ is a lower bound on the entire fine
cell ending at $i/M_0$.

Take the same angular and delay meshes, simply translating
the delay by two. If a delay interval consists of $m$
fine cells beginning at $i_0/M_0$, integrate its left and
right linear basis functions against these lower constants.
The two resulting integers are
\[
 \left\lfloor\frac{\sum_{j=1}^m r_{i_0+j}(2m-2j+1)}
                       {2000mM_0}\right\rfloor,\qquad
 \left\lfloor\frac{\sum_{j=1}^m r_{i_0+j}(2j-1)}
                       {2000mM_0}\right\rfloor .
\]
These are exactly the floors on scale $10^9$. Use the
nonnegativity of $[D_k]_+$ to decrease the true density
to the one with these piecewise constant lower weights
before using the signed interpolant. For a negative
vertex contribution add one unit to the applicable integer
to obtain an upper bound for the integrated weight, exactly
as before. Keep the angular factor \eqref{eq:angular-multiplier} and
all its previous rounding rules.

The new running sums are bounded by $12M_0H_0$ and
the arrays by $2H_0$. This follows by induction since
each step adds at most $2H_0$. We also check $0\le r_i\le H_0$.
The two new sums of products are at most $2H_0m^2$ with
$m\le8192$. At rank six a retained cell now has
$\inf g<(1+\sup t)/2\le3$, with $3$ again a grid point,
so $R_5\le41$. At rank five $W\le39$ and at rank six
$W\le41$. The bounds $M\le49$, $B\le41$ and all earlier
arithmetic bounds on the angular quadrature are unchanged.

The included delays and coordinates are bounded, so the
same small fixed lower cutoff suffices in the realization.

The directed results on the additional delay strips are
\[
 \begin{array}{c|rrr|r}
 k &\text{cells}&\text{retained}&\text{positive}&
                 10^{18}\text{ times the saving}\\ \hline
 5&221226880&71808271&69912273&1614745802707084\\
 6&160379464&51833690&42159959&2200889385491992
 \end{array}
\]
Subtracting these two amounts from the endpoint
in \eqref{eq:sixth-rank-coefficient} gives
\[
 \begin{aligned}
 K_6&<6.542484705380368127-.001614745802707084-.002200889385491992\\
    &=6.538669070192169051 .
 \end{aligned}
\]

\emph{Larger angular ratios.}
At the fifth and sixth changes of level we include the
part with $8<a\le16$, where $a=t_1/t_k$ at rank $k$.
Use $2\le t\le6$ at rank five and $1\le t\le5$ at rank
six. The density at the latter rank is $-\bar F'(t)$.
These angular regions are disjoint from the previous
ones in the corresponding rank. They are bounded
and involve only nonnegative contributions, so they can
be added in precisely the same comparisons.

On every angular axis extend the mesh in units $1/32$
to $512$, using steps $h,2h,4h,8h$ in order with break
points at $80,160,384$ and taking $h=1$ at rank five
and $h=2$ at rank six. Thus $256$ is a grid point.
Use only cells with first coordinate lower endpoint
at least $256$ in these units. The delay mesh has step
$2$ in the same units. At rank six keep the restriction
$2\inf g<1+\sup t$. On this extension omit also cells with
$W\le\max(3a,R_3)$ at the center, where $R_3=a+b+3c$.
At rank six omit those with $W\le R_5$ there as well. Keep all the same affine choices
and signed rounding rules. Use the fine grid delay
weights from the two extra delay intervals throughout,
including the lower ranges of $t$. Use the formula
for $r_i$ also on those additional cells ending above
two for rank five and above one for rank six. This remains valid
at rank five since $\bar f'$ is nonincreasing to the
right of two. At rank six, $-\bar F'=1/t^2$ on $[1,3]$
and the general expression is valid also there.

Here $R_3\le80$ and at rank six the same alignment as
before gives $g\le3$, so $R_5\le73$. Hence $B\le68$
and $M\le84$ throughout. All thresholds are below $300$,
including $B/.2468<276$ and the width thresholds.
The former bounds on the plane numerators still hold on
replacing $49,8$ by $84,16$ in the new expressions
and $10^4$ by $2\cdot10^4$ in the old ones.
The grid has $h_i/b_i\le1/9$ at every coordinate
with upper endpoint $b_i$ and width $h_i$. Thus
the factor in \eqref{eq:angular-multiplier}, including the rounding
allowances, is still below $2\cdot10^6$ in the integer units.

The angular product with repeated group factorials is at
most $512^5\cdot120$. The absolute value of the scaled numerator
is at most
\[
 64(300\cdot10^6)(10^9+1)(2\cdot10^6)\cdot4000\cdot32^5.
\]
The final denominator is between $32^4\cdot10^6$ and
$512^5\cdot120\cdot32\cdot10^6$. Fewer than $2\cdot10^9$ cells enter the sum.

The results for $8<a\le16$ are
\[
 \begin{array}{c|rrr|r}
 k &\text{cells}&\text{retained}&\text{positive}&
                 10^{18}\text{ times the saving}\\ \hline
 5&1371462400&21833542&21447916&900949054942665\\
 6&943453728&22774601&17364932&397407030589470
 \end{array}
\]
These amounts are in addition to the two delay strips,
giving from their preceding endpoint
\begin{equation}
 \begin{aligned}
 K_6&<6.538669070192169051-.000900949054942665-.000397407030589470\\
    &=6.537370714106636916 .
 \end{aligned}\label{eq:extended-coefficient}
\end{equation}

\subsection{The change of level at the seventh prime}\label{sub:seven}

\sectionopening{In this subsection, we continue the comparison of
Section~\ref{sub:radial} to a seventh prime factor. We retain the inequalities
at the third and fifth factors. Lemma~\ref{lem:seveninterval}
identifies the interval of integration. Proposition~\ref{prop:seventh}
gives the resulting bound for $K_*$.}

Fix the conditions through rank six. Compare continuation
at $L_6$ with continuation at $L_7$. The difference occurs
once in Proposition~\ref{prop:finite}, even when its projection onto
the angular coordinates intersects a region used at an
earlier rank.

Use coordinates $(a,b,c,d,g,j,1)/Y$ in descending
order. Put
\[
 R_3=a+b+3c,\quad R_5=a+b+c+d+3g,\quad
 W=a+b+c+d+g+j+1+t .
\]
Keep the thresholds above, with these seven coordinates.
Write $H_{\le i}(W)$ for the minimum of all thresholds
through rank $i$, starting at rank three. The new choices
give the minimum $H^{(7)}(W)$. Set
\[
 D_7=H_{\le6}(W)-\max\{a/\rho,H^{(3)}(R_3),
                            H_{\le5}(R_5), H^{(7)}(W)\}.
\]
\begin{lemma}[Radial interval at the seventh prime]\label{lem:seveninterval}
With the preceding notation,
\[
 G_7\ge4\!\!\int_{8\ge a\ge b\ge c\ge d\ge g\ge j\ge1}
  \frac{da\,db\,dc\,dd\,dg\,dj}{abcdgj}
  \int_2^4\bar f'(t)[D_7]_+\,dt .
\]
\end{lemma}
\begin{proof}
At fixed angular coordinates and $t$, the radial interval has
endpoints
\[
 Y_- =\max\{a/\rho,H^{(3)}(R_3),H_{\le5}(R_5),H^{(7)}(W)\},
 \qquad Y_+=H_{\le6}(W).
\]
Its length is $[Y_+-Y_-]_+=[D_7]_+$. The fifth condition
implies the sixth by ordering.

As in \eqref{eq:fifth-radial-width}, the seventh condition is accounted for
by $\bar f(t)=0$ for $t\le2$. Integrating the nonnegative density
on the indicated subregion gives the bound.
\end{proof}
At the upper endpoint of this radial interval use one
fixed affine plane for each of the $126$ old choices.
At the lower endpoint choose one choice for each minimum
inside the maximum, using the full convex maximum for
that candidate. There are $129$ new choices and the third
and fifth sieve conditions have respectively $11$ and $61$ choices.
Apply the same signed interpolation as for $G_5$, with six
angular coordinates in \eqref{eq:angular-multiplier}. The integer
rule for the delay weights is exactly that at rank five.

The calculation uses the same widths on all six angular
axes. In units of $1/32$ the steps are $h,2h,4h$ on
the intervals bounded by $32,80,160,256$, and the delay
step is $\Delta$ in those units. Discarding any cell
is permissible. In particular cells with $\inf g\ge
1+\sup t$ satisfy $W\le R_5$. In addition to the center comparison of
Section~\ref{sub:directed-quadrature}, omit cells with
$W\le\max(R_3,R_5)$ at the center. On cells
used, each test at a vertex is directed exactly as in
the fifth-rank calculation.

For $h,\Delta\in\{2,4,8\}$ on the indicated grids,
$M\le57$, $B\le49$, and every threshold is below $200$.
Indeed the largest full or complement square is bounded
by the total upper coordinate sum plus the largest coordinate.
For the affine numerators use the bounds at ranks five and
six with $57$ in place of $49$.
The six upper angular endpoints together with their repeated
group factorials have product at most $256^6\cdot720<2^{58}$.

The multiplier \eqref{eq:angular-multiplier} uses the allowance of six
units for negative vertices and is bounded by $3\cdot10^6$
since each angular cell has relative width at most $1/5$.
Each integrated delay weight, including rounding allowances,
is at most $10^9/8+1$ because its delay cell has width at most
$1/4$, the derivative bound is at most one and the integral
of the linear interpolation function on that cell is half
its width. The products including the factor $4000$ are
therefore bounded by
\[
 128(201\cdot10^6)(10^9/8+1)(3\cdot10^6)\cdot4000\cdot32^6.
\]
The denominator lies between $32^6\cdot10^6$ and
$256^6\cdot720\cdot64\cdot10^6$.
At most $32\binom{61}{6}$ cells enter this sum.

For the retained cells, we may omit
some of the $126$ frozen planes when taking their minimum.
\begin{lemma}[Comparison of affine functions on a rectangle]\label{lem:planes}
Let $x_0$ be the center of the rectangle, $v_i$ its coordinate
half-edges and $x_i=x_0+v_i$ for $1\le i\le7$. Let $L_0$
minimize $\lfloor10^6L(x_0)\rfloor$ among the affine functions.
For a competitor $L$ put
\[
 G=10^6(L-L_0),\qquad
 g_i=\lfloor10^6L(x_i)\rfloor-\lfloor10^6L_0(x_i)\rfloor
 \quad(0\le i\le7).
\]
Throughout the rectangle,
\[
 G\ge g_0-1-\sum_{i=1}^7\big(|g_i-g_0|+2\big).
\]
\end{lemma}
\begin{proof}
We have $|G(x_i)-g_i|<1$. For $|u_i|\le1$, affinity gives
\[
 G(x_0+\textstyle\sum_i u_i v_i)
 =G(x_0)+\sum_i u_i\bigl(G(x_0+v_i)-G(x_0)\bigr).
\]
Each difference has modulus at most $|g_i-g_0|+2$, while
$G(x_0)\ge g_0-1$.
\end{proof}

A nonnegative right side in Lemma~\ref{lem:planes} therefore proves pointwise
dominance of $L_0$ for the minimum, including after floors.
This argument applies because all endpoints are even in
the integer units and the half-steps are exact. Any plane
retained without this test is included in full.

\Needspace{7\baselineskip}
\begin{proposition}[The seventh correction and the upper coefficient]\label{prop:seventh}
With $(h,\Delta)=(4,4)$ the calculation gives
$17010304$ cells, of which $4426566$ reach the signed
interpolation and $1045267$ have positive sums.
With the same downward rounding to units of $10^{-18}$,
\begin{equation}
 \begin{aligned}
 G_7&\ge .000475599184362996,\\
 K_*&=6.537370714106636916-.000475599184362996\\
    &=6.536895114922273920<6.536896.
 \end{aligned}
 \label{eq:seventh-correction}
\end{equation}
The last strict inequality persists after dividing $K_*$
by any contraction factor $c\in(1-10^{-10},1)$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:seveninterval} with the mesh above.
Lemma~\ref{lem:planes} justifies the omitted affine functions.
The integrated lower bounds use the order of interpolation in
Lemma~\ref{lem:interpolate} and the delay weights of
Section~\ref{sub:directed-quadrature}. The integer sum in units of $10^{-18}$
is $475599184362996$. Subtracting this from the previous
coefficient gives \eqref{eq:seventh-correction}. Finally,
\[
 6.536896(1-10^{-10})-K_*=.000000884424036480>0.
\]
\end{proof}

The seventh correction is evaluated on its original region.
The additional delay and angular integrals in \eqref{eq:extended-coefficient}
enter separately.

\subsection{Realization and transfer}\label{sub:transfer}

\sectionopening{In this subsection, we pass from the integrals of
Section~\ref{sub:radial} to a sieve on integers. A common contraction of the
exponents gives the strict inequalities required in
Section~\ref{sec:products}. Lemma~\ref{lem:lengths} verifies the lengths
of the prime variables. Proposition~\ref{prop:realize} gives the
coefficients with which we finish the proof of Proposition~\ref{prop:upper}.}

For a fixed angular accuracy majorize $V$ by a nonnegative
smooth angular weight from Lemma~\ref{lem:majorant}, supported
where all shares relative to $\log m$ are above $3(.055)/4=.04125$.
On the support of $w$ we have $N/\mathcal L^{A+6}\le m<N$,
so all primes are above $N^{.035}$ for large $N$.

\begin{lemma}[Lengths of the prime variables]\label{lem:lengths}
For the smooth majorant above and $2\le j\le18$, the length
conditions in the proof of Proposition~\ref{prop:products}
hold uniformly. One may take $T'=.64$ and any sufficiently
small $\kappa>0$ satisfying
$6\kappa<.035$ and $108\kappa+3T'/2<1$.
\end{lemma}
\begin{proof}
With $T'=.64$ and $\kappa$ as above we have
$\Theta<T'<2/3$ and $6j\kappa+3T'/2<1$ for every $j\le18$.
Fix $0<\epsilon_0<.0006$ sufficiently small.

The order-three identities introduce at most $6j\le108$
convolution variables. Use the common roughness projector in
the proof of \eqref{eq:product-distribution} with the constant depending on
$j$. The reciprocal sum over proper powers above $N^{.035}$
gives error $O(N^{1-.0175+o(1)})$ off the zero shift, and
even a zero shift would contribute only $O(N^{T'+o(1)})$.
Smooth separation and the shifted divisor moments introduce
fixed logarithmic powers. A medium variable has the roughness
and character estimates used in \eqref{eq:product-distribution}.
Without such a variable each prime requires one factor above
exponent $1/3+\epsilon_0$, since $6\kappa<.035$. Thus $j=2$
and there are exactly two long unrestricted variables. The
two-variable Poisson bound is $N^{6j\kappa+3T'/2+o(1)}$
in total. For small moduli use Lemma~\ref{lem:conductors} with $\alpha=.07$.
Both lengths exceed a constant times $N^{.035}$, so the
large sieve has middle term at most $N^{1-.0175+o(1)}$
and modulus cap $N^{.41}$. This verifies the product length
conditions with power savings where needed.
\end{proof}

\begin{proposition}[Realization of the upper sieve]\label{prop:realize}
Under the hypotheses of Proposition~\ref{prop:upper}, for each
fixed angular accuracy there exist $c\in(1-10^{-10},1)$ and
bounded coefficients $\lambda_d$ supported on $(d,N)=1$ such that
\[
 \sum_{d\mid v}\lambda_d\ge {\bf1}_{v\ {\rm prime}}
 \quad(v>N^{c\rho}),\qquad
 \frac{\mathcal L}{C_N}\sum_d\frac{\lambda_d}{\varphi(d)}<K
\]
for sufficiently large $N$. The same coefficients satisfy
\eqref{eq:product-distribution} for the smoothed product sum.
\end{proposition}
\begin{proof}
Propositions~\ref{prop:finite} and~\ref{prop:seventh} with the preceding quadratures
give $2e^{-\gamma} B_h(\varnothing)\le K_*$ for all sufficiently
small fixed $h$. Indeed the smallest exponent in any region used
has size $1/Y$, and the preceding threshold bounds permit
$h<1/301$ for the ranks five through seven. The cutoff may
be decreased further for all other constraints.
For each retained term use the placement of its most
recent level choice. At each new nonzero subset impose the
squares \eqref{eq:square-conditions} on the exposed variables, using the retained
third cube for its last square when necessary. Later
variables satisfy the full squares by the alternating cube
tests and descending order. After the last selected variable
the complement squares agree with the full squares.

The width option uses its own full-square argument in
\eqref{eq:admissible-levels}. Thus a new level justifies the entire retained
term independently of its former placement.

Here are the choices of parameters for this upper sieve.
First fix the medium range of \eqref{eq:product-level}--\eqref{eq:first-frequency}, with
$\epsilon_0$ sufficiently small. For the higher form
$L_+(b)$ at $.2125<b<.236$, let $T=L_+(b)$ and
fix the placement parameter $\eta_{\rm r}>0$ small
compared with $\kappa$ and $e=1/480000$. In particular
$A_{\rm r}=n-\eta_{\rm r}\ge\kappa/2$. Then contract all
ideal upper sieve exponents by a common $c<1$ sufficiently
close to one, with $1-c<10^{-10}$. We have
$K_*/c<K$ and $(1-c)b<e$ for these subsets. Use the
nominal $T$ in \eqref{eq:moment-range}. Before the small-prime and mesh
errors the loads satisfy
\[
 \begin{aligned}
 q&\le cA_{\rm r},\qquad s=cb,\qquad
 r\le c(T-b-A_{\rm r})
    =T-s-A_{\rm r}-(1-c)(T-A_{\rm r}),\\
 1+s-2T&\ge2e-(1-c)b>e,\qquad
       .2125c<s\le.236c .
 \end{aligned}
\]
Thus even at the upper endpoint the distance to $.236$
is at least $.236(1-c)$. The margins in the first
and third groups relative to \eqref{eq:factor-placement} are bounded below
by $(1-c)\kappa/2$ and $(1-c)(.606-1/3-\epsilon_0)$.
The medium estimates and \eqref{eq:dispersion-lengths}--\eqref{eq:spectral-norms} therefore
apply with fixed margins.

For the estimate using $W_j$ and original levels choose a
separate parameter $\eta_{\rm w}$ sufficiently small
compared with $1-c$, $e$ and $\kappa$. In the basic test, at a possible
width equality, the contracted diagonal exponent is
at most $2n+c(s+2r)$, where $s,r$ here refer to the
uncontracted upper bounds in \eqref{eq:admissible-levels}. This is at most
$2n(1-c)+c(1+2\eta_{\rm w})<1$, with fixed margin.
The two placement parameters may differ since neither
enters the rule for retaining a term.

For a width placement using \eqref{eq:moment-range} use its
adjusted nominal level as above, including the optional
increase. For the additional range $.236\le s\le.2468$
use the strict tests leading to \eqref{eq:PowerCriterion},
whose margins persist under sufficiently small contraction.
Take a fixed support margin $\omega>0$ much smaller
than all these gaps and put the entire small-prime
divisor in the first group. Also take $2\rho+\omega<.41$
to cover the first two rough ranks by the below-half
case of \eqref{eq:product-distribution}. Choose $h$ sufficiently small afterwards,
then choose the mesh width sufficiently small compared
with $h$ times all the remaining margins. This controls
the total error in the auxiliary exponents since at most $\Theta/h$
variables can be retained. For large enough $N$ the
$o(1)$ changes of exponent from switching logarithmic
scales are smaller still. Only auxiliary sieve primes
are contracted. The primes defining the angular bands
and the signed weight keep their original exponents.

Use the finite realization of \eqref{eq:product-minorant}--\eqref{eq:marked-density} with
actual small-prime cutoff $N^{ch}$, lower auxiliary exponent $h$
and $m_0=\lfloor\omega/(8ch)\rfloor$, so that
$(4m_0+6)ch\le\omega$. For each eligible auxiliary prime between
$N^{ch}$ and $N^{c\rho}$ draw its nominal exponent independently
in the mesh interval containing its exponent divided by $c$, with law proportional to
$dt/t$, using the same auxiliary exponent throughout the iteration.
Fix an order and $v$. Group all omitted terms by the first
omitted initial segment $P$ of primes dividing $v$. If $E(P,v)$
is the set of eligible primes dividing $v$ later in this order,
the sum of the omitted terms with this initial segment is
\[
 (-1)^{|P|}\sum_{J\subseteq E(P,v)}(-1)^{|J|}
 =-{\bf1}_{E(P,v)=\varnothing}\le0,
\]
since $|P|$ is odd. Each omitted term occurs once. Thus retaining
the other terms gives an upper bound for the rough indicator.
Multiply by the small-prime indicator, apply \eqref{eq:product-minorant}
with the sign of each term and average over the auxiliary exponents. Hence
the resulting divisor sum $\sum_{d\mid v}\lambda_d$
is nonnegative for every positive integer $v$ and
majorizes primality for $v>N^{c\rho}$. The coefficients
are bounded at fixed precision and supported on
$(d,N)=1$. Apply the grouping argument following
\eqref{eq:marked-density} with actual lower exponent $ch$ and mesh
scaled by $c$. By Lemma~\ref{lem:common}, removing coincidences between groups introduces
$O((N+N^{T'})N^{-ch+o(1)})$. For each mesh multiset split
the averaged scalar by final option, range placement and
moment when applicable. These finite choices leave the scalar
independent of the prime identities within each interval.
By Lemma~\ref{lem:lengths}, both parts of \eqref{eq:product-distribution} use the same coefficients.

Contraction leaves the measure $dt/t$ unchanged, while
by Mertens' formula~\cite{Mertens} the small-prime product is asymptotic to
$2e^{-\gamma}C_N/(ch\mathcal L)$. The total absolute
rough mass is $O(1/h)$ by the exponential series.
Consequently, for some absolute $c_0>0$,
\[
 \frac{\mathcal L}{C_N}\sum_d\frac{\lambda_d}{\varphi(d)}
 \le \frac{K_*}{c}
    +O\big((ch)^{-2}e^{-c_0m_0\log m_0}\big)+o(1)<K
\]
for sufficiently small fixed $h$ and then large $N$.

The moment and placement are chosen at the nominal auxiliary exponents.
In particular a contracted load crossing $.236$ keeps the
moment chosen before contraction, using the uniform margin
of \eqref{eq:PowerCriterion}. All these choices apply to the
same coefficient independently of which range is estimated.
\end{proof}

\begin{proposition}[Transfer of the upper density]\label{prop:transfer}
Let $V^+$ be a fixed smooth majorant as in Lemma~\ref{lem:majorant}
and $\Psi(\boldsymbol\ell)=w(1-m/N)V^+(\mathbf t)$. Suppose
$\lambda_d$ satisfies the conclusions of Proposition~\ref{prop:realize}
and is supported on $d\le N$. Then
\[
 \sum_{\boldsymbol\ell}\Psi(\boldsymbol\ell){\bf1}_{N-m\ {\rm prime}}
 \le K\delta H_N\mathcal I(V^+)+o(\delta H_N).
\]
\end{proposition}
\begin{proof}
On the support of $w$, $N-m\ge N/\mathcal L^{A+6}>N^{c\rho}$
for large $N$. Put $D_\lambda=\sum_d\lambda_d/\varphi(d)$.
By nonnegativity of $\Psi$, the divisor bound in
Proposition~\ref{prop:realize} and \eqref{eq:product-distribution}, the left
side is at most
\[
 \sum_{\boldsymbol\ell}\Psi(\boldsymbol\ell)
 \sum_{(d,m)=1}\frac{\lambda_d}{\varphi(d)}+
 O_E(N\mathcal L^{-E}).
\]
For each tuple the inner sum differs from $D_\lambda$ by at most
\[
 \sum_{\substack{\ell\mid m\\\ell\ {\rm prime}}}
 \sum_{\substack{d\le N\\\ell\mid d}}\frac{|\lambda_d|}{\varphi(d)}
 \ll \sum_{\substack{\ell\mid m\\\ell\ {\rm prime}}}
                   \frac{\mathcal L}{\ell-1}
 \ll \mathcal L N^{-.035}
\]
by $\varphi(\ell d')\ge(\ell-1)\varphi(d')$ and
$\sum_{d'\le N}1/\varphi(d')\ll\mathcal L$.
There are $O(N)$ tuples by bounded rank and unique factorization.
Hence the total error is
$O_E(N\mathcal L^{-E}+N^{1-.035}\mathcal L)=o(\delta H_N)$
when $E>A+2$. Use $D_\lambda<K C_N/\mathcal L$ before
approximating the nonnegative sum of $\Psi$. Lemma~\ref{lem:angular}
gives
\[
 \frac{K C_N}{\mathcal L}\sum_{\boldsymbol\ell}\Psi(\boldsymbol\ell)
 =K\delta H_N\bigl(\mathcal I(V^+)+o(1)\bigr).
\]
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:upper}]
Choose $V^+$ by Lemma~\ref{lem:majorant} at accuracy $\varepsilon$.
The coefficients of Proposition~\ref{prop:realize} have support
$d\le N^{T'}$ with $T'=.64$. Apply Proposition~\ref{prop:transfer}
and use $V\le V^+$. The upper limit of the normalized sum in
\eqref{eq:upper-sieve-products} is at most $K(\mathcal I(V)+\varepsilon)$.
Let $\varepsilon\downarrow0$.

\end{proof}

\subsection{A finer subdivision at ranks three through seven}\label{sub:refined}

\sectionopening{In this subsection, we isolate the quadrature estimates
that suffice for Corollary~\ref{cor:refined}. We retain the delay
and angular extensions of Section~\ref{sub:directed-quadrature}.}

Write $I_3^0$ for the integral through $t=12$ and $G_j^0$ for
the correction on the original region at rank $j$, before either
extension. For $j=7$ use the region in Lemma~\ref{lem:seveninterval}.
Consider the following five bounds. The middle column gives the
number of cells before discarding any by the center tests.
\begin{equation}\label{eq:finegrid}
\begin{array}{c|r|r}
 &\text{cells}&\text{bound}\\ \hline
 10^{10} I_3^0&70498224&\le1292295120\\
 10^{10} G_4^0&1217413120&\ge359226133\\
 10^{18} G_5^0&6894988800&\ge34241373205880521\\
 10^{18} G_6^0&2571739632&\ge6010937783656166\\
 10^{18} G_7^0&1709759456&\ge1950177517119096
\end{array}
\end{equation}

\begin{lemma}[Cell counts on the finer grids]\label{lem:finecounts}
Halve both the angular and delay widths at ranks three through five.
At rank six halve only the angular widths. At rank seven take
$(h,\Delta)=(2,2)$. The resulting counts are those in
\eqref{eq:finegrid}.
\end{lemma}
\begin{proof}
At rank three, for a delay cell with right endpoint $u$ and
angular step $d$, there are $\lceil u/d\rceil$ possible intervals
for $a$. Thus the count is $\sum_u\binom{\lceil u/d\rceil+1}{2}$,
where the successive values of $1/d$ are $192,96,48,48$.
At ranks four and five the numbers are
\[
 128\binom{384+2}{3},\qquad 64\binom{224+3}{4},
\]
by ordering the angular intervals with repetition.

At rank six let $y_0<\cdots<y_{111}$ be the left angular endpoints
in units of $1/32$. At rank seven write $z_0<\cdots<z_{55}$ for
the corresponding endpoints. For fixed fifth interval $i$,
the first four form a multiset of indices at least $i$.
The sixth index at rank seven has $i+1$ choices. Hence the counts are
\[
 \sum_{\substack{32\le t<96\\2\mid t}}
 \sum_{2y_i<32+t+2}\binom{115-i}{4},\qquad
 \sum_{\substack{64\le t<128\\2\mid t}}
 \sum_{z_i<32+t+2}(i+1)\binom{59-i}{4}.
\]
These evaluate to the last two counts in \eqref{eq:finegrid}.
\end{proof}

At ranks three and four the centers still lie in $768^{-1}\mathbb Z$.
In the notation of Section~\ref{sub:directed-quadrature}, each angular relative
width is at most $1/48$ and each delay width is at most $1/16$.
The upper weight of a vertex, including successive roundings, is at most
\[
 H\left(\frac{1}{48^2\cdot16}+\frac{10}{H}\right)<H/20000.
\]
Indeed the angular factors are bounded by the relative widths,
the delay density by two, and each linear basis function integrates
to half the delay width. There are at most $16$ vertices.
The absolute sum is therefore below
$1.22\cdot10^9\cdot4\cdot140QH/1024<7\cdot10^{34}$.

At rank five the angular denominator before scaling is at most
$512^4\cdot24$ and the plane numerators at most twice the previous
bounds. The delay step is $2/64$ and $Z=1024$ is unchanged.
For ranks five and six the scaled numerator bound $2\cdot10^{35}$
still applies. At rank seven the bounds in Section~\ref{sub:seven}
already include $(2,2)$. We collect the estimates for the sums
in Lemma~\ref{lem:precision}.

\begin{proposition}[Refining only the seventh delay integral]\label{prop:delayonly}
The estimate \eqref{eq:uppergoal} holds with $K_d=6.536878065$.
\end{proposition}
\begin{proof}
Keep \eqref{eq:extended-coefficient} and use $(h,\Delta)=(4,2)$ in
Lemma~\ref{lem:seveninterval}. The angular endpoints are unchanged
from Proposition~\ref{prop:seventh}. With $z_i$ as in
Lemma~\ref{lem:finecounts}, the even indices give these endpoints.
The cell count is
\[
 \sum_{\substack{64\le t<128\\2\mid t}}
 \sum_{z_{2i}<32+t+2}(i+1)\binom{31-i}{4}=34020608.
\]
The directed summation of Lemma~\ref{lem:direction} with $(h,\Delta)=(4,2)$ retains $8865922$ cells,
of which $2140545$ have a positive integral lower bound. It gives
\[
 10^{18}G_7\ge492650294240566,\qquad
 6.537370714106636916-.000492650294240566
 <K_d(1-10^{-10}).
\]
Apply Propositions~\ref{prop:realize} and~\ref{prop:transfer}
with this strict inequality in the density estimate.
\end{proof}

\begin{lemma}[The first two quadratures]\label{lem:early}
On the finer grids the right side of \eqref{eq:fourth-rank-coefficient} decreases
by $.0008122653$.
\end{lemma}
\begin{proof}
With the widths of Lemma~\ref{lem:finecounts}, the directed
sums of Section~\ref{sub:directed-quadrature} give
\[
 10^{10}I_3^0\le1292295120,\qquad
 10^{10}G_4^0\ge359226133 .
\]
At rank three take
the upper sum on each cell. At rank four take the positive part
after summing the signed vertex contributions on each cell.
The tail for $t>12$ is unchanged. The decrease is
\[
 10^{-10}(1293413180-1292295120+359226133-352221540)
 =.0008122653.\qedhere
\]
\end{proof}

\begin{proposition}[Dependence on the five integrals]\label{prop:fine}
The estimate \eqref{eq:uppergoal} holds with
$K'=6.531388256$ in place of $K$.
\end{proposition}
\begin{proof}
The new estimates replace the old ones on the same regions.
At ranks three and four use Lemma~\ref{lem:early}.
Use Lemma~\ref{lem:fullsum} on the three finer grids.
By Lemma~\ref{lem:extensions}, the four integrals outside the
original regions contribute at least $.005113991273731211$.
Hence the coefficient before contraction is at most
\[
 \begin{aligned}
 K'_*
 &=6.579517-.0008122653-.005113991273731211\\
 &\quad-10^{-18}(34241373205880521+6010937783656166
                        +1950177517119096)\\
 &=6.531388254919613006.
 \end{aligned}
\]
Since $K'(1-10^{-10})-K'_* = .0000000004272481684>0$,
the proof of Proposition~\ref{prop:realize} applies with
$K'_*,K'$ in place of $K_*,K$. No placement has changed.
Proposition~\ref{prop:transfer} and the smooth majorants in the
proof of Proposition~\ref{prop:upper} now give the assertion.
\end{proof}

\begin{lemma}[Directed integration of a signed interpolant]\label{lem:direction}
Consider one cell at rank $k=5,6,7$. Write $n=k-1$,
$P=\prod_i\Delta_i$, $Q=\prod_i b_i\prod_j r_j!$ in the
integer coordinates of Section~\ref{sub:directed-quadrature}, and let
$V=\prod_j(r_j+1)$ be the number of angular vertices.
At an angular vertex $v$ and a delay endpoint $e$ let $d_{ve}$
be the integer lower bound for $10^6D_k$ obtained from the chosen
affine functions. Let $a_v$ be the rounded multiplier in
\eqref{eq:angular-multiplier} at scale $10^6$, and $b_e$ the rounded integral
of the delay basis function at scale $10^9$, both rounded down.
Put $\eta_{ve}={\bf1}_{d_{ve}<0}$. A lower bound for $10^{18}$
times the cell contribution, including the factor four, is
\[
 \left\lfloor\frac{4000P}{10^6 Q V}
 \left[\sum_{v,e} d_{ve}(a_v+n\eta_{ve})(b_e+\eta_{ve})\right]_+
 \right\rfloor.
\]
\end{lemma}
\begin{proof}
First decrease the angular and delay densities as in
Section~\ref{sub:directed-quadrature}, while the integrand is still $[D_k]_+$.
In particular at odd ranks use the piecewise constant density
obtained after rounding the two summands of the derivative bound.
Let $A_v$ and $B_e$ denote the unrounded multiplier and basis
integral for these decreased densities. Then
\[
 a_v\le10^6 A_v\le a_v+n,\qquad b_e\le10^9 B_e\le b_e+1 .
\]
The first bound uses at most $n$ angular groups. The affine
choices give a concave minorant of $D_k$. Its value is at least
the barycentric average of the $10^{-6}d_{ve}$, since the
product of the interpolation weights expresses each point as
a convex combination of the vertices. Integration against the
decreased densities gives the lower bound
\[
 \frac{4P}{10^6 QV}\sum_{v,e}d_{ve}A_vB_e .
\]
For $d_{ve}<0$ use the two upper bounds on the weights and
otherwise the two lower bounds. The cell integral is nonnegative,
so the resulting sum may be replaced by its positive part.
Multiplication by $10^{18}$ and downward rounding give the formula.
\end{proof}

\begin{lemma}[The final three quadratures]\label{lem:fullsum}
The last three bounds in \eqref{eq:finegrid} hold.
\end{lemma}
\begin{proof}
Use the grids of Lemma~\ref{lem:finecounts}. Denote the unit
of the angular and delay coordinates by $1/C$. For a cell
$\mathcal B$ put $A(\mathcal B)$ equal to the integer in
Lemma~\ref{lem:direction}, or zero on discarded cells. For
$t=t_0,t_0+2,\ldots,t_0+2C-2$ put
\[
 Z_k(t)=\sum_{\mathcal B\ \mathrm{over}\ [t/C,(t+2)/C]}A(\mathcal B).
\]
Take $(C,t_0)=(64,128),(32,32),(32,64)$ at ranks five,
six and seven respectively. At each angular vertex evaluate
the two delay endpoints. The lower radial endpoint is rounded
up by adding one to its floor in units of $10^{-6}$.
The upper endpoint is the minimum of the floored affine
functions chosen at the center. Lemma~\ref{lem:planes} permits
the omissions at rank seven.

The integer sums, with $n_k$ the number of cells reaching
interpolation and $p_k$ the number with positive signed sum
before the final division, are
\[
 \begin{array}{c|r|r|r}
 k& n_k&p_k&\sum_t Z_k(t)\\ \hline
 5&1301108984&1288441419&34241373205880521\\
 6&421990292&374341025&6010937783656166\\
 7&494862634&290498361&1950177517119096
 \end{array}
\]
The delay intervals have disjoint interiors. Thus
$10^{18}G_k^0\ge\sum_t Z_k(t)$ by Lemma~\ref{lem:direction}.
\end{proof}

\begin{lemma}[The four additional integrals]\label{lem:extensions}
The changes at ranks five and six outside the regions of
\eqref{eq:finegrid} reduce the upper coefficient by at least
$.005113991273731211$, independently of the subdivisions on
the original regions.
\end{lemma}
\begin{proof}
Put $a=t_1/t_k$ at rank $k$. Up to sets of measure zero,
the additional regions in Section~\ref{sub:directed-quadrature} are
\[
\begin{array}{c|cc}
 & a\le8 & 8<a\le16\\ \hline
 k=5 & 4<t\le6 & 2\le t\le6\\
 k=6 & 3<t\le5 & 1\le t\le5 .
\end{array}
\]
For each rank the two columns are disjoint. On $a\le8$
the original delay range ends at $4$ or $3$, respectively.
By the successive changes of level in Proposition~\ref{prop:finite},
each integral enters once. Adding the four lower sums in
Section~\ref{sub:directed-quadrature} gives, in units of $10^{-18}$,
\[
 \begin{aligned}
 &1614745802707084+2200889385491992\\
 &\qquad+900949054942665+397407030589470
 =5113991273731211.
 \end{aligned}
\]
\end{proof}

\begin{lemma}[Integer precision in the upper sieve]\label{lem:precision}
For the subdivisions of Sections~\ref{sub:directed-quadrature}, \ref{sub:seven}
and~\ref{sub:refined}, the affine numerators at ranks five through
seven and the angular denominators before scaling at these ranks
have absolute value below $2^{63}$. The scaled products and the
partial sums in the directed quadratures have absolute value below
$2^{127}$. Thus one may use signed $64$-bit integers for the former
and signed $128$-bit integers for the latter, widening before multiplication.
\end{lemma}
\begin{proof}
At ranks three and four put $m_0=262144$, $Q=10^{10}$ and $H=10^{16}$.
The delay sums and products are bounded by
$\max(14m_0H,4m_0^2H,4H^2)<10^{33}$.
The absolute sums on the original and finer grids are bounded,
respectively, by
\[
 10^8\cdot4\cdot140Q\cdot2H<2\cdot10^{37},
 \qquad 1.22\cdot10^9\cdot4\cdot140QH/1024<7\cdot10^{34}.
\]

For the remaining ranks the bounds on the affine numerators
in Sections~\ref{sub:directed-quadrature} and~\ref{sub:seven} are at most
\[
 2\max\{2500\cdot10^6\cdot32(53\cdot57+23\cdot16),
              10^4\cdot10^6\cdot240000\}<2^{63}.
\]
The factor two allows for the finer scale at rank five.
Before scaling, the angular denominator is at most
$\max(512^5\cdot120,256^6\cdot720)<2^{63}$.
For the additional delay intervals,
$12M_0H_0<2^{63}$ and $2H_0\cdot8192^2<2^{127}$.

Let $P$ bound the absolute numerator before division, $D$ be a
lower bound for the denominator, and $J$ bound the number of
cells in a single sum. The preceding vertex and mesh bounds give
\[
 \begin{array}{l|ccc}
  \text{Region}&P&D&J\\ \hline
  k=5,6,\ a\le8&2\cdot10^{35}&32^4\cdot10^6&6.90\cdot10^9\\
  k=5,6,\ 8<a\le16&6\cdot10^{36}&32^4\cdot10^6&2\cdot10^9\\
  k=7&5\cdot10^{37}&32^6\cdot10^6&32\binom{61}{6}
 \end{array}
\]
Here $a=t_1/t_k$. The denominators after scaling are at most
$\max(512^5\cdot120\cdot32,256^6\cdot720\cdot64)10^6$.
Since division precedes summation, each partial sum is bounded by
$J(P/D+1)$. In all three cases this is below $10^{35}$, while
$P<2^{127}$. The same bounds apply to partial vertex sums since
the estimates used absolute values throughout.
\end{proof}

\section{Integrating the positive part}\label{sec:angular}

\sectionopening{In this section, we bound the integral in \eqref{eq:anggoal}.
The five sums from Appendix~\ref{app:amplitudes} must be combined before taking
positive parts.}

On each clipped grid let $Q_i$ be the positive
part of the cumulative weight on the first $i$ supports, with
$Q_0=0$. Enumerate the following lists and signed contributions.
\[
\begin{array}{c|c|c}
 i&\text{first band}&\text{contribution}\\ \hline
 1,2,3&0&Q_i-Q_{i-1}\\
 4&1&Q_4\\
 5&\ge 2&Q_5
\end{array}
\]
Indeed, where the smallest share is below $.07$, the active
lists have identical band indices and the sum telescopes. On
$[.07,\beta)$ exactly the first four supports are active,
and from $\beta$ onwards all five are active.
We integrate these signed contributions only to evaluate the
single nonnegative angular weight $[W]_+$. Use their absolute
values in every error and tail estimate.

When computing $Q_{i-1}$ on the $i$th grid only the band indices
of the list matter. The part of the first band below $\alpha_i$
does not enter that increment. In the following formulas for
$\mathcal U$ we write a sum over the five contributions
implicitly. Use $M=8192,1024,768,512,256$ at ranks three to seven
respectively and $M=96$ from eight through eighteen.
\emph{An exact Fourier series.}
Write $I_i=(a_i,b_i)$ for the 27 refined intervals
and $B=(i_1,\ldots,i_k)$ for a nondecreasing list
with multiplicities $m_i$. Define
\[
 c_i(n)=\int_{a_i}^{b_i} e^{2\pi\mathrm i n t}\,\frac{dt}t,\qquad
 w_B=\frac{\Delta_a(B)}{\prod_i m_i!}.
\]

Here $a$ indexes the support and $\Delta_a$ is its signed contribution in the table,
and empty clipped intervals are omitted. The final width is
$.461$, and all preceding widths are below $.033$.
For lists with lower sum
less than one, there are at most two occurrences of the final band.
With one such occurrence there are at most ten others,
and with two at most two others. Thus the widths sum
to at most
\[
 \max\{18(.033),\, .461+10(.033),\,2(.461)+2(.033)\}<1.
\]

\begin{lemma}[Fourier expansion on the simplex]\label{lem:fourier}
Only cells with $\sum_j a_{i_j}<1<\sum_j b_{i_j}$ have
positive angular mass. On these cells $\sum_j b_{i_j}<2$, and
\begin{equation}
 \begin{aligned}
 \mathcal U&=\sum_{k=3}^{18}\sum_B w_B
     \int_{\substack{\sum_j t_j=1\\ t_j\in I_{i_j}}}
             \frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}\\
  &=\sum_{k=3}^{18}\sum_B w_B
       \left(\prod_{j=1}^k c_{i_j}(0)+
         2\Re\sum_{n=1}^\infty \prod_{j=1}^k c_{i_j}(n)\right).
 \end{aligned}                                               \label{eq:simplex-fourier-series}
\end{equation}
\end{lemma}
\begin{proof}
Put $f_i(t)={\bf1}_{I_i}(t)/t$ and $g=f_{i_1}*\cdots*f_{i_k}$.
The simplex integral is $g(1)$. Permutations within a band
preserve the measure, giving the divisor $\prod_i m_i!$.
The preceding width bound puts $\operatorname{supp}g$ in $(0,2)$.
For the continuous periodization $G(t)=\sum_{m\in\mathbb Z}g(t+m)$,
\[
 G(0)=g(1),\qquad \int_0^1G(t)e^{2\pi i nt}\,dt=\prod_j c_{i_j}(n).
\]
The coefficients are $O_B((1+|n|)^{-k})$ by integration by parts.
Fourier inversion at zero and conjugate symmetry give \eqref{eq:simplex-fourier-series}.

\end{proof}

\begin{lemma}[Absolute and oscillatory Fourier tails]\label{lem:tails}
For an integer $M\ge1$ put $C_B=\prod_j(3a_{i_j})^{-1}$. Then
\[
 |c_i(n)|\le\frac1{\pi n a_i}\quad(n\ge1),\qquad
 \left|2\Re\sum_{n>M}\prod_jc_{i_j}(n)\right|
 \le\frac{2C_B}{(k-1)M^{k-1}}.
\]
For $k=3$ the absolute value of the real remainder on
the left also satisfies the following upper bound
\begin{equation}
 \frac{C_B}{3M^3}\sum_{j=1}^3\frac{1}{3a_{i_j}}+
 \sum_{\substack{e_j\in\{a_{i_j},b_{i_j}\}\\
                    \sum e_j\notin\mathbb Z}}
 \frac{1}{6^3 e_1e_2e_3
            \|\sum e_j\|_{\mathbb R/\mathbb Z}(M+1)^3}.         \label{eq:oscillatory-tail}
\end{equation}
\end{lemma}
\begin{proof}
Integration by parts gives
\[
 2\pi n|c_i(n)|\le a_i^{-1}+b_i^{-1}
   +\int_{a_i}^{b_i}t^{-2}\,dt=2/a_i.
\]
Use $\pi>3$ and $\sum_{n>M}n^{-k}\le M^{1-k}/(k-1)$.
For triples retain the endpoint term
\[
    \frac{e^{2\pi\mathrm i n b_i}/b_i-
          e^{2\pi\mathrm i n a_i}/a_i}{2\pi\mathrm i n}.
\]
It satisfies the same bound as $c_i(n)$, with error
at most $2/(2\pi n a_i)^2$ by a second integration.
Telescope the three factors and sum $n^{-4}$ by
integration, giving the first term of \eqref{eq:oscillatory-tail}.
In the product of endpoint terms, phases with integer
sum have zero real part due to $\mathrm i^{-3}$.
For the remaining sums $\theta$, partial summation
and the finite geometric series give
\[
 \left|\sum_{n>M}\frac{e^{2\pi\mathrm i n\theta}}{n^3}\right|
 \le\frac{1}{2\|\theta\|_{\mathbb R/\mathbb Z}(M+1)^3}.
\]
This proves the second term, including the factor two
in \eqref{eq:simplex-fourier-series}.
\end{proof}

\emph{Coefficient precision.}
We evaluate
each complex $c_i(n)$ to absolute error $<10^{-23}$
for $0\le n\le8192$. Put $D=10^{130}$ and $S_{\rm fp}=10^{35}$.
A rounding at either scale consists of taking the floor
after scaling each real coordinate by that denominator.
For $n\ge1$ use endpoint differences of
\[
 I(u)=\int_u^\infty \frac{e^{\mathrm i t}}t\,dt,\qquad
 u=2\pi n a_i,\ 2\pi n b_i.
\]
These differences are $I(2\pi n a_i)-I(2\pi n b_i)$.
For $u<96$ use the identity
\[
 I(u)= I(96)+\log(96/u)+H(96)-H(u),\qquad
 H(u)=\sum_{j\ge1}\frac{(\mathrm i u)^j}{j!\,j}.
\]
All arguments are above $1/3$. For $u\ge96$ use
\begin{equation}
 I(u)=e^{\mathrm i u}\sum_{j=0}^{r-1}
      \mathrm i(-\mathrm i)^j j!\,u^{-j-1}
       +O^*\!\left((r-1)!u^{-r}\right),                     \label{eq:endpoint-expansion}
\end{equation}
where $O^*(v)$ denotes absolute value at most $v$.
This follows by repeated integration by parts and
absolute integration of the last derivative. Use
$r=24,16,12,10,8$ beginning respectively at
$96,256,640,1500,5200$. The remainder in each range
is $<10^{-25}$ by substitution at its left endpoint.

We record explicit allowances for rounding.
\begin{itemize}
 \item Use Machin's identity~\cite[p.~1]{Feldman}
\[
 \pi=16\arctan(1/5)-4\arctan(1/239).
\]
Indeed, take arguments in $(5+\mathrm i)^4=2(239+\mathrm i)(1+\mathrm i)$,
using $0<4\arctan(1/5)<\pi/2$.
Retain 128 terms of each arctangent series~\cite[(4.24.3)]{DLMF}.
Rounding the terms at scale $D$ and bounding the
alternating remainders introduces an error below $10^{-125}$.
Thus forming the one-step phase arguments $2\pi a_i$
or $2\pi b_i$ at scale $D$ and multiplying by $n$
introduces an error below $10^{-117}$. The subsequent floor of
an argument in \eqref{eq:endpoint-expansion} at scale $S_{\rm fp}$ introduces an error of at most $1/S_{\rm fp}$.

These argument changes are harmless since $|I'|\le3$
and $|(e^{\mathrm i u})'|=1$ here. At a transition
between algorithms use the stated formula at the rounded
argument. The phase obtained by repeated rotation uses the
higher precision argument. Against the floored argument the
additional phase error is at most $1/S_{\rm fp}$ by the same derivative
bound, and the sum of the moduli of the retained asymptotic
terms is below one.
 \item For $H(u)$ and $e^{\mathrm i u}$ on $[0,96]$
use degree 400. The tail is below
$2(96^{401}/401!)<10^{-70}$. Each floor in the
recursion for $u^j/j!$ at scale $D$ contributes at most
$e^{96}/D$ to the sum of errors in later terms.

This follows by bounding the propagation over $h$
further multiplications by $96^h/h!$. Including the
additional divisions by $j$ in $H$, the total rounding
before final conversion to scale $S_{\rm fp}$ is below
$401(e^{96}+1)/D$. Thus each complex Taylor result at
scale $S_{\rm fp}$ has error below $4/S_{\rm fp}$.
The powers of a one-step rotation are formed by successive
complex multiplication rounded at scale $S_{\rm fp}$.

After $n$ steps the error relative to the rotation at
the scale-$D$ argument is at most
$(6n/S_{\rm fp})(1+4/S_{\rm fp})^n<10^{-28}$, since each new floor introduces an error of
at most $2/S_{\rm fp}$ in modulus.

  \item Evaluate logarithms of ratios in $[1,512]$
by extracting powers of two. On $[1,2]$ with
$z=(x-1)/(x+1)$ use the terms up to $z^{95}$
in $2\sum_{j\ge0} z^{2j+1}/(2j+1)$.
The tail is at most $3(1/3)^{97}$. Rounding $z$ at
scale $D$ introduces an error of at most $3/D$ by differentiation,
and the 48 recursive power and division steps have total
error below $10^4/D$ by contraction. Hence the error
even after recombination and the last floor is below
$2/S_{\rm fp}$. This includes the zero frequency.
 \item In \eqref{eq:endpoint-expansion} the successive real moduli have
ratio at most $24/96$. Thus the sum of their rounding
errors at scale $S_{\rm fp}$ is at most $32/S_{\rm fp}$ and the exact
sum of moduli is below one. Combining this estimate
with the phase error, the final complex floor, and
the remainder gives error below $2\cdot10^{-25}$ at
each large endpoint including 96. The small-endpoint
formula now gives the asserted $10^{-23}$ for the
difference of any two endpoints.
\end{itemize}

\begin{proposition}[Error in the finite Fourier sum]\label{prop:rounding}
For $0\le n\le M$ let $\widetilde c_i(n)$ be the computed coefficients.
Set $\widetilde c_i(-n)=\overline{\widetilde c_i(n)}$ for $1\le n\le M$.
For each list $B$ in \eqref{eq:simplex-fourier-series},
\[
 \left|w_B\sum_{|n|\le M}\left(\prod_{j=1}^k c_{i_j}(n)
 -\prod_{j=1}^k\widetilde c_{i_j}(n)\right)\right|
 \le |w_B|k(2M+1)10^{-23}.
\]

\end{proposition}
\begin{proof}
Clipping only increases the lower endpoint of each surviving band.
Since $b_i/a_i<2.1<1+4/5+(4/5)^2/2$, we have
\[
 |c_i(n)|\le\log(b_i/a_i)<4/5,\qquad
 |\widetilde c_i(n)|\le |c_i(n)|+10^{-23}<1 .
\]
For $a_j=c_{i_j}(n)$ and $b_j=\widetilde c_{i_j}(n)$ use
\[
 \prod_{j=1}^k a_j-\prod_{j=1}^k b_j
 =\sum_{j=1}^k(a_j-b_j)\prod_{r<j}b_r\prod_{r>j}a_r .
\]
Each summand is bounded by $10^{-23}$ by the coefficient
estimates above. The products use integer multiplication
without intermediate rounding. Sum over $|n|\le M$ and
multiply by $|w_B|$.
\end{proof}

\begin{proposition}[An upper bound for the signed Fourier sum]\label{prop:fouriersum}
For a fixed rank $k$ let $M$ be its truncation parameter and put
\[
 T_k=\Re\sum_B w_B\sum_{|n|\le M}\prod_{j=1}^k\widetilde c_{i_j}(n),
 \qquad E_k=k(2M+1)10^{-23}\sum_B |w_B|.
\]
Let $R_B$ be the absolute tail bound of Lemma~\ref{lem:tails}.
Then the contribution of rank $k$ to $\mathcal U$ is at most
\[
 T_k+E_k+\sum_B |w_B|R_B .
\]
At rank three one may also use \eqref{eq:oscillatory-tail} for $R_B$
and take the smaller of the two resulting upper bounds.
\end{proposition}
\begin{proof}
Split \eqref{eq:simplex-fourier-series} at $|n|=M$. Proposition~\ref{prop:rounding}
bounds the total error in the finite part by $E_k$. In the
remainder the terms at $n$ and $-n$ are conjugate. Apply
Lemma~\ref{lem:tails} to their real sum and multiply the bound
by $|w_B|$, including when $w_B<0$. Rounding $T_k$, $E_k$ and
each $|w_B|R_B$ upwards to multiples of $10^{-20}$ preserves
the inequality.
\end{proof}

\section{The finite comparison and conclusion}\label{sec:conclusion}

\sectionopening{In this section, we evaluate the two columns of
\eqref{eq:signed-angular-contributions} using Appendix~\ref{app:amplitudes}. We then substitute
their sums and the upper bound of Section~\ref{sec:capdirect} into
\eqref{eq:sieve-comparison}.}

Write $a_{i,t}=10^9 x_{i,t}$ for the integer in
Appendix~\ref{app:amplitudes} on support $i$ with list of band indices $t$.
The signed entry for support $i$ of \eqref{eq:signed-angular-contributions} is
$\sum_t a_{i,t} C_{i,t}$, with $C_{i,t}$ as in
Section~\ref{sec:weight}. The angular entry for $i$
uses the first $i$ supports. With the notation of
Section~\ref{sec:angular}, we integrate $Q_i-Q_{i-1}$ for
$i=1,2,3$ and $Q_i$ for $i=4,5$ on the respective domains
in the table at the start of that section.

For each list apply Lemma~\ref{lem:selectsigned} to the available
bounds for the whole term in units of $10^{-15}$. Include the empty list for the constant. The
following sums use Appendix~\ref{app:amplitudes}.
There are $454358$ angular cells across the five integration
domains. Of their increments $137202$ are positive and
$22612$ negative. By Lemma~\ref{lem:marks}, a list with $m$ copies of
band $j$ has $\binom{m}{u}$ ways of choosing $u$ copies
in a mark. In the angular integral the factor for that
same band is $1/m!$, independently of the chosen marks.
\begin{proposition}[Numerical comparison]\label{prop:numerical}
The five constants satisfy
\[
 10^9(c_1,c_2,c_3,c_4,c_5)
 =(221969591,129280512,67451944,581297953,0).
\]
The contributions in units of $10^{-24}$ and $10^{-20}$ are
\begin{equation}
\begin{array}{c|r|r}
 i&\text{signed}&\text{angular}\\ \hline
 1& -3727767289921113092413326&1229296720786956855\\
 2& -323644925718781056968961 &502773255031054831\\
 3& 47404584693566941951716&169609176634739276\\
 4& 8930697586089212407828823&2579606708535150962\\
 5& -69553290707914003073658&28934375783604441705
\end{array}
\label{eq:signed-angular-contributions}
\end{equation}
In particular
\[
 S=4.857136664434971197324594,\qquad U=.33415661644592343629.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:appendix}, the signed column is the scalar
product of the integer amplitudes with the signed integer bounds.
Combine the ordinary terms of Proposition~\ref{prop:ordinarysplit}
with Lemmas~\ref{lem:strip} and~\ref{lem:pairbands} and
Proposition~\ref{prop:late}.
In units of $10^{-24}$ the two order-nine sums are
\[
\begin{array}{c|r|r}
 i&\text{singletons}&\text{pairs}\\ \hline
 1&-451885384302546479655180&169775828728907349738715\\
 2&-335025942622748140111077&81563596178469849842443\\
 3&-140894970121471948246716&43295066337462923398526\\
 4&-444970094900226971040052&37121121801374070169363\\
 5& -69928272416568905339400&0
\end{array}
\]
Add both columns to the ordinary numerator in
Proposition~\ref{prop:ordinarysplit} on each support.
Proposition~\ref{prop:linear} then gives \eqref{eq:lowergoal}.

For the angular column apply Proposition~\ref{prop:fouriersum}
separately on each support. Put $q=10^{20}$ and form
\[
 F_i=\sum_{k=3}^{18}\lceil q T_k\rceil,\qquad
 R_i=\sum_{k=3}^{18}\sum_{B}\lceil q |w_B| R_B\rceil,\qquad
 E_i'=\sum_{k=3}^{18}\lceil q E_k\rceil ,
\]
where the lists $B$ have length $k$ on the $i$th grid.
For an integer evaluation of $E_i'$ put $d_i(B)=10^9\Delta_i(B)$
and let $M_k$ denote the truncation parameter at rank $k$. Then
\[
 E_i'=\sum_{k=3}^{18}\left\lceil
 \frac{k(2M_k+1)}{10^{12}k!}
 \sum_B |d_i(B)|\binom{k}{m_0,\ldots,m_{26}}
 \right\rceil .
\]
Indeed $10^{20}10^{-23}10^{-9}=10^{-12}$ and the multinomial
coefficient divided by $k!$ gives $1/\prod_j m_j!$.
For $R_i$ at $k=3$ compute the inner sum twice, once for each tail estimate
of Lemma~\ref{lem:tails}, and keep the smaller sum. This gives
\[
\begin{array}{c|r|r|r}
 i& F_i&R_i&E_i'\\ \hline
 1&1229295470615780180&1250171173785&2890\\
 2&502772618114870179&636916182610&2042\\
 3&169608864341715981&312293022120&1175\\
 4&2579606319788219283&388746927861&3818\\
 5&28934373877374047663&1906230382772&11270
\end{array}
\]
Thus $qU=\sum_i(F_i+R_i+E_i')$, proving \eqref{eq:anggoal}.

For \eqref{eq:uppergoal} use Proposition~\ref{prop:upper}, whose coefficient
is rounded up after contraction.
\end{proof}

\proofstep{The initial comparison}
Apply Proposition~\ref{prop:reduction} with the constants of Proposition~\ref{prop:numerical} and Proposition~\ref{prop:upper}.
With $z=(1-b)/(1+b)$ apply Lemma~\ref{lem:log} with $m=25$ to obtain
\[
 \log(1/b)\le2\left(\sum_{i=0}^{24}\frac{z^{2i+1}}{2i+1}
          +\frac{z^{51}}{51(1-z^2)}\right).
\]
Denote the upper bound on the right by $P(z)$. With
$z_b=(1-b)/(1+b)$, rational arithmetic gives
\[
 \left\lfloor 10^{15}\bigl(S-K(U+P(z_b))\bigr)\right\rfloor
 =\begin{cases}
 43056164336 & (b=.6644),\\
 22306371684252 & (b=2/3).
 \end{cases}
\]
The respective excesses over $.00004305$ and $.02230637$ are
\[
 \begin{aligned}(43056164336-43050000000)10^{-15}&=6.164336\cdot10^{-9},
 \\
 (22306371684252-22306370000000)10^{-15}&=1.684252\cdot10^{-9}.\end{aligned}
\]
Both absorb the uniform $o(1)$ in \eqref{eq:sieve-comparison} for sufficiently large $N$.
Thus
\[
 D_{.6644,.055}(N,I)>.00004305\,\delta H_N,\qquad
 D_{2/3,.055}(N,I)>.02230637\,\delta H_N.
\]

\begin{corollary}[A refinement of the exponent]\label{cor:refine}
For fixed $A>0$, every sufficiently large even $N$ and every
interval $I\subset[0,1]$ of length $\delta\ge L^{-A}$ satisfy
\[
 D_{.6643957,.055}(N,I)>.0000007492\,\delta H_N .
\]
\end{corollary}
\begin{proof}
With $b=.6643957$ the same rational upper bound for the logarithm
gives the integer floor $749205034$ at scale $10^{15}$.
Since $749205034>749200000$, Proposition~\ref{prop:reduction}
gives the assertion for all sufficiently large $N$.
\end{proof}

\begin{proposition}[Threshold for the numerical comparison]\label{prop:threshold}
For the constants in Propositions~\ref{prop:numerical} and~\ref{prop:upper},
\[
 .6643956< b_*:=\exp(U-S/K)<.6643957.
\]
For $1/2\le b\le1$ the main term in \eqref{eq:sieve-comparison} is positive
exactly when $b>b_*$.
\end{proposition}
\begin{proof}
Write $F(b)=S-K(U+\log(1/b))=K\log(b/b_*)$.
The proof of Corollary~\ref{cor:refine} gives $F(.6643957)>0$.
At $b=.6643956$, Lemma~\ref{lem:log} gives
\[
 10^{15}F(b)\le
 \left\lceil10^{15}\bigl(S-K(U+P_{25}(z_b))\bigr)\right\rceil
 =-234680997<0,\qquad z_b=\frac{1-b}{1+b}.
\]
Now $K>0$, so the signs give both inequalities.
\end{proof}
Combining Proposition~\ref{prop:threshold} with Lemma~\ref{lem:moving},
we obtain, uniformly for $b=b(N,I)\in[1/2,1]$,
\[
 \frac{D_{b,.055}(N,I)}{|I|H_N}
 \ge K[\log(b/b_*)]_+-o_A(1).
\]
Here we also used $D_{b,.055}\ge0$. This gives a positive constant
when $b$ stays a fixed distance above $b_*$. It gives no rate
as $b\downarrow b_*$.

\begin{corollary}[Two refinements of the exponent]\label{cor:delayonly}
For fixed $A>0$, every sufficiently large even $N$ and every
interval $I\subset[0,1]$ of length $\delta\ge L^{-A}$ satisfy
\[
 \begin{aligned}
 D_{.6643943,.055}(N,I)&>.0000003011\,\delta H_N,\\
 D_{.664333,.055}(N,I)&>.0000007687\,\delta H_N.
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:delayonly} in Proposition~\ref{prop:reduction}.
For $b=.6643943$ the upper bound $P$ in the initial comparison gives
\[
 \lfloor10^{15}(S-K_d(U+P(z_b)))\rfloor=301139503>301100000.
\]
For the second bound combine Lemma~\ref{lem:early} with the
seventh integral of Proposition~\ref{prop:delayonly}. Since
\[
 6.537370714106636916-.0008122653-.000492650294240566
 <6.536065800(1-10^{-10}),
\]
the same argument gives \eqref{eq:uppergoal} with $K_e=6.536065800$.
Now take $b=.664333$. We have
\[
 \lfloor10^{15}(S-K_e(U+P(z_b)))\rfloor=768767773>768700000.
\]
\end{proof}

\begin{corollary}[The comparison at $b=.664$]\label{cor:refined}
For fixed $A>0$, every sufficiently large even $N$ and every
interval $I\subset[0,1]$ of length $\delta\ge L^{-A}$ satisfy
\[
 D_{.664,.055}(N,I)>.00020207\,\delta H_N .
\]
In particular we obtain $1+1.664$ in the terminology of Li and Liu.
\end{corollary}
\begin{proof}
Put $b=83/125$ and $z=(1-b)/(1+b)=21/104$.
With $K'$ as in Proposition~\ref{prop:fine}, Lemma~\ref{lem:log}
and the constants of Proposition~\ref{prop:numerical} give
\[
 \left\lfloor10^{15}\left[S-K'\left(U+P_{25}(z)
       +\frac{2z^{51}}{51(1-z^2)}\right)\right]\right\rfloor
 =202074914253>202070000000.
\]
The excess over $.00020207$ is at least $4914253\cdot10^{-15}$.
Proposition~\ref{prop:reduction} with $K'$ gives the assertion for all
sufficiently large $N$, uniformly in $I$.
\end{proof}

\begin{proposition}[The refined comparison for varying exponents]\label{prop:refinedrange}
Put $K'=6.531388256$ and $b'_*= \exp(U-S/K')$ with $S,U$ as in
Proposition~\ref{prop:numerical}. Uniformly for $1/2\le b\le1$
and the intervals of Theorem~\ref{thm:main},
\[
 \frac{D_{b,.055}(N,I)}{\delta H_N}
 \ge K'[\log(b/b'_*)]_+-o_A(1).
\]
In particular $b'_*<.664$.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:fine} in \eqref{eq:sieve-comparison}. The uniformity
in $b$ follows from Lemma~\ref{lem:moving}. The main term equals
$K'\log(b/b'_*)$, and the count is nonnegative. The logarithm
bound in the proof of Corollary~\ref{cor:refined} gives
$K'\log(.664/b'_*)\ge202074914253\cdot10^{-15}>0$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
At $b=.664$, Proposition~\ref{prop:refinedrange} gives
\eqref{eq:main-bound} with the constant of Corollary~\ref{cor:refined}.
The initial
comparison in this section gives the second inequality with $b=2/3$.
\end{proof}

\subsection*{Verification of the finite estimates}

\sectionopening{In this subsection, we specify the finite sums underlying
Theorem~\ref{thm:main}. All amplitudes are given in Appendix~\ref{app:amplitudes}.
Part~\ref{part:lower} gives the signed bounds for $S$.
Part~\ref{part:upper} gives the quadratures for $K'$ and the Fourier estimates for $U$.}

For $S$ and $U$, use the same $1990$ amplitudes in both columns
of \eqref{eq:signed-angular-contributions}. The first column is linear in the amplitudes.
In the second column, take the positive part only after combining
the active supports as in Section~\ref{sec:angular}.
For $K'$ replace the five integrals on the original regions by the
bounds in \eqref{eq:finegrid}. Include each of the two additional
delay intervals and each of the two angular extensions in
\eqref{eq:extended-coefficient} once. In particular the two subdivisions of the
seventh integral in Propositions~\ref{prop:delayonly} and~\ref{prop:fine}
give alternative bounds for the same integral.

\appendix
\section{Integer amplitudes}\label{app:amplitudes}

\sectionopening{In this section, we give the coefficients of the weight
defined in Section~\ref{sec:weight} and illustrate how they enter
\eqref{eq:signed-angular-contributions}.}

For each support the table gives pairs consisting of a band
string and the numerator of its amplitude at scale $10^9$.
Each character in the string specifies the band of one
marked prime factor in Section~\ref{sec:weight}. The digits
\texttt{0} through \texttt{9} denote bands $0$ through $9$.
For the remaining bands we use one letter per band.
\[
\begin{array}{c|rrrrrrrrrrr}
 \text{Letter}&\mathtt A&\mathtt B&\mathtt C&\mathtt D&\mathtt E&
 \mathtt F&\mathtt G&\mathtt H&\mathtt I&\mathtt J&\mathtt K\\ \hline
 \text{Band}&10&11&12&13&14&15&16&17&18&19&20
\end{array}
\]
Number the endpoints in Section~\ref{sec:weight} starting
at zero. If $a_j,a_{j+1}$ are consecutive endpoints after
clipping at the cutoff of the support, band $j$ consists of
the prime factors $\ell$ of $m=N-p$ for which
$a_j\le\log_N\ell<a_{j+1}$.

For instance, on support $5$ the string \texttt{9E} denotes
the list $(9,14)$. We select two prime factors $\ell_1,\ell_2$
of $m$ satisfying
\[
\begin{aligned}
 \text{band }9:\quad &.18375\le\log_N\ell_1<25/128
 &&\Longleftrightarrow& N^{.18375}&\le\ell_1<N^{.1953125},\\
 \text{band }14:\quad &.22975\le\log_N\ell_2<.24125
 &&\Longleftrightarrow& N^{.22975}&\le\ell_2<N^{.24125}.
\end{aligned}
\]
By Lemma~\ref{lem:marks}, the string \texttt{2222} specifies four
distinct prime factors from band $2$, giving
$\binom{n_{5,2}(m)}4$ choices. A dash \texttt{-} denotes
the empty list and gives the constant term.
All omitted entries vanish. Within each support read across
the page.

\proofstep{Reading the table in \eqref{eq:signed-angular-contributions}}
\begin{lemma}[Reconstruction from the integer amplitudes]\label{lem:appendix}
Let $A_{i,t}=10^9 x_{i,t}$ be the printed numerator and let
$C_{i,t}$ be the signed integer defined in Section~\ref{sec:weight}.
The signed entry for support $i$ in \eqref{eq:signed-angular-contributions} equals
$\sum_t A_{i,t}C_{i,t}$. For squarefree $m$ on this support
the corresponding summand of $10^9 W(m)$ is
\[
 \sum_t(-1)^{|t|}A_{i,t}\prod_{j=0}^{20}
 \binom{n_{i,j}(m)}{\nu_j(t)}.
\]
\end{lemma}
\begin{proof}
The signed entries have scale $10^{-9}10^{-15}=10^{-24}$.
The sign is included in $C_{i,t}$. In the pointwise weight,
Lemma~\ref{lem:marks} counts the choices and each selected
factor contributes a minus sign.
\end{proof}
For example, the first two entries on support $1$ give
\[
 10^9 c_1=221969591,\qquad 10^9 x_{1,(0)}=175725926.
\]
For a remainder on this support the second entry contributes
$-175725926\,n_{1,0}(m)/10^9$ to $W(m)$, since the list
$(0)$ selects one prime factor from band zero. Its contribution
to the first signed entry in \eqref{eq:signed-angular-contributions}, before
multiplication by $10^{-24}$, is
\[
 175725926\cdot(-4923737778063095)
     =-865228380431319855300970.
\]
Here the second factor is $C_{1,(0)}$ and already includes
the sign. In the angular column we first add the contributions
of all applicable lists on a cell and then take the positive
part as in Section~\ref{sec:angular}.

\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 1 (880 entries)}\par
{\footnotesize\begin{verbatim}
-       221969591  0       175725926  1       625541488  2       648848777  3       630893965
4       465533288  5       515296158  6       277513318  7       223152939  8       406189763
9       457442929  A       358636629  B       344194901  C       325305537  D       183033774
E       217812738  F       263793485  G       143930904  H        66765542  I        76070212
J        92487330  K        92487330  00      129482262  01      579297824  02      602605112
03      584650300  04      419289623  05      469052493  06      231269653  07      176909274
08      359946098  09      411199265  0A      312392964  0B      297951236  0C      279061872
0D      136790109  0E      171569073  0F      217549820  0G       97687239  0H       20521878
0I       29826547  0J       46243665  0K       46243665  11      562376478  12      535075094
13      382220246  14      266687357  15      304225589  16      291964850  17      275272675
18      337517655  19      340329633  1A      221956382  1B      224642596  1C      145182537
1D      148864573  1E      153392057  1F      145179847  1G      128448238  1H       25721787
1I       46243665  1J       46243665  1K       46243665  22      394180913  23      374170324
24      421279619  25      355689902  26      337140775  27      337971166  28      315660449
29      133289914  2A      190418753  2B      177652639  2C      159252872  2D      186971745
2E      210906708  2F      128448238  2G      128448238  2H       25721787  2I       46243665
2J       46243665  2K       46243665  33      386286885  34      367697626  35      369509416
36      331171353  37      308079591  38      185572641  39      227726472  3A      166478450
3B      166160840  3C      167300080  3D      166160840  3E       92487330  3F      133433981
3G       96053850  3H       46243665  3I       46243665  44      273536193  45      289825756
46      239596443  47      137728432  48      164454704  49      190415740  4A      170599145
4B      160753697  4C      144800020  4D       92487330  4E       94853170  4F      102904859
4G       46297956  4H       46243665  55      265213303  56      145435709  57      145435709
58      152140424  59      190415740  5A      157082670  5B      131192969  5C       92487330
5D       92487330  5E       98957930  5F       82069800  5G       46243665  5H       18609339
66      138730995  67      157923806  68      124873565  69      173317376  6A      138473331
6B      122809264  6C       92487330  6D       92487330  6E      128238702  6F       56735958
6G       35960908  77       92487330  78      177172406  79       92487330  7A       92487330
7B       92487330  7C       92487330  7D      118319705  7E      126336883  88       78557168
89       92487330  8A      119841842  8B      125933477  8C      121301247  8D      109494365
8E        6470601  99      156734405  9A      125574319  9B      122299787  9C       84391619
AA       46553120  AB       36312758  000      83238597  001     533054159  002     556361447
003     538406635  004     373045959  005     422808828  006     185025988  007     130665609
008     313702433  009     364955600  00A     266149299  00B     251707571  00C     232818207
00D      90546444  00E     125325409  00F     171306155  00G      51443575  011     516132813
012     488831429  013     335976581  014     220443693  015     257981924  016     245721185
017     229029011  018     291273990  019     294085968  01A     175712717  01B     178398931
01C      98938873  01D     102620908  01E     107148392  01F      98936182  01G      82204573
022     347937248  023     327926659  024     375035954  025     309446238  026     290897110
027     291727501  028     269416784  029      87046249  02A     144175088  02B     131408975
02C     113009207  02D     140728080  02E     164663043  02F      82204573  02G      82204573
033     340043220  034     321453961  035     323265751  036     284927688  037     261835927
038     139328977  039     181482807  03A     120234785  03B     119917175  03C     121056415
03D     119917175  03E      46243665  03F      87190316  03G      49810185  044     227292528
045     243582091  046     193352778  047      91484767  048     118211039  049     144172075
04A     124355480  04B     114510032  04C      98556355  04D      46243665  04E      48609506
04F      56661195  04G       6580229  055     218969638  056      99192044  057      99192044
058     105896759  059     144172075  05A     110839005  05B      84949304  05C      46243665
05D      46243665  05E      52714265  05F      35826135  066      92487330  067     111680142
068      85100501  069     127073711  06A      92229666  06B      76565599  06C      46243665
06D      46243665  06E      81995037  06F      10492293  077      61658220  078     135061449
079      46243665  07A      46243665  07B      46243665  07C      46243665  07D      72076040
07E      80093218  088      39278584  089      46243665  08A      73598178  08B      79689812
08C      75057582  08D      78543773  099     110490740  09A      79330655  09B      76056122
09C      58583794  0AA      33982040  0AB      27396396  111     509233222  112     321778882
113     166389931  114     350422631  115     312158365  116     259536120  117     302562141
118     223526071  119     107450899  11A     113009207  11B     117629795  11C     113009207
11D     115463898  11E     165583349  11F      92487330  11G      94613374  11H       5199910
122     130094297  123     320955065  124     333033533  125     305249104  126     278541989
127     257096614  128     102357913  129     141334418  12A     128491874  12B     126652667
12C     121056415  12D     119436462  12E      46243665  12F      98717664  12G      71921816
133     283298146  134     247165807  135     220365457  136     177063616  137      94661219
138     101131820  139     130172257  13A     117645985  13B     101340708  13C      94661219
13D      46243665  13E      52714265  13F      72375738  144     186327047  145      95704096
146      95848136  147      95848136  148      99952896  149     133152385  14A      91518809
14B      86965734  14C      46243665  14D      59104558  14E      71965452  14F      35693919
155     122478421  156     111096669  157     111096669  158     138877367  159     118795847
15A      84760571  15B      46243665  15C      46243665  15D      77194257  15E      92096344
166      92487330  167      97033476  168     137513564  169      46243665  16A      46243665
16B      46243665  16C      72051490  16D      83752369  16E      82791675  177      99636468
178      42110957  179      46243665  17A      47743644  17B      74720881  17C      79124084
17D      77194257  17E      74312176  188      39278584  189      70284742  18A      79916250
18B      66971400  18C      52714265  199     102552057  19A      57203443  19B      46243665
1AA       9571121  1AB       1129960  222     298155562  223     316326069  224     258496319
225     212633059  226      77955637  227     102887149  228     113286969  229     142077623
22A     117185831  22B     104753841  22C      94898805  22D      50237837  22E      74532809
22F      74532809  233     257088673  234     207378075  235      98046201  236      98517594
237     103605072  238     111618624  239     141301189  23A      92469561  23B      84329391
23C      46243665  23D      92487330  23E      92487330  244     105702587  245     105702587
246     105702587  247     105702587  248     135699904  249      46243665  24A      52529205
24B      66146191  24C      92487330  24D      96774783  24E      94773388  255      92487330
256      92487330  257     117743089  258      46243665  259      46243665  25A     103828822
25B      96873529  25C      83514551  25D      81593164  25E      77750388  266     126989998
267     129837507  268      39773064  269      71965452  26A      93149863  26B      80243167
26C      61089211  26D      59167823  26E      54680551  277      30829110  278      67832744
279     110218936  27A      78039726  27B      64868438  27C      46243665  288     111244036
289      97773277  28A      39958125  28B      26341139  299      52462003  333     198373456
334      88878908  335     114621515  336      92487330  337      94635736  338     135769453
339      46243665  33A      87699919  33B      92487330  33C      95629371  33D      94010505
33E      94170519  344      99537751  345     114029188  346     101764457  347     125624827
348      46243665  349     132205056  34A      92148901  34B      84209416  34C      71999540
34D      70887585  355     128520624  356     134683503  357     139219357  358      70492971
359     122952889  35A      77750388  35B      66760294  35C      48251681  35D      46243665
366     143186449  367      67283560  368     107056624  369     110949355  36A      55160026
36B      46243665  36C      25203770  377     123316440  378     122768746  379      83615403
37A      23658676  388      13819031  444     173519035  445     129013845  446      82859361
447      66274995  448     121858235  449     106325967  44A      60612622  44B      48233344
455      92487330  456     118614201  457     120473383  458     103397204  459      20116793
466     117130613  467     105109905  468       9229643  477      28528009  555     112824859
556      96420824  557      60952643  566      21123550  0000     36994932  0001    480358951
0002    489595905  0003    464733125  0004    313392864  0005    363155734  0006    133227951
0007     84421944  0008    267458768  0009    318711935  000A    219588025  000B    205463906
000C    186574542  000D     44302780  000E     70872224  000F    105357784  0011    449367271
0012    416865977  0013    287559027  0014    170839221  0015    193128920  0016    199477520
0017    182785346  0018    245030325  0019    240143125  001A    129469052  001B    129844972
001C     52695208  001D     55149898  001E     60904727  001F     42286811  0022    301693583
0023    270565252  0024    315577033  0025    263202573  0026    244653446  0027    245483836
0028    223173119  0029     40802584  002A     87648666  002B     79032054  002C     66765542
002D     94484416  002E    118419378  0033    293799555  0034    271685086  0035    259005439
0036    238684023  0037    215592262  0038     86614711  0039    114717265  003A     73991120
003B     73673510  003C     74812751  003D     73673510  0044    181048863  0045    197338426
0046    147109114  0047     45241102  0048     67862614  0049     97928410  004A     78111815
004B     68266367  004C     52312690  0055    172725973  0056     52948380  0057     52948380
0058     59653094  0059     97928410  005A     64595340  005B     38705639  0066     46243665
0067     60890330  0068     45327437  0069     80830046  006A     45986001  006B     30321934
0077     30829110  0078     92950493  0111    447667589  0112    275535217  0113    103418161
0114    286610097  0115    265914701  0116    213292455  0117    256318476  0118    176462797
0119     43634389  011A     66765542  011B     71386131  011C     66765542  011D     69220233
011E    119339684  0122     83850632  0123    265141299  0124    286789868  0125    259005439
0126    232298324  0127    210852949  0128     50914338  0129     87377692  012A     82248209
012B     80409002  012C     74812751  012D     73192797  0133    237054481  0134    200922142
0135    174121792  0136    130819951  0137     48417554  0138     54888155  0139     83928592
013A     71402320  013B     55097043  013C     48417554  0144    140083382  0145     49460432
0146     49604472  0147     49604472  0148     53709231  0149     86908720  014A     45275144
014B     40722069  0155     60685707  0156     64853004  0157     64853004  0158     92633702
0159     72552182  015A     38516906  0166     46243665  0167     50789811  0168     97740500
0177     68807358  0222    247995217  0223    255276248  0224    212252654  0225    166389395
0226     31711973  0227     51443575  0228     56643484  0229     77879437  022A     70942167
022B     58510176  022C     47449403  0233    210845008  0234    161134410  0235     51802536
0236     52273929  0237     57361407  0238     65374959  0239     95057524  023A     46225896
023B     38085727  0244     59458922  0245     59458922  0246     59458922  0247     59458922
0248     89456239  0255     46243665  0256     46243665  0257     71499424  0266     74713873
0267     83593842  0333    152129791  0334     42635243  0335     68377850  0336     46243665
0337     48392071  0338     84738377  0344     53294086  0345     67785523  0346     55520792
0347     79381162  0355     82276959  0356     77126801  0357     78618002  0366     71593224
0444     86759517  0445     64160841  0446     32152553  1111    357286554  1112    127552427
1113    220808071  1114    275369496  1115    211872947  1116    241316407  1117    199264981
1118     53946869  1119    114284168  111A     63466753  111B     84635168  111C     75733057
111D     62673029  1122    259272355  1123    251609792  1124    210805391  1125    178064330
1126     32085823  1127     46243665  1128     57463093  1129     86106621  112A     59424001
112B     46252712  112C     27363348  1133    204227411  1134    162857196  1135     55879636
1136     62971769  1137     62971769  1138     63791378  1139     80544615  113A     35931237
113B     16491971  1144     81381402  1145     63812534  1146     63812534  1147     63812534
1148     77803894  1155     77341765  1156     46243665  1157     97209048  1166     46243665
1167     81350196  1222    186829790  1223    184690917  1224     33259241  1225     33259241
1226     46243665  1227     51443575  1228     67180749  1229     79624308  122A     23492764
122B     11060774  1233     41980737  1234     37049700  1235     55813766  1236     55813766
1237     80559784  1238     61013676  1244     46243665  1245     46243665  1246     64551151
1247     60998030  1255     78391255  1256     56345354  1266     52276125  1333     41499086
1334     46243665  1335     46243665  1336     64470706  1337     45874907  1344     48910981
1345     46243665  1346     37130144  1355     54018190  1444     39310115  1445     12867969
2222    150795230  2223     68588007  2224     50160346  2225     50160346  2226     50160346
2227     85029323  2228     54553002  2233     67880789  2234     61049822  2235     61049822
2236     61049822  2237     40665076  2244     46243665  2245     49761957  2246     40299079
2255     28581858  2333     46243665  2334     46243665  2335     29380679  2336     28980729
2344     25290715  3333     46243665  3334     15203760  00001   414760657  00002   397035149
00003   397765558  00004   270156888  00005   276683781  00006    70321168  00007    38178279
00008   221215103  00009   272468270  0000A   172391530  0000B   159220242  0000C   140330877
00011   349176765  00012   324588909  00013   243518707  00014    98012970  00015   122624680
00016   141227940  00017   130090138  00018   207515240  00019   185314780  0001A    91636357
0001B    72529176  00022   260649828  00023   156981679  00024   208971547  00025   183027601
00026   179726404  00027   178718294  00028   159936247  00033   193800006  00034   177551725
00035   183209349  00036   159456141  00037   147583831  00044   113825530  00045   129224582
00046    87970672  00055    99663449  00111   355176594  00112   203569765  00113    40446392
00114   205032759  00115   185973037  00116   169004253  00117   189552934  00118   137168389
00122    33988670  00123   203690204  00124   219145676  00125   183564837  00126   177998007
00127   155322959  00133   189612754  00134   149407644  00135   129431579  00136    82402397
00144    87118104  00222   204400140  00223   203782930  00224   167325424  00225   132519248
00233   166749749  00234   113883582  00333   112331345  01111   275199044  01112    85078901
01113   163439453  01114   217707940  01115   168032239  01116   179750774  01117   156517409
01122   216281936  01123   196222896  01124   164288078  01125   138027976  01133   142251405
01134   100138072  01222   147876518  01223   134178360  02222   105966936  11111    77072775
11112   173381778  11113   162034751  11114   148558714  11115    93275321  11116    83936561
11122   119996248  11123   146169485  11222   130621911  000001  293299628  000002  257041492
000003  311818759  000004  248595074  000005  159232272  000011  202658210  000012  212736220
000013  206140877  000022  260502976  000111  212405607  000112  130433671  001111  176957489
\end{verbatim}}
\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 2 (624 entries)}\par
{\footnotesize\begin{verbatim}
-       129280512  0        97773789  1       185622006  2       126992765  3        81027360
4       201307386  5       121160318  6       255778523  7       278364291  8       167408858
9       106921004  A       124756453  B       126026893  C       126026893  D       127967778
E       137467078  F        99928486  G        89320260  H        46651763  I        79430564
J        63013447  K        96739419  00       66267065  01      154115283  02       95486041
03       49520636  04      169800663  05       89653595  06      224271799  07      246857567
08      135902135  09       75414281  0A       93249730  0B       94520170  0C       94520170
0D       96461055  0E      105960355  0F       68421763  0G       57813537  0H       15145040
0I       47923841  0J       31506723  0K       48369709  11      136634982  12       91102012
13      170682496  14      283403123  15      138424624  16      141161834  17      137375196
18      105924638  19       62150310  1A      128237367  1B      121570989  1C      124927126
1D      125803771  1E      166834937  1F       93342333  1G       43915525  1H       17553265
1I       31506723  1J       31506723  1K       48369709  22      174575637  23      177818649
24       79840381  25      120715534  26       98097376  27       82809270  28       79778646
29      202224790  2A      122120088  2B      128444337  2C      118510057  2D       88869797
2E       63013447  2F       61704233  2G       32712461  2H       52028601  2I       31506723
2J        1205738  33       88144722  34       76568959  35       44996799  36       68050109
37       71533140  38      101369769  39      108525150  3A       95113583  3B       83042052
3C       63013447  3D       63013447  3E       80196545  3F       26132073  3G       12653093
3H       31506723  44      115918853  45       78925700  46      107196074  47      150523016
48      137322420  49       94284792  4A       63013447  4B       63013447  4C       63013447
4D       65910482  4E       86917277  4F       10417530  4G       38032662  4H        2126044
55       75005665  56       70028720  57      123060878  58      126098140  59       67429045
5A       63013447  5B       63013447  5C       63013447  5D       87229877  5E       70888802
5F        1492219  5G        8326582  66       73040797  67       83690137  68      155383738
69       63013447  6A       63013447  6B       63013447  6C       69976121  6D       69015427
6E       32303361  6F        8216722  77      191306332  78       71278863  79       63013447
7A       92622929  7B       73831825  7C       64387143  7D       38007076  7E       28068511
7F       21089194  88       76943608  89       99561349  8A       37824796  8B       20727735
8C        6470601  8D        7924601  8E       19799070  99       31506723  9A       10959778
9C       13067369  9D       12400835  AA       21410961  AB       18480035  000      34760342
001     122608559  002      63979318  003      18013913  004     138293940  005      58146872
006     192765076  007     215350844  008     104395411  009      43907558  00A      61743007
00B      63013447  00C      63013447  00D      64954332  00E      74453632  00F      36915039
00G      26306814  011     105128259  012      59595288  013     139175772  014     251896400
015     106917901  016     109655110  017     105868473  018      74417915  019      30643587
01A      96730644  01B      90064266  01C      93420403  01D      94297048  01E     135328214
01F      61835610  01G      12408801  022     143068914  023     146311926  024      48333658
025      89208811  026      66590653  027      51302546  028      48271923  029     170718067
02A      90613365  02B      96937613  02C      87003334  02D      57363073  02E      31506723
02F      30197510  02G       1205738  033      56637999  034      45062236  035      13490076
036      36543385  037      40026417  038      69863045  039      77018426  03A      63606860
03B      51535328  03C      31506723  03D      31506723  03E      48689821  044      84412130
045      47418977  046      75689351  047     119016292  048     105815697  049      62778069
04A      31506723  04B      31506723  04C      31506723  04D      34403759  04E      55410553
055      43498941  056      51302763  057      91554155  058      94591417  059      35922322
05A      31506723  05B      31506723  05C      31506723  05D      55723154  05E      39382079
066      66321335  067      52183413  068     136994908  069      31506723  06A      31506723
06B      31506723  06C      38469398  06D      37508704  06E        796638  077     157587962
078      35639432  079      31506723  07A      61116206  07B      42325102  07C      32880420
07D       7056484  088      38471804  089      68054626  08A       6318073  111      47102365
112     147513393  113     283772692  114      74160848  115      75202996  116      69815310
117      43779350  118      74354323  119     135252578  11A      81758294  11B      79520869
11C      87923641  11D      82342724  11E      31506723  11F      30415189  122     310897437
123      82988380  124      32513252  125      31827157  126      39604499  127      49871919
128      67208390  129      57942143  12A      56131917  12B      44799836  12C      31506723
12D      42138146  12E      53814500  133      61662797  134      71900988  135      68940968
136      93633470  137      94069964  138      90411320  139      75572149  13A      31506723
13B      31506723  13C      31506723  13D      54628556  13E      68311175  144      85230004
145     104702952  146      95816112  147      97733269  148      92948518  149      31506723
14A      31506723  14B      31506723  14C      66368373  14D      59086388  14E      35011077
155      60651471  156      35890634  157      67094460  158      31629550  159      31506723
15A      31506723  15B      57218749  15C      47774067  15D      15862781  166      31958211
167      85572828  168      18388831  169      37905577  16A      54499724  16B      47914080
16C      12661572  177      70954318  178      35639432  179      69008221  17A      47410766
17B      13847886  188      81746857  189      43916517  222      90793163  223      45549873
224      59650169  225      75753058  226      84491030  227      71702990  228      71203484
229      62746476  22A      31506723  22B      38212544  22C      47163971  22D      88399954
22E      67087113  233      59415920  234      59799482  235      69538072  236      86771744
237      74846281  238      74594842  239      31506723  23A      48369709  23B      48889055
23C      74764906  23D      27409286  23E      25407891  244      68606214  245      74140925
246      70845763  247      83061899  248      31506723  249      31506723  24A      66179802
24B      45607523  24C       5907407  255      91913083  256      73359587  257      59891718
258      31506723  259      83227093  266      23349628  267      31506723  268      72849218
269      43263454  277      75896757  278      73255877  279       8156877  288      13501893
333      69458666  334      66621869  335      40879261  336      70605850  337      76438961
338      32911525  339      92836980  33A      30406219  33B      16501019  344      55963025
345      57186761  346      59859682  347      31506723  348      63472402  349       4699353
355      36033295  356      27177670  357      23582299  358      65830153  366       8712750
367      83254705  368      17298285  377      25635662  444       5473678  445      29760370
446      66768393  447      82383524  455      52715500  456      16181308  0000      3253619
0001     60694880  0002      8482707  0003      2705612  0004     84055079  0005     27856792
0006    158449947  0007    183844121  0008     57688583  000A     30553893  000B     31506723
000C     31506723  000D     33447609  000E     40086862  0011     54876688  0012     53810352
0013     84078729  0014    193147674  0015     80205959  0016     74914885  0017     73170168
0018     41719610  0019      5644460  001A     65223920  001B     59676255  001C     61913680
001D     62498109  001E    102660205  0022     92472828  0023    109246984  0024     20638179
0025     43252269  0026     25767530  0027     19795823  0028     11815043  0029    124094363
002A     57797428  002B     62119464  002C     55496611  002D     25856350  0033     25131275
0034     17080724  0036      1240460  0037      2245078  0038     35740350  0039     56947008
003A     32100136  003B     20028605  0044     52905407  0045     15423348  0046     41855466
0047     81223331  0048     78413733  0049     31271345  0055     11992218  0056     32576806
0057     52363219  0058     63084694  0059      4415598  0066     47549589  0067     25222837
0068     97377693  0077    123869592  0111     30917609  0112    116006670  0113    246501252
0114     50525421  0115     24237612  0116     34708779  0117     12272627  0118     40067401
0119     98542294  011A     50251571  011B     48014146  011C     56416917  011D     50836000
0122    262142178  0123     51309938  0124      1006529  0126      8097776  0127     18365195
0128     36939683  0129     20414870  012A     24625194  012B     13293113  0133     30156074
0134     40394264  0135     37434245  0136     62126746  0137     62563241  0138     58904597
0139     44065425  0144     53723281  0145     73196229  0146     64309389  0147     66226546
0148     61441795  0155     44693798  0156     17164677  0157     35587736  0158       122826
0166     25238750  0167     54066104  0177     37235948  0222     55924186  0223     28849306
0224     28143446  0225     44246335  0226     52984307  0227     45396176  0228     50096580
0229     49194274  0233     27909197  0234     28292759  0235     38031349  0236     55265021
0237     43339557  0238     43088119  0244     37099491  0245     42634202  0246     39339040
0247     51555176  0255     60406360  0256     54633630  0257     28384994  0266     15798482
0333     37951942  0334     35115145  0335      9372538  0336     39099127  0337     44932238
0344     24456302  0345     25680037  0346     28352959  1112    150507681  1113     96171303
1114      8075988  1115     38224653  1117     30873470  1118     34602941  1119     31795438
111A     44326956  111B      9987254  1122     38305818  1123     21135702  1124     16396512
1125     30138008  1126     47262835  1127     31506723  1128     31810890  1129     41887396
1133     15834231  1134     31009808  1135     63822234  1136     40871248  1137     37271441
1138     40051639  1144     15764129  1145     43094087  1146     27235234  1147     28093169
1155     39325944  1156     48842521  1166     51681400  1222     18504879  1223     35075469
1224     44518142  1225     62380550  1226     48755259  1227     43555349  1228     35741962
1233     55253290  1234     50442508  1235     31998875  1236     31678442  1237      6932424
1244     31506723  1245     37796305  1246      5930999  1333     36251302  1334     31506723
1335     31506723  1336       587786  1344     21729578  2222     54299352  2223     16441315
2224     34868977  2225     34868977  2226     46046933  2233      9869599  2234     16700567
2235      6317393  2244     10679985  2333     31506723  2334      7759511  3333      2228780
00006   118518005  00007   152337398  00013     3755903  00014   122050196  00015    56215688
00016    46514070  00017    43417510  00022     7712127  00023    55700234  00033    24917591
00112    91680565  00113   165338205  00114     8774143  00116     9781894  00122   203403356
00123    33165947  01111     4337122  01112   115230819  01113    67129680  01122     7482460
11111    44011070  11112    28880805  000000  109758799  000002   57352024
\end{verbatim}}
\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 3 (432 entries)}\par
{\footnotesize\begin{verbatim}
-        67451944  0        50588958  1        46773729  2        33725972  3        50196787
4        49033772  5        49657600  6       134212897  7       154809552  8        52251839
9        38188123  A        50588958  B        50588958  C        50588958  D       188998448
E       141013596  F        33725972  G        33725972  H        36934249  I        33725972
J        33725972  00       33725972  01       29910743  02       16862986  03       33333801
04       32170786  05       32794614  06      117349911  07      137946566  08       35388853
09       21325137  0A       33725972  0B       33725972  0C       33725972  0D      172135462
0E      124150610  0F       16862986  0G       16862986  0H       20071263  0I       16862986
0J       16862986  11       16862986  12       41327631  13       67152593  14       23721189
15      101401086  16       92315277  17      101616133  18       40345390  19       58009337
1A       41725515  1B       32534390  1C       62210356  1D       83268879  1E       35788841
1F       16862986  1G       16862986  1H       51338322  1I       16862986  1J       16862986
22       50378478  23       19696652  24       24321960  25       19276154  26       41834100
27       45113860  28       39978879  29       76604867  2A       31010713  2B       24281290
2C       33725972  2D       33725972  2E       33725972  2F       16862986  2G       16862986
2H       16862986  2I       15942679  33       49804615  34       33725972  35       33725972
36       30401387  37       38832161  38      101026161  39       28418546  3A       34508119
3B       33725972  3C       33725972  3D       32943825  3E       69231269  3G       21867339
3H       16862986  44       42293846  45       33237067  46       36586666  47       67052966
48       39947783  49       33725972  4A       16243895  4B       12918055  4C        9982368
4D       57476634  4E       32182612  55       32009185  56       75225880  57       73944270
58       33725972  59       30821349  5B       12718413  5C       32534688  5D        6396870
5E       14345956  66      123237683  67       82217575  68       13097893  69       33725972
6B        2492779  6C        6962674  6D        6001980  6E        5041287  77       28859901
78       33725972  79       60242662  7A        5198563  7B       10818379  7C        1373696
7F       24800457  88       96200144  89       36353838  8A        2165862  8D        8431493
8E       21037016  99       16862986  9B        1063022  9C        7014457  9D       16054122
9E        3969342  AC       35903428  BB       41621504  000      16862986  001      13047757
003      16470815  004      15307800  005      15931628  006     100486925  007     121083580
008      18525867  009       4462151  00A      16862986  00B      16862986  00C      16862986
00D     155272475  00E     107287624  012      24464645  013      50289607  014       6858203
015      84538100  016      75452291  017      84753147  018      23482404  019      41146351
01A      24862529  01B      15671404  01C      45347370  01D      66405893  01E      18925855
022      33515492  023       2833666  024       7458974  025       2413168  026      24971114
027      28250874  028      23115893  029      59741881  02A      14147727  02B       7418304
02C      16862986  02D      16862986  02E      16862986  033      32941629  034      16862986
035      16862986  036      13538401  037      21969175  038      84163175  039      11555560
03A      17645133  03B      16862986  03C      16862986  03D      16080839  03E      52368283
044      25430860  045      16374081  046      19723680  047      54671659  048      23084797
049      16862986  04A       8121948  04B       6459027  04C        243926  04D      40613648
04E      15319626  055      16004593  056      55461129  057      73482453  058      16862986
059      15410674  05C      25966903  066      95894835  067      80253841  069      16862986
077      28859901  078      16862986  079      43379676  088      79337158  089      19490852
111      17476083  112      56149685  113      27829934  114       7165414  115      14627161
116      54027754  117      25859737  118      43844513  119      70251401  11A      55088986
11B      39534534  11C      16862986  11D      18067825  11E      16862986  122      36080517
123      25679403  124      17832398  125      16542552  126      16862986  127      16862986
128      38674510  129      70780233  12A      16862986  12B      16862986  12C      16862986
12D       6231564  12E      65746612  133      37212502  134      16862986  135      16862986
136      16862986  137      63542689  138      54362654  139      16862986  13A      16862986
13B      16862986  13C      16862986  13D      41047841  13E      19831598  144      18129065
145      32898572  146      36875624  147      38472059  148      16862986  149      16862986
14A       8121948  14B       6459027  14C       2489058  155      67084510  156      75232279
157      41633824  158      16862986  159      15410674  166      92021729  167      19984553
168      13097893  169      64924519  178      64169673  179      25251139  188       5929550
222      39753816  223      19377197  224      16862986  225      16862986  226      84035262
227      64457694  228      60495035  229      16862986  22A      16862986  22B      10157166
22D       2822118  233      17299144  234      20382515  235      24289116  236      24480194
237      51103632  238      16862986  239      16862986  244      23485822  245      26081309
246      35290781  247      12381307  248      16862986  249      81462864  255      16004593
256      19764751  257        461817  258      83208209  259       8714871  266      20478704
267       1963734  268      34055317  277      49600915  333      18522212  334      33725972
335      64312389  336      44028089  337      16862986  338      10670773  339      20485409
344      57202560  345      16862986  346      16862986  347      12381307  348      42398859
355      11478021  444       2380179  0006     66760953  0007     82381192  000D    108022864
000E     72034225  0011      4125738  0012      7601659  0013     29288507  0014      7871374
0015     50137452  0016     40424190  0017     47317746  001C     23338842  001D     48082458
0022     13335741  0029     29540918  0033     16078643  0038     76386762  0039      3779147
0047     39082076  0048      6221811  0056     35696379  0057     70420523  0066     67546184
0067     78290107  0068      8130491  0077     28859901  0111       613097  0112     26691165
0113     18725116  0116     32344493  0117      7222743  0119     48914704  011A     33832554
011B     22668532  0123      9898053  0128     25773417  0129     67650859  0133     20349516
0137     46679703  0138     37499668  0145     16035585  0146     20012638  0147     26090753
0155     51079917  0156     55467528  0157     41172007  0166     64678881  0167     18020819
0222     18451292  0226     67172276  0227     45275117  0228     43632049  0234      3519529
0235      7426130  0236      7617208  0237     34240646  0244      6622836  0245      9218323
0246     18427795  0333      1659226  0334     16862986  0335     47449403  0336     27165103
0344     40339574  1111     16862986  1112     54649587  1115      6734695  1118     97807567
1119     30284120  1122     14776386  1125      3353699  1126     36280332  1127     31232527
1128     62018437  1135      6868994  1136     13925093  1137     34076129  1145     11411363
1146      9617454  1155     11532943  1222     78790884  1223      4009421  1224     55240882
1225     35439650  1226     36080517  1227     38400109  1233     15135873  1234     16750763
1235     27924283  1236     15781351  1244     24523106  1333     16862986  1334     24622497
2223     28845158  2224     21302525  2225     29787295  2233     22763724  2234     19377197
2333     18171459  00001    15979551  00002       41993  00011    26379524  00023    28735637
000000 1890241201  000001  232650656  000002  182775366  000003  210494537  000005   65910039
000011   77013639  000111    3314804
\end{verbatim}}
\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 4 (51 entries)}\par
{\footnotesize\begin{verbatim}
-       581297953  E         1785199  G       101479034  H       138973909  I        94898805
J        48655141  K        47449403  1C       27538591  1G       37166646  1H       52649312
1I       47449403  1J        1205738  2H       47449403  3E       18281580  47       16896814
56       62928504  79       43135400  7F        7885073  8E       76622385  9D       74097101
119       5471625  128      85114385  137      24108244  145      26847633  146      13482330
156       2132918  169       5754127  178      10313293  226      40157834  227      36413976
235      65926312  236      35566802  244      46541649  245      19950419  258        512339
334      55208914  1118     13304752  1126     77317707  1127     72785826  1135     37535769
1136     27729184  1144     50477807  1224     59928432  1225     32106886  1226     13497547
1233     79371060  1234     41254324  1333     49678183  2223     76946172  2224     38245141
2233     42857138
\end{verbatim}}
\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 5 (3 entries)}\par
{\footnotesize\begin{verbatim}
H        43169800  9E       59594858  2222     23607960
\end{verbatim}}

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}

\begingroup
\small
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{\refname}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\setlength{\baselineskip}{.96\baselineskip}

\bibitem{Arz} L. Arzeno,
\href{https://doi.org/10.5281/zenodo.25455811}{Unconditional refinements of Proposition $(1-a)$ and Goldbach
Proposition $(1+a)$, multi-profile fractional bounds for $H_2$, and rational shifted
convolutions for $r(n)$}, Zenodo, version~3.1.0, 20 December 2026.

\bibitem{ABL} E. Assing, V. Blomer and J. Li,
\href{https://arxiv.org/abs/2005.13915}{Uniform Titchmarsh divisor problems},
\href{https://doi.org/10.1016/j.aim.2021.108076}{Adv. Math. \textbf{393} (2021), Paper No.~108076}.

\bibitem{ChanOct} S. Chan,
\href{https://doi.org/10.5281/zenodo.23724359}{A $(1+1.7482)$ theorem for the Goldbach problem},
Zenodo, version~3, October 2026.

\bibitem{Chan} S. Chan,
\href{https://aixiv.online/abs/2611.00586}
{Theorem $(1+1.75)$ on the Goldbach conjecture}, aiXiv:2611.00586v1, 6 November 2026.

\bibitem{Dav} H. Davenport,
\href{https://doi.org/10.1093/qmath/os-8.1.313}{On some infinite series involving arithmetical functions~(II)},
Quart. J. Math. Oxford Ser. \textbf{8} (1937), 313--320.

\bibitem{Del} P. Deligne,
\href{https://numdam.org/articles/10.1007/BF02684373/}{La conjecture de Weil I},
Publ. Math. IH\'ES \textbf{43} (1974), 273--307.

\bibitem{DI} J.-M. Deshouillers and H. Iwaniec,
\href{https://doi.org/10.1007/BF01390728}{Kloosterman sums and Fourier coefficients of cusp forms},
Invent. Math. \textbf{70} (1982), 219--288.

\bibitem{Dr} S. Drappeau,
\href{https://doi.org/10.1112/plms.12022}{Sums of Kloosterman sums
in arithmetic progressions, and the error term in the dispersion method},
Proc. Lond. Math. Soc. (3) \textbf{114} (2017), no.~4, 684--732.

\bibitem{Feldman} J. Feldman,
\href{https://personal.math.ubc.ca/~feldman/m121/pi.pdf}{Computation of $\pi$},
University of British Columbia, 2003.

\bibitem{Ford} K. Ford,
\href{https://ford126.web.illinois.edu/Sieve_methods_notes_part6.pdf}
{Sieve methods}, lecture notes, Spring 2011, Chapter~VII, The linear sieve.

\bibitem{WuProject} The goldbach-lean project,
\href{https://github.com/subfish-zhou/goldbach-lean}{Wu04/Wu08: $1+1.8938$},
research code, GitHub, consulted 22 December 2026.

\bibitem{GT} B. Green and T. Tao,
\href{https://arxiv.org/abs/0807.1736}{The M\"obius function is strongly orthogonal to nilsequences},
\href{https://doi.org/10.4007/annals.2012.175.2.3}{Ann. of Math. (2) \textbf{175} (2012), no.~2, 541--566}.

\bibitem{Guo} Z. Guo, N. Z. Li, Z. Luo, Z. Shen and Z. Yan,
\href{https://arxiv.org/abs/2612.04463}{An explicit threshold for
$(1+1.70)$ in Goldbach's problem and a bound for all even integers},
arXiv:2612.04463v1, 2 December 2026.

\bibitem{HB} D. R. Heath-Brown,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa47/aa4713.pdf}
{The divisor function $d_3(n)$ in arithmetic progressions},
\href{https://doi.org/10.4064/aa-47-1-29-56}{Acta Arith. \textbf{47} (1986), no.~1, 29--56}.

\bibitem{HBidentity} D. R. Heath-Brown,
\href{https://doi.org/10.4153/CJM-1982-095-9}{Prime numbers in short intervals and a generalized Vaughan identity},
Canad. J. Math. \textbf{34} (1982), 1365--1377.

\bibitem{HK} P. Humphries and R. Khan,
\href{https://doi.org/10.1007/s00039-020-00526-4}{On the random
wave conjecture for dihedral Maa\ss{} forms},
Geom. Funct. Anal. \textbf{30} (2020), no.~1, 34--125.

\bibitem{Iw} H. Iwaniec, \emph{Spectral Methods of Automorphic Forms},
second edition, \href{https://doi.org/10.1090/gsm/053}{Graduate Studies in Mathematics \textbf{53}},
American Mathematical Society, Providence, RI, 2002.

\bibitem{IK} H. Iwaniec and E. Kowalski,
\emph{Analytic Number Theory}, Amer. Math. Soc. Colloq. Publ.
\href{https://doi.org/10.1090/coll/053}{\textbf{53}}, American Mathematical Society, Providence, RI, 2004.

\bibitem{Ked} K. S. Kedlaya,
\href{https://kskedlaya.org/ant/book-analytic-nt.html}{Notes on analytic number theory},
revised notes for MIT 18.785, Chapters~10, 16 and~17.

\bibitem{Keq} keqing (alias \texttt{muxkin}), Open Conjecture Formalization Community,
\href{https://doi.org/10.5281/zenodo.25094678}{Formalizing asymmetric Chen--Goldbach and shifted twin-prime theorems in Lean~4:
conditional $(1\pm(1+\epsilon))$ under Elliott--Halberstam and unconditional
$(1\pm1.88)$ via pure Bombieri--Vinogradov}, software, Zenodo, version~1.0.2, 11 December 2026.

\bibitem{KS} H. H. Kim and P. Sarnak,
Refined estimates towards the Ramanujan and Selberg conjectures,
Appendix 2 to H. H. Kim, Functoriality for the exterior square of
$\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$,
\href{https://doi.org/10.1090/S0894-0347-02-00410-1}{J. Amer. Math. Soc. \textbf{16} (2003), no.~1, 139--183}.

\bibitem{LL} J. Li and J. Liu,
\href{https://arxiv.org/abs/2606.05224}{Theorem $(1+1.9)$ on the Goldbach conjecture},
arXiv:2606.05224v2, 8 August 2026.

\bibitem{LLcond} J. Li and J. Liu,
\href{https://hexagonmath.org/2612.01076v1}{A conditional proof of the Goldbach conjecture},
Hexagon preprint 2612.01076, version~1, 10 December 2026.

\bibitem{May} J. Maynard,
\href{https://arxiv.org/abs/2006.08250}{Primes in arithmetic
progressions to large moduli III, uniform residue classes},
\href{https://doi.org/10.1090/memo/1544}{Mem. Amer. Math. Soc. \textbf{306} (2025), no.~1544, v+98~pp.}.

\bibitem{Mertens} F. Mertens,
\href{https://doi.org/10.1515/crll.1874.78.46}{Ein Beitrag zur analytischen Zahlentheorie},
J. Reine Angew. Math. \textbf{78} (1874), 46--62.

\bibitem{DLMF} National Institute of Standards and Technology,
\href{https://dlmf.nist.gov/}{Digital Library of Mathematical Functions},
Release 1.2.9, 15 December 2026, Chapters~1, 4, 5 and~10.

\bibitem{Pas} A. Pascadi,
\href{https://doi.org/10.1017/fmp.2026.10025}{Large sieve inequalities
for exceptional Maass forms and the greatest prime factor of $n^2+1$},
Forum Math. Pi \textbf{14} (2026), Paper No.~e8, 54~pp.

\bibitem{Saha} A. Saha,
\href{https://arxiv.org/abs/1509.07489}{Hybrid sup-norm bounds for Maass newforms of powerful level},
\href{https://doi.org/10.2140/ant.2017.11.1009}{Algebra Number Theory \textbf{11} (2017), no.~5, 1009--1045}.

\bibitem{Shi} P. Shi, \href{https://hexagonmath.org/pdf/2612.00670v1}
{Directed Buchstab quadrature for a factor-restricted Goldbach sieve}, Hexagon preprint 2612.00670, version~1, 7 December 2026.

\bibitem{Su} X. Su and ChatGPT,
\href{https://github.com/bill137sxj/goldbach-1-plus-1.74695}{A sieve deduction at Goldbach $1+1.73808$},
research note, 26 November 2026, with earlier calculations and
refinements of 29 November 2026.

\bibitem{Vah} A. H. Vahedi,
\href{https://doi.org/10.5281/zenodo.25398430}{Variational linear-sieve weights for Chen's $(1+\alpha)$ problem under
Elliott--Halberstam, Ford--Maynard polytope thresholds for binary Goldbach,
and non-Archimedean obstructions to $\theta=5/8$}, Zenodo, version~2 (2026).

\bibitem{WZS} J. Wang, T. Zhu and X. Song,
\href{https://arxiv.org/abs/2612.04863}{The $(1+1.745928)$ bound in Goldbach's problem
via a quadratic refinement of Chen's weight}, arXiv:2612.04863v1 (2026).

\bibitem{Young} M. P. Young,
\href{https://arxiv.org/abs/1710.03624}{Explicit calculations with Eisenstein series},
\href{https://doi.org/10.1016/j.jnt.2018.11.007}{J. Number Theory \textbf{199} (2019), 1--48}.

\bibitem{Zhang8} R. Zhang,
\href{https://doi.org/10.5281/zenodo.23649264}{Theorem $(1+1.8)$ on the Goldbach conjecture},
Zenodo (2026).

\bibitem{Zhang75} R. Zhang,
\href{https://doi.org/10.5281/zenodo.24184562}{Theorem $(1+1.75)$ on the Goldbach conjecture},
Zenodo (2026).

\bibitem{Zhu1} W. Zhu,
\href{https://doi.org/10.5281/zenodo.24653682}{Theorem $(1+1.73307428661835795213)$ on the Goldbach conjecture},
Zenodo, version~1 (2026).

\bibitem{Zhu} W. Zhu,
\href{https://doi.org/10.5281/zenodo.24690767}
{Theorem $(1+1.70845)$ on the Goldbach conjecture and
Theorem $(1-1.67293)$ on the twin prime conjecture}, Zenodo, version~2, 30 November 2026.

\bibitem{Zhu2} K. W. Zhu,
\href{https://doi.org/10.5281/zenodo.25366118}
{Theorem $(1+1.69977)$ on the Goldbach conjecture for all sufficiently large even numbers,
with a stacked bound $(1+1.69428)$ and a twin-prime analogue $(1-1.67174)$},
Zenodo, announcement, 18 December 2026.

\end{thebibliography}
\endgroup
\end{document}